\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage{amsmath,amssymb,amscd,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,needspace}
\usepackage{microtype}
\usepackage[margin=2.5cm]{geometry}
\usepackage{listings}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On the generalized Ogg conjecture},pdfauthor={},pdfsubject={Rational torsion and rational cuspidal divisors on modular Jacobians}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\OO}{\mathcal O}
\newcommand{\Gm}{\mathbf G_m}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Div}{Div}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PSL}{PSL}

\newcommand{\red}{\mathrm{red}}
\newcommand{\Crat}{C_{\mathrm{rat}}}
\newcommand{\Cgeom}{C_{\mathrm{geom}}}
\newcommand{\Tors}{\mathrm{tors}}
\title[On the generalized Ogg conjecture]{On the generalized Ogg conjecture}
\date{November 26, 2026}

\begin{document}
\begin{abstract}
We prove that, for every positive integer $N$, every rational torsion
point of $J_0(N)$ is represented by a rational divisor of degree zero
supported on the cusps.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\section{Introduction}
For a positive integer $N$, the noncuspidal points of $X_0(N)$
classify elliptic curves equipped with a cyclic subgroup of order $N$, and
$J_0(N)=\Jac(X_0(N))$ is its Jacobian. Noncuspidal rational points on $X_0(N)$
describe cyclic isogenies over $\Q$; those on $X_1(N)$
describe elliptic curves with a specified rational point of order $N$.
These interpretations connect questions about elliptic curves to the
arithmetic of modular curves. The cusps supply rational base points
and explicit divisor classes in their Jacobians. Ogg's work on these
classes formed part of the development that led to Mazur's theorems
on rational torsion and Eisenstein ideals
\cite{Ogg1973,Ogg,Mazur}; see also the historical account
\cite{BalakrishnanMazur}.

In 1973, Ogg computed the order of the class
$[(0)-(\infty)]$ on $J_0(\ell)$ for a prime $\ell>3$:
it is the numerator of $(\ell-1)/12$
\cite[\S3, pp.~227--230]{Ogg1973}.
His calculation uses modular units obtained from the discriminant
and the Dedekind eta function. The same paper relates cuspidal
classes to unramified intermediate covers of
$X_1(\ell)\to X_0(\ell)$ and records the groups generated by cusps
at the genus-one levels. Ogg subsequently conjectured that
$[(0)-(\infty)]$ generates all of $J_0(\ell)(\Q)_{\Tors}$
\cite[Conjecture~2]{Ogg}. Mazur proved this conjecture in 1977:
for every prime $\ell\ge5$, the rational torsion group is cyclic
of the stated order, with this generator
\cite[Theorem~(1)]{Mazur}. His Eisenstein ideal compares the
Hecke action on cuspidal divisors, modular forms, and torsion
Galois representations. These comparisons remain central at
composite level, where the operators at primes dividing the level
and the fields of definition of the cusps also enter.

Let $\Crat(N)$ be the image in $J_0(N)(\Q)$ of the degree-zero
divisors defined over $\Q$ and supported on the cusps. Let
$\Cgeom(N)\subset J_0(N)(\overline{\Q})$ be the image of all
geometric degree-zero cuspidal divisors, and put
\[
 \Cgeom(N)(\Q)=\Cgeom(N)\cap J_0(N)(\Q).
\]
The Manin--Drinfeld theorem \cite{Manin,Drinfeld} gives
\[
 \Crat(N)\subseteq\Cgeom(N)(\Q)
       \subseteq J_0(N)(\Q)_{\Tors}.
\]
The generalized Ogg conjecture identifies the rational torsion
with the rational cuspidal classes. The equality of the two
cuspidal groups asks, in addition, for rational cuspidal divisor
representatives. Motivated by a question of Ribet, Yoo formulated
this assertion in \cite[Conjecture~1.3]{YooCuspidal}.
We prove both equalities at every level.

\begin{theorem}\label{thm:main}
For every positive integer $N$,
\[
 J_0(N)(\Q)_{\Tors}=\Crat(N)=\Cgeom(N)(\Q).
\]
\end{theorem}

\subsection{Previous results}
The extension from prime to prime-power level brought the
component groups of N\'eron models into the calculation.
For $N=\ell^r$, with $r\ge2$ and $\ell\ge5$ a prime satisfying
$\ell\not\equiv11\pmod {12}$, Lorenzini determined the
prime-to-$2\ell$ part of the rational torsion and identified it
with the corresponding cuspidal part \cite{Lorenzini}.
The proof uses specialization to component groups and explicit
relations among cusps. Ling subsequently computed rational
cuspidal subgroups and related component groups at odd
prime-power levels \cite{Ling}. These calculations made the
dependence on the exponent of a prime in the level explicit.

Takagi computed the cuspidal class number at squarefree level
\cite{Takagi}; this formula is an input to Ohta's comparison.
At squarefree level, Ohta proved the equality of rational torsion
and rational cuspidal groups on the $p$-primary part for every
$p\ge5$, and for $p=3$ when $3\nmid N$ \cite{Ohta}.
For general $N$, Ren proved that the rational torsion has
trivial $p$-primary part when
$p\nmid6N\prod_{\ell\mid N}(\ell^2-1)$ \cite{Ren}.
Ribet and Wake gave a proof for squarefree $N$ and
$p\nmid6N$ by comparing annihilators as modules over the Hecke
algebra \cite{RibetWake}. Their argument relates the torsion
comparison directly to the Eisenstein ideal and its action on
modular forms.

Yoo treated arbitrary levels at every prime $p\ge5$ satisfying
$p^2\nmid N$ \cite[Theorem~1.4]{Yoo}. The same theorem gives
the $3$-primary equality when $9\nmid N$ and either $3\nmid N$
or some prime divisor of $N$ is congruent to $-1$ modulo $3$.
Thus the known result at $p\ge5$ includes all multiplicities of
the other prime factors of $N$. We use precisely these
statements, recorded in Theorem~\ref{thm:published-yoo}.
The present argument treats the entire $2$-primary part,
the additional $3$-primary cases, and the $p$-primary parts with
$p\ge5$ and $p^2\mid N$.

Explicit calculations have also settled individual composite levels.
Lupoian computed two-torsion through theta hyperplanes and verified
the generalized Ogg conjecture for
$N=42,55,63,72,75$ \cite[Theorem~1]{Lupoian}.

The rationality of a cuspidal divisor representative has a
parallel history. Wang and Yang proved
$\Crat(N)=\Cgeom(N)(\Q)$ for $N=n^2M$, where $n\mid24$
and $M$ is squarefree \cite{WangYang}. Guo, Yang, Yoo, and Yu
proved this equality for $N=\ell^2M$, with $\ell$ any prime and
$M$ squarefree, including $\ell\mid M$ \cite{GuoYangYooYu}.
Their work develops modular-unit descriptions adapted to the
Galois orbits of cusps. Yoo computed the structure of
$\Crat(N)$ for general $N$ \cite{YooCuspidal}.
More recently, Yoo and Yu proved the equality of the two
cuspidal groups for $N=ML^2$, with $M$ squarefree and $L$ an
odd prime power or the product of two odd prime powers
\cite{YooYu}. In the present proof, the construction of
rational cuspidal divisors for every rational torsion point
gives both equalities in Theorem~\ref{thm:main}.

\subsection{The proof}
We first relate multiplicative torsion to congruence covers.
We construct a finite flat subgroup of the N\'eron model and a based
cover with integral expansions at every finite place.
The unbounded-denominators theorem of
Calegari, Dimitrov, and Tang \cite{CDT} makes this cover
congruence. Wohlfahrt's theorem \cite{Wohlfahrt} then identifies
its level from its compact cusp widths. The use of integral
root expansions in this argument appears in Yin
\cite[Proposition~8.1]{Yin}; Chi, Liu, and Nie apply the method
to isogeny lifts and the Manin constant
\cite[\S4]{ChiLiuNie}. Najman uses the common-cover construction
and a characteristic-two Hecke-socle comparison for rational
torsion on $J_1(p)$ \cite[\S\S3, 5]{NajmanTorsion}.
We give the integral subgroup and descent constructions needed
here in Section~\ref{sec:foundations} and at their later uses.

For the $2$-primary part at odd level and at level $2M$ with
$M$ odd, an integral Eisenstein-index calculation and the Hecke
socle bound compare torsion of every order with cuspidal
divisors. The odd-level calculation also gives a relation theorem
for the closed Gaussian points in the rational Picard group. This theorem
supplies the two divisor corrections in the passage from
$4M$ to $2M$.

At higher prime-power depth, the proof uses two degeneracy maps
on a common integral model. We compute their action on the
whole special fiber, including its multiplicities, and obtain
balanced identities for torsion classes. The subsequent
descent requires equality between function norms and cusp-unit
norms, with constants included. We prove this equality by
expanding eta products at the cusps and solving the resulting
integer congruences. Hilbert~90 first controls the divisors
fixed by a deck transformation and then descends a divisor
class to the lower curve. The induction at $3$ includes all
$\Q(\zeta_3)$-rational primary torsion. At $p\ge5$ it includes
the scalar-fixed primary torsion on the marked curve. Field
traces of the resulting cuspidal divisors give the required
rational representatives.

The proof ends in Section~\ref{sec:assembly} with the primary
decomposition of a rational torsion point. The appendix contains
the finite matrix, phase, group-ring, and norm calculations,
with their complete inputs, programs, and outputs.

\section{Divisors and congruence covers}
\label{sec:foundations}

For $N\ge1$, the congruence subgroups used below are
\[
 \begin{aligned}
 \Gamma(N)&=\ker\bigl(\SL_2(\Z)\longrightarrow
                               \SL_2(\Z/N\Z)\bigr),\\
 \Gamma_1(N)&=\left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}
       \in\SL_2(\Z):c\equiv0,\ a\equiv d\equiv1\pmod N\right\},\\
 \Gamma_0(N)&=\left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}
       \in\SL_2(\Z):c\equiv0\pmod N\right\}.
 \end{aligned}
\]
The map in the first line is reduction modulo $N$.

For a smooth compact modular curve $X$ over a number field $F$, write
$J_X=\Jac(X)$ and let $\Div^0_{\mathrm{cusp}}(X_{\overline F})$
be the group of geometric degree-zero divisors supported on its cusps.
Put
\[
 C_F(X)=\im\bigl(\Div^0_{\mathrm{cusp}}(X_{\overline F})^{\Gal(\overline F/F)}
                 \longrightarrow J_X(F)\bigr).
\]
For $X/\Q$, write $\Crat(X)=C_\Q(X)$.  Throughout, $X_0(N)$ is
the smooth compact modular curve over $\Q$, and we abbreviate
$J_N=J_{X_0(N)}$, $C_F(N)=C_F(X_0(N)_F)$, and
$\Crat(N)=C_\Q(N)$.  The cusp $\infty$ defines the Abel--Jacobi map
$x\mapsto[x-\infty]$.  Write $\Cgeom(N)$ for the image of all
geometric degree-zero cuspidal divisors; $\Cgeom(N)(F)$ denotes its
$\Gal(\overline F/F)$-fixed subgroup.  Put
\[
 \Sigma(N)=\ker\bigl(J_0(N)\longrightarrow J_1(N)\bigr).
\]
Here $J_0(N)=J_N$, $J_1(N)=\Jac(X_1(N))$, and the map is pullback
on Picard varieties.  The character realization of $\Sigma(N)$ uses the
maximal compact unramified quotient of $X_1(N)\to X_0(N)$.
Manin--Drinfeld gives the torsion of every cuspidal divisor class
\cite{Manin,Drinfeld}.  Consequently
\begin{equation}\label{eq:natural-inclusions}
 \Crat(N)\subseteq\Cgeom(N)(\Q)
       \subseteq J_N(\Q)_{\Tors}.
\end{equation}
For a positive integer $n$, we use the arithmetic functions
\[
 \begin{gathered}
 \tau(n)=\#\{d>0:d\mid n\},\qquad
 \sigma_1(n)=\sum_{d\mid n}d,\qquad
 \varphi(n)=\#(\Z/n\Z)^\times,\\
 \psi(n)=n\prod_{p\mid n}(1+p^{-1}),\qquad
 \omega(n)=\#\{p\text{ prime}:p\mid n\}.
 \end{gathered}
\]
The valuation $v_p$ on $\Q$ is normalized by $v_p(p)=1$.
Write $n_p=p^{v_p(n)}$, $\operatorname{oddpart}(n)=n/2^{v_2(n)}$,
and $\operatorname{num}(a/b)=a$ for positive coprime integers $a,b$.
For a finite group $G$, $|G|_p$ is the $p$-part of its order;
for an abelian group $A$, $A[p^\infty]$ is its $p$-primary torsion subgroup.
For an abelian variety or a $p$-divisible group $A$ over a field $F$, write
\[
 T_pA=\varprojlim_r A[p^r](\overline F),
\]
with transition maps $[p]$. For a group over a discrete valuation ring
of mixed characteristic, this notation refers to its generic fiber.
For a number field $F$, $\OO_F$ is its ring of integers, and
$\OO_{F,v}$ is the valuation ring of its completion $F_v$ at a finite place.
Put $\zeta_m=e^{2\pi i/m}$ and
\[
 \Phi_m(X)=\prod_{\substack{1\le a\le m\\\gcd(a,m)=1}}
                         (X-\zeta_m^a).
\]
Write $\mu_m$ for the group scheme defined by $T^m=1$, with
multiplication as its group law, and
$\mu_{p^\infty}=\varinjlim_r\mu_{p^r}$.
Define the cyclotomic characters by
\[
 \sigma\zeta_m=\zeta_m^{\chi_m(\sigma)},\qquad
 \chi_m:\Gal(\overline\Q/\Q)\longrightarrow(\Z/m\Z)^\times,
 \qquad \chi_{p^\infty}=\varprojlim_r\chi_{p^r}.
\]
For $z$ in the upper half-plane and $q=e^{2\pi iz}$, put
\[
 \eta(z)=q^{1/24}\prod_{n\ge1}(1-q^n),\qquad
 \Delta(z)=\eta(z)^{24},\qquad
 E_2(z)=1-24\sum_{n\ge1}\sigma_1(n)q^n.
\]

\begin{theorem}[Yoo, Theorem 1.4]\label{thm:published-yoo}
Let $\ell$ be a prime.  If $\ell\ge5$ and $\ell^2\nmid N$, then
$J_N(\Q)[\ell^\infty]=\Crat(N)[\ell^\infty]$.
For $\ell=3$, the same conclusion holds if $9\nmid N$ and either
$3\nmid N$ or some prime $q\mid N$ satisfies $q\equiv-1\pmod3$.
\end{theorem}
This is \cite[Theorem 1.4]{Yoo}.  The remaining three-primary cases at
depth at most one will be proved below by an auxiliary-prime descent.

\subsection{Correspondences and primary projections}
For a correspondence with maps $\alpha,\beta$, its Picard action is
$\beta_*\alpha^*$.  Its action on logarithmic differentials is
$\Tr_\beta\alpha^*$; under a principal polarization this is the
Rosati-transposed cotangent action.  We retain this convention at bad primes
as well as good ones.  For a finite map $f$ of degree $d$,
$f_*f^*=[d]$ on the lower Jacobian.

Whenever an integer prime to $\ell$ is inverted on a finite
$\ell$-primary group, the inverse means an integer inverse modulo the
exponent of that group.  If a descent gives a point $R$ with $mR$ torsion,
then $R$ is torsion and has primary projections.

\subsection{Integral models}
Katz--Mazur's cyclic moduli problem, together with a representable finite
\'{e}tale auxiliary level prime to the residue characteristic, has a regular
two-dimensional model.  Its compactification is the normalization of the
same $j$-line in its generic function field
\cite[Theorems 6.6.1--6.6.2 and 8.6.2--8.6.3]{KM}.
At a compact cusp, after a finite unramified coefficient extension, the
normalization has a cyclotomic coefficient discrete valuation ring (DVR)
and a Tate parameter.
At the coarse cusp $\infty$ of $X_0(N)$, at every prime, this parameter is
the unscaled $q$ and the complete ring is $\Z_\ell[[q]]$
\cite[8.11.10]{KM}\cite[proof of Proposition 2]{EdixhovenManin}.
The fine constructions below specify the auxiliary level, its connected
component, and the transported marking.

Let $R$ be an unramified complete DVR with perfect residue field, and let
$\mathscr X/R$ be a proper
flat regular model of a geometrically connected smooth curve.  Suppose it
has a smooth section meeting a component of multiplicity one.  The gcd of
the geometric component multiplicities is then one.  Raynaud's
cohomological-flatness criterion and Picard comparison give
\begin{equation}\label{eq:original-picard}
 \Pic^0_{\mathscr X/R}\simeq\mathcal J^0,
\end{equation}
where $\mathcal J$ is the N\'{e}ron model over $R$
\cite[Theorems 7.2.1, 8.1.4, and 8.2.1]{RaynaudPicard}.
The identity functor is smooth and separated.  One description of the
separatedness assertion is useful.  A generically trivial line bundle of
degree zero on every component is given by a vertical divisor $V$ with
$V\cdot C=0$ for every component $C$.  The kernel of the intersection matrix
is generated over $\Q$ by the whole fiber $F$.  Thus $V=aF$; the
multiplicity-one component forces $a\in\Z$, and $aF$ is principal.
After a ramified extension, we use the base change of
\eqref{eq:original-picard} and of this N\'{e}ron model.

For a finite flat commutative group $H$, Raynaud's Picard--torsor duality
identifies homomorphisms $H\to\Pic_{\mathscr X/R}$ with the corresponding
$H^D$-torsors, modulo torsors from the base
\cite[Proposition 6.2.1]{RaynaudPicard}; here $H^D$ is the Cartier dual.
Its hypotheses are properness, flatness, finite presentation, and universal
$H^0(\OO)=R$.  Rigidifying at the chosen section removes the base torsor.
If $H^D$ is \'{e}tale, the resulting
based torsor is finite \'{e}tale over the whole model.  Its generic
restriction is the based torsor associated with
$H_L\to\Pic_{\mathscr X_L/L}$, where $L=\operatorname{Frac}(R)$.

\subsection{Integral cusp expansions}
Applications of the unbounded-denominators theorem to congruence covers
appear in \cite{Yin,ChiLiuNie,NajmanTorsion}.  We use the following
number-field form.
\begin{lemma}\label{lem:based-integral-cover}
Let $X$ be a compact congruence modular curve over a number field $L$, with
its fixed modular function $j$, and let $Y\to X$ be a geometrically connected
finite cover unramified on the compact curves.  Fix a cusp of $Y$ and its
unscaled modular parameter $t$, after enlarging $L$ to contain its coefficient
field.  Suppose that, for every finite place $v$ of $L$, expansion on this
same based branch gives an embedding
\begin{equation}\label{eq:fraction-branch}
 L(Y)\hookrightarrow\operatorname{Frac}(\OO_{L,v}[[t]])
\end{equation}
compatible with one Laurent expansion over $L$, and that
$j(t)\in\OO_{L,v}[[t]][t^{-1}]$.  Then the analytic subgroup defining $Y$
is a congruence subgroup.
\end{lemma}
\begin{proof}
Choose a primitive element $\theta$ for the finite separable extension
$L(Y)/L(j)$.  In its monic equation, multiply $\theta$ by one polynomial
$c(j)\in\OO_L[j]\setminus\{0\}$ clearing all denominators of all
coefficients.  The new element $z=c(j)\theta$ is still primitive and is
integral over $\OO_L[j]$.  For example, a coefficient $a_i(j)$ becomes
$c(j)^i a_i(j)$, which is integral because already $c(j)a_i(j)$ is.

Fix $v$.  The image $z(t)$ is integral over the normal ring
$\OO_{L,v}[[t]][t^{-1}]$.  Hypothesis \eqref{eq:fraction-branch} puts it
in that ring's fraction field.  Normality therefore gives
\[
 z(t)\in\OO_{L,v}[[t]][t^{-1}].
\]
The function and branch have been fixed before $v$ was chosen, so their
Laurent coefficients lie in $L$ and are integral at every finite place.
They lie in $\OO_L$.  There is one finite pole order, namely the pole order
of the fixed rational function at the chosen cusp.

The integrality of $z$ over $L[j]$ also shows that it has no poles away
from the cusps.  Indeed, at a noncuspidal valuation a negative value of $z$
would make the leading term of its monic equation the unique term of
smallest valuation.  Choose an integer $a\ge0$ such that $\Delta^a z$
is holomorphic at all the cusps.  It is a holomorphic modular form of
weight $12a$ for the subgroup defining $Y$, with integral coefficients in
a fractional power of the modular $q$.  The unbounded-denominators theorem
of Calegari--Dimitrov--Tang, including its number-field formulation
\cite[Theorem 1.0.1 and Remarks 6.3.1--6.3.2]{CDT}, implies that this
form is congruence modular.  Hence $z$ is fixed by a principal congruence
subgroup.  Since $L(Y)=L(j,z)$ and $j$ is invariant under the full modular
group, that subgroup fixes the entire function field.  It is therefore
contained in the subgroup defining $Y$.
\end{proof}

An integral \'{e}tale neighborhood of the based cusp or an integral
root on the fixed line-bundle cover will give
\eqref{eq:fraction-branch} in the original cusp parameter.

\begin{theorem}\label{thm:formal-cover}
Let $\varphi:A\to J_N$ be a $\Q$-isogeny whose morphism on the original
N\'{e}ron formal groups is an isomorphism at every finite prime.  The
based cover
\[
 Y=X_0(N)\times_{J_N}A\longrightarrow X_0(N),
 \qquad y_\infty=(\infty,0),
\]
is geometrically connected and congruence.  Under Jacobian autoduality,
the kernel of the dual isogeny is contained in $\Sigma(N)$.
\end{theorem}
\begin{proof}
If $J_N=0$, then $A=0$ and $Y=X_0(N)$, which gives the assertions.
Otherwise the Abel--Jacobi map
identifies $H_1(X_0(N)(\C),\Z)$ with the period lattice of its Jacobian.
It is in particular surjective on the abelianized fundamental group.
An isogeny corresponds analytically to a finite-index sublattice.  Its
pullback along this surjection has transitive monodromy, so $Y_\C$ is
connected.  The cover is finite \'{e}tale on the compact curves because
the isogeny is \'{e}tale in characteristic zero.

At a prime $\ell$, extend Abel--Jacobi from the smooth locus of the
integral modular curve to the original N\'{e}ron model.  The cusp section
maps to zero.  The invertible tangent matrix of $\varphi$ makes the
N\'{e}ron morphism \'{e}tale at zero.  In the integral fiber product, the
local ring $B$ at $(\overline\infty,0)$ is a regular two-dimensional local
domain and
\[
 \widehat B=\Z_\ell[[q]].
\]
Here an \'{e}tale local map with unchanged residue field induces an
isomorphism on completed local rings.  The injection $B\hookrightarrow
\widehat B$ follows from Krull intersection.  The generic fiber of this
neighborhood is an open of the fixed geometrically integral $Y_{\Q_\ell}$.
Thus its fraction field gives
\[
 \Q(Y)\hookrightarrow\Q_\ell(Y)
       \hookrightarrow\operatorname{Frac}(\Z_\ell[[q]]).
\]
The branch is the one through $y_\infty$ at every prime.  The previous
lemma proves that $Y$ is congruence.

Let $\Gamma_Y\subseteq\Gamma_0(N)$ be its analytic subgroup, including
$-I$.  Compact \'{e}taleness preserves each cusp width.  Conjugating the
translation matrix at a cusp $a/c$ gives the width
$N/\gcd(c^2,N)$.  All widths divide $N$ and the width at zero is $N$.
Wohlfahrt's level theorem therefore gives
$\Gamma(N)\subseteq\Gamma_Y$
\cite{Wohlfahrt}\cite[Chapter II, Theorem 9]{Maass}.
The chosen cusp over $\infty$ has width one, so
$T=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ is in
$\Gamma_Y$.  Modulo $\Gamma(N)$ this matrix generates the image of
$\Gamma_1(N)$.  Consequently
$\pm\Gamma_1(N)\subseteq\Gamma_Y$, and the compact map from $X_1(N)$
factors through $Y$.

Write $i:X_0(N)\to J_N$, $j_Y:Y\to A$, and $\pi:Y\to X_0(N)$ for
the maps in the pullback square.  On Picard varieties
$\pi^*i^*=j_Y^*\varphi^*$.  Thus the dual kernel, identified with its
image under $i^*$, is killed by pullback to $Y$, and hence by pullback to
$X_1(N)$.  This proves the Shimura containment.  Geometric containment of
the two $\Q$-subgroup schemes descends by faithful flatness.
\end{proof}

\begin{theorem}\label{thm:multiplicative-two}
Let $G\subset J_N$ be a subgroup scheme over $\Q$ of order $2^r$.
If its schematic closure in the original N\'{e}ron model over $\Z_2$
is a finite flat closed subgroup isomorphic to $\mu_{2^r}$, then
$G\subseteq\Sigma(N)$.
\end{theorem}
\begin{proof}
Let $f:J_N\to B=J_N/G$ and let $H$ be the stated closure.  Write
$\mathcal J_N$ and $\mathcal B$ for the N\'{e}ron models over $\Z_2$.
The extended
map vanishes on $H$: it vanishes generically and $H$ is flat, while the
target is separated.  For a group scheme $G/R$ with identity section $e$,
write $\omega_G=e^*\Omega^1_{G/R}$.  The closed immersion
$H\hookrightarrow\mathcal J_N$
gives a quotient of conormal modules
\[
 \coker(f^*\omega_{\mathcal B}\to\omega_{\mathcal J_N})
             \twoheadrightarrow\omega_H=\Z_2/(2^r).
\]
Hence the determinant length of $\Lie f$ is at least $r$.
Raynaud's isogeny formula on the original N\'{e}ron Lie lattices is
\begin{equation}\label{eq:raynaud-length}
 \operatorname{length}\coker(\Lie f)
 +\operatorname{length}\coker(\Lie f^t)=v_2(\deg f)=r
\end{equation}
\cite[Theorem 2.1.1]{RaynaudIsogenies}
\cite[\S3.1 and (3.4.2)]{CesManin}.
Both lengths are nonnegative, so $\Lie f^t$ is invertible over $\Z_2$.
At an odd prime,
a companion isogeny has composite $[2^r]$ with $f^t$.  The product of the
integral Lie matrices is a unit scalar, so each is invertible.  Apply
Theorem~\ref{thm:formal-cover} to $f^t:B^t\to J_N$, using the principal
polarization of $J_N$.  Its dual kernel is exactly $G$.
\end{proof}

\begin{corollary}\label{cor:formal-two}
For every $N$,
\[
 \ker\bigl(J_N(\Q)_{\Tors}\longrightarrow
                  \mathcal J_N(\F_2)\bigr)\subseteq\Sigma(N)[2].
\]
Reduction in this kernel is to the identity point.
\end{corollary}
\begin{proof}
In integral formal coordinates, a point reducing to zero has coordinates
in $2\Z_2$.  Multiplication by two sends them into $4\Z_2$.  If a nonzero
point has minimum coordinate valuation $s\ge2$, its double has minimum
valuation exactly $s+1$: the linear term has that valuation and all
higher terms have valuation at least $2s>s+1$.  Iterating cannot give
zero.  Odd multiplication is an invertible formal map.  Formal rational
torsion is therefore killed by two.

Let $P\ne0$ be one such point.  The two sections $0,P$ lie in an affine
neighborhood of their common special point.  Their scheme-theoretic
union has coordinate ring an order in $\Z_2\times\Z_2$ containing the
diagonal.  It is finite and free of rank two.  Its immersion into the
whole N\'{e}ron model is closed, since it is proper over the base; the
generic group law extends by flatness.  Such an order has the form
\[
 R_a=\{(x,y):x-y\in2^a\Z_2\},\qquad a\ge1.
\]
With $e=(0,2^a)$, the split group law forces
\[
 \Delta(e)=e\otimes1+1\otimes e-2^{1-a}e\otimes e.
\]
Integrality forces $a\le1$.  Thus $a=1$, and $u=1-e$ satisfies
$u^2=1$ and $\Delta(u)=u\otimes u$.  The closure is $\mu_2$.
Theorem~\ref{thm:multiplicative-two} now applies to the global subgroup
generated by $P$.
\end{proof}

\subsection{Cyclic divisor descent}
Let $f:X\to Y$ be a cyclic map of degree $m$ between smooth
proper geometrically connected modular curves over a field $K$
of characteristic zero, carrying cusps to cusps, with deck
generator $\sigma$. Suppose $c\in X(K)$ is a totally ramified
cusp, and put $b=f(c)$.

If a $K$-line bundle $L$ has invariant class, choose an isomorphism
$\sigma^*L\simeq L$ and scale it to act as the identity on $L_c$.
The product of its $m$ translates is an automorphism of $L$, hence a
constant, whose value at $c$ is one.  This gives a linearization.
At a ramified point, the tangent character is faithful on the inertia
group.  Twisting by an integral multiple of that point cancels the
character on the fiber of $L$.  The chosen multiples are Galois
compatible, so they form a $K$-divisor.  After all characters are
cancelled, the linearized bundle descends to $Y$.  If the branch locus
is cuspidal, the correction is a cusp divisor.  If noncuspidal branch
points remain, their correction must be retained; the Gaussian argument
below treats exactly this situation for a double cover.

For the descent by functions, write $U_X(K)$ for the functions on $X$
whose divisors are supported on cusps, including
$K^*$.  Assume ramification away from cusps is absent and
\begin{equation}\label{eq:unit-norm-input}
 U_Y(K)\cap\Nm K(X)^*=\Nm U_X(K).
\end{equation}
Let $A$ be a degree-zero $K$-divisor, and suppose
$(\sigma-1)[A]$ has a degree-zero cuspidal representative $D$.
Choose $f_0$ with
\[
 (\sigma-1)A-D=\Div(f_0).
\]
Its norm is a cusp unit and a function norm.  By
\eqref{eq:unit-norm-input}, choose $g\in U_X(K)$ with
$\Nm g=\Nm f_0$.  Put $u=f_0/g$, so $\Nm u=1$.
Distinct automorphisms of a field are linearly independent over
that field. Indeed, suppose
$\sum_{i=1}^r c_i\tau_i(x)=0$ for every $x$ is a nonzero relation
with the fewest terms, so all $c_i\ne0$. A one-term relation is
impossible on evaluating at $x=1$, so $r\ge2$.
Choose $y$ with $\tau_1(y)\ne\tau_r(y)$. Subtracting
$\tau_r(y)$ times the relation at $x$ from the relation at $yx$
gives
\[
 \sum_{i=1}^{r-1}c_i\bigl(\tau_i(y)-\tau_r(y)\bigr)\tau_i(x)=0.
\]
Its first coefficient is nonzero, contradicting minimality.

The cyclic Hilbert 90 formula is
\[
 t=\sum_{i=0}^{m-1}
       \left(\prod_{j=0}^{i-1}\sigma^j(u^{-1})\right)\sigma^i(a),
 \qquad a\in K(X),
\]
where an empty product is one.  Linear independence of the distinct
automorphisms $1,\sigma,\ldots,\sigma^{m-1}$ permits a choice of $a$
with $t\ne0$, since the coefficient of $a$ is one.  Reindexing gives
\[
 \sigma(t)=u\sum_{i=1}^{m}
       \left(\prod_{j=0}^{i-1}\sigma^j(u^{-1})\right)\sigma^i(a)
       =ut.
\]
Indeed, the term with $i=m$ equals the term with $i=0$, because
$\Nm u=1$ and $\sigma^m=1$.  Thus $f_0/g=\sigma(t)/t$, and the
noncuspidal part of $A-\Div(t)$ is invariant.  At an unramified
closed point, pullback has ramification index one, so an invariant
integral divisor descends with integer coefficients, including at inert
points.

We obtain $A-\Div(t)=f^*E+D'$ with $D'$ cuspidal.  Since $f^*b=mc$,
replace $E$ by $E-(\deg E)b$ and $D'$ by $D'+m(\deg E)c$ to make both
degrees zero.  If $[A]$ is torsion, pushforward shows that $m[E]$ is
torsion, because the correction is cuspidal.  Hence $[E]$ is torsion.
We may then take its primary projection.

\subsection{Nilpotent Picard classes}
\begin{lemma}\label{lem:nil-root}
Let $R$ be an unramified complete mixed-characteristic DVR with residue
field $k$ of characteristic $p$.  Let $\mathscr X/R$ be proper, flat, and
regular, with special fiber $F$ satisfying $H^0(F,\OO_F)=k$ and a smooth
based section $c$ on a multiplicity-one proper reduced component $O$ with
$H^0(O,\OO_O)=k$.
Let $r\ge1$.  Suppose a rigidified line bundle $L$ on $\mathscr X$ has a
compatible trivialization $L^{p^r}=\OO$, and its special class is in the
image of $H^1(F,1+I)$ for an ideal $I\subset\OO_F$ with $I^p=0$.  Then at $c$, in
compatible frames, the fixed power trivialization has the form
\[
 t_c(q)=1+p^{r+1}a(q),\qquad a(q)\in R[[q]],\quad a(0)=0.
\]
Its $p^r$-th root with value one is integral in the same parameter $q$.
\end{lemma}
\begin{proof}
First $H^0(\mathscr X\bmod p^s,\OO)=R/p^s$ for every $s$.  The
sequence
$0\to\OO_F\xrightarrow{p^{s-1}}\OO_{\mathscr X\bmod p^s}
\to\OO_{\mathscr X\bmod p^{s-1}}\to0$ proves this by induction:
subtract a lift of the scalar section at the preceding stage; the
remainder is a scalar in $k$ times $p^{s-1}$.  The section $c$ gives
injectivity of the scalar map.

Choose frames whose reductions give transitions $1+f_{ij}$ with
$f_{ij}\in I$.  Their transitions $g_{ij}$ satisfy
$g_{ij}^{p^r}\equiv1\pmod{p^r}$.  Indeed $g_{ij}^p\equiv1\pmod p$
and raising an element of $1+p^sR$ to the $p$-th power raises its
congruence depth by at least one.  The local power-trivialization units
$t_i$ therefore glue modulo $p^r$ to a global scalar.  Use the prescribed
rigidification to make the frame at $c$ have value one.  This scalar is
one, so $t_i=1+p^r\widetilde h_i$.

On the multiplicity-one component $O$, the regular functions
\[
 d_{ij}=\frac{g_{ij}^{p^r}-1}{p^r}
\]
vanish.  To check this, at its generic DVR write $g_{ij}=1+pa$.  Every
binomial term after division has valuation at least
$v_p\binom{p^r}{j}+j-r\ge j-v_p(j)\ge1$.
Generic vanishing extends on the reduced integral component $O$.
Consequently the restrictions of $\widetilde h_i$ glue to a regular
function on proper $O$.  It is constant, and its value at $c$ is zero.
The completed special fiber at $c$ is $O$, so
$\widetilde h_c\in pR[[q]]$, as asserted.

The binomial root is well defined $q$-adically because $a(0)=0$.
For $j\ge1$ its scalar coefficient has valuation
\[
 v_p\left(\binom{1/p^r}{j}p^{(r+1)j}\right)
       =j-v_p(j!)\ge1.
\]
Every factor $1-ip^r$ in the numerator is a unit, which proves the
equality.  Only finitely many powers $a(q)^j$ contribute to each
coefficient of $q$.  The fixed root is therefore in $1+pR[[q]]$.
\end{proof}

When this lemma is applied to a rational torsion point, the line-bundle
cover is fixed first by quotienting the dual Jacobian by that point and
dualizing.  At primes different from $p$, the companion isogeny gives an
integral formal inverse.  The lemma supplies the same based branch at
$p$.  Lemma~\ref{lem:based-integral-cover} and the compact-width argument
then put the original point in $\Sigma(N)(\Q)$.  The cyclotomic character
description of the Shimura group gives
$\Sigma(N)(\Q)=\Sigma(N)[2]$ \cite{LingOesterle}; in particular its odd
primary rational part is zero.

\section{Two-primary torsion at odd levels}\label{sec:odd-two}

Throughout this section $N$ is odd.  Put $R=\Z_2$, $K=\Q_2$, and
\[
 J=J_0(N),\qquad C=\Crat(N)[2^\infty],\qquad
 T_N=J(\Q)[2^\infty],\qquad
 \Sigma=\ker\bigl(J_0(N)\longrightarrow J_1(N)\bigr).
\]
The coefficients of a rational cusp divisor are constant on each rational
cusp orbit.  Fix an embedding $\overline\Q\hookrightarrow\overline\Q_2$;
bars on torsion points denote reduction at $2$ for this embedding.

\begin{theorem}\label{thm:odd-two}
For every odd positive integer $N$,
\[
 J_0(N)(\Q)[2^\infty]=\Crat(N)[2^\infty].
\]
\end{theorem}

The levels $1$ and $3$ have zero Jacobian and satisfy the theorem
directly.  We use the lattice and defect formulas below with $N>1$.
The proof also determines the special-fiber trace kernel used in the
Gaussian argument.

\subsection{Integral differentials and the quotient}

We use the compactified coarse modular curve $X=X_0(N)_R$.  For odd $N$
it is smooth and proper with geometrically connected fibers, its
reduced cusp divisor $D_\infty$ is finite etale, and the completion at
the cusp $\infty$ is $R[[t]]$, where $t=e^{2\pi iz}$ on the generic
fiber; see
\cite[Proposition 6.4, Theorem 5.13, and the proof of Theorem 6.7]{CesModular}.

\begin{lemma}\label{odd2:coarse-integrality}
A characteristic-zero weight-two form holomorphic at all cusps, whose
complete expansion at $\infty$ is integral, defines a section of
$\Omega^1_{X/R}(D_\infty)$.  For cusp forms the analogous statement
holds with $\Omega^1_{X/R}$.  The resulting cusp-form lattice has
injective reduction of its $t$-expansion modulo $2$.
\end{lemma}

\begin{proof}
The generic form gives a logarithmic differential on the coarse curve.
Its possible horizontal poles are already accounted for by $D_\infty$.
Since the special fiber is geometrically integral, there is only one
vertical prime divisor.  A pole along this divisor is detected in the
completed smooth cusp chart.  The assumed integral expansion excludes
such a pole.  On the regular surface $X$, a rational section of an
invertible sheaf with no codimension-one pole extends everywhere.
This proves the first assertion and its cuspidal version.

For the last assertion, suppose an integral section has expansion zero
modulo $2$.  Its reduction vanishes on the formal germ at a smooth
point of the integral special curve, so it vanishes identically.
The section is therefore divisible by $2$ in the integral lattice.
\end{proof}

For $N\ge5$ put $Y=X_1(N)_R$ and
$\Delta_N=(\Z/N\Z)^\times/\{\pm1\}$.  The finite modular map
$\pi:Y\to X$ is finite flat of degree $|\Delta_N|$.  Indeed, it is
finite by the finite maps to the $j$-line.  At a closed point the source
is Cohen--Macaulay, while the target is regular of dimension two.
A system of parameters on the target remains a system of parameters
under a finite map, so the source is a maximal Cohen--Macaulay module
over the target and is locally free.  At codimension-one points the
same conclusion follows from torsion-freeness over a discrete valuation
ring.

Over $k=\overline{\F}_2$, a generic elliptic curve has automorphism group
$\{\pm1\}$.  A generator of odd order distinguishes all the other
diamonds.  The diamond action on $Y_k$ is consequently faithful and
generically free.  Hence
\[
 [k(Y_k):k(Y_k)^{\Delta_N}]
 =|\Delta_N|=[k(Y_k):k(X_k)].
\]
The invariant function field is $k(X_k)$, and the finite comparison
between the normal projective quotient and $X_k$ is an isomorphism:
\begin{equation}\label{odd2:special-quotient}
 Y_k/\Delta_N=X_k.
\end{equation}

\begin{lemma}\label{odd2:quotient-picard}
Let a finite group $G$ act on a smooth proper connected curve $Y$ over
an algebraically closed field $k$ of characteristic $p$.  Pullback from
$Y/G$ to $Y$ is injective on the $p$-primary torsion points of its
Picard group.
\end{lemma}

\begin{proof}
If the pullback of a line bundle $L$ is trivial, a trivialization
converts its canonical $G$-linearization into a character
$\rho:G\to k^\times$.  If $L^{p^a}=1$, the induced character satisfies
$\rho^{p^a}=1$.  There is no nontrivial $p$-power root of unity in
$k^\times$, so $\rho=1$.  The trivializing section is invariant and
descends.  More explicitly, a local trivialization of $L$ gives
\[
 (\pi_*\pi^*L)^G
 =L\otimes(\pi_*\OO_Y)^G=L.
\]
The descended section trivializes $L$.
\end{proof}

Applied to \eqref{odd2:special-quotient}, this proves that $\pi^*$ is
injective on all geometric special-fiber two-primary points.  Thus the
reduction of every point of $\Sigma[2]$ is zero.

\subsection{Support descent}

\begin{lemma}\label{odd2:support-descent}
Let $q$ be an odd prime, let $M$ be odd, and let $A=\Z/2^a\Z$.
If a holomorphic Katz form at level $qM$ has expansion $H(t^q)$, then
there is a holomorphic form at level $M$ with expansion $H(t)$.
The assertion includes $q\mid M$ and every multiplicity of $q$ in $M$.
\end{lemma}

\begin{proof}
Starting with $(E,C_{qM})$, quotient by the standard order-$q$
subgroup of $C_{qM}$.  Write $\phi:E\to E'$ for this quotient and set
$D_q=\ker(\phi^\vee)$.  The resulting data are
\[
 (E',C_M,D_q).
\]
When $q\mid M$, the two order-$q$ lines $D_q$ and $C_M[q]$ are
transverse.  Conversely, quotienting $E'$ by $D_q$, taking the dual
isogeny $\phi:E\to E'$, and taking $\phi^{-1}C_M$ recovers a cyclic
group of order $qM$.  To check cyclicity, work etale locally so that
the relevant $q$-primary torsion is constant: choose the two
transverse lines as coordinate axes in the free rank-two module.
The preimage of the prescribed cyclic group is cyclic exactly when
the added line is transverse.  This description is unchanged when
$v_q(M)>1$.

The intermediate analytic group is
\[
 \Gamma'=\Gamma_0(M)\cap\Gamma^0(q)
 =\begin{pmatrix}1&0\\0&q\end{pmatrix}^{-1}
   \Gamma_0(qM)
   \begin{pmatrix}1&0\\0&q\end{pmatrix}.
\]
Here $\Gamma^0(q)$ consists of the matrices in $\SL_2(\Z)$ whose
upper-right entry is divisible by $q$.
Transport the form along this description, normalizing the invariant
differential by the quotient isogeny.  Its differential is a unit
because $q$ is invertible in $A$.  On
\[
 E'=\operatorname{Tate}(t),\qquad C_M=\mu_M,\qquad
 D_q=\langle t^{1/q}\rangle,
\]
the transported expansion is $H(t)$.  The Tate description at the
other cusps uses powers or roots of the cusp parameter and unit
factors on differentials.  Thus transport preserves holomorphy.

Put $L=\operatorname{lcm}(M,q)$ and pass to the full $L$-level cover,
adjoining its roots of unity.  If an additional prime-to-$2$ level is
needed to make the moduli problem fine, add one and subsequently use
faithfully flat descent.  At a tested cusp write
$s=t^{1/L}$.  Translation
\[
 T_1=\begin{pmatrix}1&1\\0&1\end{pmatrix}
\]
sends $s$ to $\zeta_Ls$ and fixes $H(s^L)$.  This assertion is needed
on each determinant component.  On the component with Tate basis
$(\zeta_L^u,t^{1/L})$, $u\in(\Z/L\Z)^\times$, the translation
replaces $D_q$ by $\langle\zeta_q^u t^{1/q}\rangle$.  Substitution in
the original expansion gives
\[
 H\bigl((\zeta_q^u t^{1/q})^q\bigr)=H(t).
\]
The $q$-expansion principle on each component therefore shows
$T_1$-invariance.  The proof of \cite[Lemma 3.2]{ConradQexp} applies
to each smooth connected full-level component, as discussed in
\cite[\S1]{ConradQexp}.  Over $A$, injectivity also follows from the
field case by induction: a section with zero expansion is zero modulo
$2$, hence is twice a section modulo $2^{a-1}$, to which induction
applies.

It remains to identify the group generated by the descent data:
\begin{equation}\label{odd2:group-generation}
 \langle\Gamma',T_1\rangle=\Gamma_0(M).
\end{equation}
The kernel of reduction modulo $q$ is already in $\Gamma'$.  If
$q\mid M$, the image of $\Gamma'$ is the diagonal torus and the image
of $\Gamma_0(M)$ is the upper Borel; $T_1$ supplies the missing upper
unipotent subgroup.  If $q\nmid M$, these two images are the lower
Borel and $\SL_2(\F_q)$, and the same upper unipotent subgroup
generates the latter together with the former.  Integral reduction
and the Chinese remainder theorem give the stated images, including
the conditions at all other prime powers in $M$.  The
determinant-changing diagonal transformations preserve the moduli
data already used.  Thus we have the complete descent datum for
level $M$.  Faithfully flat descent of sections on the elliptic
locus, followed by the same tame Tate charts at the cusps, gives the
required holomorphic form.
\end{proof}

\subsection{The trace ideal}

Let
\[
 E_K=\left\langle E_2(z)-dE_2(dz):1<d\mid N\right\rangle_K,
 \qquad V=S_2(\Gamma_0(N),K)\oplus E_K,
\]
where $S_2(\Gamma_0(N),K)$ is the space of weight-two cusp forms
over $K$.  For $f\in V$, write $f(t)=\sum_{n\ge0}a_n(f)t^n$.
Let $\widetilde{\mathbb T}$ be the full $R$-Hecke algebra on $V$,
including every bad $U_q$, and let $\mathbb T$ be its cuspidal image.
The ideal
\begin{equation}\label{odd2:trace-ideal}
 I_{\rm tr}=(T_\ell-1-\ell:\ell\nmid N)
 \subset\widetilde{\mathbb T}
\end{equation}
is generated over the primes $\ell\nmid N$ and includes $T_2-3$.
We use the same notation for its image in
$\mathbb T$.

For a Picard correspondence $u=\beta_*\alpha^*$, the action on
differentials is $\operatorname{Tr}_\beta\alpha^*$.  Under the
Jacobian cotangent identification this is $(u^\dagger)^*$, where
$u^\dagger$ denotes the Rosati adjoint.  It is the convention for
which the usual Fourier formulas, residues, and logarithmic
derivatives commute.  In particular $a_1(T_nf)=a_n(f)$, including
the operators at bad primes.

Put
\[
 \mathcal M^+=\{f\in V:a_n(f)\in R\text{ for all }n\ge1\}.
\]
The coefficient pairing gives
\begin{equation}\label{odd2:positive-duality}
 \mathcal M^+=\Hom_R(\widetilde{\mathbb T},R).
\end{equation}
In characteristic zero the coefficient functionals span $V^*$: a form
whose positive expansion vanishes is constant, and a constant weight-two
form is zero.
The relation $a_1T_n=a_n$ and commutativity show that the pairing is
nondegenerate on the Hecke side as well.  Indeed, if
$u\in\widetilde{\mathbb T}$ satisfies $a_1(uf)=0$ for every $f$, then
$a_n(uf)=a_1(uT_nf)=0$ for every $n$, and $u=0$.
The operators $T_n$ span the full algebra, so its $R$-dual imposes
exactly the positive-coefficient integrality conditions.  The
algebra preserves an integral lattice and is a finite free, closed
$R$-module.  Reduction of \eqref{odd2:positive-duality} is therefore
an injection into $t\F_2[[t]]$.

The same pairing gives
\begin{equation}\label{odd2:cuspidal-duality}
 \mathbb T\simeq\Hom_R(\mathcal S,R),\qquad
 \mathcal S=H^0(X,\Omega^1_{X/R}).
\end{equation}
For surjectivity, the coefficient functionals span the full dual
modulo $2$ by Lemma~\ref{odd2:coarse-integrality}.  Nakayama's lemma
then gives the integral surjectivity.  Injectivity is the same
commutativity argument.

\begin{lemma}\label{odd2:forbidden-series}
The series $F(t)=\sum_{n\ge1}\sigma_1(n)t^n$ is not the positive
expansion modulo $2$ of an element of $\mathcal M^+$.
\end{lemma}

\begin{proof}
Suppose otherwise, and choose $b\ge0$ such that $H=2^bf$ has integral
constant coefficient $c$.  Modulo $2^{b+1}$ its complete expansion is
$c+2^bF(t)$.  For an odd $q\mid N$, the identity
\[
 U_qF(t)=(q+1)F(t)-qF(t^q)
\]
gives
\[
 U_qH-(q+1)H=-q\{c+2^bF(t^q)\}\pmod {2^{b+1}}.
\]
Lemma~\ref{odd2:coarse-integrality}, or its pullback to a fine odd
level followed by Kodaira--Spencer, makes this an integral Katz form.
Divide by the unit $-q$ and apply
Lemma~\ref{odd2:support-descent}.  This removes one occurrence of
$q$ from the level while retaining expansion $c+2^bF(t)$.
Repeating the operation exactly as often as the prime occurs in $N$
reaches level one.  A holomorphic weight-two form over
$\Z/m\Z$ at level one has constant expansion
\cite[II, Proposition 5.6]{Mazur}.  Its coefficient of $t$ would
nevertheless be $2^b\ne0$ modulo $2^{b+1}$, a contradiction.
\end{proof}

\begin{lemma}\label{odd2:bad-recurrence}
If $q^r\Vert N$, then
\[
 U_q^{r-1}(U_q-1)(U_q-q)\in I_{\rm tr}.
\]
\end{lemma}

\begin{proof}
For each primitive cuspidal newform, use its two-adic Galois
representation, and let its trace act scalarly on its full oldspace.
On $E_K$ use the trace of $1\oplus\chi_{2^\infty}$.  Chebotarev and closedness
of $\widetilde{\mathbb T}$ show that the resulting operator
$t(\sigma)$ is in this algebra and is congruent to
$1+\chi_{2^\infty}(\sigma)$ modulo $I_{\rm tr}$.  This follows by approximating
the trace by good-prime Hecke operators in the finite collection of
representations involved.  Since $q$ is odd, a Frobenius lift at $q$
has $\chi_{2^\infty}(\sigma)=q$.

We verify the exact relation
\begin{equation}\label{odd2:trace-old-relation}
 U_q^{r+1}+qU_q^{r-1}=U_q^r t(\sigma)
\end{equation}
on every oldspace.  The standard newform and local representation
facts used in this calculation are given in
\cite[Theorem 9.1.10, Sections 9.2 and 20.2]{RibetStein}.
If the conductor exponent at $q$ is zero, the old basis
$f_j=f(q^jz)$, $0\le j\le r$, satisfies
\[
 U_qf_0=a_qf_0-qf_1,\qquad U_qf_j=f_{j-1}\quad(j\ge1).
\]
Its annihilating polynomial is
$X^{r-1}(X^2-a_qX+q)$, and the trace is $a_q$.
If the conductor exponent is one, there are $r$ old vectors,
$U_qf_0=\varepsilon f_0$ with $\varepsilon=\pm1$, and the
annihilator is $X^{r-1}(X-\varepsilon)$.  The trace is
$\varepsilon(1+q)$, and
\[
 X^2-\varepsilon(1+q)X+q
 =(X-\varepsilon)(X-q\varepsilon).
\]
If the conductor exponent is $e\ge2$, trivial nebentypus gives
$a_q=0$.  The old string is nilpotent of length at most
$r-e+1\le r-1$, so every term of
\eqref{odd2:trace-old-relation} is zero.  Finally, the formal
$E_2(dz)$ strings have the first displayed matrix with $a_q=q+1$;
their modular hyperplane is stable and gives the same relation on
$E_K$.  Reduction of \eqref{odd2:trace-old-relation} modulo
$I_{\rm tr}$ proves the assertion.
\end{proof}

\begin{proposition}\label{odd2:trace-annihilator}
The full trace ideal satisfies
\[
 I_{\rm tr}=\operatorname{Ann}_{\widetilde{\mathbb T}}(E_K).
\]
\end{proposition}

\begin{proof}
The inclusion from left to right follows from the good-prime
Eisenstein eigenvalues.  Modulo $2$, the good-prime recurrences and
Lemma~\ref{odd2:bad-recurrence} determine all positive coefficients
from those indexed by divisors of $N$.  At $2$ the recurrence is
$a_{2n}=a_n$; at an odd good prime it is the usual
$a_{\ell n}=a_{n/\ell}$ modulo $2$; and the bad-prime recurrence has
order $r+1$ at $q^r\Vert N$.  The space of solutions is precisely
\[
 W=\langle F(t^d):d\mid N\rangle_{\F_2},\qquad
 \dim_{\F_2}W=\tau(N).
\]
These series satisfy the recurrences, and their coefficients on the
divisor indices form a triangular matrix with diagonal $1$.

Set $A=\widetilde{\mathbb T}/I_{\rm tr}$.  It surjects onto the
image algebra on $E_K$, a free $R$-module of rank $\tau(N)-1$.
Its rational rank is the same: $T_2-3$ is zero on $E_K$ and
invertible on the cuspidal space, since every cuspidal eigenvalue
satisfies $|a_2|\le2\sqrt2<3$ in characteristic zero.
By \eqref{odd2:positive-duality}, the dual of $A/2A$ embeds in $W$.
If its dimension were $\tau(N)$, it would contain $F(t)$, contrary
to Lemma~\ref{odd2:forbidden-series}.  Thus $A$ needs at most
$\tau(N)-1$ generators over $R$.  A finite $R$-module of this rank
with this generator bound has no torsion: in its decomposition into
a free part and cyclic torsion modules, each nonzero torsion summand
would add a generator modulo $2$.  The surjection to the
Eisenstein image is consequently an isomorphism.  Its kernel is the
claimed annihilator.
\end{proof}

\subsection{The cusp lattice and eta periods}

For $d\mid N$ write
\[
 g_d=\gcd(d,N/d),\qquad w_d=\varphi(g_d).
\]
The cusps of denominator $d$ form one rational orbit of size $w_d$
\cite[Theorem 2.17 and Lemma 2.19]{YooCuspidal}.  The coefficient
at each cusp in that orbit gives the lattice
\begin{equation}\label{odd2:weighted-cusp-lattice}
 \mathcal D_R=\{(a_d)\in R^{\{d\mid N\}}:
                       \sum_{d\mid N}w_da_d=0\}.
\end{equation}
It is primitive because $w_1=1$.
For a vector $r=(r_\delta)$ with $\sum r_\delta=0$, put
\[
 f_r=\frac1{24}\sum_{\delta\mid N}\delta r_\delta E_2(\delta z).
\]
The residue at a cusp of denominator $d$ is
$(\Lambda_Nr)_d$, where
\begin{equation}\label{odd2:eta-matrix}
 24\Lambda_N(d,\delta)=A_N(d,\delta)
 =\frac{N\gcd(d,\delta)^2}{g_d d\delta}.
\end{equation}
This follows either by the Tate parameter at that cusp or by the
eta transformation formula: $f_r$ is the logarithmic derivative of
$\prod\eta(\delta z)^{r_\delta}$ wherever the latter is defined.

Both the weights and the matrix factor over prime powers.  If
$N=p^e$ and $d=p^a$, $\delta=p^b$, then
\[
 A_{p^e}(p^a,p^b)=p^{e+2\min(a,b)-a-b-\min(a,e-a)}.
\]
Remove row factors $p^{e-a-\min(a,e-a)}$ and column factors $p^{-b}$.
The remaining matrix is $(p^{2\min(a,b)})$.  Replace row $a$ by
row $a$ minus row $a-1$, in descending order of $a$.  Its first
diagonal entry is $1$ and its later diagonal entries are
$p^{2a}-p^{2a-2}$.  Multiplying the removed factors back gives
\begin{equation}\label{odd2:eta-determinant}
 \det A_{p^e}
 =p^{e(e-1)-\lfloor e^2/4\rfloor}(p^2-1)^e.
\end{equation}
Indeed, the exponent of $p$ contributed by the removed factors and
the differences is
\[
 \begin{aligned}
 &\sum_{a=0}^e\bigl(e-a-\min(a,e-a)\bigr)
   -\sum_{b=0}^e b+\sum_{a=1}^e(2a-2)\\
 &\qquad=\frac{e(e+1)}2-\left\lfloor\frac{e^2}4\right\rfloor
          -\frac{e(e+1)}2+e(e-1)
 =e(e-1)-\left\lfloor\frac{e^2}4\right\rfloor.
 \end{aligned}
\]
Here $\sum_{a=0}^e\min(a,e-a)=\lfloor e^2/4\rfloor$.
For general $N$, the tensor-product determinant gives
\[
 \det A_N=\prod_{p^e\Vert N}
       (\det A_{p^e})^{\tau(N)/(e+1)}.
\]

Every weighted column sum is the same:
\begin{equation}\label{odd2:weighted-columns}
 \sum_{d\mid N}w_d A_N(d,\delta)=\psi(N).
\end{equation}
For an interior local column $1\le b\le e-1$, the sum is
\[
 p^{e-b}+p^b+(1-p^{-1})
 \left(\sum_{a=1}^{b}p^{e+a-b}
       +\sum_{a=b+1}^{e-1}p^{e-a+b}\right)
 =p^e+p^{e-1}.
\]
The two sums after multiplication by $1-p^{-1}$ are
$p^e-p^{e-b}$ and $p^{e-1}-p^b$, respectively.
For either endpoint column $b=0,e$, the weighted sum is
\[
 p^e+1+(1-p^{-1})\sum_{a=1}^{e-1}p^a
 =p^e+1+(p^{e-1}-1)=p^e+p^{e-1}.
\]
Tensoring proves \eqref{odd2:weighted-columns}.
Thus $\Lambda_N$ identifies the sum-zero hyperplane with the
weighted degree-zero hyperplane over $K$.

Let $\mathcal M$ impose integrality of the complete expansion in
$V$, and set $\mathcal E=\mathcal M\cap E_K$ and
$\mathcal E^+=\mathcal M^+\cap E_K$.  The residue sequence on the
smooth proper curve is surjective onto the trace-zero sections on
its finite etale cusp divisor.  Take its direct preimage over the
submodule \eqref{odd2:weighted-cusp-lattice}.  Over $K$, subtracting
the uniquely prescribed Eisenstein residue vector leaves a cusp
form.  Lemma~\ref{odd2:coarse-integrality} then identifies this
preimage with $\mathcal M$, giving an exact sequence
\begin{equation}\label{odd2:residue-exact}
 0\longrightarrow\mathcal S\longrightarrow\mathcal M
 \xrightarrow{\operatorname{Res}}\mathcal D_R\longrightarrow0.
\end{equation}

The positive coefficients of $f_r$ are
\[
 a_n(f_r)=-\sum_{\delta\mid\gcd(n,N)}
                  \delta r_\delta\sigma_1(n/\delta).
\]
On the indices $n\mid N$ the matrix is triangular with diagonal
$-n$, a unit in $R$.  Its constant coefficient is
$24^{-1}\sum\delta r_\delta$.  Hence, identifying Eisenstein
forms with their $r$-vectors,
\begin{align}
 \mathcal E^+&=\{r\in R^{\{\delta\mid N\}}:\sum r_\delta=0\},
 \label{odd2:Eplus}\\
 \mathcal E&=\{r\in\mathcal E^+:
             A(r):=\sum\delta r_\delta\in8R\}.
 \label{odd2:Ecomplete}
\end{align}
Put $a=\min(3,\min_{p\mid N}v_2(p-1))$.  Since the ideal generated
by all $\delta-1$, $\delta\mid N$, is generated by the $p-1$,
\begin{equation}\label{odd2:E-index}
 [\mathcal E^+:\mathcal E]=2^{3-a}.
\end{equation}

\begin{proposition}\label{odd2:periods}
The completed logarithmic-derivative lattice of rational modular
units, modulo constants, is
\[
 \mathcal E_{\rm per}
 =\{r\in\mathcal E:
     P_p(r):=\sum_{\delta\mid N}v_p(\delta)r_\delta\in2R
        \text{ for every }p\mid N\}.
\]
Moreover, the natural residue map identifies
\[
 \mathcal M/(\mathcal S+\mathcal E_{\rm per})=C,
 \qquad
 \mathcal E/\mathcal E_{\rm per}=\Sigma[2]\subset C
\]
as embedded Hecke modules.
\end{proposition}

\begin{proof}
First let $u$ be a rational modular unit.  Invert
\eqref{odd2:eta-matrix} over $\Q$ to obtain the rational vector
$r$ with $\Lambda_Nr=\Div(u)$.  After multiplying $r$ by a
sufficiently divisible positive integer $m$, the resulting eta
product is a weight-zero modular function, with the same
divisor as $u^m$.  Their ratio is constant, and $d\log u=f_r$.
On the good regular model, multiply $u$ by a power of $2$ to
remove its vertical divisor.  Its expansion near $\infty$ is
$t^bU(t)$ with $U\in R[[t]]^\times$, so its logarithmic derivative
is integral.  The triangular coefficient formula forces every
$r_\delta$ to belong to $\Z_2$.  These exponents are rational, so
their denominators are odd.  Clear them by an odd integer $D$.
The eta product with exponents $Dr$ has logarithmic derivative
equal to that of $u^D$, hence differs from $u^D$ by a constant.
It is consequently modular with trivial character.

For integer weight-zero eta products, Newman's criterion states
that modularity on $\Gamma_1(N)$ is equivalent to
\[
 \sum\delta r_\delta\equiv0\pmod {24},\qquad
 \sum(N/\delta)r_\delta\equiv0\pmod {24};
\]
the character on $\Gamma_0(N)$ is the quadratic character of
$\prod\delta^{r_\delta}$
\cite[Theorem 1.1]{Savitt}.  Applying the necessity and the character
formula to $Dr$ gives all the claimed parity conditions; $D$ is
odd, so it may be cancelled in these conditions.

Conversely, approximate an $r$ satisfying the displayed conditions
by integer sum-zero vectors to precision $2^j$, $j\ge3$.
These retain $A=0$ modulo $8$ and every $P_p=0$ modulo $2$.
As every divisor of $N$ is odd,
\[
 B(r):=\sum(N/\delta)r_\delta\equiv NA(r)\pmod8.
\]
Multiply an approximation by an odd integer which is $1$ modulo
$2^j$ and $0$ modulo $3$.  Both congruence sums are now divisible
by $24$, and the squareclass is a square.  Newman's criterion gives
a rational modular unit.  The completed lattice generated
by these units is closed, so approximation proves the asserted
description of $\mathcal E_{\rm per}$.

The eta matrix has full rank; thus these units give a full-rank
lattice of principal cusp divisors.  If a rational cusp divisor is
geometrically principal, choose a defining function $f$ over a finite
Galois extension $L/\Q$.  For $\sigma\in\Gal(L/\Q)$, the constants
$c_\sigma=\sigma f/f$ satisfy
$c_{\tau\sigma}=c_\tau\tau(c_\sigma)$.  Choose $a\in L$ so that
\[
 b=\sum_{\sigma\in\Gal(L/\Q)}c_\sigma^{-1}\sigma(a)\ne0.
\]
Such an $a$ exists by independence of the automorphisms.  Reindexing
gives
\[
 \tau b=\sum_\sigma\tau(c_\sigma^{-1})(\tau\sigma)(a)
       =c_\tau\sum_\rho c_\rho^{-1}\rho(a)=c_\tau b.
\]
Thus $f/b$ is a rational defining function.  The quotient of the rational
degree-zero cusp lattice by these divisors is therefore the rational cuspidal group.  Completion and
\eqref{odd2:residue-exact} identify its two-primary part with
$\mathcal M/(\mathcal S+\mathcal E_{\rm per})$.

It remains to identify the embedded subgroup.  Let
$x_p=P_p(r)\bmod2$.  The squareclass is $\prod p^{x_p}$.
The compact-character description of the Shimura subgroup
\cite[Theorems 1 and 2]{LingOesterle} requires triviality at $-1$,
at roots of $d^2+1$, at roots of $d^2+d+1$, and at the cusp inertia
elements with $(d-1)^2=0$ modulo $N$.  For a quadratic character at
odd level, the order-three condition and the cusp condition are
automatic.  The remaining conditions are
\begin{equation}\label{odd2:quadratic-character-conditions}
 \begin{array}{c|c}
 \text{prime factors of }N&\text{condition}\\\hline
 \text{some }p\equiv3\pmod4&
                 \sum_{p\equiv3\ (4)}x_p=0,\\
 \text{all }p\equiv1\pmod4&
                 \sum_{p\equiv5\ (8)}x_p=0.
 \end{array}
\end{equation}
To see necessity for the parity image of $\mathcal E$, reduce
$A(r)=\sum(\delta-1)r_\delta$ modulo $4$ in the first case and
modulo $8$ in the second.  For sufficiency set $r_p=x_p$,
$r_1=-\sum x_p$, and the other coordinates equal to zero.  In the
first case $A$ is already divisible by $4$; if it is $4$ modulo
$8$, adding $2$ to an $r_p$ with $p\equiv3\pmod4$ and subtracting
$2$ from $r_1$ corrects it.  In the second case the stated condition
already makes $A$ divisible by $8$.

Choose an integral representative and an odd Chinese-remainder
multiple that enforces the two modulo-$24$ conditions.  Its eta
product $F$ is a function on $X_1(N)$ with the prescribed quadratic
character.  The character conditions make it trivial on elliptic
and cusp inertia.  Therefore the divisor
\[
 D=\tfrac12\Div(F^2)
\]
on $X_0(N)$ is an integral rational cusp divisor: the orders are
even before division, and the square-function on the base has
rational expansion.  Its pullback is $\Div(F)$, so $[D]\in\Sigma[2]$.
The corresponding residue vector is the chosen $r$ and thus gives
the same class in $C$.  If this class vanished, dividing $F$ by a
pullback from the base would leave a constant and its character
would be trivial.  Conversely, every admissible quadratic
character was constructed in this way.  This proves the embedded
equality.  Residues and logarithmic derivatives commute with the
Picard correspondences, so the identification respects the Hecke
action.
\end{proof}

In particular,
\begin{equation}\label{odd2:shimura-dimension}
 s:=\dim_{\F_2}\Sigma[2]
 =\begin{cases}
    \omega(N),&p\equiv1\pmod8\text{ for every }p\mid N,\\
    \omega(N)-1,&\text{otherwise}.
   \end{cases}
\end{equation}
The cyclotomic Galois action on $\Sigma$ makes all points of
$\Sigma[2]$ rational, consistently with their explicit divisor
representatives.

\subsection{The constant defect}

Set
\[
 C^+=\mathcal M^+/(\mathcal S+\mathcal E^+).
\]
The lattice $\mathcal E^+$ is saturated in $\mathcal M^+$.
Consequently $\mathcal M^+/\mathcal E^+$ is free, and the inclusion
of $\mathcal S$ in it has finite cokernel $C^+$.
Dualizing that inclusion over $R$ and using
\eqref{odd2:positive-duality}--\eqref{odd2:cuspidal-duality} gives
\begin{equation}\label{odd2:index-duality}
 (C^+)^\vee=\mathbb T/I_{\rm tr},
 \qquad (\ )^\vee=\Hom(\ ,\Q_2/\Z_2).
\end{equation}
In detail, the dual of $\mathcal M^+/\mathcal E^+$ is the
Eisenstein annihilator in $\widetilde{\mathbb T}$, the dual of
$\mathcal S$ is $\mathbb T$, and the $\operatorname{Ext}^1_R$
term is $(C^+)^\vee$.  Proposition~\ref{odd2:trace-annihilator}
identifies its image ideal with $I_{\rm tr}$.

Since $\mathcal M\cap(\mathcal S+\mathcal E^+)=\mathcal S+\mathcal E$,
there is an exact sequence
\begin{equation}\label{odd2:defect-sequence}
 0\longrightarrow C/\Sigma[2]\longrightarrow C^+\longrightarrow Q_N
 \longrightarrow0,
 \qquad Q_N=\mathcal M^+/(\mathcal M+\mathcal E^+).
\end{equation}
The constant coefficient embeds $\mathcal M^+/\mathcal M$ into
$K/R$.  Write its order as $2^b$; then
\begin{equation}\label{odd2:defect-length}
 |Q_N|=2^{b-(3-a)}.
\end{equation}

\begin{lemma}\label{odd2:constant-defect}
For odd $N>1$, the group $Q_N$ is cyclic of order $2$ if every
prime factor of $N$ is $1$ modulo $8$, and is zero otherwise.
\end{lemma}

\begin{proof}
First $b\le2$.  If a positive-integral form has constant coefficient
of denominator exactly $2^b$, multiply by an integral unit and by
$2^b$ to obtain an integral form with complete expansion $1$
modulo $2^b$.  Lemma~\ref{odd2:support-descent} removes each prime
factor, with multiplicity, from the level.  At level one,
\cite[II, Proposition 5.6]{Mazur} gives a constant expansion killed
by $12$.  Thus
$2^b\mid12$.

If every prime factor is $1$ modulo $4$, then in fact $b\le1$.
Suppose an integral characteristic-zero form $H$ has expansion
$1$ modulo $4$.  Its reduction as a Katz form equals $b_2$, the
weight-two Hasse square modulo $4$.  Indeed
$u^2b_2'=b_2+12r$ is the Weierstrass transformation rule, so
$b_2$ defines such a form modulo $4$, with Tate expansion $1$;
the componentwise expansion principle gives the equality
\cite[II, Sections 5.5--5.6]{Mazur}.

Choose a root $t$ of $t^6-36t^3+216=0$ in a finite extension of
$\Q_2$ and consider
\begin{equation}\label{odd2:good-cm-equation}
 y^2+txy+y=x^3.
\end{equation}
The points of the Newton polygon are $(0,3)$, $(3,2)$, and $(6,0)$.
Its lower hull is the segment of slope $-1/2$ joining the first and
last points, so $v_2(t)=1/2$.  The Weierstrass coefficients give
\[
 \begin{gathered}
 b_2=t^2,\qquad b_4=t,\qquad b_6=1,\qquad b_8=0,\\
 c_4=b_2^2-24b_4=t^4-24t,\\
 c_6=-b_2^3+36b_2b_4-216b_6=-t^6+36t^3-216=0,\\
 \Delta=-b_2^2b_8-8b_4^3-27b_6^2+9b_2b_4b_6
       =t^3-27.
 \end{gathered}
\]
Thus this curve has good reduction and $j=1728$, while
$v_2(b_2)=1$.  Each $p\mid N$ splits in $\Z[i]$; the action of
$i$ on $E[p^e]$ has two free rank-one eigenspaces over
$\Z/p^e\Z$.  Choosing one at each prime power gives a cyclic
$i$-stable subgroup of order $N$, after a finite extension.
The good model extends this prime-to-$2$ level structure.
At this point weight two and the automorphism $i$ force the value
of $H$ in characteristic zero to equal its negative, so that value
is zero.  Its reduction modulo $4$ must equal $b_2$, whose valuation
is exactly one.  This is impossible.

If some $p\equiv3\pmod4$, equation~\eqref{odd2:E-index} gives
$b\ge2$, so $b=2$ and $Q_N=0$.  If all primes are $1$ modulo
$4$ and some is $5$ modulo $8$, it gives $b\ge1$, so $b=1$
and again $Q_N=0$.

Finally suppose every prime is $1$ modulo $8$.  Choose $p\mid N$
and put $n=\operatorname{num}((p-1)/12)$.  The prime-level cusp
order and Eisenstein index theorem
\cite[II, Proposition 9.7]{Mazur} give
\[
 |\Crat(p)|_2=n_2,\qquad |\Sigma(p)[2]|=2,\qquad
 |\mathbb T(p)/I_{\rm tr}(p)|_2=n_2.
\]
Here the trace ideal is the Eisenstein annihilator by
Proposition~\ref{odd2:trace-annihilator}.  Applying the already
proved lattice identities at this prime level yields $|Q_p|=2$.
Since $\mathcal E^+=\mathcal E$ there, a positive-integral form
with half-integral constant exists.  Pulling it up to level $N$
keeps its Fourier coefficients and its membership in the sum of
the cuspidal and principal-character Eisenstein spaces.  Therefore
$b\ge1$.  The upper bound gives $b=1$; now $a=3$ and
\eqref{odd2:defect-length} gives $|Q_N|=2$.
\end{proof}

Combining the preceding results gives the full finite-index statement
\begin{equation}\label{odd2:full-index}
 0\longrightarrow Q_N^\vee\longrightarrow\mathbb T/I_{\rm tr}
 \longrightarrow(C/\Sigma[2])^\vee\longrightarrow0.
\end{equation}
Adjoining primitive degree coordinates
to the source and target lattices in
\eqref{odd2:weighted-columns} shows that the determinant of $A_N$
on their degree-zero sublattices is $\det(A_N)/\psi(N)$.
Indeed, in such bases the quotient coordinate is multiplication by
$\psi(N)$.  Equations~\eqref{odd2:eta-determinant},
\eqref{odd2:E-index}, and \eqref{odd2:shimura-dimension} therefore give
\begin{equation}\label{odd2:cuspidal-order}
 v_2|C|=
 \sum_{p^e\Vert N}\frac{\tau(N)e}{e+1}v_2(p^2-1)
 -\sum_{p\mid N}v_2(p+1)-3(\tau(N)-1)+(3-a+s).
\end{equation}
The factors of $p$ in \eqref{odd2:eta-determinant} are odd; this
explains why only $p^2-1$ contributes to the first sum.

\subsection{The geometric etale socle}

The logarithmic-differential argument below also occurs in
\cite[Lemma 5.2]{NajmanTorsion}.

\begin{lemma}\label{odd2:socle}
For every maximal ideal $\mathfrak m$ of $\mathbb T$,
\[
 \dim_{\mathbb T/\mathfrak m}J_k(k)[\mathfrak m]\le1,
 \qquad k=\overline{\F}_2.
\]
Consequently the Pontryagin dual of each finite Hecke-stable subgroup
of $J_k(k)[2^\infty]$ is locally cyclic over $\mathbb T$.
\end{lemma}

\begin{proof}
Smooth proper duality and base change give
$\mathcal S/2\mathcal S=H^0(X_{\F_2},\Omega^1)$.
Equation~\eqref{odd2:cuspidal-duality} identifies this module with
\[
 \Hom_{\F_2}(\mathbb T/2\mathbb T,\F_2).
\]
For any abelian variety $B/k$, the Weil pairing sends a point
$P\in B[2](k)$ to a character $B^\vee[2]\to\mu_2$.
Pulling back $dz/z$ gives an injection
\begin{equation}\label{odd2:weil-dlog}
 B[2](k)\otimes_{\F_2}k
 \hookrightarrow\omega_{B^\vee[2]}
 =\omega_{B^\vee}.
\end{equation}
To check injectivity, over the perfect field $k$ the reduced
subgroup of $B[2]$ is an etale direct factor $(\Z/2)^f$, where
$f=\dim_{\F_2}B[2](k)$.
Its Cartier dual gives a direct factor $\mu_2^f$ in
$B^\vee[2]$, whose coordinate logarithmic differentials are
independent.  The cotangent equality in
\eqref{odd2:weil-dlog} follows because $[2]$ has zero differential.

Write $i_B$ for this injection.  For an endomorphism $u$ of $B$,
functoriality reads $i_B(uP)=(u^\vee)^*i_B(P)$.  The principal
polarization turns this into $(u^\dagger)^*$, precisely the
Picard-correspondence action fixed above.  Thus the injection is
equivariant for every Hecke operator, including bad $U_q$.
Equivalently one can conjugate the alternate cotangent convention
by Fricke: its matrix conjugation exchanges
$\operatorname{diag}(1,q)$ and $\operatorname{diag}(q,1)$ and
inverts diamonds.  This equality of correspondences extends to the
good abelian schemes.

For $\kappa=\mathbb T/\mathfrak m$, the $\mathfrak m$-socle of
$\Hom_{\F_2}(\mathbb T/2\mathbb T,\F_2)$ is
$\Hom_{\F_2}(\kappa,\F_2)$, of dimension one over $\kappa$.
Tensoring with $k$ and using \eqref{odd2:weil-dlog} proves the bound.
For a finite Hecke module $A$ in the stated group, the dimension of
$A^\vee/\mathfrak m A^\vee$ equals that of $A[\mathfrak m]$.
Nakayama proves local cyclicity.
\end{proof}

Define the geometric trace kernel
\[
 \mathcal K_N=J_k(k)[2^\infty][I_{\rm tr}],\qquad
 \overline C=\red_2(C).
\]
Corollary~\ref{cor:formal-two}, Proposition~\ref{odd2:periods},
and Lemma~\ref{odd2:quotient-picard} identify the kernel of
reduction on $C$:
\begin{equation}\label{odd2:actual-cusp-reduction}
 \overline C=C/\Sigma[2].
\end{equation}
The good Hecke operators act by $1+\ell$ on rational cusp orbit
divisors.  This also follows by applying residues to the corresponding
Eisenstein eigenforms and using the invertibility of
$\Lambda_N$.  Hence $\overline C\subset\mathcal K_N$.
By Lemma~\ref{odd2:socle} and \eqref{odd2:full-index},
\begin{equation}\label{odd2:trace-bound}
 |\mathcal K_N|\le|\mathbb T/I_{\rm tr}|
 =2^{\epsilon_N}|\overline C|,
 \qquad
 \epsilon_N=
 \begin{cases}1,&p\equiv1\pmod8\text{ for all }p\mid N,\\0,&\text{otherwise}.
 \end{cases}
\end{equation}
The group is finite because its Hecke annihilator contains a power
of $2$.  All its points are rational over $\F_2$.  Frobenius $F$ is
invertible on geometric points, and Eichler--Shimura gives
\[
 0=F(T_2-3)=(F-1)(F-2).
\]
On a finite two-primary group $F-2=F(1-2F^{-1})$ is invertible:
the inverse of the second factor is a finite geometric series.
It follows that
\begin{equation}\label{odd2:trace-rational}
 \mathcal K_N=J(\F_2)[2^\infty][I_{\rm tr}].
\end{equation}

\subsection{Compact characters and multiplicative roots}

Suppose that every prime factor of an odd integer
$M>1$ is $1$ modulo $4$.  Write
$M=\prod q^{e_q}$ and $a_q=v_2(q-1)\ge2$.
Choose a generator $\theta_q$ of the local two-primary character
group, of order $2^{a_q}$.  A two-primary character at $q^{e_q}$
factors through $q$, since the reduction kernel has odd order.

\begin{lemma}\label{odd2:compact-characters}
Under the compact-character realization of $\Sigma(M)$, its
two-primary geometric points correspond exactly to
\[
 \left\{(k_q)\in\prod_{q\mid M}\Z/2^{a_q}\Z:
      k_q\equiv0\pmod2\ \text{for every }q,
      \quad\sum_q k_q/2\equiv0\pmod2\right\}.
\]
\end{lemma}

\begin{proof}
Choose a root $i_q$ of $-1$ modulo $q^{e_q}$.  For some odd $b_q$,
\[
 \theta_q(i_q)=i^{b_q},\qquad\theta_q(-1)=-1.
\]
At the Chinese-remainder root with orientation
$\varepsilon=(\varepsilon_q)$, the character $\prod\theta_q^{k_q}$
has value
\begin{equation}\label{odd2:compact-phase}
 i^{\sum b_qk_q}(-1)^{\sum\varepsilon_qk_q}.
\end{equation}
Triviality for orientations differing at only $q$ forces $k_q$
even.  Once all $k_q$ are even, the first factor of
\eqref{odd2:compact-phase} is $(-1)^{\sum k_q/2}$, since $b_q$
is odd.  Thus triviality at all Gaussian inertia elements is
equivalent to the two displayed conditions.  These conditions also
kill $-1$.  The order-three inertia is killed by every two-primary
character.  The cusp inertia has diagonal entry $1$ modulo each
$q$, so its image in a two-primary local character is trivial.
These are all the compactness conditions in
\cite[Theorem 1]{LingOesterle}.  The criterion follows.
\end{proof}

There are two useful consequences.  If a compact endpoint $x$ has
local exponent $4u$, $u$ odd, at a single prime $p$, and all
$a_q\ge3$, then a square root of $x$ would have exponent $2$
modulo $4$ at $p$ and exponent $0$ modulo $4$ elsewhere.  It fails
the sum-of-halves condition.  More generally, if $k_q$ is odd on a
nonempty set $S$ and zero off $S$, then a square root of
$(\prod\theta_q^{k_q})^2/x^\varepsilon$ would satisfy
\begin{equation}\label{odd2:root-parity}
 \ell_q\equiv k_q-2\varepsilon u\,\mathbf1_{q=p}
                   \pmod {2^{a_q-1}}.
\end{equation}
Here $\mathbf1_{q=p}$ is $1$ when $q=p$ and $0$ otherwise.
Its exponents remain odd on $S$, contradicting the first condition.
Simultaneously inverting the Picard-character convention changes no
parity in these assertions.

\begin{lemma}\label{odd2:actual-root}
Let $A/\Q$ be an abelian variety with good reduction at $2$, and let
$U\in\operatorname{End}_{\Q}(A)$ have special action $F+V$, with $FV=2$.  Let
$n=2^r\ge4$, and suppose
\[
 B\in A(\Q(\zeta_n))[2^\infty],\qquad\overline B=0,
 \qquad
 \sigma B-B=-\frac{\chi_n(\sigma)-1}{2}\,t,
\]
where $t\in A(\overline\Q)$, $\ord(t)=n/2$, and $Ut=3t$.
The divided coefficient is taken modulo $n/2$ using an odd
representative of $\chi_n(\sigma)$.  There is a torsion point
$W$ with
\[
 2W=t,\qquad\ord(W)=n,\qquad
 \sigma W=\chi_n(\sigma)W.
\]
Its schematic closure in the good abelian scheme over $\Z_2$ is
the finite flat closed subgroup $\mu_n$.
\end{lemma}

\begin{proof}
Factor the characteristic polynomial of $U$ over $\Z_2$ into its
coprime unit-root and nonunit-root factors.  Their integral Bezout
identity gives the Fitting projector $e\in\Z_2[U]$ onto the
$U$-unit part of the two-divisible group.  On any finite
two-primary group in question it is represented by an integer
polynomial in $U$.  It therefore commutes with global Galois and
with reduction, and fixes $t$ because $Ut=3t$.  Put $Z=eB$.
It is formal and has exactly the same cocycle as $B$.

On an isocrystal slope strictly between $0$ and $1$, the commuting
operators $F$ and $V$ are both topologically nilpotent, so their
sum cannot be invertible.  The unit factor is ordinary.  The
connected part of its two-divisible group is of multiplicative
type: its Cartier dual has etale special fiber, hence each finite
level of that dual is etale over the complete base.  Since an
etale torsion point is determined by its reduction, the formal
point $Z$ lies in this connected multiplicative part.  Inertia
acts on it through the full two-adic cyclotomic character.

Let $I_2$ be the inertia subgroup at $2$ for the chosen embedding.
Choose $\tau\in I_2$ with $\chi_{2^\infty}(\tau)=-1$; the
two-power cyclotomic tower over $\Q_2$ is totally ramified.
The two descriptions of its action give
\[
 \tau Z=-Z,\qquad \tau Z-Z=t,
 \qquad\text{hence }2Z=-t.
\]
Set $W=-Z$.  Then $2W=t$ and $\ord(W)=n$.  The original cocycle
now gives, for every global $\sigma$,
\[
 \sigma W=W+\frac{\chi_n(\sigma)-1}{2}t
          =\chi_n(\sigma)W.
\]
Thus the generated generic subgroup is a global copy of $\mu_n$.

Let $\mathcal A$ be the good abelian scheme.  The closure of this
subgroup inside the finite flat group $\mathcal A[n]$ is finite
and torsion-free over $\Z_2$, hence finite flat.  The group law
extends by generic density in flat products.  The closure lies in
the connected multiplicative factor, so its Cartier dual is a
quotient of an etale group scheme and is etale.  The displayed
global Galois law makes its generic dual the constant group
$\Z/n\Z$.  A finite etale group over $\Z_2$ with constant generic
fiber is constant.  Dualizing proves that the closure is
$\mu_n$.
\end{proof}

For $A=J_0(M)$ and $U=T_2$, the Eichler--Shimura relation supplies
the required special action, and
\cite[Theorem 6]{LingOesterle} gives $T_2=3$ on $\Sigma(M)$.
Theorem~\ref{thm:multiplicative-two} therefore places the root constructed in Lemma~\ref{odd2:actual-root} inside $\Sigma(M)$
whenever its endpoint is Shimura.

\subsection{The exceptional coset}

Assume every prime factor of $N$ is $1$ modulo $8$.  Choose
$p\mid N$, put $a=v_2(p-1)$ and $h=2^{a-2}$.  Csirik's description of the
Eisenstein kernel \cite[Theorems 5.1(c) and 5.4(b)]{Csirik} gives
points $x,d$ whose degeneracy pullbacks to level $N$ satisfy
\begin{align}
 &\ord(x)=h,\quad hd=0,\quad x\in\Sigma(N),
 \quad\sigma x=\chi_h(\sigma)x,
 \label{odd2:csirik-endpoint}\\
 &\sigma d-d=-\frac{\chi_{2h}(\sigma)-1}{2}x,
 \qquad I_{\rm tr}d=0.
 \label{odd2:csirik-cocycle}
\end{align}
Both points are defined over $\Q(\zeta_{2h})$.
The local character of $x$ is the inflation of a primitive
order-$h$ character at $p$, and thus has local exponent $4u$ for
an odd $u$, in the coordinates of
Lemma~\ref{odd2:compact-characters}.  Degeneracy pullback on the
Shimura subgroup is character inflation
\cite[Theorem 4]{LingOesterle}, so the exact order of $x$ is
preserved even through repeated prime powers.  Good Hecke
operators commute with the pullbacks, giving the stated full
upper trace relations.  Since the field is totally ramified at
$2$, its reduction $\overline d$ is a point of $\mathcal K_N$.

\begin{proposition}\label{odd2:exceptional-coset}
If all prime factors of $N>1$ are $1$ modulo $8$, then
\[
 \mathcal K_N=\overline C\ \sqcup\ (\overline d+\overline C),
\]
and the second coset contains no reduction of a rational torsion
point of $J_0(N)$.  If some prime factor is not $1$ modulo $8$,
then $\mathcal K_N=\overline C$.  In both cases
\[
 \mathcal K_N^\vee\simeq\mathbb T/I_{\rm tr}.
\]
\end{proposition}

\begin{proof}
The nonexceptional case follows at once from
\eqref{odd2:trace-bound}.  In the exceptional case, suppose a
rational torsion point $P$ reduces to $\overline d$.  Its
odd-primary part is in the rational formal kernel and hence is
zero by Corollary~\ref{cor:formal-two}.  Thus $P$ is two-primary.
The point $B=d-P$ is formal and has cocycle
\eqref{odd2:csirik-cocycle}.  Apply
Lemma~\ref{odd2:actual-root} with $n=2h$ and endpoint $x$.
It gives a root $2W=x$ with finite flat closure
$\mu_{2h}$, so Theorem~\ref{thm:multiplicative-two} gives
$W\in\Sigma(N)$.  Its character would have exponent $2$
modulo $4$ at $p$ and $0$ modulo $4$ elsewhere, contradicting
Lemma~\ref{odd2:compact-characters}.  Therefore
$\overline d$ has no rational torsion lift.

In particular $\overline d\notin\overline C$, so
\eqref{odd2:trace-bound} is attained and the two cosets are exactly
the displayed ones.  If $P$ reduced to
$\overline d+\overline Q$ with $Q\in C$, the rational torsion
point $P-Q$ would reduce to $\overline d$, which is impossible.
The local cyclic surjections from $\mathbb T/I_{\rm tr}$ onto
$\mathcal K_N^\vee$ are now isomorphisms by equality of their
orders.  This also proves the last assertion in the nonexceptional
case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd-two}]
Let $P\in T_N$.  At every odd good prime $\ell$, reduction is
injective on two-primary torsion.  Rationality and
Eichler--Shimura imply
\[
 (T_\ell-1-\ell)P=0\qquad(\ell\nmid2N).
\]
At $2$,
$\overline P\in J(\F_2)$ and $T_2=F+V$, $FV=2$, give
$(T_2-3)\overline P=0$.  Hence
$\overline P\in\mathcal K_N$.
Proposition~\ref{odd2:exceptional-coset} forces
$\overline P\in\overline C$ in every case.  Choose $Q\in C$
with the same reduction.  The difference $P-Q$ belongs to the
rational formal kernel, which lies in the embedded
$\Sigma[2]\subset C$ by Corollary~\ref{cor:formal-two} and
Proposition~\ref{odd2:periods}.  Therefore $P\in C$.
The reverse containment follows from Manin--Drinfeld, and the
genus-zero levels mentioned at the start complete the assertion.
\end{proof}

\section{The Gaussian divisor kernel}\label{sec:gaussian}

Let $M>1$ be odd with all its prime factors congruent to $1$ modulo
$4$, and write $M=\prod_{q\mid M}q^{e_q}$.  A Gaussian point means
an order-two elliptic point on
$X_0(M)$.  Put $t=\omega(M)$ and
\[
 G_M=\F_2^t/\langle(1,\ldots,1)\rangle.
\]
The set $G_M$ indexes the rational closed Gaussian points, each of
degree two.  We first justify this description.  On a curve with
complex multiplication by $\Z[i]$, the $i$-stable cyclic subgroup
of order $q^{e_q}$ is one of the two eigenspaces of $i$ on
$E[q^{e_q}]$.  The two roots of $-1$ are distinct because $q$ is
odd, and each eigenspace is free of rank one over
$\Z/q^{e_q}\Z$.  Each is a kernel defined over $\Q(i)$.
Conjugation exchanges the choices at every prime simultaneously.
The units of $\Z[i]$ preserve every eigenspace and do not identify
opposite choices.  Since $M>1$, no orientation is fixed by
conjugation.  Thus each closed point has exact residue field
$\Q(i)$, with the asserted indexing.

For $x\in G_M$ write $P_x$ for this closed point, and define
\begin{equation}\label{odd2:kappa-definition}
 \begin{split}
 \kappa_M:\F_2^{G_M}&\longrightarrow
   J_0(M)(\Q)/(2J_0(M)(\Q)+\Crat(M)),\\
 f&\longmapsto
 \left[\sum_{x\in G_M}f(x)(P_x-2\infty)\right].
 \end{split}
\end{equation}
Taking the coefficients as $0$ or $1$ defines the same element
independently of their integral lifts, since the target is killed
by $2$.

\begin{theorem}\label{thm:gaussian}
The kernel of \eqref{odd2:kappa-definition} is the one-dimensional
space of constant functions:
\[
 \ker\kappa_M=\langle\mathbf1\rangle.
\]
\end{theorem}

\subsection{A ramified cover and its half-class}

Let $S$ be a nonempty even-cardinality subset of the primes
dividing $M$.  At each $q\in S$ choose a character $\vartheta_q$ of
$\left(\Z/q^{e_q}\Z\right)^\times$ of
exact order $2^{a_q}$, with $a_q=v_2(q-1)$, and put
\[
 \chi=\prod_{q\in S}\vartheta_q,\qquad
 r=\max_{q\in S}a_q,\qquad n=2^r.
\]
Each local character sends $-1$ to $-1$, so $\chi(-1)=1$ and
$\chi$ descends through the diamond group.  Its image has exact
order $n$.  The intermediate curve $X_\chi$ of
$X_1(M)\to X_0(M)$ defined by its kernel is a geometrically
connected cyclic cover of degree $n$, defined over $\Q$ with
constant deck group.

At a cusp with denominator valuation $j$ at $q^{e_q}$, the
parabolic diagonal is $1$ modulo $q$, because
\[
 j+\max(e_q-2j,0)\ge1.
\]
Thus the character is unramified at every cusp, including all
repeated-prime cusps.  It kills order-three inertia as well.
At the Gaussian orientation $\varepsilon$, let $\gamma_\varepsilon$
be a stabilizer lift.  It squares to $-I$, so its image is $\pm1$.
Its value is
\begin{equation}\label{odd2:branch-affine}
 \chi(\gamma_\varepsilon)
 =c(-1)^{\sum_{q\in S}\varepsilon_q},\qquad c=\pm1.
\end{equation}
The reduced branch divisor $D$ is therefore the divisor of one of
the two complementary nonconstant affine patterns associated with
$S$.  It is a rational divisor of even degree.

Put $F=\Q(\zeta_n)$ and choose a deck generator $g$.  The cyclic
function-field extension has an eigenfunction
\[
 y\in F(X_\chi)^*,\qquad g^*y=\zeta_n y.
\]
This can be obtained by applying a character idempotent to an
element of a normal basis; some such projection is nonzero.
The function $f=y^n$ is on the base.  At a branch point its
valuation is $n/2$ modulo $n$, and elsewhere its valuation is
zero modulo $n$.  Hence, for an integral divisor $E$ defined over
$F$,
\begin{equation}\label{odd2:kummer-divisor}
 \Div(f)=\frac n2D+nE,\qquad\deg E=-\deg D/2.
\end{equation}
Define the degree-zero Picard classes
\[
 H=[-E-(\deg D/2)\infty],\qquad
 s=[D+2E],\qquad D_0=[D-\deg D\,\infty].
\]
Then
\begin{equation}\label{odd2:actual-half}
 2H=D_0-s.
\end{equation}
The function $y^2$ generates the compact unramified quotient of
degree $n/2$.  This quotient is geometrically connected, and the
associated Picard class has exact order $n/2$; otherwise its
Kummer equation would split after adjoining constants.  Thus
\begin{equation}\label{odd2:half-endpoint}
 s\in\Sigma(M),\qquad\ord(s)=n/2,\qquad
 \text{the character of }s\text{ is }\chi^2.
\end{equation}
Changing the Picard-character convention simultaneously inverts
all these characters and leaves every subsequent parity unchanged.

For global $\sigma$, choose an odd representative
$u$ of $\chi_n(\sigma)$.  Since the cover and its deck generator
are rational, $\sigma y$ and $y^u$ have the same eigenvalue.
Their quotient $h_\sigma$ belongs to $F(X_0(M))^*$.  Taking
divisors in $h_\sigma^n=\sigma f/f^u$ and cancelling $n$ in the
free divisor group gives
\[
 \Div(h_\sigma)=\frac{1-u}{2}D+\sigma E-uE.
\]
Substitution in the definitions gives the exact divided cocycle
\begin{equation}\label{odd2:gaussian-cocycle}
 \sigma H-H=-\frac{u-1}{2}s,\qquad\sigma s=us.
\end{equation}
Changing $u$ by $n$ changes the coefficient by $n/2$, which kills
$s$, so the divided coefficient is well-defined.  Constants in the
Kummer equation and in $h_\sigma$ have zero divisor.

\subsection{Affine branch divisors}

Suppose that
\begin{equation}\label{odd2:assumed-half}
 D_0=2Q+C_0,\qquad Q\in J_0(M)(\Q),\quad C_0\in\Crat(M).
\end{equation}
The odd-primary part of $C_0$ has a half in that same finite
rational cuspidal group; absorb it into $Q$.  We may assume
$C_0$ is two-primary.  Put $Y=H-Q$.  Then
\begin{equation}\label{odd2:half-torsion}
 2Y=C_0-s.
\end{equation}
The right side is two-primary torsion, so $Y$ is two-primary torsion.

For an odd good prime $\ell\nmid M$, good reduction is injective
on two-primary torsion and gives
\[
 T_\ell Y=(\sigma_\ell+\ell\sigma_\ell^{-1})Y.
\]
Choose odd $v$ with $\ell v\equiv1$ modulo $n$.
Equation~\eqref{odd2:gaussian-cocycle} gives the exact cancellation
\begin{equation}\label{odd2:gaussian-trace}
 (T_\ell-1-\ell)Y
 =-\frac{(\ell-1)+\ell(v-1)}2s
 =-\frac{\ell v-1}{2}s=0.
\end{equation}
The last coefficient is divisible by the exact order $n/2$ of $s$.
Since $F/\Q$ is totally ramified at $2$, the reduction of $Y$
belongs to $J_0(M)(\F_2)$.  On that special fiber $T_2-3$
annihilates it.  Therefore
\[
 \overline Y\in\mathcal K_M.
\]

If some prime of $M$ is $5$ modulo $8$,
Proposition~\ref{odd2:exceptional-coset} supplies
$P\in\Crat(M)[2^\infty]$ with
$\overline P=\overline Y$; put $\varepsilon=0$.
Otherwise all prime factors are $1$ modulo $8$.  Choose $p\in S$
with $a_p=r$, so that the Csirik parameter at this prime is
$h=2^{r-2}=n/4$.  The same proposition gives
$P\in\Crat(M)[2^\infty]$ and
$\varepsilon\in\{0,1\}$ such that
\[
 \overline Y=\varepsilon\overline d+\overline P.
\]
Here $d,x$ are defined over $\Q(\zeta_{n/2})\subset F$.
Their cocycle, originally written with $\chi_{n/2}$ before
division, can be written with $\chi_n$: changing an odd
representative by $j(n/2)$ changes the divided coefficient by
$j(n/4)$, which kills $x$.

Consequently the formal point
\[
 B=Y-\varepsilon d-P
\]
satisfies
\[
 \sigma B-B=-\frac{\chi_n(\sigma)-1}{2}(s-\varepsilon x).
\]
The endpoint $s-\varepsilon x$ has exact order $n/2$.  If $\varepsilon=1$, this
follows because $s$ has that order whereas $x$ has the strictly
smaller order $n/4$.  Both are Shimura, so
$T_2(s-\varepsilon x)=3(s-\varepsilon x)$.
Lemma~\ref{odd2:actual-root} and
Theorem~\ref{thm:multiplicative-two} give a compact
Shimura character for a point $W$ with $2W=s-\varepsilon x$.

In the coordinates of Lemma~\ref{odd2:compact-characters}, write
the character $\chi$ as $\prod\theta_q^{k_q}$.
The exponent $k_q$ is odd on $S$ and zero elsewhere.  The
character of $s$ has exponent $2k_q$; the optional correction
$x$ has exponent $4u$, $u$ odd, at the single prime $p$.
The character of $W$ must therefore satisfy
\eqref{odd2:root-parity}.  Its exponent is odd at every $q\in S$,
contrary to Lemma~\ref{odd2:compact-characters}.
This proves that \eqref{odd2:assumed-half} is impossible for the
branch pattern of \eqref{odd2:branch-affine}.

\subsection{Compression to affine patterns}

\begin{proof}[Proof of Theorem~\ref{thm:gaussian}]
The complete Gaussian divisor gives the constant relation.
Indeed, in $\Div(j-1728)$ the order-two elliptic points
have multiplicity one, all other interior zeros have even
multiplicity, and the polar divisor is rational and cuspidal.
Normalize each term to degree zero at $\infty$.  Its class shows
\begin{equation}\label{odd2:constant-pattern}
 \mathbf1\in\ker\kappa_M.
\end{equation}
This proves the theorem if $t=1$, because the domain then has a
single coordinate.

Proceed by induction on $t$.  For $t\ge2$, forget an entire
prime power $q^{e_q}$.  The lower level still has an odd split
prime, so the upper and lower Gaussian closed points both have
exact residue field $\Q(i)$.  Their divisor pushforward
coefficient is
\[
 [\Q(i):\Q(i)]=1.
\]
The cusp $\infty$ also pushes forward with coefficient one.
Thus a normalized Gaussian pair class pushes to the normalized
lower pair class.  This pushforward preserves rational doubles
and rational cusp divisors.

Let $\mathbf e_q$ be the class in $G_M$ of the standard basis vector
indexed by $q$.  On the orientation quotient the fibers are
$\{x,x+\mathbf e_q\}$.  If $f\in\ker\kappa_M$, its pushforward is
\[
 P_qf(x)=f(x)+f(x+\mathbf e_q)
 \in\ker\kappa_{M/q^{e_q}}.
\]
Induction says that every $P_qf$ is constant.  Thus there are
$c_q\in\F_2$ with $f(x+\mathbf e_q)-f(x)=c_q$.
The flips $\mathbf e_q$ generate $G_M$ and have the sole relation
$\sum_q\mathbf e_q=0$.  Following that relation gives $\sum_qc_q=0$.
The $c_q$ therefore define a linear functional $\lambda$ on
$G_M$, and successive flips yield
\[
 f(x)=f(0)+\lambda(x).
\]
If $\lambda\ne0$, its coefficients define a nonempty even
subset $S$.  Equation~\eqref{odd2:branch-affine} realizes either
this affine pattern or its complement as the branch divisor of
the cyclic cover just constructed.  By
\eqref{odd2:constant-pattern}, both have the same kernel status.
The preceding argument excludes such a pattern.  Hence
$\lambda=0$ and $f$ is constant.

\end{proof}

\section{The semistable two-primary case}
\label{sec:even2-semistable}

Throughout the dyadic arguments below, $M$ is odd, and we write
\[
 T_L=J_L(\Q)[2^\infty],\qquad C_L=\Crat(L)[2^\infty].
\]
\begin{theorem}\label{thm:semistable-two}
For every odd positive integer $M$, one has $T_{2M}=C_{2M}$.
\end{theorem}
Let $U=U_2$ act in the Picard convention.  For a finite two-primary
group $H$ preserved by $U$, choose $r\ge1$ such that the kernels and images
of its powers have stabilized.  The Fitting decomposition is
\[
 H=H^{\mathrm{nil}}\oplus H^{\mathrm{ord}},\qquad
 H^{\mathrm{nil}}=\ker U^r,\quad H^{\mathrm{ord}}=\operatorname{im}U^r.
\]
Indeed, if $x=U^ry$ and $U^rx=0$, then stabilization gives
$y\in\ker U^{2r}=\ker U^r$, so $x=0$; the cardinality formula for
$U^r$ gives the direct sum.  The operator $U$ is nilpotent on the first
summand and invertible on the second.  If $U^m=1$ on
$H^{\mathrm{ord}}$, then $U^{rm}$ is the projection
$e_H:H\to H^{\mathrm{ord}}$.  These projections are
functorial and preserve $C_{2M}\subset T_{2M}$, because pullback and
norm preserve rational cuspidal divisors.  On a finite free $\Z_2$-module
with a $U$-action, the compatible projections modulo $2^a$ define the
ordinary projector $e=\lim_{r\to\infty}U^{r!}$.

\subsection{The nilpotent factor}
Put $A=J_M$, $a=T_2\in\End(A)$, and use the two degeneracies to define
\[
 \delta=(\alpha^*,\beta^*):A^2\longrightarrow J_{2M},\qquad
 \delta'=(\alpha_*,\beta_*):J_{2M}\longrightarrow A^2.
\]
In the Picard convention fixed above,
\[
 U\delta=\delta V,\quad V=\begin{pmatrix}a&2\\-1&0\end{pmatrix},
 \qquad \delta'\delta=\begin{pmatrix}3&a\\a&3\end{pmatrix}.
\]
Let $B=\left(\begin{smallmatrix}-1&a\\0&-1\end{smallmatrix}\right)$.
Multiplication gives $B\delta'\delta=V^2-1$.  In fact
\begin{equation}\label{even2:nil-identity}
 \delta B\delta'=U^2-1\quad\hbox{on }J_{2M}.
\end{equation}
It holds on the old image by the matrix identity.  On the connected new
subvariety, $\delta'=0$ and $U=-w_2$, so it holds there too.  The old and
new images generate the Jacobian up to isogeny; equality on these images
is equality of homomorphisms.
Theorem~\ref{thm:odd-two} makes $\delta'P$ cuspidal for $P\in T_{2M}$.
Thus $(U^2-1)P\in C_{2M}$.  If $U^rP=0$ and $2s\ge r$, then
\[
 P=-\sum_{j=0}^{s-1}U^{2j}(U^2-1)P\in C_{2M}.
\]
This proves the theorem on the entire nilpotent factor.

\subsection{An integral ordinary Frobenius quotient}
\begin{lemma}\label{even2:ordinary-local}
For $P\in J_{2M}(\Q_2)[2^\infty]^{\mathrm{ord}}$, the point
$(U-1)P$ reduces to the identity point of the original N\'{e}ron model.
Consequently $UP=P$ for $P\in T_{2M}^{\mathrm{ord}}$.
\end{lemma}
\begin{proof}
Let $k=\F_2$, and let $\mathcal J/\Z_2$ be the semistable N\'{e}ron model. In the
quasi-finite flat group $\mathcal J^0[2^n]$, take the finite part whose
special fiber is $\mathcal J_k^0[2^n]$.  These form the finite-identity
two-divisible group $\mathscr H$.  Its connected part $\mathscr C$
is finite flat at each finite level and specializes, on geometric points,
only to the identity.  This construction is functorial; it is the usual
finite-part construction in semistable reduction, including at the
residue characteristic \cite[IX, \S5]{SGA7}\cite[\S5]{ConradSemistable}.

Set $T=T_2J_{2M}$ and $T_c=T_2\mathscr C$.  The inclusions
\[
 T_c/2^nT_c=\mathscr C[2^n](\overline\Q_2)
       \lhook\joinrel\longrightarrow J_{2M}[2^n](\overline\Q_2)=T/2^nT
\]
show $T_c\cap2^nT=2^nT_c$.  Hence $T/T_c$ is free.  Let $e$ be the
$U$-unit idempotent on $T/T_c$.  The free quotient $E=e(T/T_c)$ occurs
in the exact sequence
\begin{equation}\label{even2:integral-quotient}
 0\longrightarrow\mathscr C^{\mathrm{ord}}(\overline\Q_2)
 \longrightarrow J_{2M}[2^\infty](\overline\Q_2)^{\mathrm{ord}}
 \longrightarrow E\otimes_{\Z_2}(\Q_2/\Z_2)\longrightarrow0.
\end{equation}
We claim that inertia is trivial on $E$ and arithmetic Frobenius is $U$.
It suffices to check both assertions on $E\otimes\Q_2$, since $E$ is
a free integral quotient.

For the good old factor $J_M$, let $L$ be the \'{e}tale Tate module of
its special two-divisible group.  It is unramified, and its Frobenius $F$
is invertible.  Eichler--Shimura gives $a=F+2F^{-1}$.  The matrix
\[
 S=\begin{pmatrix}-F&-2F^{-1}\\1&1\end{pmatrix}
 \quad\hbox{satisfies}\quad
 S^{-1}\begin{pmatrix}a&2\\-1&0\end{pmatrix}S
       =\begin{pmatrix}F&0\\0&2F^{-1}\end{pmatrix}.
\]
Its determinant $2F^{-1}-F=-F^{-1}(F^2-2)$ is a unit over $\Z_2$.
Therefore the ordinary factor of $L^2$ has $U=F$ integrally.

The two-new factor is purely toric: the abelian part of the special
identity of $J_{2M}$ is the product of the two copies of $J_M$ coming
from the two main components, and the old map is an isogeny onto that
part.  For a purely toric semistable abelian variety, Raynaud
uniformization gives
\[
 0\longrightarrow\mathscr T[2^n]\longrightarrow B[2^n]
      \longrightarrow Y/2^nY\longrightarrow0,
\]
where $Y$ is the unramified period lattice, the character lattice of the
dual Raynaud torus.  The toric two-divisible group is connected, so the
quotient by $T_c$ retains exactly $Y\otimes\Z_2$.  In particular it
retains the directions responsible for nonidentity components.

Orient the edges in the modular reduction graph from the first main
component to the second.  The involution $w_2$ exchanges these components
and applies Frobenius to the enhanced supersingular label, since the
unique subgroup of order two at a supersingular point is $\ker F$.
Thus $-w_2$ acts as Frobenius on $H_1$ of the graph.  Resolving a thick
node subdivides an edge and leaves this assertion unchanged.  The two
identities
\[
 U+w_2=\alpha^*\beta_*,\qquad
 U^\dagger+w_2=\beta^*\alpha_*
\]
show that both $U$ and its Rosati adjoint act as $-w_2$ on the torus:
the right hand sides factor through a good abelian variety, and a
homomorphism from a torus to an abelian variety is zero.  Hence the
character and period conventions give the same Frobenius action
\cite[Proposition 3.8]{RibetRepresentations}.
The rational old/new isogeny now proves the claim on $E\otimes\Q_2$,
and thus on $E$.

The image of $P$ in the last term of \eqref{even2:integral-quotient} is
Galois fixed.  Therefore $(U-1)P$ lies in $\mathscr C^{\mathrm{ord}}$;
properness of its finite flat level makes it reduce to the identity.
For globally rational $P$, Corollary~\ref{cor:formal-two} puts this
difference in $\Sigma(2M)[2]$.  Ling--Oesterl\'{e}'s Hecke formula gives
$U=[2]$ there, for both correspondence directions
\cite[Theorem 6]{LingOesterle}.  The difference is consequently both
$U$-nilpotent and $U$-ordinary, and is zero.
\end{proof}

Let $\mathbb T^{\mathrm{ord}}$ denote the complete ordinary cuspidal
Hecke order, and put
\begin{equation}\label{even2:ideal}
 I=(U-1,\ T_\ell-1-\ell:\ell\nmid2M).
\end{equation}
The lemma and good-prime Eichler--Shimura prove that $I$ annihilates
$T_{2M}^{\mathrm{ord}}$ at every two-power order.

\subsection{Logarithmic differentiation}
The socle estimate requires a map on all rational two-torsion, including
points on nonidentity components.  We give its construction and its
compatibility with correspondences.

\begin{lemma}\label{even2:vertical-dlog}
Let $\mathscr Y/\Z_2$ be a regular arithmetic surface with smooth
generic curve.  If a rational function $g$ has only vertical divisor on
an open subset, then $d\log g$ belongs to the relative dualizing sheaf
on that subset.
\end{lemma}
\begin{proof}
The dualizing sheaf is invertible, so membership may be tested at
codimension one.  At a horizontal point $g$ is a unit and
$\Omega^1\to\omega$ gives the assertion.  At a vertical generic DVR
$B_0$, choose a separating parameter $\bar z$ for its residue function
field over $\F_2$, and lift it to $z$.  The restricted valuation on
$\Q_2(z)$ is the Gauss valuation, because a polynomial with a unit
coefficient has nonzero reduction at the transcendental $\bar z$.
Thus its valuation ring is $A_0=\Z_2[z]_{(2)}$.  Normalization in the
finite function-field extension and localization recover $B_0$.
On completion there is a finite extension of complete DVRs
$A=\widehat A_0\to B=\widehat B_0$.

Lift the finite separable residue extension by Hensel's lemma to a
finite \'{e}tale $A'/A$ inside $B$.  Then $B/A'$ is totally ramified
of degree $e=v_B(2)$.  A uniformizer $t$ has degree at least $e$ over
$\operatorname{Frac}(A')$ by its valuation, hence has degree exactly
$e$.  Its minimal polynomial is Eisenstein,
\[
 F(T)=T^e+\sum_{i<e}a_iT^i,\qquad a_i\in2A',\quad a_0\notin4A',
\]
and $B=A'[t]$, since the latter is already a complete DVR with the same
fraction field.  Finite duality and the monogenic different identify
the completion of the \emph{geometric} dualizing lattice as
\begin{equation}\label{even2:different}
 \widehat\omega_{\mathscr Y/\Z_2,B_0}=F_T(t)^{-1}B\,dz.
\end{equation}
Indeed one may first normalize an open of $\mathbf P^1_{\Z_2}$ in the
function field and compute its complementary module at $B_0$; completion
preserves this finite duality, and the \'{e}tale factor has unit different.

The derivation $\partial_z$ preserves $A$, and extends integrally over
the \'{e}tale algebra $A'$.  Thus $\partial_z a_i\in2A'$.  Differentiating
$F(t)=0$ gives
\[
 \frac{dt}{t}=-\frac{\sum_{i<e}(\partial_z a_i)t^i/t}{F_T(t)}\,dz.
\]
The numerator before division by $t$ is in $2B=t^eB$, so the displayed
numerator is in $B$.  Equation~\eqref{even2:different} proves integrality.
Completion is faithfully flat, so it descends to $B_0$.  Writing
$g=t^nu$ with $u\in B_0^*$ completes the proof, because $du/u$ is
integral and $n\,dt/t$ is integral.
\end{proof}

For a smooth proper geometrically connected curve $C/\Q_2$ with a
rational point, let $\Lambda_C$ be its canonical integral dualizing
lattice.  An admissible model in the sense of \cite{Cais} is a proper
flat normal model that is cohomologically flat in dimension zero and
has rational singularities.  A proper regular model with a section is
admissible \cite[Proposition 3.3]{Cais}.  If two smooth proper curves
admitting admissible models are related by a finite generically
\'{e}tale map, there are admissible models over the \emph{same}
discrete valuation ring on which the map is finite
\cite[Theorem 3.4]{Cais}.  Every modular curve used here
has the rational cusp at infinity, and every finite map of our
characteristic-zero curves is generically \'{e}tale.  These are
precisely the hypotheses needed, including for source $X_0(4M)$.
Theorem 4.4 and Propositions 4.5--4.6 of \cite{Cais} identify the
global dualizing lattices and give integral pullback and trace.
Different degeneracy maps may use different finite normal models;
canonical model independence permits their composition.
\begin{proposition}\label{even2:theta}
There is a canonical additive map
\[
 \theta_C:J_C(\Q_2)[2]\longrightarrow\Lambda_C/2\Lambda_C
\]
which intertwines Picard pullback and norm with differential pullback
and trace.  If $C$ has a regular semistable model, then
\[
 \ker\theta_C=J_C^1(\Q_2)[2].
\]
Here $J_C^1(\Q_2)$ is the kernel of reduction to the identity point
of the N\'{e}ron model.
\end{proposition}
\begin{proof}
Represent $P$ by a rational degree-zero divisor $D$, and choose
$f$ with $\Div_C(f)=2D$.  The rational point on $C$ ensures the
existence of this divisor representative.  On a regular model the
horizontal closure $\bar D$ is Cartier.  If $h$ is a local Cartier
equation, then $f/h^2$ has vertical divisor and
\[
 \eta_h=d\log f-2d\log h\in\omega
\]
by Lemma~\ref{even2:vertical-dlog}.  On overlaps the difference is
in $2\omega$.  These reductions define a section of $\omega/2$.
Changing $D$ changes its horizontal equations as well as the square
factor in $f$; the remaining vertical factor again has integral dlog.
Thus the class is independent of choices.  Products prove additivity.
Torsion-freeness of $H^1(\omega)$ gives
$H^0(\omega)/2=H^0(\omega/2)$.

On a regular semistable model write
\[
 \Div(f)=2\bar D+\sum_i n_iC_i.
\]
At a regular node $uv=2$, the local expression
$f=h^2u^av^b\epsilon$ gives
\begin{equation}\label{even2:node-dlog}
 \eta_h=(a-b)\frac{du}{u}+d\log\epsilon.
\end{equation}
Its residue on the edge $C_i-C_j$ is $n_i-n_j\pmod2$.
Every exceptional component resolving a thick node is retained here.
If $\theta_C(P)=0$, connectedness makes all $n_i$ have the same parity.
Since the special fiber is reduced, division of $f$ by a power of two
makes its whole divisor $2E$ for an integral Cartier divisor $E$.
The line bundle $L=\OO(E)$ is two-torsion on the model and has degree
zero on every component.  On a smooth normalized component, zero Kummer
differential says $dg=0$ for its square-trivializing function.  Over a
perfect field of characteristic two this means $g=h^2$; the torsion-free
divisor group makes the restricted line bundle trivial.  The kernel of
normalization on the multidegree-zero Picard group of a nodal curve is
a torus.  Its geometric points have no two-torsion in characteristic
two.  Thus $L_k$ is trivial.  The regular semistable Picard/N\'{e}ron
comparison places $P$ in $J_C^1$.

Conversely, a formal two-torsion point is represented in $\Pic^0$ by
$L$ with $L_k$ trivial.  Its square is $\OO(V)$ for a vertical divisor
whose intersection with every component is zero.  The intersection
form is the negative sum of the squares of differences across edges;
connectedness makes $V$ a multiple of the whole reduced fiber.  This
divisor is principal, so $L^2$ is trivial on the model.  Relative to the
trivialization of $L_k$, its square trivialization is a global special
unit, hence a constant.  Its dlog is zero.  This proves the kernel claim.

For naturality, take normal finite admissible models over the same
$\Z_2$ for a finite map $h:C'\to C$; their existence is part of Cais's
Theorem 3.4.  Transfer the construction from regular resolutions by the
canonical birational trace.  At a vertical generic DVR $B_0$, an integral
lift of $\theta(P)$ is characterized by
\begin{equation}\label{even2:artin-congruence}
 \widetilde\theta(P)\equiv d\log f\pmod{2\omega_{B_0}}.
\end{equation}
This congruence is on the full Artin ring $B_0/2B_0$, including its
nilpotents.  The relative canonical module of the special fiber has no
embedded associated primes: the normal arithmetic surface is
Cohen--Macaulay, its dualizing module is maximal Cohen--Macaulay, and
two is a nonzerodivisor.  Consequently these complete generic-stalk
congruences determine the global class.

Integral differential pullback preserves \eqref{even2:artin-congruence}.
For norm one uses the exact characteristic-zero identity
\[
 d\log\Nm(g)=\Tr_h(d\log g).
\]
Over a target vertical generic point the source is a finite semilocal
normalization.  The congruence at each of its maximal DVRs holds in its
finite dualizing module, and the integral dualizing trace preserves
$2\omega$.  Purity gives both equalities globally.  Model independence
allows different finite models for the two sides of a correspondence.
\end{proof}

For example, if
$t^2=2z$ and $\eta=dz/(2t)$ generates the dualizing lattice, then
\[
 d\log t=(t/z)\eta,\qquad
 \Tr(\eta)=0,\qquad\Tr(t\eta)=dz.
\]
The coefficient $t/z$ vanishes on the reduced component but not modulo
two.  Moreover $\Tr(d\log t)=dz/z=d\log(-2z)$, the logarithmic
differential of the norm.

For $U_2=\beta_*\alpha^*$ on $X_0(2M)$ the differential operator is
$\Tr_\beta\alpha^*$.  At the cusp, $\alpha^*q=t$ and
$\beta^*q=t^2$, whence in characteristic zero
\[
 \Tr_\beta\alpha^*\left(f(q)\frac{dq}{q}\right)
 =\frac{f(q^{1/2})+f(-q^{1/2})}{2}\frac{dq}{q}
 =\sum_n a_{2n}(f)q^n\frac{dq}{q}.
\]
This identifies the operator with Fourier $U_2$;
Proposition~\ref{even2:theta} gives its integrality.  The
same calculation gives the bad odd operators, and the extra good-prime
branch gives the usual $T_\ell$.  Thus equivariance is for the full
Hecke algebra with the fixed Picard convention.

\subsection{The ordinary socle}
Let $\Lambda=H^0(\mathscr X,\omega)$ for the regular semistable model
of $X_0(2M)$, and let $S_q$ be the lattice of cusp forms with integral
expansion at $\infty$.  Edixhoven's exact comparison for $2\parallel N$
gives, for $Q=S_q/\Lambda$,
\[
 4Q=0,\qquad UQ[2]=0
\]
\cite[Propositions 2.7 and 2.9]{EdixhovenIntegral}.  Hence $U^2Q=0$:
$2Ux=0$ first, and then $U(Ux)=0$.  It follows that
\begin{equation}\label{even2:ordinary-lattice}
 \Lambda^{\mathrm{ord}}=S_q^{\mathrm{ord}}.
\end{equation}
The comparison applies to every odd $M$.

The pairing $(t,f)\mapsto a_1(tf)$ identifies
\[
 S_q^{\mathrm{ord}}
   =\Hom_{\Z_2}(\mathbb T^{\mathrm{ord}},\Z_2).
\]
Indeed $a_1(T_nf)=a_n(f)$ separates forms.  If $a_1(tf)=0$ for all $f$,
commutation with $T_n$ makes every coefficient of $tf$ vanish, so $t=0$.
The rational pairing is thus perfect on both sides; the integral Hecke
algebra is spanned by the $T_n$, so its dual is exactly the coefficient
lattice.  Proposition~\ref{even2:theta} and
Corollary~\ref{cor:formal-two} give a Hecke-equivariant injection
\[
 T_{2M}^{\mathrm{ord}}[2]\lhook\joinrel\longrightarrow
       (\Lambda/2\Lambda)^{\mathrm{ord}}:
\]
an ordinary point in its kernel is formal, hence in $\Sigma(2M)[2]$,
where $U$ kills it, so it is zero.  If $A=\mathbb T^{\mathrm{ord}}/2$
and $\mathfrak m$ is maximal, then
\[
 \Hom_{\F_2}(A,\F_2)[\mathfrak m]
       =\Hom_{\F_2}(A/\mathfrak m,\F_2)
\]
has dimension one over $A/\mathfrak m$.  Consequently
\begin{equation}\label{even2:socle}
 \dim_{\mathbb T^{\mathrm{ord}}/\mathfrak m}
       T_{2M}^{\mathrm{ord}}[\mathfrak m]\le1.
\end{equation}

\subsection{The ordinary Eisenstein index}
Put $R=\Z_2$ and $K=\Q_2$.  Let $S_K$ be the entire
ordinary cusp space and set
\[
 F_d=\frac d{24}\bigl(E_2(dz)-2E_2(2dz)\bigr),\quad d\mid M,
 \qquad E_K=\sum_{d\mid M}KF_d,\quad V=S_K\oplus E_K.
\]
For $f_a=\sum a_dF_d$, the positive coefficient at
$n$ equals
\begin{equation}\label{even2:eisenstein-coefficient}
 -\sum_{d\mid\gcd(n,M)}d a_d\,
              \sigma_1(\operatorname{oddpart}(n/d)).
\end{equation}
At indices $n,d\mid M$ the matrix is triangular with unit diagonal
$-d$.  Thus its positive-integral and fully integral lattices are
\begin{equation}\label{even2:eisenstein-lattices}
 E^+=\{f_a:a\in R^{\tau(M)}\},\qquad
 E=\{f_a:a\in R^{\tau(M)},\ \sum d a_d\in8R\}.
\end{equation}
The constant of $f_a$ is $-\sum d a_d/24$, and $E^+/E=R/8R$.

Let $\widetilde{\mathbb T}$ be the integral ordinary Hecke image on
$V$, and $\mathbb T$ its image on $S_K$.  The coefficient argument just
used, on both sides of the pairing $a_1(tf)$, gives
\[
 M^+=\{f\in V:a_n(f)\in R\ (n>0)\}
    =\Hom_R(\widetilde{\mathbb T},R),
 \qquad S=S_K\cap R[[q]]=\Hom_R(\mathbb T,R).
\]
Both Hecke orders are finite free: their stable cusp coefficient lattice
and explicit Eisenstein lattice provide integral realizations.  Reduction
of $M^+$ into positive series is injective, since divisibility of every
positive coefficient by two means $f/2\in M^+$.

\begin{lemma}\label{even2:trace-annihilator}
In $\widetilde{\mathbb T}$ the ideal
$I_{\mathrm{tr}}=(U-1,T_\ell-1-\ell:\ell\nmid2M)$ equals
$I_E=\operatorname{Ann}(E_K)$.
\end{lemma}
\begin{proof}
The inclusion $I_{\mathrm{tr}}\subseteq I_E$ is immediate.  For an odd
$q^e\parallel M$, continuity and Chebotarev applied simultaneously to
the finitely many newform Galois representations give a scalar trace
operator $t(\sigma)$ in the complete Hecke order with
$t(\sigma)\equiv1+\chi_{2^\infty}(\sigma)\pmod{I_{\mathrm{tr}}}$.
Choose a lift of arithmetic Frobenius at the odd prime $q$.  Its
cyclotomic value is $q$.  The full old blocks have annihilating
polynomials
\[
 \begin{array}{c|c|c}
 \text{conductor exponent}&\text{polynomial}&\text{trace}\\ \hline
 0&X^{e-1}(X^2-a_qX+q)&a_q\\
 1&X^{e-1}(X-a_q)&a_q(1+q),\quad a_q=\pm1\\
 \ge2&X^{e-1}&\text{not needed}.
 \end{array}
\]
They imply, on every block and on the selected Eisenstein space,
$U_q^{e+1}+qU_q^{e-1}=U_q^et(\sigma)$.  In the conductor-one case
the remaining evaluation is $q(1-a_q^2)=0$; in higher conductor every
term already contains the annihilating nilpotent factor.  Therefore
\begin{equation}\label{even2:bad-recurrence}
 U_q^{e-1}(U_q-1)(U_q-q)\in I_{\mathrm{tr}}.
\end{equation}

A positive series modulo two killed by the ideal is determined by its
coefficients at $d\mid M$.  The $U_2$ relation removes powers of two,
the good-prime Hecke recurrence removes good primes, and
\eqref{even2:bad-recurrence} limits each bad exponent to $0,\ldots,e$.
These recurrences commute.  Thus the dual of
$(\widetilde{\mathbb T}/I_{\mathrm{tr}})/2$ has dimension at most $\tau(M)$.
On the other hand the quotient surjects onto
$\widetilde{\mathbb T}/I_E$, which is free of rank $\tau(M)$ by coefficient
duality on $E_K$.  This surjection splits as an $R$-module map.  A
nonzero kernel would, by Nakayama, add a generator modulo two.  The
kernel is therefore zero.
\end{proof}

For $d\mid M$ put $g_d=\gcd(d,M/d)$ and $w_d=\varphi(g_d)$.  The
two rational cusp orbits of denominators $d,2d$ both have degree $w_d$.
Define the invertible matrix
\begin{equation}\label{even2:cusp-matrix}
 A_M(d,e)=\frac{M\gcd(d,e)^2}{g_dde}.
\end{equation}
The full cusp-order matrix at $2M$ is $A_M\otimes
\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$.
For the exponent pattern $r_d=a_d,r_{2d}=-a_d$, its residues are
$(b,-b)$ with $b=A_Ma/24$.  The weighted column sums are
\begin{equation}\label{even2:weighted-columns}
 (w_d)_d^tA_M=\psi(M)(1,\ldots,1).
\end{equation}
To verify this for $q^e$, split the row sum at the column index $j$.
The endpoint factors $\varphi(q^{\min(i,e-i)})/q^{\min(i,e-i)}$
are one, the interior factors are $1-1/q$, and the two geometric sums
give $q^{e-1}(q+1)$ independently of $j$.  Tensoring proves the formula
for all $M$, including repeated prime factors.

On the two-part eta exponent block the operator is
$\left(\begin{smallmatrix}3&2\\-1&0\end{smallmatrix}\right)$.
Conjugation by $\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$
gives on residues
\[
 U_{\mathrm{res}}=\begin{pmatrix}2&1\\0&1\end{pmatrix},
 \qquad e_{\mathrm{res}}=2-U_{\mathrm{res}}
                  =\begin{pmatrix}0&-1\\0&1\end{pmatrix}.
\]
Hence the ordinary part of the weighted degree-zero rational divisor
lattice is exactly
\begin{equation}\label{even2:ordinary-divisors}
 D^{\mathrm{ord}}=\{(b,-b):b\in R^{\tau(M)}\}.
\end{equation}
The idempotent $e_{\mathrm{res}}$ preserves the integral residue lattice.

The completed lattice of rational unit periods in $E_K$ is
exactly $E$.  Invert the rational cusp-order
matrix on the divisor of a rational unit.  The weighted column identity
ensures weight zero.  Clearing rational exponents and multiplying to
satisfy the eta congruences and character condition produces an eta quotient with the same divisor as a power of the unit.  Their ratio
is constant, so the unit's dlog belongs to the rational eta span.
At the rational cusp, regularity and disjoint cusp closures give
$u=2^vq^a\epsilon(q)$ with $\epsilon\in R[[q]]^*$.  Its dlog is
integral.  Equation~\eqref{even2:eisenstein-coefficient} and the constant
therefore put its ordinary part in $E$.

Conversely, take an integral vector $a$ with $\sum d a_d\in8\Z$.
For $r_d=a_d,r_{2d}=-a_d$, the two eta congruence sums are
$A=-\sum d a_d$ and $B=\sum(M/d)a_d$.  Odd squares are one modulo
eight, so $B\equiv-MA\pmod8$.  Every odd-prime character moment
cancels, and the two-character moment $-\sum a_d$ is even.  At any
prescribed two-adic precision, an odd multiplier congruent to one at
that precision and divisible by three makes $A,B$ divisible by $24$.
Newman's criterion \cite[Theorem 1.1]{Savitt} then gives a rational modular unit.  Approximation proves the claimed equality of
completed period lattices.

\subsection{The logarithmic lattice}
On the regular semistable model retaining every cusp, let $C$ be the
disjoint reduced cusp closure and put $L=H^0(\omega(C))$.  The residue
sequence is
\begin{equation}\label{even2:log-residues}
 0\longrightarrow H^0(\omega)\longrightarrow L
 \xrightarrow{\mathrm{Res}}
 \ker\bigl(\Tr:H^0(C,\OO_C)\to R\bigr)\longrightarrow0.
\end{equation}
Its final surjectivity is integral: on every connected reduced fiber,
$H^0(\OO(-C))=0$, so duality gives $H^1(\omega(C))=0$; cohomology
and Nakayama give the same vanishing over $R$.  The connecting map into
$H^1(\omega)=R$ is the sum of residue-field traces.  We insert the
explicit orbitwise rational vectors with weights $w_d$ into this kernel.

The lattice $L$ is stable under both differential directions of Hecke
correspondences.  To justify this integrally, use the generalized
Jacobian with reduced cusp modulus.  The smooth rigidified Picard
functor is first pushed out along its identity torus into the N\'{e}ron
model of that torus; this preserves identity cotangents.
The quotient by the \'{e}tale closure of zero is the
generalized N\'{e}ron model.  Its cotangent is therefore
$H^1(\OO(-C))^\vee=L$.  Pullback and norm for finite maps preserving
the cusp sets extend to these N\'{e}ron models
\cite[\S\S1.3, 1.6, 1.8 and Theorem 1.16]{JordanRibetScholl}.

Let $M_0\subset V$ be the lattice of forms with all coefficients,
including the constant, in $R$.  Then
\begin{equation}\label{even2:M0}
 M_0=L\cap V,\qquad
 \mathrm{Res}(M_0)=D^{\mathrm{ord}},\qquad
 M_0/(S+E)\simeq C_{2M}^{\mathrm{ord}}.
\end{equation}
For the nontrivial inclusion, a fully integral cusp germ has nonnegative
valuation on the component through $\infty$.  Its residues at every
cusp on that component are integral.  The anti-diagonal pattern makes
the residues on the opposite component integral as well.  Lift this
vector by \eqref{even2:log-residues}, and apply the integral ordinary
projector.  If its vector is $(b,-b)$, the unique Eisenstein representative
is $F_a$ with $a=24A_M^{-1}b$.  Thus the projected lift minus $F_a$ is
ordinary cuspidal, so the lift belongs to $V$.  Subtracting it from the
given form leaves a q-integral ordinary cusp form; it belongs to
$H^0(\omega)$ by \eqref{even2:ordinary-lattice}.  This proves the first
two assertions.  Quotienting the divisor sequence by the completed
unit periods $E$ proves the last one.  Principal rational cusp divisors
are represented by rational functions: the Galois ratios of a function
are constants and Hilbert 90 rescales it.

We next prove that every element of $M^+$ has constant denominator at
most eight.  If its constant has exact denominator $2^b$ with $b>0$,
scale it to a form
\[
 H(q)=1+2^b\sum_{n>0}c_nq^n,\qquad c_n\in R.
\]
Choose an odd full auxiliary level $L_0$ divisible by $3M$, and an
unramified coefficient ring $W$ containing the required roots of unity.
On the proper fine Deligne--Rapoport curve with this level and a cyclic
order-two subgroup, a fixed $2^rH$ extends as an integral Hodge-square
section: localization of coherent sections on the proper model clears
one denominator.  Pull it to the formal ordinary locus of the tame
curve by choosing its canonical connected subgroup of order two.
If $r>0$, reduction of this section vanishes at the chosen cusp, hence
on the geometrically integral ordinary curve.  It is globally divisible
by two there.  Iterating proves that $H$ itself is integral on that
formal ordinary locus.

Katz's finite Igusa covers exist over every $W/2^m$ for our odd auxiliary
level, have connected special fiber, and have an injective one-cusp
q-expansion map with flat cokernel
\cite[\S1.0, \S1.2.3, and Lemma 1.4.3]{KatzCongruences}.
Let $T_{b,b}$ be the Igusa cover over $W/2^b$ parametrizing
trivializations of the connected $2^b$-torsion by $\mu_{2^b}$.
Its canonical differential $\omega_{\mathrm{can}}$ pulls back to
$dT/T$ under the universal trivialization, where $T$ is the
multiplicative coordinate on $\mu_{2^b}$.  Put
$h=H/\omega_{\mathrm{can}}^2$.  Its expansion is one
on the full $W/2^b$-thickening, so $h=1$ there.  The deck transformation
$3\in(\Z/2^b)^*$ changes $\omega_{\mathrm{can}}$ to
$3^{-1}\omega_{\mathrm{can}}$, while fixing the underlying canonical
ordinary curve.  It sends $h$ to $9h$.  Therefore $1=9$ in $W/2^b$,
and $b\le v_2(8)=3$.  The form $F_1$ has constant $-1/24$, so the
bound is attained.  Since $E^+/E=R/8R$ supplies all these constants,
\begin{equation}\label{even2:constant-defect}
 M^+=M_0+E^+.
\end{equation}

The submodule $E^+=M^+\cap E_K$ is saturated.  Its quotient is free,
and its dual is $I_E$ under the coefficient pairing.  Apply integral
duality to
\[
 0\longrightarrow S\longrightarrow M^+/E^+
 \longrightarrow X^+\longrightarrow0,\qquad
 X^+=M^+/(S+E^+).
\]
Using $\operatorname{Ext}^1_R(X^+,R)=\Hom(X^+,K/R)$ gives
\[
 0\longrightarrow I_E\longrightarrow\mathbb T
       \longrightarrow(X^+)^\vee\longrightarrow0.
\]
Lemma~\ref{even2:trace-annihilator} identifies the last quotient with
$\mathbb T/I$.  Equations~\eqref{even2:M0}--\eqref{even2:constant-defect},
and $M_0\cap(S+E^+)=S+E$, identify $X^+$ with $C_{2M}^{\mathrm{ord}}$.
Thus
\begin{equation}\label{even2:complete-index}
 \mathbb T^{\mathrm{ord}}/I
       \simeq(C_{2M}^{\mathrm{ord}})^\vee.
\end{equation}

\subsection{The ordinary torsion group}
Let $A=T_{2M}^{\mathrm{ord}}$.  Finite duality identifies the dual of
$A^\vee/\mathfrak mA^\vee$ with $A[\mathfrak m]$.
Equation~\eqref{even2:socle} and Nakayama make each local factor of
$A^\vee$ at most cyclic over the local Hecke order.  Since $IA=0$ by
Lemma~\ref{even2:ordinary-local}, there is a surjection from each
local factor of $\mathbb T^{\mathrm{ord}}/I$ to the corresponding
factor of $A^\vee$.  The full index \eqref{even2:complete-index} gives
$|A|\le|C_{2M}^{\mathrm{ord}}|$.  The reverse inclusion is a subgroup inclusion, so equality holds.  With
\eqref{even2:nil-identity} this proves Theorem~\ref{thm:semistable-two}.

The ordinary cusp group also has an explicit abstract description.
Modulo eight, every row of $A_M$ is a unit
multiple of $(e)_{e\mid M}$, since
$A_M(d,e)\equiv Mg_dd\,e\pmod8$.  Therefore
$E=\{a:A_Ma\in8R^{\tau(M)}\}$.  The map
$b\mapsto24b\bmod A_MR^{\tau(M)}$ has kernel $A_ME/24$ and image
$8\coker_R A_M$.  Hence
\begin{equation}\label{even2:explicit-cusp}
 C_{2M}^{\mathrm{ord}}\simeq8\coker_R A_M.
\end{equation}
For $q^e\parallel M$, discard the unit row and column factors in
$A_{q^e}$ to obtain $G_{ij}=q^{2\min(i,j)}$, $0\le i,j\le e$.
If $L_e$ has diagonal one and subdiagonal $-1$, consecutive differences
give the exact identity
\[
 L_eGL_e^t=\operatorname{diag}
 (1,q^2-1,q^2(q^2-1),\ldots,q^{2e-2}(q^2-1)).
\]
Off-diagonal entries cancel and the positive diagonal entries are
$q^{2i}-q^{2i-2}$.  Since $\det L_e=1$, the local elementary divisors
are one and $e$ copies of $2^{t_q}$, where $t_q=v_2(q^2-1)$.
Tensoring the prime-power matrices and multiplying the cokernel by
eight proves that, for each nonempty subset $S$ of the prime divisors
of $M$, there is a cyclic factor of exponent
$\sum_{q\in S}t_q-3$, with multiplicity $\prod_{q\in S}v_q(M)$.
Zero exponents are omitted.  In particular
\[
 \operatorname{length}_R C_{2M}^{\mathrm{ord}}
 =\sum_{q^e\parallel M}\frac{\tau(M)e}{e+1}v_2(q^2-1)
       -3\tau(M)+3.
\]

\section{The level \texorpdfstring{$4M$}{4M}}
\label{sec:even2-four}

\begin{theorem}\label{thm:four-two}
For every odd positive integer $M$,
\[
 J_0(4M)(\Q)[2^\infty]=\Crat(4M)[2^\infty].
\]
More precisely, the three transposition quotients of the full-two
cover induce a surjection
\[
 \left(T_{2M}/C_{2M}\right)^3\twoheadrightarrow T_{4M}/C_{4M}.
\]
\end{theorem}

\subsection{The symmetric-group diagram}
Conjugation by $\tau\mapsto2\tau$ identifies $X=X_0(4M)$ with the
curve for $\Gamma(2)\cap\Gamma_0(M)$.  Reduction modulo two gives its
$\Q$-defined deck group $\SL_2(\F_2)=S_3$ over $B=X_0(M)$.
Let $c$ generate $A_3$, put $Z=X/\langle c\rangle$, and write
\[
 \pi:X\longrightarrow Z,\qquad f:Z\longrightarrow B,\qquad
 P=\ker(\Nm_f)^0.
\]
The quadratic extension is
\begin{equation}\label{even2:sign-cover}
 \Q(Z)=\Q(B)(\sqrt{j-1728}).
\end{equation}
Indeed, order the three nonzero points of $E[2]$.  The sign of their
permutation is the squareclass of the discriminant of the cubic
defining $E[2]$; after removal of a square factor this is $j-1728$.
Every cusp width at odd level is odd.  Thus the sign cover is
ramified at each cusp, with one point above it and the same residue
field.  The remaining ramification consists of the elliptic
points of order two.  A point above $j=1728$ with trivial elliptic
inertia has even valuation in \eqref{even2:sign-cover}.

A transposition $b$ gives a quotient
\[
 \beta:X\longrightarrow Y=X/\langle b\rangle\simeq X_0(2M).
\]
Choose it so that $\beta(\tau)=2\tau$ in the usual coordinates.
Both $f$ and $\beta$ have a rational ramified cusp.  Their Jacobian
pullbacks are injective: a nontrivial kernel class would be
two-torsion and define an \'{e}tale quadratic cover factoring
through the given double cover.  Equality of degrees would identify
these covers, contradicting ramification.  Duality also shows that
$\ker\Nm_f$ is connected, so its rational points are those of $P$.

There are no Gaussian branch points if some prime dividing $M$ is
$3\pmod4$.  Otherwise their closed orbits have residue field $\Q(i)$
and the Gaussian indices of Theorem~\ref{thm:gaussian}.
The Gaussian branch points of $Y\to B$ map with residue degree one:
multiplication by $i$ on $E[2]$ has the unique invariant line
$\ker(1+i)$, so the additional order-two subgroup is defined over
the same field as the Gaussian point.  This includes every prime
power in $M$.

\subsection{A cubic model for the Prym}
\begin{proposition}\label{even2:prym-four}
For every finite unramified extension $K/\Q_2$,
\[
 4P(K)[2^\infty]=0.
\]
\end{proposition}
\begin{proof}
Let $R$ be the ring of integers of $K(\zeta_3)$, and let $k=R/2R$.
Add full three-level structure with specified Weil pairing over $R$.
If $3\mid M$, select the component on which the
order-three subgroup of the cyclic marking is the specified line.
The odd cyclic marking is finite \'{e}tale on the elliptic locus,
since $E[M]$ is finite \'{e}tale.  This holds with unrestricted
prime powers in $M$.

The full-two cover of the full-three curve is the modular
model \cite[\S7.1]{KumarKuwata}
\[
 X(6):y^2=x^3+1,\qquad
 h=\frac{x^3+4}{3x^2}:X(6)\longrightarrow X(3).
\]
The point $Q=(0,1)$ has order three.  Translation by $Q$ is
\begin{equation}\label{even2:translation}
 x'=\frac{2(1-y)}{x^2},\qquad
 y'=-y+\frac{y-1}{x}(x-x').
\end{equation}
Its invariant functions are
\[
 x_V=\frac{x^3+4}{x^2},\qquad
 y_V=\frac{y(x^3-8)}{x^3},\qquad y_V^2=x_V^3-27.
\]
The last identity follows by expanding
\[
 (x^3+1)(x^3-8)^2=(x^3+4)^3-27x^6
               =x^9-15x^6+48x^3+64.
\]
Thus this translation generates the modular $A_3$ action.

At the supersingular point the regular chart is
\begin{equation}\label{even2:prym-chart}
 x=u(u+t),\qquad y=1+u^2(u+t),\qquad 2=tu(u+t).
\end{equation}
Substitution gives
$y^2-x^3-1=u^2(u+t)\{2-tu(u+t)\}$.
The translation \eqref{even2:translation} becomes exactly
\begin{equation}\label{even2:prym-action}
 (u,t)\longmapsto(t,-u-t).
\end{equation}
For example $x'=-tu$ and $(y'-1)/x'=2/(tu)-u=t$.
The third iterate is the identity and $tu(u+t)$ is preserved.
The lower coordinate is $h=(u^2+ut+t^2)/3$, since
$t^2=4/x^2$ and $x=u^2+ut$.

The special fiber consists of three ordinary components meeting at
supersingular triples.  After the odd finite \'{e}tale pullback,
each component is the Frobenius twist of the fine odd-level curve.
Its function field is obtained by adjoining $\sqrt h$ to the
lower function field.  Since that field is separable over the
$h$-line, $h$ is not a square; the purely inseparable quadratic
extension is the function field of one connected component.
There is one triple for each supersingular point of the fine base.

The cusp charts are smooth discs $R[[v]]$ with lower parameter
$v^2$ up to a unit.  Full-two cusp inertia has order two; at level
six these are $q^{1/6}$ and $q^{1/3}$.  Adding odd cyclic level
introduces only odd roots of the cusp parameter, whose coprime
normalization is again a smooth disc.  The three cusp lifts are
permuted by $A_3$.  Thus the listed triples are all the nonsmooth
points of the special fiber.

Make the tame extension $\varpi^3=2$ and blow up
$(u,t,\varpi)$ at every triple.  The $\varpi$-chart is
$u=\varpi X$, $t=\varpi Z$, $1=XZ(X+Z)$.
Its exceptional compactification is
\begin{equation}\label{even2:exceptional-cubic}
 E_s:XZ(X+Z)=W^3.
\end{equation}
In characteristic two its partial derivatives are $Z^2,X^2,W^2$,
so it is a smooth cubic.  Its attachment points are
$[1:0:0]$, $[0:1:0]$, $[1:1:0]$.  In the $u$-chart,
\[
 t=uz,\qquad\varpi=uw,\qquad w^3=z(1+z).
\]
At $z=0,1$ the derivative of the last equation is a unit, so it
eliminates $z$ and leaves the precise semistable node
$\varpi=uw$.  The $t$-chart treats the third attachment.
These three charts cover the exceptional divisor.

The action \eqref{even2:prym-action} on this cubic is
$\rho[X:Z:W]=[Z:X+Z:W]$.  It is free: for $W\ne0$ a fixed point
would force $X=Z=X+Z=0$, and for $W=0$ it permutes the three
attachment points.  It cycles the three central components.
On the generic fiber full-three level removes elliptic stabilizers
and cusp inertia is two, so the $A_3$ action there is also free.
The quotient of the whole semistable model therefore has one
central component $C$ and one elliptic tail
$E'_s=E_s/\langle\rho\rangle$ at each supersingular point, attached
at one node.  The graph is a tree.  Its Jacobian has good reduction
over $R[\varpi]$.  Contraction of an unstable genus-zero central
component does not change this statement.

Inertia $\sigma(\varpi)=\zeta_3\varpi$ acts on the cubic by
$[X:Z:W]\mapsto[X:Z:\zeta_3W]$.
It commutes with $\rho$ and fixes the attachment points.  Its
induced automorphism on $E'_s$ is nontrivial of order three and
fixes the attachment origin.  Otherwise it would be a deck
translation $\rho^a$, and a fixed attachment would force $a=0$.
Thus $1+\sigma+\sigma^2=0$ on $\Jac(E'_s)$.

On $C$, inertia is trivial.  The map $C\to B_k$ is purely
inseparable of degree two, so its norm is an isomorphism on
rational $\ell$-adic Tate modules for odd $\ell$.
Compact-type reduction identifies the rational Tate space of the
fine Prym with the sum of the tail spaces.  The fine Prym itself
has good reduction over $R[\varpi]$, by the
N\'{e}ron--Ogg--Shafarevich criterion.  Faithfulness of its rational
Tate module gives $1+\sigma+\sigma^2=0$ on its own good special
fiber.

Edixhoven's filtration of the Prym's own N\'{e}ron special fiber
\cite[Theorems 4.2 and 5.3]{EdixhovenTame} has a connected unipotent
subgroup $F^1$ and quotient the $\sigma$-fixed subgroup of the
good special fiber.  The quotient is killed by three, because
\[
 (\sigma-1)(\sigma^2-1)=3
 \quad\text{under }1+\sigma+\sigma^2=0.
\]
The positive filtration is killed by four
\cite[Remark 5.4(2)]{EdixhovenTame}.  In its jet description the
coordinates lie in $(\varpi)\subset k[\varpi]/(\varpi^3)$.
In characteristic two multiplication by two sends this ideal into
its square, and multiplication by four into $(\varpi^4)=0$.
Thus every two-primary special point is killed by four.

The formal kernel over the original unramified ring has no
two-primary torsion.  To prove this, write
$[2](T)=2T+Q(T)+O(T^3)$.  The reduced quadratic term is
Frobenius-linear.  The special identity group is unipotent and
killed by some power of two, so comparison of the lowest-degree
terms in the iterates of $[2]$ makes $\bar Q$ nilpotent under
composition.  A nonzero order-two point of minimum coordinate
valuation $v\ge2$ is impossible since the linear term has valuation
$v+1<2v$.  For $v=1$, write $T=2w$; dividing the equation by four
and reducing gives $\bar w+\bar Q(\bar w)=0$ with $\bar w\ne0$,
contradicting nilpotence.  Thus specialization is injective on
two-primary torsion, and the fine Prym has exponent at most four.

The fine-to-coarse cover of $Z$ has effective group $A_4$ if
$3\nmid M$ and $C_3$ on the chosen component if $3\mid M$.
Reduction modulo three gives $\SL_2(\F_3)$ or its order-six
upper Borel, respectively, followed by division by $\{\pm1\}$.
Both effective groups have odd abelianization.
The kernel of Picard pullback injects into their character groups:
a trivialization of a pulled-back bundle and its translates differ
by constants on a proper connected curve.  Hence there is no
geometric two-primary kernel.  Norm commutes with this pullback,
as one checks on divisors away from the branch loci; the connected
image of $P$ lies in the fine Prym.  Since $\Q_2(\zeta_3)$ is
unramified, the fine exponent bound proves the assertion over $K$.
\end{proof}

\subsection{The first Gaussian correction}
\begin{lemma}\label{even2:prym-two-cusps}
Every point of $P(\Q)[2]$ is represented by a rational
degree-zero cusp divisor on $Z$.
\end{lemma}
\begin{proof}
If $M=1$, the sign cover $Z\to X_0(1)$ is branched exactly at
$j=1728$ and the cusp $\infty$.  Riemann--Hurwitz gives genus
zero; its rational cusp identifies $Z$ with $\mathbf P^1$ over
$\Q$.  Thus $P=0$ and the assertion is immediate.  Assume $M>1$.

The involution $\iota$ of $f$ acts by $-1$ on $P$, so
$L\in P(\Q)[2]$ is invariant.  A rational cusp makes it a line bundle over $\Q$.  Normalize $\iota^*L\simeq L$ to be the
identity at a rational ramified cusp $x_0$.  Its square is a
constant equal to one there, and hence gives a linearization over $\Q$.

Let $D$ be the reduced rational ramification divisor of negative
stabilizer signs.  Twisting by $\OO(-D)$ makes inertia trivial.
Quotient descent gives $L=f^*E\otimes\OO(D)$ with $E$ a line bundle on $B$.  Since $2\deg E+\deg D=0$, $\deg D$ is even.
Put $y_0=f(x_0)$ and
$R=[E+(\deg D/2)y_0]\in J_B(\Q)$.  Then
\begin{equation}\label{even2:first-gaussian}
 L=f^*R+[D-\deg D\,x_0],\qquad
 2R=-[f_*D-\deg D\,y_0].
\end{equation}
The second equality follows from $2L=0$, $f^*f_*D=2D$,
$f^*y_0=2x_0$, and injectivity of $f^*$.

If a prime factor of $M$ is $3\pmod4$, there are no Gaussian
branch points, and $D$ is already cuspidal.  Otherwise all prime
factors of $M$ are $1\pmod4$.  Modulo twice $J_B(\Q)$ and
rational cusps, the second equation is then the Gaussian
obstruction of Theorem~\ref{thm:gaussian}.  Its kernel consists of
constant patterns.  If the Gaussian part of $D$ is all one,
reverse the entire linearization; its new negative divisor is
the complementary ramification divisor, with no Gaussian part.
If the pattern is zero, retain the linearization.  In every case
$D$ is now cuspidal.  Consequently $2R$ is torsion, so $R$ is torsion.
Taking two-primary parts and applying Theorem~\ref{thm:odd-two}
makes $R$ rationally cuspidal.  Equation
\eqref{even2:first-gaussian} proves the result.
\end{proof}

\subsection{Rational eta units and norms}
Write $\eta_\delta(\tau)=\eta(\delta\tau)$.  A $\Q$-rational function at
level $L$ whose divisor is supported on cusps has the expression
\begin{equation}\label{even2:eta-complete}
 u=\lambda\prod_{\delta\mid L}\eta_\delta^{e_\delta},
 \qquad \lambda\in\Q^*,\quad e_\delta\in\Z .
\end{equation}
For an eta quotient of weight zero with trivial character, the
integral modularity conditions are
\begin{equation}\label{even2:newman}
 \begin{gathered}
 \sum_\delta e_\delta=0,\qquad
 \sum_\delta\delta e_\delta\equiv0\pmod{24},\qquad
 \sum_\delta(L/\delta)e_\delta\equiv0\pmod{24},\\
 \sum_\delta v_p(\delta)e_\delta\equiv0\pmod2
 \quad\text{for every }p\mid L .
 \end{gathered}
\end{equation}
The eta transformation formula explains these conditions: the two
sums modulo 24 cancel the translation multipliers at infinity and
zero, and the valuation conditions make the quadratic character
of $\prod\delta^{e_\delta}$ trivial.  Completeness of
\eqref{even2:eta-complete} for rational units follows from
\cite[Theorem 7 and Corollaries 8--9]{RouseWebb}.  Namely, multiply
by a power of $\Delta$ to remove all cusp poles, and by a rational
scalar to clear the bounded Fourier denominators.  The resulting
holomorphic congruence form has integral coefficients and no zero
in the upper half-plane, so that theorem gives an integral eta
quotient.  Remove the power of $\Delta$.

At $1/c$ on $X_0(L)$, $c\mid L$, put
$m=L/c$, $h=\gcd(c,m)$, $w=m/h$.  The cusp residue field is
$\Q(\zeta_h)$.  Choose $a,b\in\Z$ with $a(c/h)+bw=1$.
In the chart
$\gamma=\left(\begin{smallmatrix}1&0\\c&1\end{smallmatrix}\right)$,
put $q_c=\exp(2\pi i\tau/w)$.  A parameter defined over the cusp residue field is
\begin{equation}\label{even2:actual-cusp-parameter}
 t=\zeta_m^a q_c .
\end{equation}
To verify the field of definition, write the Tate cyclic marking
as $z=\zeta_L q_E^{c/L}$.  Then
$t=(z^c)^a q_E^b$ and
$q_E=\zeta_h^{-a}t^w$, $z^c=\zeta_h^b t^{c/h}$.
The latter two expressions recover the marked Tate curve over
$\Q(\zeta_h)$.  Different Bezout choices change $t$ by a unit of
that field.

For $\eta_\delta$, put $k=\gcd(c,\delta)$, $C=c/k$, $D=\delta/k$,
and choose $d$ with $Dd\equiv1\pmod C$.  Its analytic phase and
positive amplitude are
\begin{equation}\label{even2:eta-phase}
 \phi(c,\delta)=\frac{D+1/D}{24C}
                   -\frac{s(d,C)}2-\frac18,\qquad
 \left(\frac{k}{\delta}\right)^{1/2}.
\end{equation}
Its $q_c$-order is $wk^2/(24\delta)$.
Here the Dedekind sum is
\[
 s(d,C)=\sum_{j=1}^{C-1}
       \left(\!\left(\frac jC\right)\!\right)
       \left(\!\left(\frac{dj}C\right)\!\right),\qquad
 ((x))=\begin{cases}x-\lfloor x\rfloor-\tfrac12,&x\notin\Z,\\
                    0,&x\in\Z.
       \end{cases}
\]
In particular $s(d,1)=0$.
For an explicit derivation, choose
$\left(\begin{smallmatrix}D&b_0\\C&d\end{smallmatrix}\right)
\in\SL_2(\Z)$.  The transformed argument is
$(k/D)\tau-b_0/D$.  The eta multiplier contributes
$(D+d)/(24C)-s(d,C)/2-1/8$, and the translation contributes
$-b_0/(24D)$.  Since $Dd-Cb_0=1$, their sum is
\eqref{even2:eta-phase}.  The common square root of $c\tau+1$
cancels for a weight-zero product.
Consequently the leading coefficient of \eqref{even2:eta-complete}
in the parameter \eqref{even2:actual-cusp-parameter} is
\begin{equation}\label{even2:eta-leading}
 \lambda\exp\left(2\pi i\left[
       \sum_\delta e_\delta\phi(c,\delta)
       -\ord_{1/c}(u)\frac{a}{m}\right]\right)
 \prod_{p\mid L}p^{\frac12\sum_\delta e_\delta
                   (v_p(\gcd(c,\delta))-v_p(\delta))}.
\end{equation}

Let $g,u$ be nonzero rational functions on a smooth curve over a
number field. At a closed point $x$ with residue field $k(x)$,
choose a local parameter $z$ and write
\[
 g=g_xz^m(1+O(z)),\qquad
 u=u_xz^n(1+O(z)),\qquad
 g_x,u_x\in k(x)^*,\quad
 m=\ord_x(g),\quad n=\ord_x(u).
\]
If $u$ is a function norm from the quadratic extension defined
by $\sqrt g$, then
\begin{equation}\label{even2:tame-symbol}
 (-1)^{mn}g_x^{\,n}u_x^{-m}\in k(x)^{*2}.
\end{equation}
Identify the completed local field with $k(x)((z))$.
Its characteristic is zero, so a unit with constant term one
has a square root with constant term one. Removing this unit
square and an even power of $z$ from $g$ preserves the quadratic
extension. If $m$ is odd, it has an equation $t^2=g_xz$ and
$\Nm(t)=-g_xz$. A norm witness has the form
$t^n(a+O(t))$, with $a\in k(x)^*$, and therefore
\[
 u_x=(-g_x)^na^2.
\]
Substitution into \eqref{even2:tame-symbol} gives
$g_x^{n(1-m)}a^{-2m}$, a square because $1-m$ is even.
Negative values of $m$ and $n$ are allowed in these Laurent
expansions. If $m$ is even and $g_x$ is a square,
every factor in \eqref{even2:tame-symbol} is a square.
If $m$ is even and $g_x$ is not a square, the completed
extension is the unramified quadratic extension
\[
 k(x)(\sqrt{g_x})((z))/k(x)((z)).
\]
Its norms have even valuation, so $n$ is even, and the displayed
expression is again a square. Finally, replacing $z$ by a
parameter with leading coefficient $\alpha\in k(x)^*$ changes
$g_x,u_x$ to $g_x\alpha^{-m},u_x\alpha^{-n}$. These factors
cancel in \eqref{even2:tame-symbol}, as do the parameter
corrections in \eqref{even2:eta-leading}.

\begin{lemma}\label{even2:first-norm}
Let $\mathcal U_L$ denote the group of rational cusp units at level
$L$, including $\Q^*$.  For odd $M$,
\[
 \mathcal U_{2M}\cap\Nm_\beta\Q(X_0(4M))^*
                   =\Nm_\beta\mathcal U_{4M}.
\]
\end{lemma}
\begin{proof}
Put $H=\eta_1^{24}/\eta_2^{24}$ on $X_0(2)$ and
$w=\eta_1^8/\eta_4^8$ on $X_0(4)$.  The exact identities are
\begin{equation}\label{even2:first-kummer}
 \beta^*H=w(w+16),\qquad
 \beta^*(H+64)=(w+8)^2.
\end{equation}
The eta identity behind them is
\[
 \eta_2^{24}=\eta_1^{16}\eta_4^8+16\eta_1^8\eta_4^{16}.
\]
For $\operatorname{Im}z>0$, define the Jacobi theta constants by
\[
 \vartheta_2(z)=\sum_{n\in\Z}e^{\pi i(n+1/2)^2z},\quad
 \vartheta_3(z)=\sum_{n\in\Z}e^{\pi in^2z},\quad
 \vartheta_4(z)=\sum_{n\in\Z}(-1)^ne^{\pi in^2z}.
\]
Substitute
$\vartheta_4(2\tau)=\eta_1^2/\eta_2$,
$\vartheta_2(2\tau)=2\eta_4^2/\eta_2$,
$\vartheta_3(2\tau)=\eta_2^5/(\eta_1^2\eta_4^2)$
in Jacobi's $\vartheta_3^4=\vartheta_2^4+\vartheta_4^4$
and multiply by $\eta_1^8\eta_2^4\eta_4^8$.
Since $g=H+64$ has order $-1$ at infinity,
the quadratic function field is obtained by adjoining
$\sqrt g$.

With upper parameter $t$ and lower parameter $q=t^2$, the two roots
of $z(z+16)=H(t^2)$ are distinguished by their leading terms.
Thus $w(-t)=-16-w(t)$, and
\[
 t(w(t)+8)=V(t^2),\qquad V\in\Z_2[[q]]^*,\quad V(0)=1.
\]
Hence $g=q^{-1}V(q)^2$.
Let $R=\widehat{\Z_2[[q]]_{(2)}}$ and $F=\operatorname{Frac}R$.
The vertical extension is $F(t)$, $t^2=q$.
Its integral ring is $R[t]$: its reduction is the field
$\F_2((q))(\sqrt q)$ and its maximal ideal is generated by two,
so it is a DVR.  Its trace is contained in $2R$.
If a norm $W$ belongs to $1+2R$, its witness has residue one
because the residue norm is the square map.  Writing it as
$1+2z$ gives
\begin{equation}\label{even2:vertical-norm}
 \Nm(1+2z)=1+2\Tr(z)+4\Nm(z)\equiv1\pmod{4R}.
\end{equation}

Write
$u=\lambda\prod_{d\mid M}\eta_d^{b_{0,d}}\eta_{2d}^{b_{1,d}}$ and
$A=\ord_\infty u$.  The ramified rational infinity cusp
forces $\lambda=(-1)^Aa^2$ for some $a\in\Q^*$.
Remove the scalar norm $a^2$.
Put $E_d(t)=\prod_{\nu\ge1}(1-t^{d\nu})$ and
$B_d=b_{0,d}+2b_{1,d}$.
For odd $d$ the exact Euler norm is
\begin{equation}\label{even2:Euler-norm}
 E_d(t)E_d(-t)=E_d(q)^3/E_{2d}(q).
\end{equation}
Separate the even indices, contributing $E_d(q)^2$, and the odd
indices, contributing $E_d(q)/E_{2d}(q)$.
First take this identity in the finite free power-series algebra
$\Z_2[[t]]/\Z_2[[q]]$; the determinant norm is continuous in
the parameter topology.  Then base change to $R[t]/R$.

Dividing $u$ by the norm of
$t^A\prod_dE_d(t)^{B_d}$ gives
\[
 W=\prod_d(E_d(q)^2/E_{2d}(q))^{-b_{0,d}-3b_{1,d}}.
\]
It is a norm in $1+2R$, hence is one modulo four.
For any positive integer $m$,
\begin{equation}\label{even2:square-series}
 \frac{E_m(q)^2/E_{2m}(q)-1}{2}
              \equiv\sum_{\nu\ge1}q^{m\nu^2}\pmod2.
\end{equation}
Indeed the product is $\prod_\nu(1-q^{m\nu})/(1+q^{m\nu})$.
Its first-order expansion modulo four counts divisors of each
integer, an odd number exactly for squares.  A finite collection
of these series with different $m$ is independent, since its
least active $m$ gives the unique lowest term.  Therefore
\begin{equation}\label{even2:first-parity}
 b_{0,d}\equiv b_{1,d}\pmod2\qquad(d\mid M).
\end{equation}
The identity
$4R\cap\Z_2[[q]]=4\Z_2[[q]]$ justifies this coefficient test after
vertical localization and completion.

At the lower rational cusp $1/2$, the width is $M$ and $g$ has
order $-M$ and leading coefficient one.  In fact
$\phi(2,1)=-1/12$ and $\phi(2,2)=-1/24$,
so $H$ has phase $24(-1/12+1/24)=-1$ and amplitude one;
the parameter correction for order $-M$ is also one.
The constant 64 does not alter its leading term.
For each odd $p\mid M$, formula \eqref{even2:eta-leading} gives
the valuation of the leading coefficient of $u$ as $-S_p/2$, where
\[
 S_p=\sum_dv_p(d)(b_{0,d}+b_{1,d}).
\]
Lower modularity makes $S_p$ even.  The square condition
\eqref{even2:tame-symbol} then gives $S_p\equiv0\pmod4$,
since $M$ is odd.

The exact exponent norm on each odd axis is
$b_0=3a_0+2a_1$, $b_1=-a_0+2a_2$.
All its integer solutions are
\begin{equation}\label{even2:first-preimage}
 a_{0,d}=-b_{1,d}+2z_d,\quad
 a_{1,d}=(b_{0,d}+3b_{1,d})/2-3z_d,\quad
 a_{2,d}=z_d,\qquad z_d\in\Z .
\end{equation}
Their weight is half the target weight, and
$a_0+2a_1+4a_2=b_0+2b_1$.
Thus weight and the infinity Newman congruence hold.
Every odd character moment is $S_p/2$, hence even.
The dyadic character moment is even if $\sum z_d$ is even,
since the lower condition makes $\sum b_{1,d}$ even.

For the reciprocal congruence define
\[
\begin{aligned}
 P_0&=\sum_dd(b_{0,d}+2b_{1,d}),&
 F_0&=\sum_d(M/d)(2b_{0,d}+b_{1,d}),\\
 W_0&=\sum_d(M/d)b_{1,d},&
 T_0&=\sum_d(M/d)(b_{0,d}-b_{1,d}).
\end{aligned}
\]
Lower modularity gives $24\mid P_0,F_0$.
Using $d^{-1}\equiv d\pmod4$ and $M^2\equiv1\pmod4$,
\[
 2P_0-MF_0\equiv3\sum_ddb_{1,d}\pmod4,
\]
so $4\mid W_0$.
The exact relation $2T_0=F_0-3W_0$ implies $6\mid T_0$.
The source reciprocal sum is $T_0+3\sum_d(M/d)z_d$.
Choose $z_d=0$ for $d\ne M$ and the even value
$z_M\equiv-T_0/3\pmod8$.  Every congruence in
\eqref{even2:newman} now holds.
The upper eta product is a rational unit.
Its norm has the target exponents and the sign $(-1)^A$.
Multiplication by the rational scalar $a$ restores $\lambda$, proving
the exact norm equality.
\end{proof}

\subsection{The second Gaussian correction}
\begin{lemma}\label{even2:second-gaussian}
If $a\in J_X(\Q)[2^\infty]$ satisfies
$(1-b)a\in\Crat(X)$ and $\Nm_\beta a\in\Crat(Y)$, then
\[
 a\in\beta^*J_Y(\Q)[2^\infty]+\Crat(X)[2^\infty].
\]
\end{lemma}
\begin{proof}
For $M=1$, the curve $X=X_0(4)$ has genus zero, so $a=0$ and
the assertion is immediate.  Assume $M>1$.

Represent $a$ by a rational degree-zero divisor $A$.
Let $D_0$ be a rational cusp divisor representing $(1-b)a$.
Choose $h_0$ with
$\Div(h_0)=D_0-(1-b)A$.
Its norm is a lower cusp unit.  Lemma~\ref{even2:first-norm}
gives an upper cusp unit $v$ with $\Nm v=\Nm h_0$, including
the constant.  Hilbert 90 gives $h_0/v=t/(bt)$.
After replacing $A$ by $A+\Div(t)$, its part away from cusps is
$b$-invariant.

Unramified invariant divisors descend integrally, including at
inert closed points, where the ramification index is one.
At a ramified point split any signed coefficient as
$n=2\lfloor n/2\rfloor+\epsilon$, $\epsilon=0$ or $1$.
Thus
\begin{equation}\label{even2:ramified-divisor}
 A=\beta^*F+D_{\rm G}+C,
\end{equation}
where $F$ is rational on $Y$, $C$ is a rational cusp divisor, and
$D_{\rm G}$ is a reduced rational divisor of Gaussian branch points.
Using rational ramified cusps $x_0,y_0$, set
$R=[F-\deg F\,y_0]$ and
$r_{\rm G}=[D_{\rm G}-\deg D_{\rm G}\,x_0]$.
The degree correction leaves a rational degree-zero cusp class,
so $a=\beta^*R+r_{\rm G}+c$.

If $D_{\rm G}=0$, \eqref{even2:ramified-divisor} already has the
required form.  This includes every $M$ with a prime factor
$3\pmod4$.  If $D_{\rm G}\ne0$, all prime factors of $M$ are
$1\pmod4$.  Taking norms and pushing to $B$ puts its Gaussian
pattern in the kernel of Theorem~\ref{thm:gaussian}.
The residue degrees are one, as checked above.
The pattern is consequently constant and, being nonzero, is all one.
In this case use the function $h=w+8$ in
\eqref{even2:first-kummer}.
Its order is odd at every interior ramification point; at all
other interior points its divisor is a pullback.  Hence
\[
 \Div(h)=D_{\rm G}+\beta^*G+C_0
\]
for a rational divisor $G$ on $Y$ and a cusp divisor $C_0$.
Subtracting this principal divisor gives
$A\sim\beta^*(F-G)+C-C_0$.

In either case, for a lower divisor of degree $d$, replace it
by that divisor minus $dy_0$, and the cusp remainder by that
remainder plus $2dx_0$.  Since $\beta^*y_0=2x_0$, the identity
is preserved and both classes have degree zero.
We obtain $a=\beta^*R'+c'$.  Manin--Drinfeld makes $c'$ torsion,
and injectivity of $\beta^*$ makes $R'$ torsion.
Taking two-primary parts proves the assertion.
\end{proof}

\subsection{The three-old quotient}
\begin{proof}[Proof of Theorem~\ref{thm:four-two}]
Division by three is an automorphism of a finite two-primary group.
Put $e=(1+c+c^2)/3$.
For $v\in(1-e)T_X$ and the three transpositions $s_0,s_1,s_2$,
\[
 \sum_{i=0}^2(1+s_i)v=3v+(1+c+c^2)s_0v=3v.
\]
Each $(1+s_i)v$ is the pullback of its norm to
$X/\langle s_i\rangle$.  This summand lies in the sum of the three
old images.  The maps $\pi^*$ and $\Nm_\pi/3$ identify $eT_X$
with $T_Z$.

For $z\in T_Z$, its norm to $B$ is cuspidal by
Theorem~\ref{thm:odd-two}.  Every cusp of $B$ has one lift with
the same residue field, so norm is surjective on rational
degree-zero cusp divisors.  Subtract a cusp class with that norm
and take its two-primary part.  The remainder is
$p\in P(\Q)[2^\infty]$.
By Proposition~\ref{even2:prym-four} and
Lemma~\ref{even2:prym-two-cusps}, $2p$ is cuspidal.

For $a=\pi^*p$, the transposition $b$ acts by $-1$.
Thus $(1-b)a=2a$ is cuspidal, and
$\beta^*\Nm_\beta a=(1+b)a=0$.
Injectivity of pullback gives $\Nm_\beta a=0$ exactly.
Lemma~\ref{even2:second-gaussian} puts $a$ in an old image
plus rational cusps.  This proves the three-old surjection.
Theorem~\ref{thm:semistable-two} kills its source.
\end{proof}

\section{The dyadic induction}
\label{sec:even2-deep}

\begin{theorem}\label{thm:deep-two}
Let $M$ be odd and $n\ge3$.  If
$T_{2^{n-1}M}=C_{2^{n-1}M}$, then $T_{2^nM}=C_{2^nM}$.
Consequently $T_{2^nM}=C_{2^nM}$ for every $n\ge0$.
\end{theorem}

Put $N=2^nM$, $L=N/2$, $X=X_0(N)$, and $Y=X_0(L)$.
The two maps $\alpha(\tau)=\tau$ and $\beta(\tau)=2\tau$ have
deck involutions
\[
 A=\begin{pmatrix}1&0\\N/2&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&1/2\\0&1\end{pmatrix}.
\]
They are defined over $\Q$ and commute modulo $\Gamma_0(N)$.
Write $D=(1-A)(1-B)$ for their group-ring action on Picard groups.
Since $4\mid L$, the lower curve has no order-two elliptic
stabilizer; a quadratic cover cannot branch at an odd-order
stabilizer.  Both covers are therefore unramified off cusps in
characteristic zero.  The cusp zero is rational and totally
ramified for $\alpha$, and infinity is rational and totally
ramified for $\beta$.  In the latter case the exact parameter
relation is $q=t^2$.

\subsection{The regular fine model}
Work over an unramified dyadic DVR $R$ containing $\zeta_3$,
with residue field $k=R/2R$.
Add a full-three basis with fixed Weil pairing, and, if $3\mid M$,
choose the component with the specified order-three line.
Let $X'$ be the resulting connected fine curve and
$h:X'\to X$ the forgetful map.
Its effective group is $A_4$ when $3\nmid M$ and $C_3$ on the
selected component when $3\mid M$.
The character argument in Proposition~\ref{even2:prym-four}
shows
\begin{equation}\label{even2:fine-injection}
 h^*:J_X[2^\infty]\hookrightarrow J_{X'}[2^\infty].
\end{equation}

Fix the normalization $\mathscr X'$ of $\mathbf P^1_R$ in this
fine function field.  It is finite over the projective $j$-line.
On the elliptic locus it is the fine cyclic-subgroup moduli
scheme.  Katz--Mazur's regularity theorem for cyclic subgroups
\cite[Theorem 6.6.1]{KM}, followed by the finite \'{e}tale
full-three rigidification, makes this locus regular of dimension
two, including its supersingular points.
The compactification is the normalization of
\cite[\S\S8.6.2--8.6.3]{KM}.

We also verify regularity at cusps on this same model.
Write $Q$ for a Tate parameter tending to zero.
After extending coefficients to the Witt ring $W=W(\overline{\F}_2)$,
the normalized mixed cusp rings of connected height $a\ge1$ and
\'{e}tale height $b\ge1$, with $a+b=n$, have the forms
\[
 \begin{cases}
 W[\zeta_{2^b}][[Q]],&a\ge b,\\
 W[\zeta_{2^a}][[t]],\quad Q=\zeta t^{2^{b-a}},&a<b.
 \end{cases}
\]
Here $\zeta$ is a root of unity in the coefficient ring.
The pure cases are $W[[Q]]$ and $W[[Q^{1/2^n}]]$.
Their coefficient rings are DVRs, hence these are regular
two-dimensional rings.  This is precisely the all-prime Tate
normalization in \cite[\S1.2, Proposition 1.2.2.1 and
Theorem 1.2.3.1]{EdixhovenModels}.
Odd level adds odd roots of unity and roots of a parameter of
odd order.  Normalizing with coprime exponents again gives
a power-series ring over the same dyadic cyclotomic DVR.
Full-three level adds $\zeta_3,Q^{1/3}$.
If an existing cusp chart is $O_c[[t]]$ with $Q=\zeta t^w$,
its normalized fine chart is $O_c[[u]]$ with
$t=u^{3/\gcd(3,w)}$ up to a unit, after an unramified extension
for the odd roots of unity.  Cubing is invertible on the
dyadic roots of unity.  Selection of a marking component when
$3\mid M$ selects some of these rings.
At the raw marked Tate-curve level simultaneous negation of the
basis pairs distinct branches; its parameter monodromy has order
dividing three and cannot identify a basis with its negative.
Quotienting these pairs leaves the same regular rings.
On the fine moduli curve the central $-I$ already acts trivially.

The lifts of the deck transformations are
\begin{equation}\label{even2:fine-involutions}
 A'=\begin{pmatrix}1&0\\3N/2&1\end{pmatrix},\qquad
 B'=\begin{pmatrix}1&3/2\\0&1\end{pmatrix}.
\end{equation}
Their squares lie in $\Gamma_0(N)\cap\Gamma(3)$, and direct
multiplication gives
\begin{equation}\label{even2:fine-commutator}
 [A',B']=
 \begin{pmatrix}
 1-9N/4&27N/8\\
 -27N^2/8&1+9N/4+81N^2/16
 \end{pmatrix}.
\end{equation}
For $N=8m$ this is
$\left(\begin{smallmatrix}
1-18m&27m\\-216m^2&1+18m+324m^2
\end{smallmatrix}\right)$, in the fine subgroup.
The transformations normalize that subgroup.
For example conjugation by $B'$ replaces the upper-right entry
of $\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
by $b+\frac32(d-a)-\frac94c$; $a,d$ are odd and $8\mid c$,
so it is integral.  The other entries and the conjugation by
$A'$ give the same divisibility requirements, and reduction
modulo three is unchanged.
Their squares are
$\left(\begin{smallmatrix}1&0\\3N&1\end{smallmatrix}\right)$
and $\left(\begin{smallmatrix}1&3\\0&1\end{smallmatrix}\right)$.
Thus they are commuting involutions on the fine curve.

The full-three marking is held fixed exactly by these deck maps.
With $P=\tau/3,Q=1/3$ on $\C/(\Z\tau+\Z)$, the isogeny
$\phi:z\mapsto2z$ defining $\beta$ sends the marking to
$(\phi P,2\phi Q)$.  The second factor restores the specified
pairing because $2\cdot2=1$ modulo three.
The lower marking is $(2\tau/3,1/3)$.
Since $\beta B'(\tau)=2\tau+3$, it is unchanged.
The integral $A'\equiv I\pmod3$ fixes
the source marking for $\alpha$.
A degree-two isogeny is an isomorphism on odd torsion, so it
transports all cyclic $M$-markings uniquely.

Both involutions extend to $\mathscr X'$ itself.
For $A'$ this follows from $j(A'\tau)=j(\tau)$ and normalization.
For $B'$ we give a finite-graph argument across all cusps.
The integral degree-two modular polynomial is
\[
\begin{split}
 \Phi_2(X,Y)={}&X^3+Y^3-X^2Y^2+1488XY(X+Y)\\
 &-162000(X^2+Y^2)+40773375XY\\
 &+8748000000(X+Y)-157464000000000 .
\end{split}
\]
Its bihomogenization restricts at the two infinity divisors to
$X_1^3Y_0^3$ and $X_0^3Y_1^3$.
It is monic in each affine variable; the displayed boundary
equations show finite fibers there as well.
Thus its projective correspondence has finite projections.
The composite of two copies also has finite projections.
Now $(j(\tau),j(2\tau))$ and
$(j(2\tau),j(B'\tau))$ are on this correspondence.
The closure of the graph of $B'$ in
$\mathscr X'\times_R\mathscr X'$ is consequently finite over
either factor, since $\mathscr X'$ is finite over the $j$-line.
A finite birational map to the normal $\mathscr X'$ is an
isomorphism.  This extends $B'$ to the whole model.
The involution and commutativity relations persist by
separatedness.

Every vertical component of this finite-$j$ model dominates
$\mathbf P^1_k$: a finite map cannot send a one-dimensional
component to a point.  Thus every vertical generic point is
ordinary.
The entire closed fiber
$Y'=(2=0)\subset\mathscr X'$ is a Cartier divisor in a regular
surface.  It is Cohen--Macaulay of pure dimension one, with no
embedded associated point.  Its local rings therefore inject into
the product of their localizations at the generic points,
retaining the complete Artinian thickness.

\subsection{Ordinary charts and the Picard identity}
We now base change the model to $W$ and write $k=\overline{\F}_2$.
For a cyclic subgroup of connected height $a$ and \'{e}tale height
$b$, $a+b=n$, $a,b\ge1$, the full ordinary completed ring is
\begin{equation}\label{even2:ordinary-ring}
 R_{a,b}=W[[q-1,z-1]]/
                (z^{2^{b-1}}+q^{2^{a-1}}).
\end{equation}
Here $q,z$ are the source and target Serre--Tate units.
In the torsion presentation the subgroup contains $\mu_{2^a}$
and is generated modulo it by $(x,1/2^b)$.
Set $z=x^{2^a}$.
Exact cyclic order is the cyclotomic condition
$\Phi_{2^a}(x^{2^b}/q)=0$, which is
\eqref{even2:ordinary-ring}
\cite[Theorem 13.6.6]{KM}.
Squaring this equation gives the isogeny relation $z^{2^b}=q^{2^a}$.
The pure endpoint rings are
\[
 R_{n,0}=W[[q-1]],\ z=q^{2^n},\qquad
 R_{0,n}=W[[z-1]],\ q=z^{2^n}.
\]
For $a\ge b$, set $\xi=z/q^{2^{a-b}}$; then
$\xi^{2^{b-1}}=-1$ and
$R_{a,b}=W[\zeta_{2^b}][[q-1]]$.
For $a<b$, set $\xi=q/z^{2^{b-a}}$ and obtain
$W[\zeta_{2^a}][[z-1]]$.
All changes are invertible since these parameters are units.
If $d=\min(a,b)\ge1$, the whole closed ring is
\begin{equation}\label{even2:whole-ring}
 R_{a,b}/2=k[[T]][\epsilon]/(\epsilon^{2^{d-1}}),
 \qquad \epsilon=\xi-1.
\end{equation}

For $\alpha$, the standard order-$2^{n-1}$ subgroup gives
$(q,z)\mapsto(q,z^2)$.  If $b\ge2$, its nontrivial deck map is
$A'(q)=q$, $A'(z)=-z$, also at the pure \'{e}tale endpoint.
At the lower pure connected endpoint the two upper branches
are
\[
\begin{array}{c|c|c}
\text{type}&\text{upper ring}&\text{source and target}\\ \hline
(n,0)&W[[q-1]]&q,\ z=q^{2^n}\\
(n-1,1)&W[[q-1]]&q,\ z=-q^{2^{n-2}} .
\end{array}
\]
Both lower maps are the identity on $q$; $A'$ exchanges them.

For $\beta$, when $a\ge2$ the map is
$(q,z)\mapsto(q^2,z)$ and
$B'(q)=-q$, $B'(z)=z$.
Its action in the cyclotomic coordinates is
\[
\begin{array}{c|c|c}
\text{range}&B'(T)&B'(\xi)\\ \hline
a>b&-T-2&\xi\\
a=b&-T-2&-\xi\\
a<b&T&-\xi .
\end{array}
\]
For $A'$ with $b\ge2$, it fixes $q$ and negates $\xi$
when $a\ge b$; when $a<b$ it sends $z-1$ to $-(z-1)-2$
and fixes $\xi$.
In every case each generator is fixed modulo the entire
ideal $(2)$, including $\epsilon$ and all its powers in
\eqref{even2:whole-ring}.
Thus $B'$ is the identity on every full closed chart of
connected height at least two, and $A'$ on every full closed
chart of \'{e}tale height at least two.

For the exceptional $\beta$ pair at lower type $(0,n-1)$,
use $W[[z-1]]$ with
$q_{\rm low}=z^{2^{n-1}}$.  Its upper branches are
\begin{equation}\label{even2:endpoint-pair}
\begin{array}{c|c|c}
\text{type}&\text{upper ring}&q_{\rm up}\\ \hline
(0,n)&W[[z-1]]&z^{2^n}\\
(1,n-1)&W[[z-1]]&-z^{2^{n-2}} .
\end{array}
\end{equation}
The first is the \'{e}tale predecessor
$q_{\rm up}=q_{\rm low}^2$; the second is the connected predecessor
$q_{\rm up}^2=q_{\rm low}$ satisfying cyclicity.
The other sign in the connected equation is not cyclic.
Both lower maps are the identity on $z$, and $B'$ exchanges
these branches.  Both have multiplicity one.
The exceptional connected heights for $B'$ are therefore
$\{0,1\}$, and those for $A'$ are $\{n-1,n\}$.
They are disjoint already for $n=3$; intermediate heights are
fixed by both on their whole closed rings.

Form the finite quotient only after reduction:
\[
 \pi_0:Y'\longrightarrow Q=Y'/\langle A',B'\rangle .
\]
For a local unit $f$ on $\pi_0^{-1}V$, the preceding full
generic-stalk calculation gives
\begin{equation}\label{even2:unit-identity}
 f\,A'B'f=A'f\,B'f.
\end{equation}
At a generic stalk where $A'$ is the identity,
$A'f=f$, $A'B'f=B'f$; at a stalk where $B'$ is the identity,
commutativity gives $B'f=f$, $A'B'f=A'f$.
Injection into the full generic localizations proves
\eqref{even2:unit-identity} everywhere, including supersingular
points and cusps.

For a finite morphism
$\pi_0$, $R^1(\pi_0)_*\Gm=0$ on the Zariski site.
At $q\in Q$, choose an affine neighborhood $\Spec A$ with
inverse image $\Spec B$, $B$ finite over $A$.
The ring $B\otimes_AA_q$ is semilocal, so every invertible
module is free.  Its trivialization and inverse descend to a
smaller neighborhood by finite presentation.
Hence the stalk of the displayed $R^1$ is zero.
Leray gives a natural equivariant isomorphism
\[
 \Pic(Y')=H^1(Q,(\pi_0)_*\Gm).
\]
The multiplicative sheaf endomorphism in
\eqref{even2:unit-identity} is trivial; thus
\begin{equation}\label{even2:special-picard}
 (1-A'^*)(1-B'^*)\Pic(Y')=0 .
\end{equation}
The same argument applies to the finite map obtained after any
$k$-base change: tensoring the generic-localization injection over
the field preserves it.
Thus \eqref{even2:special-picard} also holds on the relative
Picard functor, including all nilpotent contributions.

For $P\in T_N$, a line bundle representing $h^*P$ extends to
this same regular model: the horizontal closure of a generic
divisor is Cartier.  Applying $(1-A'^*)(1-B'^*)$ to it gives
an extension of $h^*DP$ trivial on the entire $Y'$.
Regular-model Picard--N\'{e}ron comparison, with the smooth
multiplicity-one cusp section, puts this point in the formal kernel.  Over an unramified dyadic ring such two-primary
torsion is killed by two: doubling takes the $2R$ disc to $4R$,
where the linear term of further doublings has strictly least
valuation.  By \eqref{even2:fine-injection},
\begin{equation}\label{even2:double-D}
 2DP=0.
\end{equation}

\subsection{The based quadratic cover}
Put $S=DP$.  If it is nonzero, use its based quadratic cover,
split at infinity.  The fine line bundle $\mathscr L$ above
has trivial whole closed fiber and square-trivial generic fiber.
The divisor $V$ of its generic square trivialization is vertical
and has intersection zero with every component.
The kernel of the vertical intersection matrix on a proper
regular model is the line of the whole fiber $F$.
Because a smooth cusp meets a multiplicity-one component,
$V=aF$ with $a\in\Z$.
The based square value at that cusp has even valuation, so $a$
is even.  Removing $V$ by a square preserves the original based
cover and gives $\mathscr L^2\simeq\OO$ on the same model.

Take frames with transitions $u_{ij}=1+2a_{ij}$.
Their squares are one modulo four.
The local square-trivialization functions therefore glue modulo
four to a global function.  Cohomological flatness gives
$H^0(\mathscr X'_{R/4},\OO)=R/4$; for this regular model with
section it follows from \cite[Proposition 3.3]{Cais}.
Its based value is one, so the functions are $s_i=1+4c_i$.
The algebras
\begin{equation}\label{even2:AS-cover}
 \OO[z_i]/(z_i^2+z_i-c_i),\qquad
 z_j=a_{ij}+(1+2a_{ij})z_i
\end{equation}
glue.  The exact calculation is
\[
 (a+(1+2a)z)^2+(a+(1+2a)z)
   =(1+2a)^2(z^2+z)+a(a+1).
\]
On each algebra $(2z_i+1)^2=1+4c_i$ is a unit, so the derivative
is a unit.  This is a finite \'{e}tale cover of the entire fine
model, with generic identification $w_i=1+2z_i$ with the original
based square-root cover.

At two, this integral based branch has parameter $q^{1/3}$
after the fine marking.  Its intersection with the original
rational Laurent field gives integrality in the original
parameter $q$, since exponents and coefficients are unchanged
by the tame refinement.
At every odd prime the dual isogeny defining this same based
cover has a companion whose composition is $[2]$; their integral
formal tangent matrices are therefore invertible.
These local branches satisfy
Lemma~\ref{lem:based-integral-cover}.
The original cover is congruence.  It is unramified on the compact
curve, so the compact-width argument of
Theorem~\ref{thm:formal-cover} gives
\begin{equation}\label{even2:D-shimura}
 S\in\Sigma(N)[2].
\end{equation}

Write its even quadratic character field as $\Q(\sqrt d)$
with $d>0$ squarefree.  The natural generator cover has
fiber squareclasses $d,1$ at infinity and zero, respectively,
by the multiplicative and \'{e}tale Tate cusp descriptions.
The cover based at infinity therefore has classes $1,d$.
Its extension \eqref{even2:AS-cover} is \'{e}tale also at the
fine cusp zero, which is defined over $\Q(\zeta_3)$.
Thus $\Q_2(\zeta_3)(\sqrt d)$ is unramified over the unramified
quadratic extension of $\Q_2$.
The dyadic squareclass criterion gives
\begin{equation}\label{even2:odd-conductor}
 d\text{ odd},\qquad d\equiv1\pmod4.
\end{equation}
Indeed an even squarefree radicand gives odd valuation, and an
odd radicand $3\pmod4$ has ramified quadratic discriminant;
neither ramification is removed by an unramified extension.
Now the discriminant equals $d$, so the character conductor
divides the odd part $M$.
Since $4\mid L$, there is no order-two elliptic stabilizer at
level $L$; odd stabilizers and cusp parabolics are killed by this
even quadratic character.  It gives a compact lower Shimura
class $S_0$.  Conjugation by $\operatorname{diag}(2,1)$ preserves
the diagonal entries modulo odd conductors, hence
\[
 \beta^*S_0=S.
\]

We need one branch fact with its square trivialization retained.
For a double cover $f:V\to W$ with a rational ramified basepoint,
suppose line bundles satisfy $L_0^2=f^*M_0$.
Then $E=M_0/(\Nm_fL_0)$ has a specified square trivialization.
Its based quadratic cover splits at every ramified point whose
unique preimage has the same residue field.
On its scheme fiber the algebra is a length-two local algebra
$k[\epsilon]/(\epsilon^2)$, and multiplication by
$a+b\epsilon$ has determinant $a^2$.
Thus the norm fiber of $L_0$ is its fiber square, and the induced
square trivialization of $E$ has square value.
The rational basepoint fixes its global twist.

Apply this to $Q=(1-A)P$.  Since
$\beta^*\Nm_\beta Q=Q+BQ=2Q-S$, we have
\[
 2Q=\beta^*(\Nm_\beta Q+S_0).
\]
The branch fact therefore makes the based $S_0$-cover split at
every same-field ramification point of $\beta$.
Besides infinity, such a point is the rational cusp $1/2^n$,
mapping to $1/2^{n-1}$.  The exact matrix equality
\[
 \begin{pmatrix}2&0\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\2^n&1\end{pmatrix}
 =
 \begin{pmatrix}1&0\\2^{n-1}&1\end{pmatrix}
 \begin{pmatrix}2&0\\0&1\end{pmatrix}
\]
gives the parameter relation $q=t^2$.
Forgetting the two-power part sends these two lower cusps to
infinity and zero on $X_0(M)$.
The fiber squareclasses are consequently $1,d$.
Splitting forces $d$ to be a rational square, so $S_0=S=0$.
For $M=1$, odd conductor alone already forces $d=1$.
Thus
\begin{equation}\label{even2:D-zero}
 (1-A)(1-B)T_N=0\qquad(n\ge3).
\end{equation}

\subsection{Norms at higher dyadic levels}
\begin{lemma}\label{even2:deep-norm}
For $r\ge3$, $M$ odd, and the scaling map
$\beta:X_0(2^rM)\to X_0(2^{r-1}M)$,
\[
 \mathcal U_{2^{r-1}M}\cap
       \Nm_\beta\Q(X_0(2^rM))^*
       =\Nm_\beta\mathcal U_{2^rM}.
\]
The equality includes rational constants.
\end{lemma}
\begin{proof}
Put $s=r-1$ and $\ell=2^sM$.
On the lower curve take
\begin{equation}\label{even2:deep-kummer}
 g=16\eta_1^8\eta_4^{16}/\eta_2^{24};
 \qquad
 h=4\eta_2^4\eta_8^8/\eta_4^{12}
 \quad\text{on the upper curve}.
\end{equation}
The exponents satisfy \eqref{even2:newman}, and
$h^2=\beta^*g$ exactly.
The infinity order of $g$ is one, so adjoining $\sqrt g$ gives
the quadratic function field.
Moreover
\[
 g/16=q(E_1^4E_4^8/E_2^{12})^2 .
\]
Its vertical completion is therefore the same $t^2=q$ extension
as in Lemma~\ref{even2:first-norm}, with integral trace in $2R$.
The norm congruence \eqref{even2:vertical-norm} applies.

Use \eqref{even2:eta-complete} to write
\[
 u=\lambda\prod_{\substack{d\mid M\\0\le i\le s}}
             \eta_{2^id}^{b_{i,d}},
 \qquad
 A=\frac1{24}\sum_{i,d}2^id\,b_{i,d}.
\]
If it is a function norm, the rational ramified infinity
cusp gives $\lambda=(-1)^Aa^2$.
Remove $a^2$.
Put $B_d=\sum_i2^ib_{i,d}$ and divide by the norm of the local
Laurent unit $t^A\prod_dE_d(t)^{B_d}$.
By \eqref{even2:Euler-norm}, the quotient $W$ has exponent vectors
\[
 b'_{0,d}=b_{0,d}-3B_d,\quad
 b'_{1,d}=b_{1,d}+B_d,\quad
 b'_{i,d}=b_{i,d}\ (i\ge2),
 \qquad \sum_i2^ib'_{i,d}=0.
\]
It has the finite, exact decomposition
\begin{equation}\label{even2:Euler-decomposition}
 W=\prod_{d,i\ge0}
       (E_{2^id}^2/E_{2^{i+1}d})^{c_{i,d}},
 \qquad
 c_{i,d}=-\sum_{j>i}2^{j-i-1}b'_{j,d}.
\end{equation}
Indeed the coefficient of $E_{2^id}$ on the right is
$2c_{i,d}-c_{i-1,d}$, with $c_{-1,d}=0$;
this equals $b'_{i,d}$, including $i=0$ by the zero weighted
sum.  All $c_{i,d}$ vanish for sufficiently large $i$.
The product is one modulo two, so the norm condition
makes it one modulo four.  Equation~\eqref{even2:square-series}
and independence by the least exponent make every $c_{i,d}$
even.  Since
$c_{0,d}\equiv b_{0,d}+b_{1,d}$ and
$c_{i,d}\equiv b_{i+1,d}$ for $i\ge1$, this proves
\begin{equation}\label{even2:deep-parities}
 b_{0,d}\equiv b_{1,d}\pmod2,\qquad
 b_{i,d}\equiv0\pmod2\quad(i\ge2).
\end{equation}
These are conditions on every odd divisor axis, including
repeated prime powers in $M$.

The exact exponent norm from the upper to the lower level is
\begin{equation}\label{even2:norm-stencil}
 b_{0,d}=3a_{0,d}+2a_{1,d},\quad
 b_{1,d}=-a_{0,d}+2a_{2,d},\quad
 b_{i,d}=2a_{i+1,d}\quad(i\ge2).
\end{equation}
The complete integer preimage under
\eqref{even2:deep-parities} is
\begin{equation}\label{even2:deep-preimage}
 \begin{aligned}
 a_{0,d}&=-b_{1,d}+2z_d,&
 a_{1,d}&=(b_{0,d}+3b_{1,d})/2-3z_d,\\
 a_{2,d}&=z_d,&
 a_{i+1,d}&=b_{i,d}/2\quad(i\ge2).
 \end{aligned}
\end{equation}
The kernel is generated on each axis by $(2,-3,1,0,\ldots)$.
The following identities give the modularity conditions:
\begin{align}
 \sum_{j,d}a_{j,d}
     &=\tfrac12\sum_{i,d}b_{i,d}=0,
       \label{even2:norm-weight}\\
 \sum_{j,d}2^jd\,a_{j,d}
     &=\sum_{i,d}2^id\,b_{i,d},
       \label{even2:norm-infinity}\\
 \sum_{j,d}v_p(d)a_{j,d}
     &=\tfrac12\sum_{i,d}v_p(d)b_{i,d}\quad(p\mid M).
       \label{even2:norm-odd-moment}
\end{align}
Define integers
\[
 \begin{split}
 F&=\sum_{i,d}\frac{2^sM}{2^id}b_{i,d}=24t,\qquad
 W_0=\sum_d(M/d)b_{1,d},\\
 H&=\frac{\sum_{i,d}i\,b_{i,d}+\sum_db_{1,d}}2,\qquad
 Z=\sum_d(M/d)z_d .
 \end{split}
\]
Integrality of $H$ follows from the lower dyadic character
condition and \eqref{even2:deep-parities}.
Using weight zero in the first of the next two identities,
direct substitution of \eqref{even2:deep-preimage} gives
\begin{align}
 \sum_{j,d}j\,a_{j,d}&=H-\sum_dz_d,
       \label{even2:norm-two-moment}\\
 T:=\sum_{j,d}\frac{2^rM}{2^jd}a_{j,d}
       &=F/2-3\cdot2^{r-3}W_0+3\cdot2^{r-2}Z .
       \label{even2:norm-reciprocal}
\end{align}
For example the three leading source terms on one axis sum to
$2^{r-2}(b_0-b_1)+3\cdot2^{r-2}z$; the higher terms are
$2^{r-i-2}b_i$.  This proves
\eqref{even2:norm-reciprocal} for every $r$.
Thus the remaining upper conditions are precisely
\begin{equation}\label{even2:remaining-norm}
 \begin{gathered}
 S_p:=\sum_{i,d}v_p(d)b_{i,d}\equiv0\pmod4
       \quad(p\mid M),\\
 H-\sum_dz_d\equiv0\pmod2,\qquad
 4t-2^{r-3}W_0+2^{r-2}Z\equiv0\pmod8 .
 \end{gathered}
\end{equation}
The factor three in \eqref{even2:norm-reciprocal} ensures the
modulo-three part of the reciprocal Newman condition automatically.

Rational cusp tests give the remaining conditions.
The data of $g$ from
\eqref{even2:eta-phase}--\eqref{even2:eta-leading} are
\[
\begin{array}{c|c|c|c}
\text{cusp denominator}&\text{width}&\ord(g)&
                         \text{positive leading amplitude}\\ \hline
2^s&M&M&16\\
2^{s-1},\ s\ge3&M&M&16\\
2^{s-1},\ s=2&M&-M&1/16\\
2&2^{s-2}M&-2^{s-2}M&1/16 .
\end{array}
\]
All these cusps are rational: their cusp conductors are one
or two.  To verify the orders, insert the exponents
$8,-24,16$ at $\delta=1,2,4$ into
$w\sum e_\delta\gcd(c,\delta)^2/(24\delta)$.
For $4\mid c$ the parenthesized sum is
$8-48+64=24$; for $c=2$ it is $8-48+16=-24$.
For $4\mid c$ the eta amplitudes are all one, leaving the
scalar 16; for $c=2$ the $\eta_4^{16}$ contribution is
$(2/4)^8=2^{-8}$, leaving $2^{-4}$.
The tame residue is independent of the distinction between
analytic and rational parameters.

At $c=2^s$, the odd-prime valuation of the leading coefficient
of $u$ is $-S_p/2$.  The lower character makes it integral.
Equation~\eqref{even2:tame-symbol} then has $p$-valuation
$MS_p/2$, which must be even.  Since $M$ is odd, this gives
every first condition of \eqref{even2:remaining-norm}.

At $c=2^{s-1}$ the dyadic amplitude exponent of $u$ is
$-\sum_db_{s,d}/2$; all lower dyadic axes contribute zero.
For $s\ge3$, the dyadic valuation of the tame residue is
$4\ord_c(u)+M\sum_db_{s,d}/2$.
For $s=2$ both signs reverse, giving the same square condition.
Consequently
\begin{equation}\label{even2:top-axis}
 \sum_db_{s,d}\equiv0\pmod4 .
\end{equation}

The remaining sign comes from $c=2$.
The exact simplification of \eqref{even2:eta-phase} is
\begin{equation}\label{even2:two-phase}
 \phi(2,\delta)=\frac{\delta}{48}
       +\frac{\gcd(2,\delta)^2}{48\delta}-\frac18 .
\end{equation}
For even $\delta$ one has $C=1$, $s(d,C)=0$ and obtains this
formula directly.  For odd $\delta$, $C=2$, $d=1$ and
$s(1,2)=0$, giving the same expression.
Put $w=2^{s-2}M$ and $v=\ord_{1/2}(u)$.
Weight zero and the scalar $(-1)^A$ give the total leading
phase of $u$ as
\[
 A/2+\sum_{i,d}b_{i,d}\phi(2,2^id)
     =A+v/(2w).
\]
For $g$, the phase is
$8(-1/12)-24(-1/24)+16(-1/48)=0$,
its order is $-w$, and its amplitude is $1/16$.
The phase of the tame residue is therefore exactly
\begin{equation}\label{even2:tame-phase}
 -wv/2+wA+v/2\equiv v(1-w)/2\pmod\Z .
\end{equation}
For $s\ge3$ the width $w$ is even.  All amplitudes are positive;
a rational square has positive sign, so $v$ is even.
Writing
$B_0=\sum_d(M/d)b_{0,d}$,
the exact cusp-order formula gives
\begin{equation}\label{even2:cusp-order-v}
 v=t-2^{s-5}B_0 .
\end{equation}
Indeed relative to $F/24$ the $i=0$ contribution changes from
$2^sB_0/24$ to $2^{s-2}B_0/24$, a difference
$-2^{s-5}B_0$; all $i\ge1$ contributions agree.

We finish the integer elimination separately at the first two
depths.  The lower dyadic character and
\eqref{even2:deep-parities} make $\sum_db_{1,d}$ even.
The infinity congruence modulo four then gives
$\sum_ddb_{0,d}\equiv0\pmod4$.
Since $d^{-1}\equiv d\pmod4$,
\begin{equation}\label{even2:B0W}
 4\mid B_0,\qquad 2\mid W_0 .
\end{equation}
With $z_d=0$ for $d\ne M$, the last two conditions of
\eqref{even2:remaining-norm} have a solution if and only if
\begin{equation}\label{even2:depth-cases}
\begin{array}{c|c}
r\ge5&t\equiv0\pmod2\\
r=4&H\equiv W_0/2-t\pmod2\\
r=3&H\equiv W_0/2\pmod2 .
\end{array}
\end{equation}
For $r\ge5$, the $W_0$ term is divisible by eight using
\eqref{even2:B0W}, and the $z_M$ term is divisible by eight;
the equation is $4t=0\pmod8$, while the first condition chooses
$z_M\equiv H\pmod2$.
For $r=4$, division of the displayed congruence by four after
using $W_0$ even gives
$z_M\equiv W_0/2-t\pmod2$.
For $r=3$, it gives
$z_M\equiv W_0/2-2t\pmod4$; compatibility with its prescribed
parity is precisely the last row.
These congruences determine a choice of $z_M$ satisfying both
conditions with $z_d=0$ for $d\ne M$.

For $s\ge4$, the correction in \eqref{even2:cusp-order-v}
is even by \eqref{even2:B0W}; thus $v$ even makes $t$ even.
For $s=3$, equations \eqref{even2:deep-parities} and
\eqref{even2:top-axis} give
\[
 H=\sum_db_{1,d}+\sum_db_{2,d}
                       +\tfrac32\sum_db_{3,d}\equiv0\pmod2.
\]
The infinity Newman sum modulo eight, using
$d^{-1}\equiv d\pmod8$, gives $B_0+2W_0\equiv0\pmod8$.
Equation~\eqref{even2:cusp-order-v} and $v$ even yield
$t\equiv B_0/4\equiv W_0/2\pmod2$.
This is the $r=4$ row of \eqref{even2:depth-cases}.

For $s=2$, one has $H=\sum_db_{1,d}+\sum_db_{2,d}$ even.
Set $D_d=b_{0,d}+b_{1,d}+b_{2,d}$.
Weight zero says $\sum_dD_d=0$.
For odd $d$,
\[
 (d-1)/2\equiv
       \sum_{\substack{p\mid M\\p\equiv3\ (4)}}v_p(d)\pmod2 .
\]
Every $S_p$ is divisible by four, so
$\sum_ddD_d\equiv0\pmod4$.
Subtract this from the infinity Newman congruence modulo four:
$\sum_ddb_{1,d}\equiv\sum_ddb_{2,d}\pmod4$.
Because each $b_{2,d}$ is even, multiplication by odd $d$ does
not change it modulo four, and \eqref{even2:top-axis} makes
the right side zero.  Hence $W_0\equiv0\pmod4$, which proves
the $r=3$ row.

Choose $z_M$ as in the relevant row and set the others to zero.
Then \eqref{even2:deep-preimage} satisfies every integral
condition \eqref{even2:newman}; it is a rational
upper cusp unit.  Its norm has exactly the exponents of $u$.
Its infinity order equals $A$ by
\eqref{even2:norm-infinity}, and its norm leading coefficient is
$(-1)^A$.  Multiplying by $a$ restores the removed scalar
$\lambda=(-1)^Aa^2$.  This proves the equality of functions,
including constants, at all depths $r\ge3$.
\end{proof}

\subsection{Invariant divisors and the two descents}
We first record invariant Picard descent for either cover
$f:X\to Y$ at a deep level.
Let $x_0$ be its rational ramified cusp and $y_0=f(x_0)$.
If a rational degree-zero line bundle $L_0$ is deck-invariant,
normalize an isomorphism to its deck pullback to be the identity
at $x_0$.  The composite with its conjugate is a constant
equal to one there, so it is a linearization.
Its negative stabilizer signs form a reduced rational divisor
of ramified cusps.  Twisting by that divisor removes all inertia;
the resulting bundle descends to a bundle on $Y$.
Thus before degree correction it is $f^*E+C$.
If $d=\deg E$, replace the pair by
$E-dy_0$ and $C+2dx_0$.
Since $f^*y_0=2x_0$, this gives an equality of
degree-zero classes
\begin{equation}\label{even2:invariant-descent}
 L_0=f^*R+c,\qquad R\in J_Y(\Q),\quad c\in\Crat(X).
\end{equation}
If $L_0$ is torsion then $c$ is torsion by Manin--Drinfeld,
and $2R=f_*(L_0-c)$ makes $R$ torsion.
Taking two-primary parts preserves \eqref{even2:invariant-descent}.

\begin{proof}[Proof of Theorem~\ref{thm:deep-two}]
Assume $T_L=C_L$ and take $P\in T_N$.
By \eqref{even2:D-zero}, the point $v=(B-1)P$ is $A$-invariant.
Apply \eqref{even2:invariant-descent} to $\alpha$.
The lower class is torsion, hence cuspidal by the induction
hypothesis after taking its two-primary part.
Consequently $v$ is represented by a rational
degree-zero cusp divisor $E$.

Choose a rational degree-zero divisor $A_0$ representing $P$.
The rational cusp removes the Picard descent obstruction, so
there is a $f\in\Q(X)^*$ with
\[
 (B-1)A_0-E=\Div(f).
\]
Taking the $\beta$ norm gives
$\Div(\Nm f)=-\beta_*E$.
Thus $\Nm f$ is a lower cusp unit and a function norm.
Lemma~\ref{even2:deep-norm} supplies an upper cusp unit $g$
with exactly the same norm.  Hilbert 90 gives
$f/g=B(t)/t$ for a rational function $t$.
The divisor $A_0-\Div(t)$ is therefore $B$-invariant away
from the cusps.

The cover $\beta$ is unramified away from cusps.
Its invariant divisor there is the pullback of an integral
rational divisor below.  At a split closed point the coefficients
are equal on both preimages; at an inert point the ramification
index is one, so its coefficient descends unchanged.
The same degree correction at the rational ramified infinity
cusp gives
\[
 P=\beta^*R'+c',\qquad R'\in J_Y(\Q),\quad c'\in\Crat(X).
\]
Again $R'$ is torsion because its double is the norm of a
torsion point.  Taking two-primary parts and using $T_L=C_L$
makes $P$ rationally cuspidal.
The base cases are Theorems~\ref{thm:odd-two},
\ref{thm:semistable-two}, and \ref{thm:four-two}.
The induction includes its first steps $n=3$ and $n=4$
by the separate integer calculations above.
\end{proof}

\section{The prime three}\label{sec:ternary}

Throughout this section, \(K=\Q(\zeta)\), where
\(\zeta=e^{2\pi i/3}\), and \(\tau\) is the nontrivial element of
\(\Gal(K/\Q)\).  A subscript \(3\) on a finite group denotes its
\(3\)-primary subgroup.

\begin{theorem}\label{thm:all-three}
For every positive integer \(N\),
\[
 J_0(N)(\Q)[3^\infty]=\Crat(N)[3^\infty].
\]
More precisely, for every \(n\geq2\) and every \(M\) prime to \(3\),
\begin{equation}\label{tern:full-K-statement}
 J_0(3^nM)(K)[3^\infty]
   =C_K(3^nM)_3+\Sigma(3^nM)[3](K).
\end{equation}
The sum in \eqref{tern:full-K-statement} need not be direct.
\end{theorem}

We first prove the two shallow cases, then establish unit norm
equalities and the balanced-operator identity on the integral model.
These results give \eqref{tern:full-K-statement} by induction.

\subsection{Semistable levels}

\begin{lemma}\label{tern:formal-depth}
Let \(\mathscr G\) be a smooth commutative group over an unramified
\(3\)-adic DVR \(R_0\).  Over \(R=R_0[\zeta]\), its formal
\(3\)-primary torsion is killed by \(3\), and \(\tau\) acts on that
torsion by \(-1\).  Over a DVR of absolute ramification index \(4\),
the \(3\)-primary torsion of any commutative formal group is likewise
killed by \(3\), and there is no nonzero torsion of depth greater
than \(2\).
\end{lemma}
\begin{proof}
In integral parameters at the identity, the multiplication series
has the form
\begin{equation}\label{tern:three-series}
 [3](\boldsymbol t)
 =3\bigl(\boldsymbol t+\text{terms of degree at least }2\bigr)
       +\text{terms of degree at least }3.
\end{equation}
Indeed, modulo \(3\) its differential vanishes and it factors through
relative Frobenius; in particular every coefficient of degree
strictly between \(1\) and \(3\) is divisible by \(3\).
If the minimum valuation of the coordinates is \(r>e/2\), choose
a coordinate attaining that minimum.  Its linear term in
\([3]\boldsymbol t\) has valuation \(e+r\); the other terms have
valuation at least \(\min(e+2r,3r)>e+r\).  Thus multiplication by
\(3\) preserves nonzero points at this depth and increases their
minimum depth by \(e\).  No such point can have \(3\)-power order.

For \(e=2\), a point of positive depth has its triple at depth at
least \(3>1\), and therefore its triple is zero.  Write
\(\lambda=\zeta-1\).  Since
\(\tau\lambda=-\zeta^2\lambda\), conjugation acts by \(-1\) on the
first formal quotient.  For a formal torsion point \(P\),
\(\tau P+P\) has depth at least \(2\), so it is zero by the first
part of the argument.  For \(e=4\), the triple of a point of depth
at least \(1\) has depth at least \(3>2\), and the same argument
proves the last assertion.  These are the particular cases of the
formal bound in \cite[Proposition 9]{ClarkXarles} that we use.
\end{proof}

\begin{lemma}\label{tern:semistable-anti}
If \(9\nmid L\), then
\begin{equation}\label{tern:semistable-splitting}
 J_0(L)(K)[3^\infty]
 =J_0(L)(\Q)[3^\infty]\oplus\Sigma(L)[3](K).
\end{equation}
If \(3\nmid M\), the two degeneracy pullbacks give the same
isomorphism
\begin{equation}\label{tern:shimura-M-3M}
 \Sigma(M)[3^\infty]\longrightarrow\Sigma(3M)[3^\infty].
\end{equation}
\end{lemma}
\begin{proof}
The Jacobian \(A=J_0(L)\) is semistable at \(3\).
After a finite unramified extension splitting the torus, Raynaud
uniformization has a semiabelian group \(G\) and an unramified
lattice \(Y\), with
\[
 0\longrightarrow G[3^a]\longrightarrow A[3^a]
       \longrightarrow Y/3^aY\longrightarrow0.
\]
Here we use the semistable uniformization in
\cite[Theorem 7]{ClarkXarles}.  For a point \(P\) with
\(\tau P=-P\), its image in \(Y/3^aY\)
is both fixed and negated, hence is zero.  Its unique lift to
\(G[3^a]\) is \(K\)-rational and anti-invariant.
The valuation quotient of the semiabelian group is a torus
cocharacter lattice and is torsion free.  The lift is therefore
integral.  Its reduction is again both fixed and negated, since
the quadratic extension has unchanged residue field.  It reduces
to the identity and belongs to the formal group.  Lemma
\ref{tern:formal-depth} gives \(3P=0\).

Each nonzero cyclic subgroup in the anti-invariant part is a
\(\Q\)-subgroup of type \(\mu_3\): its Galois action is the mod-\(3\)
cyclotomic character.  Vatsal's theorem for odd multiplicative
subgroups at a semistable prime puts it in \(\Sigma(L)\)
\cite[Theorem 1.1]{Vatsal}.  Conversely the Galois action on the
Shimura group is cyclotomic \cite{LingOesterle}.  The two idempotents
\((1\pm\tau)/2\) give \eqref{tern:semistable-splitting}.

For \eqref{tern:shimura-M-3M}, use the description of
\(\Sigma(L)\) by characters of
\((\Z/L\Z)^*\) trivial on \(-1\), on the elliptic stabilizer
relations \(d^2+1=0\) and \(d^2+d+1=0\), and on the parabolic
relations \((d-1)^2=0\); see
\cite[Theorems 1 and 4]{LingOesterle}.
A \(3\)-primary character at level \(3M\) ignores
\((\Z/3\Z)^*\).  The relations of order dividing \(4\) impose
nothing on it.  Every square-zero parabolic residue at level
\(M\) lifts with \(d=1\pmod3\), as does every cubic elliptic
residue, since \(d=1\) is the unique cubic elliptic root modulo
\(3\).  Thus the remaining relations at the two levels are
identical.  The matrices inducing the two degeneracies preserve
the lower-right entry \(d\); they consequently give the same
pullback of characters.  This proves the isomorphism, including
even \(M\).  At the genus-zero small levels the assertion is
vacuous.
\end{proof}

\begin{proposition}\label{tern:shallow-rational}
If \(9\nmid N\), then
\[
 J_0(N)(\Q)[3^\infty]=\Crat(N)_3.
\]
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:published-yoo}, it remains to consider
\[
 N=3\prod_{r}r^{a_r},\qquad r\equiv1\pmod3.
\]
Here \(\psi(N)=4\prod_r r^{a_r-1}(r+1)\) is a \(3\)-adic unit and
\(5\nmid N\).  At level \(5N\), Yoo's theorem applies.

Write \(\alpha,\beta:X_0(5N)\to X_0(N)\) for \(z\mapsto z,5z\)
and \(d_-=\alpha^*-\beta^*\).  Ribet's degeneracy-kernel theorem
identifies the kernel of \((x,y)\mapsto\alpha^*x+\beta^*y\) with
the antidiagonal Shimura subgroup
\cite[\S2, Proposition 1]{RibetDegeneracy}.  Thus
\(\ker(d_-)\) is contained in \(\Sigma(N)\).  Its rational odd
part is zero, so \(d_-\) is injective on rational \(3\)-primary
torsion.  The identities \(w_5\alpha^*=\beta^*\) and
\(w_5\beta^*=\alpha^*\) give \(w_5d_-=-d_-\).

Let \(P_c\) be the sum of the cusps of denominator \(c\mid N\).
Its degree is \(\varphi(\gcd(c,N/c))\), and its cusp width is
\(a_c=N/\gcd(c^2,N)\).  The two corresponding upper packets
have the same residue degree.  Directly from their widths,
\[
 \alpha^*v=(5v,v),\qquad \beta^*v=(v,5v),\qquad
 w_5(v_0,v_1)=(v_1,v_0),\qquad d_-v=4(v,-v)
\]
on the rational cusp lattice.  Define the rational
cuspidal divisor \(A_N=\sum_{c\mid N}a_cP_c\).
It has degree \(\psi(N)\), and the orders of the two discriminants
at the upper packets give
\begin{equation}\label{tern:Delta-degree}
 \Div\frac{\Delta(z)}{\Delta(5z)}=4(A_N,-A_N).
\end{equation}
In the cusp lattice tensored with \(\Z_3\), every minus class
has a representative \((v,-v)\).  Replace \(v\) by
\[
 v_0=v-\frac{\deg v}{\psi(N)}A_N.
\]
Then \(v_0\) has degree zero, and
\eqref{tern:Delta-degree} says that this replacement does not
change the class.  Since \(4\) is a unit, the minus \(3\)-primary
cuspidal group upstairs equals the image under \(d_-\) of the
lower rational cuspidal group.  These lattice operations give
integral divisor representatives: use the integral
degree-zero basis \(P_c-(\deg P_c)\infty\), omitting \(P_c=\infty\),
for the lower cusp
lattice, and reduce its \(\Z_3\)-coefficients modulo a common
exponent of the finite cuspidal class group.  This preserves
degree zero exactly.  Applying this to \(d_-P\) and then using
injectivity proves the proposition.
\end{proof}

\subsection{The cubic quotient at level \texorpdfstring{$9M$}{9M}}

Put \(Y=X_0(M)\), \(3\nmid M\).  Conjugation by
\(\operatorname{diag}(3,1)\) identifies the group for
\(X=X_0(9M)\) with \(\pm\Gamma(3)\cap\Gamma_0(M)\).
The geometric deck group over \(Y\) is
\(\PSL_2(\F_3)=A_4\).  Denote its normal four-group by \(V\).
The quotient \(Z=X/V\) has the rational model
\begin{equation}\label{tern:cubic-j}
 f:Z\longrightarrow Y,\qquad \Q(Z)=\Q(Y)(w),\qquad w^3=j.
\end{equation}
Put
\[
 E_4(z)=1+240\sum_{m\ge1}\left(\sum_{d\mid m}d^3\right)q^m,
 \qquad q=e^{2\pi iz},
\]
and set \(\gamma_2=E_4/\eta^8\). For the standard generators
\[
 S_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 T_0=\begin{pmatrix}1&1\\0&1\end{pmatrix}
\]
of \(\SL_2(\Z)\), the transformation laws give
\(\gamma_2(S_0z)=\gamma_2(z)\) and
\(\gamma_2(T_0z)=\zeta^{-1}\gamma_2(z)\).
Also \(\gamma_2^3=E_4^3/\Delta=j\).
This cubic character is the character of \(A_4/V\).
Moreover
\[
 \gamma_2(3z)
  =q^{-1}\frac{E_4(3z)}
                 {\prod_{m\geq1}(1-q^{3m})^8}
\]
has rational coefficients.  This expansion identifies the
\(\Q\)-model in \eqref{tern:cubic-j}; compare \cite[\S4]{Maier}.

At every cusp of \(Y\), the pole order of \(j\) divides \(M\)
and is prime to \(3\).  Thus \(f\) is geometrically connected
and totally ramified at every cusp, with unchanged residue
field.  Pullback on \(\Pic^0\) is injective: a nontrivial kernel
would give a nontrivial connected étale factor of the degree-three
cover, forcing that cover itself to be étale.  Dually its norm
kernel is connected.  Write
\[
 P_f=\ker\bigl(\Nm_f:\Jac(Z)\to\Jac(Y)\bigr).
\]

\begin{proposition}\label{tern:prym-model}
For every finite unramified extension \(F/\Q_3\),
\[
 3P_f(F)[3^\infty]=0.
\]
There is a fine compact model after a tame quartic extension
whose whole Jacobian has central inertia weight \(1\) and
elliptic-tail cotangent weight \(i\).
\end{proposition}
\begin{proof}
On the Legendre line \(X(2)\) with coordinate \(\ell\), the exact
equations are
\begin{equation}\label{tern:legendre-cubic}
 \begin{split}
 j&=\frac{256(\ell^2-\ell+1)^3}{\ell^2(1-\ell)^2},\\
 y&=2\ell-1,\qquad x^3=4\ell(\ell-1),\qquad y^2=x^3+1,\\
 w&=\frac{16(\ell^2-\ell+1)}{x^2},\qquad
 x=\frac{\ell(\ell-1)w}{4(\ell^2-\ell+1)}.
 \end{split}
\end{equation}
Cubing the last two expressions verifies both directions of the
function-field identification.  On the modular full-six curve
\(r^2=h^3+1\), the map to the Legendre line is
\[
 \ell_K=\frac{(r+1)(r-3)^3}{(r-1)(r+3)^3}
 \qquad\text{\cite[\S7.1]{KumarKuwata}}.
\]
The doubling formula on this elliptic curve is
\[
 x(2Q)=\frac{h^4-8h}{4(h^3+1)},\qquad
 y(2Q)=\frac{r^4+18r^2-27}{8r^3}.
\]
Substitution and factorization give
\begin{equation}\label{tern:double-Legendre}
 \frac{y(2Q)+1}{2}=\frac1{1-\ell_K}.
\end{equation}
The change \(\ell_K\mapsto1/(1-\ell_K)\) changes the
Legendre labeling.  Therefore the kernel of this quotient
map is the four translations by the two-torsion, which is precisely
the subgroup \(V\).

Enlarge \(F\) unramified to contain \(i\) and the required tame
marking labels. Let \(B\) be a geometrically connected fine curve with
symplectic full-four marking and cyclic \(M\)-marking.
When the markings overlap, choose a component inside the fixed-pairing
locus and use its stabilizer. The marking levels \(4\) and \(M\)
are prime to \(3\), so these marking problems are finite étale
on the elliptic locus. The
full-four marking removes automorphisms.  The fine curve has
smooth good reduction, including its tame Tate cusp charts
\cite[4.7.1--4.7.2, 8.6.8]{KM}.

The map \(B\to X(2)\) is étale on the elliptic locus in
characteristic \(3\).  At the
supersingular curve \(y^2=x^3-x\), all origin-preserving
automorphisms have the form
\[
 (x,y)\longmapsto(u^2x+a,u^3y),\qquad u^4=1,\quad a\in\F_3.
\]
Their action on the three nonzero two-torsion points is the
affine permutation group, and its kernel consists exactly of
\(\pm1\).  Full-four marking removes that kernel.  Further
prime-to-three cyclic marking is étale.  This proves the
assertion also when \(M\) is even or has repeated prime factors.

Normalize \(Z\times_YB\) and denote the resulting curve by
\(Z^f\).  By \eqref{tern:legendre-cubic} it is the normalization
of the same cubic elliptic cover pulled back to \(B\).  Put
\(L=F(\pi)\), \(\pi^4=3\). Write \(k\) for the common residue
field of \(F,L\), and \(B_k\) for the special fiber of the smooth
model of \(B\). Make the substitutions
\[
 x=-1+\pi^2u,\qquad y=\pi^3v.
\]
The resulting proper Weierstrass model is
\begin{equation}\label{tern:quartic-model}
 v^2=u^3-\pi^2u^2+u.
\end{equation}
Its special fiber \(E_0:v^2=u^3+u\) is smooth, including infinity:
the affine derivative in \(u\) is \(-1\).
The map to the Legendre line is
\(\ell=(1+\pi^3v)/2\).  Its only point of indeterminacy is
infinity on the special fiber.  In the exact parameters
\[
 t=-u/v,\qquad z=-1/v
\]
the equation becomes
\begin{equation}\label{tern:infinity-model}
 z=t^3-\pi^2t^2z+tz^2=t^3U(t,\pi),\qquad U(0,\pi)=1,
 \qquad
 \ell=\frac{1-(\pi/t)^3/U}{2}.
\end{equation}
Blow up the ideal \((\pi,t)\).  On the \(t\)-chart put
\(\pi=ta\); the equation \(\pi=ta\) is the usual semistable
node, and the last expression in \eqref{tern:infinity-model}
is regular.  On the other chart put \(t=\pi b\); then
\[
 \ell=\frac{b^3U-1}{2b^3U},\qquad
 \ell^{-1}=\frac{2b^3U}{b^3U-1},
\]
which is regular at \(b=0\).  These two charts resolve the
whole map.  The strict elliptic component maps to
\(\ell=1/2\); the exceptional projective line maps by
\begin{equation}\label{tern:central-map}
 \ell=(1-a^3)/2.
\end{equation}
The two components meet once.

Pull back along \(B\to X(2)\) and normalize.  Its étaleness on
the elliptic locus gives one copy of \(E_0\) and one ordinary
node over every supersingular point of \(B\).  The central
function field is obtained from \(k(B_k)\) by adjoining
\(\ell^{1/3}\). Since \(k(B_k)/k(\ell)\) is separable,
\(d\ell\ne0\), so \(\ell\) is not a cube.  A one-variable
function field over the perfect field \(k\) has a unique purely
inseparable extension of degree \(3\).  The central component
is therefore one connected Frobenius twist of \(B_k\).

It remains to check every cusp of this compactification.
In its fine chart, \(q=\xi s^a\), where \(3\nmid a\)
and \(\xi\) has order prime to \(3\).  The identity
\[
 w=\frac{1+240\sum_{m\ge1}(\sum_{d\mid m}d^3)q^m}
          {q^{1/3}\prod_{m\geq1}(1-q^m)^8}
\]
shows that the extension is exactly the extension obtained by
adjoining \(q^{1/3}\).  Adjoin \(\xi^{1/3}\) unramified and
choose integers \(b,c\) with \(ba+3c=1\).  Then
\[
 t_0=s^c\bigl(q^{1/3}/\xi^{1/3}\bigr)^b,\qquad t_0^3=s.
\]
The integral closure is \(\OO_L[[t_0]]\): this regular ring is
finite over \(\OO_L[[s]]\) and has the required fraction field.
Thus there is no further vertical cusp component.  These charts
glue with those on the elliptic locus because they normalize
the same generic field.  The whole special fiber has one
central component and one elliptic tail at each supersingular
point, attached once.  Its dual graph is a tree, so the whole
fine Jacobian has good reduction over \(L\).

Let \(\sigma(\pi)=i\pi\), with \(\sigma\) fixing \(F\).
The exact semilinear actions are
\begin{equation}\label{tern:inertia-tail}
 \sigma(u,v)=(-u,iv),\qquad \sigma(t)=it,\qquad
 \sigma(a)=a.
\end{equation}
Hence inertia is the identity on the central component and
its square is \([-1]\) on each tail.  For a prime
\(\ell_0\ne3\), the rational Tate module of the compact-type
Jacobian is the direct sum of the central and tail Tate
modules.  Norm to \(\Jac(B)\) is an isomorphism on the central
rational Tate module, because \eqref{tern:central-map} is purely
inseparable of degree \(3\), and is zero on the tails.
Consequently the rational Tate module of the connected fine
Prym \(P_f^f\) is exactly the tail summand.  Its unramifiedness
over \(L\) gives good reduction of \(P_f^f\) itself by the
Néron--Ogg--Shafarevich criterion \cite{BLR}.  Faithfulness of the
rational Tate representation of an abelian variety now gives
\begin{equation}\label{tern:actual-Prym-inertia}
 \sigma^2+1=0
 \quad\text{on the special fiber of }P_f^f.
\end{equation}
If \(Q\in P_f^f(F)[3^\infty]\), its reduction is
\(\sigma\)-fixed.  By \eqref{tern:actual-Prym-inertia} it is
killed by \(2\), hence is zero.  It belongs to the Prym's
formal group over \(L\).  Lemma~\ref{tern:formal-depth} gives
\(3Q=0\).  Here the ramification index is exactly \(4\);
indeed \(\zeta=(-1+i\pi^2)/2\) already belongs to \(L\).

Finally we descend the assertion from the fine curve.
For odd \(M\), the full-four geometric deck group is
\(\PSL_2(\Z/4\Z)\simeq S_4\).  Its abelianization is \(C_2\).
For even \(M\), the relevant group is contained in the inverse
image of the mod-two Borel and is a \(2\)-group.  In the odd
case the full-four and cubic covers are linearly disjoint,
since \(S_4\) has no quotient \(C_3\); in the even case their
degrees are coprime.  Thus these are also the geometric deck
groups of \(Z^f\to Z\).

For a proper connected Galois cover, the kernel of Picard
pullback injects into its character group: a trivialization
of the pulled-back bundle has deck translates differing by
constants, and the resulting character is trivial only when
the trivialization descends.  The displayed groups have no
nontrivial \(3\)-primary characters.  Hence
\(\Jac(Z)[3^\infty]\to\Jac(Z^f)[3^\infty]\) is injective.
Norm and pullback commute on the normalized square, as is
seen on divisors away from its branch locus.  The connected
coarse Prym therefore maps into the connected fine Prym.
The proved exponent descends by this injection.

For later use, the same construction identifies the whole
special cotangent representation: it is \(1\) on the central
factor and \(i\) on the tails, since
\(\sigma(du/v)=i\,du/v\).
\end{proof}

\subsection{The base case at \texorpdfstring{$9M$}{9M}}

\begin{lemma}\label{tern:two-cusp-Kummer}
Let \(k\) contain \(\mu_3\), and let \(f:Z\to Y\) be a morphism
of smooth proper geometrically connected curves.  Suppose that
\(\rho\) is an automorphism of \(Z\) over \(Y\), fixing
\(R_0,R_1\in Z(k)\), with images \(y_0,y_1\).
If \(L\in\Pic(Z)[3]\), \(s\in\Pic(Y)[3]\), and
\[
 (1-\rho^*)L=f^*s,
\]
the \(\mu_3\)-cover associated to \(s\) and split at \(y_0\)
is split at \(y_1\).  For \(Y=X_0(M)\), \(3\nmid M\), a
nonzero \(s\in\Sigma(M)[3](K)\) cannot have split fibers at
both \(0\) and \(\infty\).
\end{lemma}
\begin{proof}
The exact sequence
\[
 0\longrightarrow k^*/k^{*3}
 \longrightarrow H^1(Z,\mu_3)
 \longrightarrow\Pic(Z)[3]\longrightarrow0
\]
is split by evaluation at \(R_0\).  Let \(h_L\) be the unique
lift of \(L\) whose value there is zero, and normalize \(h_s\)
at \(y_0\).  Since \(\rho R_0=R_0\), the classes
\((1-\rho^*)h_L\) and \(f^*h_s\) have the same Picard image
and the same value at \(R_0\).  They are equal.  At \(R_1\)
the first evaluates to zero, so the second does also.

For the last assertion use the point-generator convention
for \(X_1(M)\): its points are pairs \((E,P)\), and a diamond
operator sends \(P\) to \(aP\).  The \(M\)-gon cusp above
\(0\) has the generator \(P=(1,1)\), so its diamond fiber
is split over \(\Q\).  At the one-gon cusp above \(\infty\)
the generator is \(\zeta_M\), and Galois acts on the
diamond fiber through its cyclotomic character modulo \(M\).
The widths at these endpoints agree upstairs and downstairs.
The maximal compact étale quotient of this diamond cover has
character group \(\Sigma(M)\) \cite{LingOesterle}.  Thus,
for a character \(\chi\) representing \(s\), its
\(0\)-based fiber at \(\infty\) is the character
\[
 \Gal(\overline\Q/K)\longrightarrow(\Z/M\Z)^*\xrightarrow{\chi}\mu_3.
\]
The first map is onto because
\(K\cap\Q(\zeta_M)=\Q\).  This value vanishes precisely when
\(\chi\), and hence \(s\), is zero.
\end{proof}

\begin{proposition}\label{tern:rational-nine}
For every \(M\) prime to \(3\),
\[
 J_0(9M)(\Q)[3^\infty]=\Crat(9M)_3.
\]
\end{proposition}
\begin{proof}
First suppose \(X_0(M)\) has no elliptic point of order \(3\).
In \eqref{tern:cubic-j} the zeros of \(j\) away from such
elliptic points have orders divisible by \(3\).  Thus the
branch locus of \(f\) consists only of cusps.
Let \(\rho(w)=\zeta w\), and set \(\delta=1-\rho^*\).
On \(P_f\) the identity \(1+\rho^*+\rho^{*2}=0\) gives
\[
 \delta^2=-3\rho^*.
\]
For \(P\in P_f(\Q)[3^\infty]\), Proposition
\ref{tern:prym-model} gives \(3P=0\).  Consequently
\(\delta P\) is \(\rho\)-invariant and
\[
 \tau(\delta P)=(1-\rho^{*-1})P
              =-\rho^{*-1}\delta P=-\delta P.
\]

Represent \(\delta P\) by a line bundle and normalize
its \(\rho\)-linearization at the rational ramified cusp
above \(0\).  Its threefold product is then the identity.
The character at any branch point has an exponent in
\(\F_3\).  Choose an automorphism of \(\overline\Q\) that
fixes \(\Q(\zeta_M)\) and restricts to \(\tau\) on \(K\).
It fixes every branch cusp.  Its action on a character
exponent is untwisted, because it inverts both \(\rho\)
and \(\zeta\).  Anti-invariance negates the same exponent.
Every exponent is therefore zero.  The linearized bundle
descends without a divisor correction:
\[
 \delta P=f^*s,\qquad s\in J_0(M)(K)[3],\qquad \tau s=-s.
\]
Here pullback is injective, so both the torsion and the
anti-invariance descend.  Lemma~\ref{tern:semistable-anti}
puts \(s\) in \(\Sigma(M)[3](K)\); Lemma
\ref{tern:two-cusp-Kummer} then gives \(s=0\).
We have proved \(\rho^*P=P\).

Normalize a linearization of \(P\) at the same cusp.
Its branch characters are Galois stable.  At a ramified
point the tangent character generates the character group;
twisting by an integral multiple of that point cancels
any specified exponent.  We can therefore cancel all
characters by a rational cuspidal divisor \(D\).
The remaining bundle descends to \(Y\).
Its degree equation says that \(\deg D\) is a multiple
of \(3\).  Subtract \((\deg D)\) times the rational
ramified cusp from \(D\), and make the corresponding
degree correction downstairs.  This does not change
the inertia characters, since the subtracted coefficient
is divisible by \(3\).  It gives
\[
 P=f^*R+[D],\qquad \deg R=\deg D=0,\qquad R\in J_0(M)(\Q).
\]
Taking norm and using \(\Nm P=0\) gives
\(3R=-f_*[D]\).  The right side is cuspidal torsion, so
\(R\) is torsion.  After simultaneous primary projection,
Proposition~\ref{tern:shallow-rational} makes \(R\)
rational cuspidal.  Hence \(P\) is rational cuspidal on
\(Z\).

This also treats the whole rational Jacobian of \(Z\).
For \(Q\in\Jac(Z)(\Q)[3^\infty]\), its norm is a rational cusp class on \(Y\).  Every cusp divisor
downstairs lifts to a cusp divisor upstairs with the
same degree and pushforward, since the cusp residue
fields do not change.  Subtract the \(3\)-primary
part of such a lift.  The remainder lies in the
connected norm kernel \(P_f\), just treated.  Cuspidal
classes on \(Z\) are torsion: pull back to \(X_0(9M)\),
apply Manin--Drinfeld, and push down.  Thus the primary
projection used here is legitimate.

We next recover the whole \(A_4\)-cover, keeping the
rational structure of its intermediate maps.  From a
cyclic nine-isogeny take its middle elliptic curve.
Its dual incoming line and its outgoing line are two
distinct lines in the three-torsion.  Over \(K\), the
pairing determines all four lines.  They define four
maps
\[
 f_0,f_\infty,f_+,f_-:X_0(9M)_K\longrightarrow X_0(3M)_K.
\]
The first two are defined over \(\Q\); conjugation
exchanges \(f_+\) and \(f_-\).  Each has the same
composite \(\pi\) with the forgetful map
\(a:X_0(3M)\to X_0(M)\).  On a dense unramified open,
the fiber-product correspondence gives
\begin{equation}\label{tern:four-maps-sum}
 \sum_i f_i^*=\pi^*a_*.
\end{equation}
The equality extends across the finite branch locus
as an equality of the closed correspondences.

For a subgroup \(H\), write \(N_H=\sum_{h\in H}h\).
The four order-three subgroups of \(A_4\) have disjoint
nonidentity elements, and their eight nonidentity
elements are exactly those outside \(V\).  Coefficient
by coefficient this proves
\begin{equation}\label{tern:A4-identity}
 \sum_{i=1}^4N_{C_{3,i}}=N_{A_4}-N_V+4.
\end{equation}
Put \(e=1-N_V/4\).  It is defined over \(\Q\), since
Galois preserves \(V\), and \(e\pi^*=0\).  For a
rational point \(P=eP\), let \(q_i=f_{i,*}P\).
Then \(q_0,q_\infty\) are rational and \(q_-=\tau q_+\).
Set
\[
 \bar q=(q_++q_-)/2,\qquad s=(q_+-q_-)/2.
\]
By Lemma~\ref{tern:semistable-anti},
\(s\in\Sigma(3M)[3](K)\), and
\eqref{tern:shimura-M-3M} writes \(s=a^*s_0\).
Thus \(f_i^*s=\pi^*s_0\) for every \(i\).
Combining \eqref{tern:four-maps-sum} and
\eqref{tern:A4-identity} gives the exact formula
\begin{equation}\label{tern:A4-rational}
 4P=e f_0^*(q_0-\bar q)
           +e f_\infty^*(q_\infty-\bar q).
\end{equation}
Both lower points on the right are rational torsion,
hence rational cusp classes by Proposition
\ref{tern:shallow-rational}.  The maps preserve cusps.
The operator \(N_V\) also takes rational cusp divisors
to rational cusp divisors, since Galois permutes its
four summands.  It follows that the non-\(V\) part
is rational cuspidal.  The \(V\)-part is pulled back
from \(\Jac(Z)\) by norm divided by \(4\), so it is
rational cuspidal as well.

Suppose now that elliptic points of order \(3\) exist
on \(X_0(M)\).  A root of \(d^2+d+1\) modulo \(M\)
then forces every prime dividing \(M\) to be
\(1\pmod3\); \(M=1\) is allowed.  In particular
\(5\nmid M\), and \(X_0(5M)\) has no such elliptic
point.  The result just proved applies at \(45M\).
Set \(N=9M\) and use the rational minus map \(d_-\)
at the auxiliary prime \(5\).  Its injectivity and
cusp-packet formulas are as in the proof of
Proposition~\ref{tern:shallow-rational}.  This time
the degree relation is supplied by
\[
 F(z)=\eta(3z)^8.
\]
At level \(9\) the two Newman sums are \(24\), its
weight is \(4\), and its squareclass is \(3^8\), a
square.  It is a modular form with trivial character,
nonzero in the upper half-plane.  Its cusp divisor
\(A\) at level \(N\) has degree
\[
 \deg A=\psi(N)/3=4M\prod_{r\mid M}(1+1/r),
\]
a \(3\)-adic unit, and direct cusp orders give
\[
 \Div\frac{F(z)}{F(5z)}=4(A,-A).
\]
The same degree elimination as in
\eqref{tern:Delta-degree} yields
\(\Crat(5N)_3^{w_5=-1}=d_-\Crat(N)_3\).
For a rational torsion point, the equality at \(5N\)
and injectivity of \(d_-\) now give the result at
\(N\).
\end{proof}

\begin{proposition}\label{tern:anti-nine}
For every \(M\) prime to \(3\),
\[
 J_0(9M)(K)[3^\infty]^{\tau=-1}
       \subseteq C_K(9M)_3+\Sigma(9M)[3](K).
\]
\end{proposition}
\begin{proof}
We first analyze an anti-invariant point on the whole
\(\Jac(Z)\) of \eqref{tern:cubic-j}.  Pull it back to
the good fine Jacobian constructed in Proposition
\ref{tern:prym-model}.  The generator
\(\sigma(\pi)=i\pi\) restricts to \(\tau\), since
\(\zeta=(-1+i\pi^2)/2\).  If \(\tau Q=-Q\), then
\(\sigma Q=-Q\) and \(\sigma^2Q=Q\).
On the central special factor \(\sigma=1\), and on
each tail \(\sigma^2=[-1]\).  In both cases the
reduction of \(Q\) is killed by \(2\).  It is
\(3\)-primary, so it is zero.

The special cotangent weights on the whole good
Jacobian are \(1\) and \(i\).  Lift a basis vector
of weight \(\chi\) to the formal augmentation ideal
and replace its lift by
\[
 \frac14\sum_{j=0}^3\chi^{-j}\sigma^j f.
\]
This produces an exact weight vector: \(\sigma\)
fixes \(i\) and the residue field.  These vectors
are integral parameters by formal smoothness.
Replace each by \((f-[-1]^*f)/2\) to make it odd.
The weights and the leading cotangent vectors
are unchanged.  For such a parameter,
\begin{equation}\label{tern:anti-evaluation}
 \sigma(f(Q))=(\sigma f)(\sigma Q)=-\chi f(Q).
\end{equation}
If \(f(Q)\ne0\) has \(\pi\)-valuation \(r\),
comparison of leading residues gives \(i^r=-\chi\).
Thus the central depths are \(2\pmod4\), the tail
depths are \(3\pmod4\), and every coordinate has
depth at least \(2\).

The cubic deck action in \eqref{tern:quartic-model}
is exactly
\begin{equation}\label{tern:rho-tail}
 \rho(u)=\zeta u+\frac{\pi^2-i}{2},\qquad \rho(v)=v.
\end{equation}
On a special tail it is \(u\mapsto u+i\); it
preserves \(du/v\).  It is the identity on the
central component.  Therefore every linear
coefficient of \(\delta=1-\rho^*\) on the whole
formal Jacobian is divisible by \(\pi\).
For \(Q\) of depth at least \(2\), the linear
terms of \(\delta Q\) have depth at least \(3\)
and the nonlinear terms have depth at least \(4\).
Lemma~\ref{tern:formal-depth} gives \(\delta Q=0\).
Equation \eqref{tern:three-series} also gives
\([3]Q\) depth at least
\(\min(4+2,3\cdot2)=6\), so \(3Q=0\).
The fine pullback is injective on \(3\)-primary
torsion, as proved above.  Both conclusions hold
on the original \(\Jac(Z)\).

When the cubic cover has no noncuspidal branch
point, normalize the linearization of this invariant
anti point at the rational ramified cusp.  Choose
conjugation fixing \(\Q(\zeta_M)\), as in the
preceding proof.  The branch exponents are both
fixed and negated, hence zero.  The point is
therefore the pullback of an anti point in
\(J_0(M)(K)[3]\), which is in \(\Sigma(M)[3]\)
by Lemma~\ref{tern:semistable-anti}.

For the \(A_4\) complement, if \(P=eP\) is anti-invariant,
then \(q_-=-\tau q_+\), whereas \(q_0,q_\infty\)
are anti-invariant.  Put
\[
 s=(q_++q_-)/2,\qquad r=(q_+-q_-)/2.
\]
Here \(s\) is anti-invariant and \(r\) is rational.
All anti terms are common pullbacks from
\(\Sigma(M)[3]\) and are annihilated by \(e\).
Equation \eqref{tern:A4-identity} consequently gives
\begin{equation}\label{tern:A4-anti}
 4P=e(f_+^*-f_-^*)r.
\end{equation}
By the shallow rational theorem, \(r\) is represented
by a rational cusp divisor.  Thus this
complement is represented by \(K\)-cusp
divisors.  The \(V\)-part just considered gives
the Shimura summand.  Its pullback is the inflation of the bottom-right matrix character,
also for the middle degeneracy \(z\mapsto3z\).
This proves the assertion when the branch locus
is cuspidal.

For the remaining \(M\), add the auxiliary prime
\(5\) and set \(N=9M\).  We use
\[
 d_+=\alpha^*+\beta^*:J_0(N)\longrightarrow J_0(5N).
\]
Ribet's antidiagonal-kernel theorem gives
injectivity on the entire geometric \(3\)-primary
group: \(d_+P=0\) implies
\((P,P)=(s,-s)\), hence \(2P=0\).
The two pullbacks identify \(\Sigma(N)_3\) with
\(\Sigma(5N)_3\) and agree there.  Indeed a
\(3\)-primary character ignores the order-four
factor at \(5\); there are no cubic elliptic
relations at either level because \(9\mid N\);
the parabolic conditions lift with residue \(1\)
at \(5\).  The matrix maps preserve \(d\).
Thus \(d_+=2\alpha^*\) is an isomorphism on these
Shimura groups.

For a lower anti point \(Q\), the proved upper
case gives \(d_+Q=c+s\).  Absorb \(s=d_+s_0\)
with \(s_0\in\Sigma(N)[3](K)\).  We have
\[
 d_+(Q-s_0)=c,\qquad \tau c=-c,\qquad w_5c=c.
\]
It remains to descend this cusp class.
Let \(L_N\) be the free \(\Z_3\)-module on
\(K\)-closed cusps.  Label the two upper packets
by their \(\alpha\)-images.  The widths and the
numerator permutation give
\begin{equation}\label{tern:five-packets}
 \alpha^*v=(5v,v),\qquad
 \beta^*v=(\tau v,5\tau v),\qquad
 w_5(U,V)=(\tau V,\tau U).
\end{equation}
To check the permutation, the cusp \(a/(5d)\)
at the lower level is equivalent to a cusp
\(a'/d\) with \(a'=5a\pmod{\gcd(d,N/d)}\).
The other degeneracy sends \(a/d\) to \(5a/d\).
Pullback uses the inverse permutation on one
packet.  On \(K\)-closed cusp orbits, the
cyclotomic permutation of exponent \(5\) is
exactly \(\tau=\tau^{-1}\): all its other
cyclotomic coordinates lie in the subgroup
fixing \(K\).

On the anti block, \eqref{tern:five-packets}
therefore gives
\begin{equation}\label{tern:five-coefficients}
 d_+v=4(v,-v),\qquad
 d_-v=6(v,v),\qquad w_5(U,V)=(-V,-U).
\end{equation}
Apply the commuting projectors
\((1-\tau)/2\) and \((1+w_5)/2\) to a degree-zero cusp representative of \(c\).
It now lies in precisely the block \(4(v,-v)\).
An anti divisor \(v\) has degree zero, because
degree is conjugation invariant and \(2\) is
a unit.  Division by \(4\) in the finite
class group, followed by reduction modulo
its exponent of the coefficients in the
degree-zero basis \(c-(\deg c)\infty\), \(c\ne\infty\),
of \(K\)-closed cusps, produces an integral
lower \(K\)-cusp divisor of degree zero
with class \(c_0\) and \(d_+c_0=c\).
Injectivity gives \(Q=s_0+c_0\), as required.
\end{proof}

\begin{corollary}\label{tern:K-nine}
Equation \eqref{tern:full-K-statement} holds for \(n=2\).
\end{corollary}
\begin{proof}
Decompose a finite \(3\)-primary point by
\((1\pm\tau)/2\).  Proposition~\ref{tern:rational-nine}
treats its rational part and Proposition
\ref{tern:anti-nine} treats its anti part.
The reverse inclusion follows from
Manin--Drinfeld and the definition of \(\Sigma\).
\end{proof}

\subsection{Rational unit norms}

For a curve \(X_0(L)\), let \(\mathcal U_L(F)\) be
the group of \(F\)-rational functions with divisors
supported on cusps; constants are included.
For this subsection put
\[
 N=3^rM,\quad L=3^{r-1}M,\quad r\geq2,\quad 3\nmid M,
 \qquad
 \beta:X_0(N)\to X_0(L),\quad z\mapsto3z.
\]

\begin{proposition}\label{tern:rational-norm}
For every such \(N\),
\begin{equation}\label{tern:rational-unit-norm}
 \mathcal U_L(\Q)\cap\Nm_\beta\Q(X_0(N))^*
                =\Nm_\beta\mathcal U_N(\Q).
\end{equation}
\end{proposition}
\begin{proof}
Write \(E(x)=\prod_{m\geq1}(1-x^m)\).
The integral eta-product theorem
\cite[Theorem 7, Corollary 8, Lemmas 15--19]{RouseWebb}
implies that every rational modular unit is a
rational constant times an eta product with
integer exponents.  To apply it, multiply the
unit by a power of \(\Delta\) to remove all cusp
poles, clear its bounded denominators, and undo
that power after applying the theorem.
Thus
\begin{equation}\label{tern:rational-eta}
 u=c\prod_{\substack{d\mid M\\0\leq i\leq r-1}}
          \eta(3^id z)^{b_{i,d}},\qquad b_{i,d}\in\Z.
\end{equation}
The weight-zero eta lattice consists
of
\begin{equation}\label{tern:eta-lattice}
 \begin{gathered}
 \sum b_{i,d}=0,\qquad
 \sum 3^id\,b_{i,d}\equiv0\pmod{24},\\
 \sum \frac{L}{3^id}\,b_{i,d}\equiv0\pmod{24},\qquad
 \sum v_\ell(3^id)b_{i,d}\equiv0\pmod2
       \quad\text{for every prime }\ell.
 \end{gathered}
\end{equation}
These are the two eta multiplier congruences
and the trivial square character.  They also
fix all character conditions in the source
lattice below.

To complete the modular cover at a vertical valuation, let
\[
 R=\widehat{(\Z_3[[q]])_{(3)}},\qquad
 F=\operatorname{Frac}(R),\qquad t^3=q,\qquad S=R[t].
\]
The polynomial \(T^3-q\) has irreducible reduction
over \(\F_3((q))\).  The ring \(S\) is a DVR
with uniformizer \(3\), residue field
\(\F_3((t))\), and residue degree \(3\).
It is the full integral closure of \(R\).
The function-field identity
\(\Q(X_0(m))=\Q(j(z),j(mz))\), together with
grouping series by exponents modulo \(3\),
embeds the upper field into \(F(t)\), compatibly
with \(\beta:q=t^3\).  The coefficient of \(t^2\)
in the basis expansion of \(j(t)\) contains
\(q^{-1}\) and only nonnegative additional
powers of \(q\), so \(j(t)\notin F\).
The modular cover has degree \(3\), so its base change is
\(F(t)/F\), and its function norms become determinant norms there.

The trace of \(S\) is contained in \(3R\).
If a norm \(W\) lies in \(1+3R\), its witness
has valuation zero, because the norm multiplies
vertical valuations by \(3\).  Its residue
has cube \(1\), so it is \(1\).  Write the
witness as \(1+3z\); determinant expansion gives
\begin{equation}\label{tern:vertical-nine}
 W=\Nm(1+3z)\equiv1+3\Tr z\equiv1\pmod9.
\end{equation}

Let \(A_\infty=\sum 3^id\,b_{i,d}/24\).
At the totally ramified rational cusp,
\(q=t^3\), a function norm with order \(A_\infty\)
has leading coefficient \(a^3\), \(a\in\Q^*\).
Divide \(u\) by this constant norm once.
All products in the remainder of the proof
are leading-normalized.
For each \(d\mid M\), put \(B_d=\sum_i3^i b_{i,d}\)
and form the local element
\[
 V(t)=t^{A_\infty}\prod_{d\mid M}E(t^d)^{B_d}\in F(t).
\]
The Euler norm identities are
\begin{equation}\label{tern:Euler-norm}
 \Nm E(t^d)=\frac{E(q^d)^4}{E(q^{3d})}\quad(3\nmid d),
 \qquad
 \Nm E(t^{3m})=E(q^m)^3,\qquad \Nm t=q.
\end{equation}
They follow by multiplying the three factors
at \(t,\zeta t,\zeta^2t\), separating the
Euler factors with index divisible by \(3\).
The exponent vector of \(W=u/\Nm V\) is
\[
 b'_{0,d}=b_{0,d}-4B_d,\qquad
 b'_{1,d}=b_{1,d}+B_d,\qquad
 b'_{i,d}=b_{i,d}\ (i\geq2),
 \qquad \sum_i3^ib'_{i,d}=0.
\]
Hence
\[
 W=\prod_{d,i\geq0}
   \left(\frac{E(q^{3^id})^3}{E(q^{3^{i+1}d})}\right)^{c_{i,d}},
 \qquad
 c_{i,d}=-\sum_{j>i}3^{j-i-1}b'_{j,d}.
\]
Each parenthesis is \(1\pmod3\), so
\eqref{tern:vertical-nine} applies.  For
\(R_m=E(q^m)^3/E(q^{3m})\), the series
\((R_m-1)/3\pmod3\) starts with \(-q^m\).
Choosing the least index with a nonzero
coefficient shows that every \(c_{i,d}\)
is divisible by \(3\).  This proves exactly
\begin{equation}\label{tern:raw-rational}
 b_{0,d}+b_{1,d}\equiv0\pmod3,\qquad
 b_{i,d}\equiv0\pmod3\quad(i\geq2).
\end{equation}
Coefficient divisibility follows from vertical
divisibility because
\(9R\cap\Z_3[[q]]=9\Z_3[[q]]\).

The norm map on eta exponents is the full stencil
\begin{equation}\label{tern:eta-stencil}
 b_0=4a_0+3a_1,\qquad
 b_1=-a_0+3a_2,\qquad
 b_i=3a_{i+1}\quad(i\geq2)
\end{equation}
on each axis \(d\).  An integral solution is
\begin{equation}\label{tern:eta-preimage}
 a_{0,d}=-b_{1,d},\quad
 a_{1,d}=(b_{0,d}+4b_{1,d})/3,\quad
 a_{2,d}=0,\quad a_{i+1,d}=b_{i,d}/3.
\end{equation}
All integral solutions add
\(z_d(3,-4,1,0,\ldots)\).
The source weight is one third of the target
weight; the infinity sum is unchanged.
For \(\ell\ne3\), the target character moment
is three times the source moment.  For
\(\ell=3\),
\[
 \sum i b_{i,d}
 =3\sum j a_{j,d}-3\sum a_{j,d}+2a_{0,d}.
\]
Thus every parity condition in
\eqref{tern:eta-lattice} passes to the source.
The kernel vector changes the last moment
by \(-2z_d\).  Only the reciprocal sum remains.

Set
\[
 F_0=\sum_{i,d}\frac{L}{3^id}b_{i,d}=24t_0,\qquad
 W_0=\sum_d(M/d)b_{1,d},\qquad
 T_0=\sum_{j,d}\frac{N}{3^jd}a_{j,d}.
\]
Substitution in \eqref{tern:eta-preimage} gives
the integer identity
\begin{equation}\label{tern:reciprocal-identity}
 3T_0=F_0-16\cdot3^{r-2}W_0,
 \qquad
 \Delta T_0=16\cdot3^{r-2}\sum_d(M/d)z_d.
\end{equation}
It already gives \(8\mid T_0\).  If \(r=2\),
the kernel at \(d=M\) changes \(T_0\) by \(16\);
choose it to make \(3\mid T_0\).
If \(r\geq3\), the target infinity congruence
and \eqref{tern:raw-rational} imply
\[
 \sum_d(M/d)b_{0,d}\equiv0\pmod3,\qquad W_0\equiv0\pmod3.
\]
Since \(d^{-1}\equiv d\pmod3\), the first
follows by reducing the infinity sum.
Equation \eqref{tern:reciprocal-identity} now
shows that the exact extra condition is
\begin{equation}\label{tern:extra-rational}
 3\mid t_0,\quad\text{equivalently }72\mid F_0.
\end{equation}

The norm condition at the cusp \(1/3\) gives
\eqref{tern:extra-rational}.
On the lower curve put
\[
 g=\frac{\eta(3z)^{12}}{\eta(z)^{12}},
 \qquad
 h=\frac{\eta(9z)^4}{\eta(3z)^4}
 \quad\text{on the upper curve}.
\]
The two eta sums and the character moment show
that \(g\) is a level-three unit and \(h\) a level-twenty-seven unit.
They satisfy \(h^3=\beta^*g\).
Since \(\ord_\infty(g)=1\), degree \(3\)
proves the field identity
\begin{equation}\label{tern:actual-Kummer}
 \Q(X_0(N))=\Q(X_0(L))(\sqrt[3]{g})
 \qquad(r\geq3).
\end{equation}

Write \(L=3^sM\), \(s=r-1\geq2\), and take
the cusp \(1/3\), of width \(w=3^{s-2}M\)
and residue field \(K\).  If \(q_c\) is
its analytic width parameter, the true
\(K\)-parameter is
\(z_c=\zeta_{3w}q_c\).
This parameter follows from the Tate construction.
In the chart for
\(\begin{pmatrix}1&0\\3&1\end{pmatrix}\),
write \(q_E=q_c^w\) for the elliptic
Tate period and use the cyclic subgroup
represented by
\(z=\zeta_Lq_E^{3/L}\).
Its multiplicative order-three subgroup
is \(\mu_3\), and the quotient marking
is represented by
\[
 z^3=\zeta_{L/3}q_E^{9/L}
      =\zeta_{3w}q_c=z_c.
\]
Conversely \(q_E=\zeta^{-1}z_c^w\);
the quotient marking and its inverse
image give the cyclic level structure
over \(K[[z_c]]\).  Its width is
\(w\), so \(z_c\) is a
uniformizer of this cusp.
The eta transformation gives \(g\) analytic
leading coefficient \(1\) and order \(w\).
Its class in the completed cusp field is
\begin{equation}\label{tern:cusp-Kummer-class}
 g=\zeta^{-1}z_c^w\pmod{\bigl(K((z_c))^*\bigr)^3}.
\end{equation}
The remaining factor has a unique cube root with constant
term \(1\) in \(K[[z_c]]\).
Put \(B_0=\sum_d(M/d)b_{0,d}\); it is divisible
by \(3\).  The cusp-order formula gives
\begin{equation}\label{tern:cusp-three-order}
 \ord_{1/3}(u)=t_0-3^{s-3}B_0.
\end{equation}
For \(s\geq3\), \eqref{tern:cusp-Kummer-class}
is an unramified extension of the cusp
valuation with residue extension
\(K(\zeta_9)/K\), of degree \(3\).
The order of a norm is divisible by \(3\).
Equation \eqref{tern:cusp-three-order} yields
\eqref{tern:extra-rational}.

For \(s=2\), put
\[
 v=\ord_{1/3}(u)=t_0-B_0/3.
\]
In the parameter \(z_c\), write
\[
 g=g_cz_c^M(1+O(z_c)),\qquad g_c=\zeta^{-1},
 \qquad
 u=u_cz_c^v(1+O(z_c)),\qquad u_c\in K^*.
\]
The cusp is ramified, and its norm condition depends on these
leading coefficients.  Define
\[
 \epsilon_d=\begin{cases}1&d\equiv1\pmod3,\\-1&d\equiv-1\pmod3,\end{cases}
 \quad
 E_0=\sum_d\epsilon_d b_{0,d},\quad
 J=\sum_d b_{2,d}/3.
\]
Here \(\epsilon_d\) is defined for every integer \(d\) prime to \(3\).
For a positive integer \(\delta\), set
\[
 g_\delta=\gcd(\delta,3),\qquad
 A=\delta/g_\delta,\qquad C=3/g_\delta.
\]
Choose integers \(B,D\) with \(AD-BC=1\), and set
\[
 \gamma_\delta=\begin{pmatrix}A&B\\C&D\end{pmatrix}.
\]
The change of coordinate
\[
 w_\delta=\frac{g_\delta^2}{\delta}z-\frac{Bg_\delta}{\delta}
\]
satisfies
\[
 Cw_\delta+D=\frac{g_\delta}{\delta}(3z+1),
 \qquad
 \delta\frac{z}{3z+1}=\gamma_\delta w_\delta.
\]
For \(C>0\), the eta transformation law is
\[
 \eta(\gamma_\delta w_\delta)=
 \exp\!\left(2\pi i\left[
   \frac{A+D}{24C}-\frac{s(D,C)}2-\frac18\right]\right)
 (Cw_\delta+D)^{1/2}\eta(w_\delta),
\]
where
\[
 s(D,C)=\sum_{a=1}^{C-1}
       \left(\!\left(\frac aC\right)\!\right)
       \left(\!\left(\frac{Da}C\right)\!\right),
 \qquad
 ((x))=
 \begin{cases}
 x-\lfloor x\rfloor-\frac12,&x\notin\Z,\\
 0,&x\in\Z.
 \end{cases}
\]
The square-root factor contributes the positive amplitude
\((g_\delta/\delta)^{1/2}\).
The leading exponential of \(\eta(w_\delta)\) contributes
\(-Bg_\delta/(24\delta)\).  Thus the leading phase of
\(\eta(\delta z)\) at the cusp, in units of \(2\pi i\), is
\[
 \frac{A+D}{24C}-\frac{s(D,C)}2-\frac18
                         -\frac{Bg_\delta}{24\delta}.
\]
If \(3\nmid\delta\), take \(D\in\{1,2\}\) inverse to \(\delta\)
modulo \(3\), and \(B=(\delta D-1)/3\).
The two terms \(D/72\) cancel.  Since
\[
 s(1,3)=(-1/6)^2+(1/6)^2=1/18,\qquad
 s(2,3)=2(-1/6)(1/6)=-1/18,
\]
the remaining Dedekind term is \(-\epsilon_\delta/36\).
If \(3\mid\delta\), take \(C=1\), \(D=0\), and \(B=-1\);
the Dedekind sum is empty and equals zero.
The resulting two phases are
\begin{equation}\label{tern:shallow-phase}
 \phi(3,\delta)=
 \begin{cases}
 \displaystyle\frac{\delta}{72}+\frac1{72\delta}
                 -\frac{\epsilon_\delta}{36}-\frac18,
                                      &3\nmid\delta,\\[4pt]
 \displaystyle\frac{\delta}{72}+\frac1{8\delta}-\frac18,
                                      &3\mid\delta.
 \end{cases}
\end{equation}
Summing \eqref{tern:shallow-phase},
using weight zero, and replacing \(q_c\)
by \(z_c\), subtracts \(v/(3M)\)
from the phase.  The reciprocal terms
cancel exactly because
\[
 \frac{v}{3M}
   =\frac1{72}\sum_d\frac{b_{0,d}}d
        +\frac18\sum_{\substack{i\geq1\\d\mid M}}
                          \frac{b_{i,d}}{3^id}.
\]
The remaining phase is \(A_\infty/3-E_0/36\).
At a prime \(\ell\ne3\), the amplitude
exponent is \(-\frac12\sum v_\ell(d)b_{i,d}\).
The raw conditions make this sum divisible
by \(3\), and the character condition
makes it even, so this amplitude is a
rational cube.  The amplitude at \(3\)
is \(3^{-3J/2}\).
Thus
\begin{equation}\label{tern:shallow-leading}
 u_c\equiv
 \exp\!\bigl(2\pi i(A_\infty/3-E_0/36)\bigr)\,3^{-3J/2}
 \pmod{\Q^{*3}}.
\end{equation}

The unit \(g/(g_cz_c^M)\) has constant term \(1\), so its
binomial series gives a cube root in \(K[[z_c]]\).
After dividing the Kummer generator by that root, the local
extension has equation
\[
 t^3=g_cz_c^M.
\]
Choose integers \(A,B\) with \(AM+3B=1\), and put
\[
 s_c=t^Az_c^B.
\]
Then
\[
 s_c^3=g_c^Az_c,\qquad
 \Nm(s_c)=(g_cz_c^M)^Az_c^{3B}=g_c^Az_c.
\]
The polynomial \(X^3-g_c^Az_c\) is Eisenstein over \(K[[z_c]]\).
Thus the extension is totally ramified of degree \(3\),
with uniformizer \(s_c\) and residue field \(K\).
The norm preserves normalized valuations, since the residue
degree is one.  If an upper function has norm \(u\), its leading term
is \(b s_c^v\), with \(b\in K^*\); the norm of its remaining
unit has constant term \(1\).  Hence
\[
 u_c=g_c^{Av}b^3,\qquad
 \frac{g_c^v}{u_c^M}
   =g_c^{v(1-AM)}b^{-3M}
   =\bigl(g_c^{Bv}b^{-M}\bigr)^3.
\]
In particular \(g_c^v/u_c^M\) is a cube in \(K\).
With \(\sqrt{-3}=\zeta-\zeta^2\), one has
\((\sqrt{-3})^{3MJ}=\zeta_{36}^{27MJ}3^{3MJ/2}\).
Equation \eqref{tern:shallow-leading} therefore gives
\[
 \frac{g_c^v}{u_c^M}\equiv
   (\sqrt{-3})^{3MJ}\zeta_{36}^{\,A_0}\pmod{\Q^{*3}},
\]
where
\begin{equation}\label{tern:shallow-root}
 A_0=-12v-12MA_\infty+ME_0-27MJ.
\end{equation}
The root \(\zeta_{36}^{A_0}\) lies in \(K\), so \(6\mid A_0\);
it is a cube in \(K\) exactly when
\(18\mid A_0\), since the roots of unity
in \(K\) are \(\mu_6\).
Put
\[
 R_0=A_0+12t_0
      =4B_0-12MA_\infty+ME_0-27MJ.
\]
Reducing in \(\Z_{(3)}\), using
\(b_{1,d}\equiv-b_{0,d}\pmod3\), gives
\[
 R_0/M\equiv
 \sum_d(4d^{-1}+d+\epsilon_d)b_{0,d}\pmod9.
\]
The residues are
\[
 \begin{array}{c|rrrrrr}
 d\bmod9&1&2&4&5&7&8\\ \hline
 d^{-1}\bmod9&1&5&7&2&4&8\\
 \epsilon_d&1&-1&1&-1&1&-1\\
 4d^{-1}+d+\epsilon_d\bmod9&6&3&6&3&6&3
 \end{array}
\]
Thus \(R_0/M\equiv6E_0\pmod9\).
The infinity sum gives \(E_0\equiv0\pmod3\),
so \(9\mid R_0\).  Also \(6\mid R_0\),
hence \(18\mid R_0\).  The norm condition
\(18\mid A_0\) now implies \(3\mid t_0\).
This proves \eqref{tern:extra-rational}
when \(s=2\).

We can therefore choose the integral source
vector \eqref{tern:eta-preimage}, with its
kernel correction, to satisfy every condition
\eqref{tern:eta-lattice}.  The corresponding
source unit has norm \(u\): the
Euler exponents, infinity order, and leading
coefficient all agree.  Restoring the
initial constant norm proves
\eqref{tern:rational-unit-norm}.
\end{proof}

\subsection{Cyclotomic unit norms}

\begin{theorem}\label{tern:cyclotomic-norm}
For \(N=3^rM\), \(r\geq2\), \(3\nmid M\), and \(L=N/3\),
\begin{equation}\label{tern:K-unit-norm}
 \mathcal U_L(K)\cap\Nm_\beta K(X_0(N))^*
                     =\Nm_\beta\mathcal U_N(K).
\end{equation}
This equality includes constants.
\end{theorem}
\begin{proof}
For \(L=3^sM\), every leading-normalized
\(K\)-rational cusp unit has a unique expansion
\begin{equation}\label{tern:K-unit-presentation}
 u=q^A
   \prod_{\substack{e\mid M\\0\leq i\leq s}}
          E(q^{3^ie})^{b_{i,e}}
   \prod_{\substack{e\mid M\\0\leq j\leq s-2}}
          E(\zeta q^{3^je})^{d_{j,e}},
 \qquad b_{i,e},d_{j,e}\in\Z,
\end{equation}
where the second product is empty if \(s=1\).
Its eta weight is zero and
\begin{equation}\label{tern:K-unit-weight}
 \sum b_{i,e}+\sum d_{j,e}=0,\qquad
 24A=\sum3^ie\,b_{i,e}+\sum3^je\,d_{j,e}.
\end{equation}
These exponent vectors satisfy the modular multiplier conditions.

At a cusp \(a/c\),
\((a,c)=1\), of width \(w_c\), the exact eta
orders are
\begin{equation}\label{tern:shift-order-formula}
 \begin{split}
 \ord_{a/c}\eta(mz)
       &=\frac{w_c}{24m}\gcd(m,c)^2,\\
 \ord_{a/c}\eta(mz+k/3)
       &=\frac{w_c}{216m}\gcd(3ma+kc,3c)^2
                \qquad(k=1,2).
 \end{split}
\end{equation}
For the second equality, the transformed
integral matrix has determinant \(9m\);
factor the gcd of its first column and
apply the eta transformation law.  This
also proves the formula with arbitrary
tame powers in \(c\) and \(m\).

Over \(K\), a rational cusp orbit splits
into two exactly at the interior
three-heights \(1,\ldots,s-1\).  For
\[
 R_m(q)=\frac{E(\zeta q^m)}{E(\zeta^2q^m)},
 \qquad m=3^je,\quad 0\leq j\leq s-2,\quad e\mid M,
\]
the two orders in \eqref{tern:shift-order-formula}
differ only at height \(i=j+1\).
At that height, with \(c=3^{j+1}d\),
their first-column gcds are
\(3^{j+1}\gcd(e,d)\) and
\(3^{j+2}\gcd(e,d)\), in one order.
The difference of cusp orders is
\[
 \pm w_c\,3^{j-1}\frac{\gcd(e,d)^2}{e}.
\]
The sign factors as a row sign and a column
sign, determined by the residues of \(a,d,e\)
modulo \(3\).  Thus the anti-divisor matrix
is block diagonal by height, and each
block is an invertible row and column
rescaling of the matrix
\(\bigl(\gcd(e,d)^2\bigr)_{e,d\mid M}\).
Its invertibility for every \(M\) follows
from the exact incidence factorization
\begin{equation}\label{tern:gcd-factorization}
 \gcd(e,d)^2=\sum_{k\mid e,\ k\mid d}J_2(k),
 \qquad
 J_2(k)=k^2\prod_{\ell\mid k}(1-\ell^{-2})>0.
\end{equation}
The incidence matrix of divisibility is
triangular with diagonal entries \(1\).
The ordinary eta matrix is an invertible
row and column rescaling of the same
gcd-square matrix on all divisors of \(L\).
Consequently ordinary etas and the shifts
span all \(K\)-rational cusp divisors over
\(\Q\); degree zero gives weight zero.

Conjugation by \(z\mapsto mz+1/3\) gives the matrix
\eqref{tern:shift-conjugation}, with \(N=L\).
It is integral when \(9m\mid L\), since the diagonal entries
of a matrix in \(\Gamma_0(L)\) agree modulo \(3\).
Its eta multiplier has
finite order.  Clear the rational
exponents and these multipliers.
Comparison of divisors on
the proper curve gives an equality
\(u^a=F\) after leading normalization,
where \(F\) is an integral product of
ordinary and shifted Euler factors.
The normalized \(u\) has bounded
denominators: multiplying by a power
of \(\Delta\) gives a holomorphic
congruence form with coefficients in
a number field.  At any finite place
of \(K\), the Gauss valuation is
multiplicative on such bounded series.
Since \(F\) has constant term \(1\)
and integral coefficients, it has
Gauss valuation zero, and so does
the normalized \(u\).  Its coefficients
are integral at every place.

Write \(b_m=b_{i,e}\) for \(m=3^ie\), and \(d_m=d_{j,e}\)
for \(m=3^je\), taking missing entries to be zero.
Order these indices \(m\) increasingly.
After removing the factors already
determined, the first coefficient at
\(q^m\) is \(-b_m-\zeta d_m\), with
the original exponents rational.
The equality \(\OO_K=\Z+\Z\zeta\)
forces both coefficients to be
integers.  Induction proves
\eqref{tern:K-unit-presentation} and
its uniqueness.

If \(u\) is a function norm,
its infinity leading coefficient is
\(a^3\), \(a\in K^*\), because
\(q=t^3\) at the rational fixed cusp
and \(\Nm t=q\).  Divide by the
norm of this constant.  Henceforth
every expression has leading coefficient
\(1\).

Put
\[
 \lambda=\zeta-1,\qquad
 R=\widehat{(\OO_{K,\lambda}[[q]])_{(\lambda)}},\qquad
 F=\operatorname{Frac}(R).
\]
As in the rational proof, the cover becomes
the extension \(t^3=q\), with integral
closure \(S=R[t]\).  Its residue
extension is purely inseparable of
degree \(3\), and \(\Tr(S)\subset3R\).
For \(z\in S\), the second elementary
symmetric function satisfies
\[
 2e_2(z)=\Tr(z)^2-\Tr(z^2),
\]
so \(e_2(z)\in3R\).  Therefore
\begin{equation}\label{tern:lambda-three-norm}
 \Nm(1+\lambda z)
 =1+\lambda\Tr z+\lambda^2e_2(z)+\lambda^3\Nm z
 \equiv1\pmod{\lambda^3}.
\end{equation}
If a norm is \(1\pmod\lambda\), its
witness has valuation zero and residue
whose cube is \(1\); the residue is
therefore \(1\), and
\eqref{tern:lambda-three-norm} applies.

Form the local expression
\[
 V(t)=t^A\prod_mE(t^m)^{b_m+d_m}\in F(t).
\]
Its norm agrees with \(u\) modulo
\(\lambda\).  Moreover, the rational series
\[
 \frac{\Nm V}{q^A\prod_mE(q^m)^{b_m+d_m}}
                    \equiv1\pmod3
\]
is also \(1\pmod{\lambda^2}\).
On the other hand,
\begin{equation}\label{tern:shift-first-coefficient}
 \frac{E(\zeta q^m)}{E(q^m)}
 \equiv1-\lambda\sum_{k\geq1}
                   \frac{kq^{mk}}{1-q^{mk}}\pmod{\lambda^2}.
\end{equation}
The series on the right starts with
\(-q^m\).  The least-index argument,
now applied to the coefficient of
\(\lambda\), gives
\begin{equation}\label{tern:raw-shift}
 d_{j,e}\equiv0\pmod3
                 \quad\text{for every }j,e.
\end{equation}
The local identity
\[
 \Nm E(\zeta t^{3m})=E(\zeta q^m)^3
\]
removes all shifted factors.  The
remaining rational Euler product is
still a local norm.  Remove its rational
canonical norm, as in the preceding
proof.  The quotient is \(1\pmod3\);
\eqref{tern:lambda-three-norm} makes it
\(1\pmod{\lambda^3}\).  Its coefficients
are rational, whose \(\lambda\)-valuations
are even, so it is actually \(1\pmod9\).
The calculation with \(E(q^m)^3/E(q^{3m})\) in the rational
proof gives
\begin{equation}\label{tern:raw-K-ordinary}
 b_{0,e}+b_{1,e}\equiv0\pmod3,\qquad
 b_{i,e}\equiv0\pmod3\quad(i\geq2).
\end{equation}
For a norm at the shallow level, put on \(X_0(9)\)
\[
 w=\left(\frac{\eta(z)}{\eta(9z)}\right)^3,\qquad
 a=3(\zeta-1),\quad b=3(\zeta^2-1),\quad
 \rho_0=\zeta-\zeta^2.
\]
The coordinate \(w\) has one simple pole
at \(\infty\) and one simple zero at
the cusp \(0\).  The level-three
function \(g\) in \eqref{tern:actual-Kummer}
has its only pole, of order \(3\), at
\(w=0\), and its remaining cusp orders
give a quadratic numerator.  Its
normalized expansion gives the exact
identity
\begin{equation}\label{tern:level-nine-coordinate}
 g=\frac{w^2+9w+27}{w^3}
    =\frac{(w-a)(w-b)}{w^3}.
\end{equation}
Indeed the Euler products give
\[
 w=q^{-1}-3+5q^2+O(q^5),\qquad
 g=q+12q^2+90q^3+O(q^4),
\]
and hence
\(gw^3=q^{-2}+3q^{-1}+9+O(q)\).
If its numerator is \(Aw^2+Bw+C\),
comparison gives \(A=1\),
\(-6A+B=3\), and \(9A-3B+C=9\).
Thus \(B=9\), \(C=27\);
the pole and degree constraints
exclude further terms.

On \(X_0(27)\), put \(W=\beta^*w\),
\(x_{27}=Wh\), and \(Y=2W+9\), with \(h\)
as in \eqref{tern:actual-Kummer}.
Then
\begin{equation}\label{tern:norm-elliptic-curve}
 x_{27}^3=(W-a)(W-b),\qquad Y^2=4x_{27}^3-27.
\end{equation}
Its six cusps are exactly
\[
 \infty,\quad P_a=(0,3\rho_0),\quad
 P_b=(0,-3\rho_0),\quad
 Q_k=(3\zeta^k,9)\quad(k=0,1,2).
\]
Indeed the three cusps \(W=\infty,a,b\)
are ramified, and \(W=0\) has precisely
the three displayed preimages.  Define
\begin{equation}\label{tern:explicit-norm-witness}
 f=\frac{2(x_{27}-3)}
          {Y-3\rho_0-2(\zeta^2-1)x_{27}}.
\end{equation}
The vertical line \(x_{27}=3\) meets the
cubic at \(Q_0,-Q_0\); the denominator
line meets it at \(P_a,Q_1,-Q_0\).
All three intersections of the latter
line are simple, as follows by
substitution in \eqref{tern:norm-elliptic-curve}.
The common point \(-Q_0\) cancels, and
the pole orders of a line and a vertical
line at infinity give
\[
 \Div(f)=Q_0+\infty-Q_1-P_a.
\]
Thus \(f\) is a cusp unit.
Multiplying over the three translates
\(x_{27},\zeta x_{27},\zeta^2x_{27}\) gives
\begin{equation}\label{tern:explicit-three-norms}
 \begin{split}
 \Nm(x_{27}-3)&=x_{27}^3-27=W(W+9),\\
 \Nm\bigl(Y-3\rho_0-2(\zeta^2-1)x_{27}\bigr)
   &=(Y-3\rho_0)^3-8(\zeta^2-1)^3x_{27}^3\\
   &=8(W-a)W(W+9),\\
 \Nm(f)&=(W-a)^{-1}.
 \end{split}
\end{equation}
In the first two equations use
\(x_{27}^3=W^2+9W+27\) and \(Y=2W+9\);
these polynomial identities hold
modulo \(\zeta^2+\zeta+1\).
Conjugation and division show that
\[
 U=\frac{w-a}{w-b}
\]
is a cusp-unit norm.

The orders from \eqref{tern:shift-order-formula}
show that \(R_1^3\) has order \(0\)
at \(0,\infty\) and orders \(-1,+1\)
at \(1/3,2/3\), respectively.  Its
eta multiplier is finite.  The group
\(\Gamma_0(9)/\{\pm1\}\) is torsion
free of genus zero and is generated
by cusp parabolics; these integral
orders make that multiplier trivial.
The eta phase gives \(w(1/3)=b\),
\(w(2/3)=a\).  Thus the divisors of
\(U\) and \(R_1^3\) agree; their
leading coefficient is \(1\).  The
coefficient of \(q\) is
\(-3(\zeta-\zeta^2)\) on both sides,
also fixing the orientation.  Hence
\[
 U=R_1^3.
\]
For each \(e\mid M\), pull back by
\(z\mapsto ez\).  This gives a
degree-three base change because
\(\ord_\infty g(ez)=e\) is prime
to \(3\); its cube root lies on the
upper modular curve.  Therefore
\(U_e=R_e^3\) is a cusp-unit
norm at every tame axis.  The Euler
identity
\[
 E(q^e)E(\zeta q^e)E(\zeta^2q^e)
       =E(q^{3e})^4/E(q^{9e})
\]
gives its mixed exponent vector
\begin{equation}\label{tern:basic-shift-norm}
 U_e=E(q^e)^3E(q^{3e})^{-12}
                  E(q^{9e})^3E(\zeta q^e)^6.
\end{equation}
Its shifted exponent in this basis
is \(6\).

Now let \(r=3\), so the lower level
is \(9M\).  Write \(d_e=d_{0,e}\).
By \eqref{tern:raw-shift}, \(d_e/3\)
is integral.  Set
\begin{equation}\label{tern:shallow-K-recovery}
 v=u^2\prod_{e\mid M}U_e^{-d_e/3}.
\end{equation}
Every factor is a \(K\)-unit and a \(K\)-function norm.
The shifted exponent is
\(2d_e-6d_e/3=0\).  The remaining
ordinary exponents are exactly
\[
 (\,2b_{0,e}-d_e,\quad
       2b_{1,e}+4d_e,\quad2b_{2,e}-d_e\,).
\]
Thus \(v\) has rational expansion
with leading coefficient \(1\), and
the \(q\)-expansion principle makes it
a rational cusp unit.  Choose
\(f_0\in K(X_0(N))^*\) with \(\Nm_\beta f_0=v\).
The rational function \(f_0\tau(f_0)\)
has rational norm \(v^2\).
Proposition~\ref{tern:rational-norm}
gives \(H\in\mathcal U_N(\Q)\) with
\(\Nm H=v^2\).  Consequently
\[
 \Nm\frac{H^2}{\beta^*v}=v^{4-3}=v.
\]
Combining this witness with the
witnesses for \eqref{tern:basic-shift-norm}
in \eqref{tern:shallow-K-recovery}
gives \(G\in\mathcal U_N(K)\) with
\(\Nm G=u^2\).  Finally
\begin{equation}\label{tern:four-minus-three}
 \Nm\frac{G^2}{\beta^*u}=u^{4-3}=u.
\end{equation}
This proves the case \(r=3\).  For \(r=2\) there are
no shifted indices.  The normalized
unit is already rational, and the
same constant-field norm and
\(4-3\) argument proves the result.

It remains to treat \(s=r-1\geq3\).
The multiplier
of \(\eta^8\) is the cubic character
\(\chi\) of \(\SL_2(\Z)\) with
\(\chi(T_0)=\zeta\), \(\chi(S_0)=1\).
It factors through \(\SL_2(\F_3)\).
For a matrix \(\begin{pmatrix}a&b\\c&d\end{pmatrix}\)
over \(\F_3\), its exponent is
\begin{equation}\label{tern:eta-eight-character}
 \chi_{\rm exp}(a,b,c,d)=
 \begin{cases}
 ab,&c=0,\\
 (a+d)/c,&c\ne0.
 \end{cases}
\end{equation}
Indeed, when \(c=0\), the matrix is
\(\operatorname{diag}(a,a^{-1})T_0^{b/a}\);
the diagonal matrix is \(\pm I\).
When \(c\ne0\), its Bruhat decomposition
is
\[
 T_0^{a/c}\operatorname{diag}(c^{-1},c)S_0 T_0^{d/c}.
\]
This proves \eqref{tern:eta-eight-character} for all
\(24\) matrices of \(\SL_2(\F_3)\).

Let \(\gamma=\begin{pmatrix}a&b\\Nu&d\end{pmatrix}
\in\Gamma_0(N)\) and \(k=(d-a)/3\).
Conjugation by \(z\mapsto mz+1/3\)
gives the integral determinant-one
matrix
\begin{equation}\label{tern:shift-conjugation}
 \begin{pmatrix}
 a+Nu/(3m)&mb+(d-a)/3-Nu/(9m)\\
 Nu/m&d-Nu/(3m)
 \end{pmatrix}.
\end{equation}
Its automorphy factor for \(\eta^8\)
is exactly \((Nu z+d)^4\).
For \(m=3^je\), \(j\leq r-2\),
equation \eqref{tern:eta-eight-character}
gives exponent
\[
 a\bigl[3^je\,b+k-3^{r-j-2}(M/e)u\bigr].
\]
The ordinary factors contribute
\(aeb\) at height \(0\),
\(-a(M/e)u\) at height \(r\),
and \(0\) at the other heights.
Thus a weight-zero source product
with ordinary exponents \(a_{j,e}\)
and shifted exponents \(c_{j,e}\)
has an eighth power with total
multiplier
\[
 a(bA_0-uB_0+kC_0)\pmod3,
\]
where
\begin{equation}\label{tern:three-multiplier-conditions}
 A_0=\sum_e e(a_{0,e}+c_{0,e}),\quad
 B_0=\sum_e(M/e)(a_{r,e}+c_{r-2,e}),\quad
 C_0=\sum_{j,e}c_{j,e}.
\end{equation}
It suffices to make all three sums
zero modulo \(3\).

The ordinary and shifted
norm stencil is obtained from
\eqref{tern:Euler-norm} and
\[
 \Nm E(\zeta t^m)=
 \begin{cases}
 E(q^m)^4/E(q^{3m}),&3\nmid m,\\
 E(\zeta q^{m/3})^3,&3\mid m.
 \end{cases}
\]
For the target vector in
\eqref{tern:K-unit-presentation},
an integral preimage is
\begin{equation}\label{tern:mixed-preimage}
 \begin{split}
 x_e:=a_{0,e}+c_{0,e}&=-b_{1,e}+3z_e,\\
 a_{1,e}&=(b_{0,e}-4x_e)/3,\\
 a_{2,e}&=(b_{1,e}+x_e)/3,\\
 a_{i+1,e}&=b_{i,e}/3\quad(i\geq2),\\
 c_{j+1,e}&=d_{j,e}/3,
 \end{split}
\end{equation}
with the \(c_{0,e}\) free.  The raw
congruences make every entry integral.
The source weight is one third of
the target weight, hence zero; its
infinity order equals the target
integer \(A\).  The infinity
condition and the raw congruences
give \(A_0=0\pmod3\).
Choose \(c_{0,M}\) to make
\(C_0=0\pmod3\), adjusting
\(a_{0,M}=x_M-c_{0,M}\).
The sole remaining condition is
\begin{equation}\label{tern:top-mixed-condition}
 \sum_{e\mid M}(M/e)
           (b_{s,e}+d_{s-2,e})\equiv0\pmod9.
\end{equation}

Let \(v_0,v_3\) be the orders
of \(u\) at the lower cusps \(0,1/3\).
Formula \eqref{tern:shift-order-formula}
gives
\begin{equation}\label{tern:mixed-cusp-difference}
 v_3-v_0=3^{s-3}\left[
       -\sum_e(M/e)b_{0,e}
       +\frac12\sum_e(M/e)(1-\epsilon_e)d_{0,e}\right].
\end{equation}
For the ordinary factors only height
\(0\) changes.  For a shifted factor,
the gcd of the first column of
\(\begin{pmatrix}3m+3&1\\9&3\end{pmatrix}\)
gives the same order as at \(0\)
when \(j\geq1\); at \(j=0\) it
also agrees if \(\epsilon_e=1\),
and increases by \(3^{s-3}M/e\)
if \(\epsilon_e=-1\).  This proves
\eqref{tern:mixed-cusp-difference}
term by term.  Its bracket is
divisible by \(3\), by
\eqref{tern:raw-shift},
\eqref{tern:raw-K-ordinary}, and
the infinity condition.
The cusp Kummer equation
\eqref{tern:cusp-Kummer-class} has
residue extension \(K(\zeta_9)/K\)
at \(s\geq3\).  The function-norm
hypothesis forces \(3\mid v_3\).
Hence \eqref{tern:mixed-cusp-difference}
gives \(3\mid v_0\).

Finally the exact reciprocal order is
\begin{equation}\label{tern:mixed-cusp-zero}
 24v_0=\sum_{i,e}\frac{L}{3^ie}b_{i,e}
             +\sum_{j,e}\frac{L}{9\cdot3^je}d_{j,e}.
\end{equation}
Modulo \(9\), every term except
the two top terms in
\eqref{tern:top-mixed-condition}
vanishes.  Since \(3\mid v_0\),
that condition follows.  All
three multipliers in
\eqref{tern:three-multiplier-conditions}
are now zero.

Let \(F_\eta\) be the leading-normalized
source eta expression supplied by
\eqref{tern:mixed-preimage}.  We
have proved that \(F_\eta^8\) is a
\(K\)-cusp unit.  Its norm
is \(u^8\), since the
Euler exponents, infinity order,
and leading coefficient agree.
The unit
\begin{equation}\label{tern:sixteen-minus-fifteen}
 \frac{F_\eta^{16}}{(\beta^*u)^5}
\end{equation}
has norm \(u^{16-15}=u\).
Restoring the initial
constant norm proves
\eqref{tern:K-unit-norm} at every
depth.
\end{proof}

\subsection{The cyclic quotients and integral model}

Return to \(N=3^nM\), \(n\geq3\), \(3\nmid M\).
Over \(K\), the adjacent maps
\[
 \alpha:X_0(N)\to X_0(N/3),\quad z\mapsto z,
 \qquad
 \beta:X_0(N)\to X_0(N/3),\quad z\mapsto3z
\]
are cyclic of degree \(3\).  We choose their generators
consistently with the matrices
\begin{equation}\label{tern:coordinate-decks}
 S=\begin{pmatrix}1&0\\-N/3&1\end{pmatrix},\qquad
 T=\begin{pmatrix}1&1/3\\0&1\end{pmatrix}.
\end{equation}
The induced actions on functions and divisor classes
are chosen so that taking a divisor commutes with the
action.  Replacing a generator by its inverse changes
none of the assertions below.  The generators commute,
have order \(3\), and satisfy
\[
 \tau S\tau=S^{-1},\qquad\tau T\tau=T^{-1}.
\]
Both adjacent lower curves have level divisible by
\(9\).  They have no elliptic stabilizer: \(d^2+1=0\)
has no solution modulo \(3\), and \(d^2+d+1=0\)
has none modulo \(9\).  Thus both coordinate covers
are unramified away from cusps.  At their rational
fixed cusps,
\begin{equation}\label{tern:ramified-base-cusps}
 \alpha^*(0)=3(0),\qquad\beta^*(\infty)=3(\infty),
\end{equation}
with no residue extension.  Put
\[
 D=(1-S)(1-T)=(S-1)(T-1).
\]
We will prove \(DQ=0\) for every
\(Q\in J_0(N)(K)[3^\infty]\).

\begin{proposition}\label{tern:balanced-integral}
Let \(Q\in J_0(N)(K)[3^\infty]\).  On an auxiliary
full-four fine curve at \(3\), the pullback of
\(DQ\), and every \(S^iT^jDQ\), extends to the
base change of the original unramified Picard
identity.  All these extensions have the same
special class.  That class lies in
\[
 \im\bigl(H^1(F,1+\mathcal J)\to\Pic(F)\bigr),
 \qquad \mathcal J^2=0,
\]
where \(F\) is the entire original special fiber
and \(\mathcal J\) is the ideal supported on the
two shallow components described below.
\end{proposition}
\begin{proof}
Choose a sufficiently large finite unramified
coefficient DVR \(R_0/\Z_3\), containing the
required prime-to-three marking roots and the
full-four pairing, and put \(k=R_0/3R_0\).
Let \(\mathscr X_0/R_0\)
be the regular compact fine model corresponding
to \(\Gamma_0(N)\cap\Gamma(4)\), on its chosen
connected component.  The cyclic moduli problem
with this representable étale auxiliary marking
is regular of dimension two by
\cite[6.6.1--6.6.2]{KM}; its compactification
is the normalization finite over the original
\(j\)-line \cite[8.6.2--8.6.3]{KM}.
The Tate charts are regular at the cusps.

A cyclic chain has the form
\[
 E_0\longrightarrow E_1\longrightarrow\cdots
                         \longrightarrow E_n.
\]
Forget its first and last arrows, retaining
\(E_1\to\cdots\to E_{n-1}\), and transport
the tame marking and full-four basis along
the first isogeny.  Correct the resulting
cubed pairing by the fixed inverse of \(3\)
modulo \(4\).  This gives a map to the fine
curve of depth \(n-2\).
It is finite.  Off the cusps, recovering
the two omitted arrows is a finite
representable three-isogeny problem
\cite[6.5.1]{KM}; imposing that their
composite is cyclic and has the prescribed
standard factors is a closed condition
in the product of these finite problems
\cite[\S6.7]{KM}.  At a cusp the
Tate parameters satisfy
\[
 q_{\rm lower}=\xi q_{\rm upper}^{\,e},
 \qquad e>0,
\]
over a finite coefficient extension.
The completed cusp rings are finite
normalizations of these Tate rings.
Thus the finite map extends to the same
compactifications.  Equivalently, each
special component maps by a nonconstant
Frobenius power of the middle ordinary
modulus, and the finite cusp charts
exclude any remaining positive-dimensional
fiber.

The compatible fine lifts are
\[
 S_4=\begin{pmatrix}1&0\\-4N/3&1\end{pmatrix},\qquad
 T_4=\begin{pmatrix}1&4/3\\0&1\end{pmatrix}.
\]
With \(A=\operatorname{diag}(3,1)\),
\begin{equation}\label{tern:fine-common-base}
 AS_4A^{-1}=\begin{pmatrix}1&0\\-4N/9&1\end{pmatrix},
 \qquad
 AT_4A^{-1}=\begin{pmatrix}1&4\\0&1\end{pmatrix}.
\end{equation}
Both matrices lie in the depth-\(n-2\)
fine group.  Their cubes lie in the
upper fine group.  For \(N=27m\),
their commutator is exactly
\begin{equation}\label{tern:fine-commutator}
 \begin{pmatrix}
 1+48m&-64m\\
 -1728m^2&1-48m+2304m^2
 \end{pmatrix},
\end{equation}
which also lies in that group.  The
index of the upper in the common lower
group is \(9\).  Hence the two commuting
order-three actions give precisely its
generic quotient.  Formula
\eqref{tern:fine-commutator} includes
\(n=3\).
For \(T_4\), the full-four cusp
parameter changes by \(q_4\mapsto\zeta q_4\).
For \(S_4\), the full-level Galois
rule conjugates its integral lower
unipotent matrix by a diagonal
cyclotomic matrix; modulo the descending
group only the exponent modulo \(3\)
matters.  These statements give
definition over \(K\) and inversion
by \(\tau\) for both fine actions,
including even \(M\).

Put \(R=R_0[\zeta]\), let
\(\mathscr X=\mathscr X_0\otimes R\),
and let \(\mathscr Y\) be its finite
normalization.  The preceding finite
common lower map identifies
\(\mathscr Y\) with the integral
closure of that lower model in the
upper generic field.  Both generic
deck transformations extend to
\(\mathscr Y\), over the common
lower model.  We will use their
actions there.

At a
supersingular point, the fine cyclic
local equations
\cite[13.4.7]{KM} give two outer
branches with initial linear terms
\(x,y\); they form a regular
parameter pair in the original
regular two-dimensional ring \(A_0\).
The multiplicities of the inner
types are
\(2\cdot3^{\min(a,n-a)-1}\), while
the two outer multiplicities are
\(1\).  Unique factorization in
\(A_0\) therefore gives
\[
 -3=u\,xyG^2.
\]
Absorb the unit \(u\) into \(x\).
For \(\lambda'=\sqrt{-3}=\zeta-\zeta^2\),
the original ramified ring and its
normalization are
\begin{equation}\label{tern:original-normalization}
 A=A_0[\lambda']/(\lambda'^2-xyG^2),
 \qquad
 B=A_0[w]/(w^2-xy),\qquad\lambda'=Gw.
\end{equation}
The ring \(B\) is normal.  The finite flat ring
\[
 C=A_0[a,b]/(a^2-x,b^2-y)
\]
has local dimension two and maximal
ideal generated by \(a,b\), hence is
regular at the relevant points.
The simultaneous sign involution
\((a,b)\mapsto(-a,-b)\) has invariant
ring \(A_0[ab]=B\); its order is a
unit.  Thus \(B\) is normal and,
being finite and generically
isomorphic to \(A\), is its
normalization.  Pulling a Weil
divisor to the factorial local
ring \(C\) and taking the norm
of a principalization proves
\(2\Cl(B)=0\).  Where only one
outer branch occurs, the
normalization is a regular
square-root parameter cover;
where neither occurs, it is
étale locally regular.
The normalized compact cusp
rings are regular cyclotomic
coefficient DVRs with one
formal parameter.  All local
Cartier obstructions on
\(\mathscr Y\) are therefore
killed by \(2\).

The generic odd-order bundle
representing the fine pullback
of \(Q\) extends to a line
bundle on \(\mathscr Y\).
Indeed, take the closure \(E\)
of a generic divisor
and let \(m=3^a\) kill its
generic class.  For some
rational function \(f_0\),
\[
 mE-\Div(f_0)=V_0
\]
is vertical.  In every local
class group,
\([E-V_0]=(1-m)[E]=0\),
because \(m\) is odd and the
class group is killed by \(2\).
Thus \(E-V_0\) is Cartier.

The conductor inclusions needed
below follow directly from
\eqref{tern:original-normalization}:
\begin{equation}\label{tern:conductor-inclusions}
 \lambda'B\subset A,\qquad
 (\lambda')^2B\subset\lambda'A.
\end{equation}
In fact
\(\lambda'(a_0+b_0w)=\lambda'a_0+Gxyb_0\).
The uniformizers \(\lambda'=-\zeta\lambda\)
and \(\lambda=\zeta-1\) differ
by a unit, so the same ideal
inclusions hold with \(\lambda\).

For a mixed ordinary type \((a,b)\), let \(a,b\ge1\) and
\(a+b=n\). Write \(x\) for the source Serre--Tate period.
In the standard coordinates for its extension of
\(\Q_3/\Z_3\) by \(\mu_{3^\infty}\), the subgroup has
connected part \(\mu_{3^a}\) and étale quotient of order \(3^b\).
Locally choose a generator with coordinates \((U,1/3^b)\),
and put \(y=U^{3^a}\). This is independent of the choice of
\(U\) modulo \(\mu_{3^a}\). The cyclicity equation is
\begin{equation}\label{tern:ordinary-cyclic}
 \Phi_3\!\left(
       y^{3^{b-1}}/x^{3^{a-1}}\right)=0,
 \qquad \Phi_3(U)=U^2+U+1
\end{equation}
in the ordinary marked
coordinates of
\cite[13.6.5--13.6.6]{KM}.
It gives \(y^{3^b}=x^{3^a}\). Quotienting by \(\mu_{3^a}\)
changes the standard period relation \((x,1)\) to
\((x^{3^a},1)\). The remaining quotient adds the relation
\((y,1/3^b)\). Multiplying the second coordinate by \(3^b\)
gives the relation \((y,1)\), so the target period is \(y\).
For \(b\ge2\), forgetting the last arrow on the generic fiber
replaces a cyclic generator by its triple. Taking the finite flat
closure gives
\[
 \alpha:(x,y)\longmapsto(x,y^3),\qquad
 S:(x,y)\longmapsto(x,\zeta y).
\]
For \(a\ge2\), forgetting the first arrow quotients by \(\mu_3\), so
\[
 \beta:(x,y)\longmapsto(x^3,y),\qquad
 T:(x,y)\longmapsto(\zeta x,y).
\]
These formulas describe the operations whose lower chart is mixed;
the outer cases are treated below.
If \(a\leq b\), its normalized
phase and parameter can be
written
\[
 \xi=y^{3^{b-a}}/x,\qquad t=y,
 \qquad \xi\text{ primitive of order }3^a.
\]
For \(d=b-a\geq0\), the
nonexceptional source operation
and target operation are,
respectively,
\[
 \begin{array}{c|c|c}
 &\text{source}&\text{target}\\ \hline
 d>0&(\xi,t)\mapsto(\zeta^{-1}\xi,t)
       &(\xi,t)\mapsto(\xi,\zeta t)\\
 d=0&(\xi,t)\mapsto(\zeta^{-1}\xi,t)
       &(\xi,t)\mapsto(\zeta\xi,\zeta t).
 \end{array}
\]
If \(a>b\), put instead
\(\xi=y/x^{3^{a-b}}\), \(t=x\).
Then the source changes
\((\xi,t)\) to \((\xi,\zeta t)\)
and the target changes it
to \((\zeta\xi,t)\).
When \(a,b\geq2\), every
displayed operation is the
identity modulo \(\lambda\)
on the full normalized ring,
including its nilpotent
quotient modulo \(\lambda\).
The reduction uses the fixed base-ring uniformizer
\(\lambda\) and retains the primitive
\(3^{\min(a,b)}\)-phase.

At \(a=1,b=n-1\), the two
shallow sheets and the outer
sheet are respectively
\begin{equation}\label{tern:three-sheets}
 x=\zeta^{-i}t^{3^{n-2}}\quad(i=1,2),
 \qquad x=t^{3^n}.
\end{equation}
The common middle period is
\(t^{3^{n-1}}\) in all three
cases: for the outer sheet
one deletes an étale end,
and for the shallow sheets
one deletes a multiplicative
end.  The exceptional deck
therefore cycles these three
sheets with \(t\) fixed.
The opposite deck acts on
each by the same
\(t\mapsto\zeta t\).
Since \(n-2\geq1\), this
preserves the displayed
source periods.  It also
agrees with commutation of
the two decks.  In particular
the outer sheet in
\eqref{tern:three-sheets}
is distinct from a shallow
formula with phase \(1\).
At the other end, \(a=n-1,b=1\), put \(t=x\).
The two shallow sheets and the outer sheet are
\[
 y=\zeta^it^{3^{n-2}}\quad(i=1,2),\qquad y=t^{3^n}.
\]
Their common lower target period is \(t^{3^{n-1}}\).
Here \(S\) cycles the three sheets with \(t\) fixed, and
\(T\) acts on each by \(t\mapsto\zeta t\).

Let \(C_0\) denote the
normalized coefficient algebra
at this end.  The normalized
three-sheet algebra is \(C_0^3\),
and the original order is
\begin{equation}\label{tern:three-sheet-order}
 C_0\ \oplus\
 \{(f_+,f_-)\in C_0^2:
                         f_+\equiv f_-\pmod\lambda\}.
\end{equation}
Evaluation of
\(C_0[\omega]/(\omega^2+\omega+1)\)
at \(\omega=\zeta,\zeta^2\)
proves this description.

For a unit \(g\) on the
normalized inverse image of
a common lower open, form
the exact product
\begin{equation}\label{tern:unit-double-difference}
 D(g)=\frac{g\,S(Tg)}{(Sg)(Tg)}.
\end{equation}
At a nonexceptional ordinary
primary, write \(Tg/g=1+\lambda b\).
Commutation and the fact that
\(S\) is the identity modulo
\(\lambda\) give
\(D(g)\in1+\lambda^2B\).
By \eqref{tern:conductor-inclusions}
this lies in \(1+\lambda A\).
The same holds for its inverse
and every deck translate.

At a three-sheet end, write
the good deck as
\(\sigma=1+\lambda\partial
\pmod{\lambda^2}\), and put
\[
 a_i=\frac{\partial\bar g_i}{\bar g_i},
       \qquad i=0,+,-.
\]
For any normalized unit, the first coefficients of
\eqref{tern:unit-double-difference}
are
\begin{equation}\label{tern:telescoping-triple}
 (v_0,v_+,v_-)
   =(a_+-a_0,\ a_--a_+,\ a_0-a_-).
\end{equation}
They sum to zero.  Every
coordinate of \(D(g)\) is
\(1\pmod\lambda\), so it and
its inverse belong to the
original order
\eqref{tern:three-sheet-order}.
To compute its original
special value, interpolate
the shallow pair as \(A+B\omega\).
Since
\(\zeta-\zeta^2=-\zeta\lambda\),
the coefficient of
\(\epsilon=\omega-1\) modulo
\(\lambda\) is \(v_--v_+\).
The coefficients for the
three cyclic translates are
\begin{equation}\label{tern:three-nil-coefficients}
 a_0+a_+-2a_-,
 \qquad -2a_0+a_++a_-,
 \qquad a_0-2a_++a_-.
\end{equation}
They are equal in characteristic
\(3\).  The good deck is the
identity on this residue
algebra.  Thus all nine
\(S^iT^jD(g)\) lie in the
original order and have the
same special value.  That
value is \(1+\epsilon c\), with \(c\) given by
\eqref{tern:three-nil-coefficients}.  At the other
end interchange \(S,T\).

These computations extend
through every complete
supersingular and cusp ring.
The ramified original base
change is a hypersurface
over the regular model,
hence is \(S_2\).
At every horizontal
height-one point, the
generic deck action makes
\eqref{tern:unit-double-difference}
and its inverse regular.
At every vertical height-one
point the preceding full
ordinary-ring calculation
does the same.
The intersection description
of an \(S_2\) ring inside
its total quotient ring
therefore puts all these
products and inverses in
the original ring.

Let \(F\) be the original special divisor, and let \(C_L,C_R\)
be the two reduced shallow prime components, each occurring
in \(F\) with multiplicity \(2\).
Set
\begin{equation}\label{tern:paired-nil-ideal}
 H=F-C_L-C_R,\qquad
 \mathcal J=I_H/I_F.
\end{equation}
Here \(I_H\) and \(I_F\) are the ideal sheaves of the effective
Cartier divisors \(H\) and \(F\).
Locally, if
\(F=G_0t_L^2t_R^2\), then
\(\mathcal J\) is generated
by \(G_0t_Lt_R\) modulo \(F\);
in particular \(\mathcal J^2=0\).
The special products above
are \(1\) on the outer and
deeper primaries and differ
from \(1\) by the indicated
first nilpotent on the two
shallow primaries.  Thus
\(D(g)-1\in\mathcal J\)
at every primary generic
point.  Both \(\OO_F\)
and \(\OO_F/\mathcal J=\OO_H\)
are effective Cartier-divisor
rings in a regular surface,
hence Cohen--Macaulay with
no embedded points.
Equality of the translated
special values, and membership
in \(\mathcal J\), consequently
extend over the whole
nonreduced fiber.

Finally choose frames for
the extended normalized
line bundle.  They can
be chosen on inverse
images of common lower
opens: at a lower stalk
the finite inverse algebra
is semilocal, every
invertible module is
free, and a generator
extends after shrinking.
Apply \(D\) to all its
transition units.  The
operation is multiplicative,
so it preserves cocycle
and change-of-frame
identities.  The proved
integrality gives a
line bundle on
\(\mathscr X\) whose
generic class is \(DQ\).
The same holds for all
deck translates.
Their special class lies
in \(H^1(F,1+\mathcal J)\);
since \(1+\mathcal J\)
is the additive coherent
sheaf \(\mathcal J\), its
image is connected and
lies in \(\Pic^0(F)\).
The generic degree is
zero.

The original curve
\(\mathscr X_0\) is
proper, flat, and regular
with connected geometric
generic fiber and a smooth
multiplicity-one cusp.
Its special multiplicities
therefore have gcd \(1\).
The original Picard
comparison of
\cite[8.1.4, 8.2.1]{RaynaudPicard},
as recalled in the
foundational discussion,
identifies its smooth
separated \(\Pic^0\) with
the original Néron identity.
Its base change to \(R\)
is the group in which the
constructed sections lie.
All translated sections have the same special class.
\end{proof}

\subsection{Formal subgroups and fixed branches}

\begin{lemma}\label{tern:formal-tame-Shimura}
Let \(w\in J_0(N)(K)[3]\), \(n\geq3\), satisfy
\(\tau w=-w\).  Suppose its injective full-four
pullback belongs to the formal kernel of the
base change of the original unramified
Picard identity in Proposition
\ref{tern:balanced-integral}.  Then
\(w\in\Sigma(N)[3](K)\), and its diamond
character has conductor prime to \(3\).
\end{lemma}
\begin{proof}
If \(w=0\) there is nothing to prove.
Otherwise its cyclic subgroup is a
\(\Q\)-subgroup of type \(\mu_3\).
The fine pullback is injective on
geometric \(3\)-primary points:
for odd \(N\) the full-four deck
group is \(S_4\) with abelianization
\(C_2\), and for even \(N\) it is
a \(2\)-group.  The character-kernel
argument in Proposition
\ref{tern:prym-model} applies.

We construct its finite flat
closure in the original smooth
group over \(R_0\).  Choose an
affine neighborhood of its
identity.  All three points
after base change to \(R\)
are integral and reduce to
that identity, so their
sections lie entirely in
the affine neighborhood.
Map its coordinate algebra
to the generic coordinate
algebra of \(\mu_3\).
Every image is integral
over \(R_0\), because all
three evaluations are
integral after adjoining
\(\zeta\).  The integral
closure of \(R_0\) in
that finite algebra is
a finite module.  Its
coordinate image is a
submodule and is finite
and torsion free over
the Noetherian DVR.
Its generic rank is \(3\).
The group law, inverse,
and identity extend by
generic equality and
flatness.  This gives
a finite flat closed
subgroup \(H\) of rank
\(3\).

Its geometric special
fiber is connected.
Over the original
unramified DVR,
Oort--Tate parameters
satisfy \(ab=3\) times
a unit \cite{OortTate}.
Connectedness gives
\(v(a)>0\); since
\(v(3)=1\), it follows
that \(v(a)=1\) and
\(b\) is a unit.
Thus \(H^D\) is
étale.  Its generic
fiber is the constant
group \(\Z/3\Z\);
henselian uniqueness
makes its integral
model constant.

The original compact
fine curve is proper,
flat, and finitely
presented, with
universal \(H^0(\OO)=R_0\),
by the regular model
and multiplicity-one
section just verified.
Raynaud's Picard
duality
\cite[6.2.1]{RaynaudPicard}
therefore turns
\(H\to\Pic\) into an
\(H^D\)-torsor on
the whole original
fine curve.  Rigidify
at the cusp
above \(\infty\).
The resulting torsor is finite étale.

Fix globally the
based cover by
quotienting the
dual Jacobian by
the subgroup generated
by \(w\), dualizing,
and pulling back the
isogeny along the
\(\infty\)-based
Abel--Jacobi map.
Functoriality of
Picard duality
identifies its fine
pullback with the
same based generic
torsor just constructed.
At every place over
\(3\) this étale
model gives the
integral branch in
the original smooth
fine cusp parameter.
The conjugates of
\(w\) are \(\pm w\);
transporting the
full-four markings
therefore gives this
assertion at all
such embeddings.
At every other
finite place,
the two companion
isogenies have
differential composite
\([3]\).  Their
formal maps on the
original Néron
models have
integral inverse
series at the
identity.
The based
Abel--Jacobi map
on the smooth
Tate cusp chart
then gives the
same global
integral branch.
The fine parameter satisfies \(q=\xi t^e\), with \(\xi\) a unit.

All hypotheses
of Lemma
\ref{lem:based-integral-cover}
now hold: a
primitive function
integral over
the affine
\(j\)-line has
its expansion
in the normal
Laurent cusp
ring at every
finite place,
and the single
based branch
is fixed
globally.
That lemma
makes the fine
cover congruence.
If \(\Gamma'\)
is the original
cover subgroup,
the fine subgroup
is
\(\Gamma'\cap\Gamma(4)\).
It contains a
principal
congruence
subgroup, hence
so does
\(\Gamma'\).
The compact
cover is étale,
so all cusp
widths are
unchanged.
The compact-width
argument of
Theorem
\ref{thm:formal-cover}
then puts \(w\)
in the Shimura subgroup.

An order-three
diamond character
has three-part
of conductor at
most \(9\).
The natural
diamond cover
has split
fiber at the
generator cusp
\(0\), and
the cyclotomic
character fiber
at \(\infty\).
Twisting to
split at
\(\infty\)
makes its
\(0\)-fiber
the cubic
character field,
up to inversion.
The fine cusp
above \(0\)
has coefficient
field unramified
at \(3\), since
only prime-to-three
marking roots
are needed.
Our same étale
torsor has
unramified fiber
there.  A
nontrivial
conductor-nine
cubic character
is ramified
at \(3\) and
remains so
after unramified
extension.
It is therefore
absent.  The
remaining cubic
character has
conductor
dividing
\(\operatorname{rad}(M)=\prod_{\ell\mid M}\ell\),
as claimed.
\end{proof}

\begin{lemma}\label{tern:fixed-branch-splitting}
Let \(f:X\to Y\) be a cyclic cover of degree
\(3\) over \(k\supset\mu_3\), with generator
\(\sigma\), and let \(x_0\in X(k)\) be a
fixed point.  If line bundles satisfy
\[
 \sigma L-L=f^*s,\qquad s\in\Pic(Y)[3],
\]
the cover associated to \(s\), based at
\(f(x_0)\), splits at every branch point
\(y\) whose single inverse image \(x\)
has \(k(x)=k(y)\).
\end{lemma}
\begin{proof}
Choose an isomorphism
\(\sigma L\simeq L\otimes f^*s\).
Compose its three translates and
choose a trivialization of \(s^3\).
The composite is a scalar
automorphism of \(L\).
Rescale the chosen trivialization
so this scalar is \(1\).
At a fixed point, choose fiber
bases \(\ell,m\) for \(L_x,s_y\).
If the isomorphism has scalar
\(a\) in these bases, its three
translates have scalar \(a^3\)
on that same fiber.  The
normalized trivialization
sends \(m^3\) to \(a^{-3}\).
The Kummer fiber is therefore
split over \(k(y)\).
It splits at \(f(x_0)\) in
particular, so it is exactly
the based cover.  The common
global normalization scalar
has been fixed before
evaluating any fiber.
\end{proof}

\begin{lemma}\label{tern:tame-deck-difference}
If a \(K\)-line bundle \(L\) on
\(X_0(N)\) satisfies
\[
 (T-1)L=w
\]
and \(w\in\Sigma(N)[3](K)\) has conductor
prime to \(3\), then \(w=0\).
The same assertion holds with \(S\).
\end{lemma}
\begin{proof}
The same tame character defines a
compact étale Shimura cover at
level \(N/3\): that level is
divisible by \(9\), so there
is no cubic elliptic stabilizer,
and every parabolic lower-right
entry is \(1\) modulo each
tame conductor prime.
The matrix map for \(\beta\)
sends
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 \longmapsto
 \begin{pmatrix}a&3b\\c/3&d\end{pmatrix},
\]
so it preserves the character.  Thus
\(w=\beta^*s\) for the same
tame \(s\in\Sigma(N/3)[3](K)\).

Take the two rational
fixed cusps
\[
 x_0=\infty,\quad x_1=1/3^n,\qquad
 y_0=\infty,\quad y_1=1/3^{n-1}.
\]
They have unchanged residue
fields and full ramification
degree \(3\).  At the second
cusp the exact matrix identity
\begin{equation}\label{tern:second-cusp-matrix}
 \begin{pmatrix}3&0\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\3^n&1\end{pmatrix}
 =
 \begin{pmatrix}1&0\\3^{n-1}&1\end{pmatrix}
 \begin{pmatrix}3&0\\0&1\end{pmatrix}
\end{equation}
gives \(t_y=t_x^3\), with
no translation constant.
Lemma~\ref{tern:fixed-branch-splitting}
makes the based \(s\)-cover
split at both endpoints.
On forgetting to level
\(M\), \(y_0\) is
\(\infty\) and \(y_1\)
has denominator prime
to \(M\), hence is cusp
\(0\).  The
\(\infty\)-based tame
diamond fiber at \(y_1\)
is the cyclic cubic
character field
\(KF_\chi\).
A nontrivial cyclic
cubic field over
\(\Q\) cannot be
contained in the
quadratic field
\(K\).  Thus
\(\chi=0\) and
\(w=0\).
For \(S\), use the
Fricke-conjugate
coordinate cover
and the Fricke
images of these
two cusps.  Fricke
inverts the
diamond character,
which does not
change its
triviality.
\end{proof}

\subsection{The balanced operator}

\begin{proposition}\label{tern:rational-balanced}
For every \(P\in J_0(N)(\Q)[3^\infty]\),
\[
 DP=0.
\]
\end{proposition}
\begin{proof}
Set \(R=DP\).  By Proposition
\ref{tern:balanced-integral}, all nine
fine pullbacks of \(S^iT^jR\) belong
to the original Picard identity
after the quadratic base change
and have the same special class.
Let \(\mathcal W\) be the finite
group generated by
\[
 S^iT^j(S-1)R,\qquad
 S^iT^j(T-1)R\qquad(0\leq i,j<3).
\]
Every element pulls back to the
formal kernel of that original
smooth group.  The group is
stable under \(S,T\).  It is
also stable under \(\tau\),
since
\begin{equation}\label{tern:rational-double-Galois}
 \tau R=S^{-1}T^{-1}R.
\end{equation}
Lemma~\ref{tern:formal-depth},
and injectivity of the fine
pullback on \(3\)-primary
torsion, give
\[
 3\mathcal W=0,\qquad
 \tau|_{\mathcal W}=-1.
\]
The relation \(\tau S\tau=S^{-1}\)
now gives \(S=S^{-1}\) on
\(\mathcal W\); since \(S^3=1\),
it gives \(S=1\) there.
Likewise \(T=1\) there.
Writing \(x=S-1\), \(y=T-1\),
we obtain the exact relations
\begin{equation}\label{tern:rational-orbit-bound}
 x^2R=xyR=y^2R=0,\qquad
 3xR=3yR=0.
\end{equation}
The group-ring identity
\(N_S D=0\), \(N_S=1+S+S^2\),
therefore gives
\[
 0=N_SR=3R+3xR+x^2R=3R.
\]

The two remaining orbit differences
\(w_S=xR\), \(w_T=yR\) are now
anti-invariant three-torsion
points with formal fine pullback.
Lemma~\ref{tern:formal-tame-Shimura}
puts both in the tame part
of \(\Sigma(N)[3]\).
Apply Lemma~\ref{tern:tame-deck-difference}
to the line bundle
representing \(R\), once for
each coordinate.  It gives
\[
 (S-1)R=(T-1)R=0.
\]
Equation
\eqref{tern:rational-double-Galois}
then makes \(R\) rational.
We have proved that \(R\)
is a rational point killed
by \(3\), with original
special class in
\(H^1(F,1+\mathcal J)\).

The rational generic
fine point extends to the
original unramified Néron
model over \(R_0\).  After
base change it is the
section constructed above,
by separatedness.  Its
special point is in the
identity component, so it
lies in the original
\(\Pic^0\).
Since its generic triple
is zero and this group
is separated, its triple
is zero on the whole
base.  Rigidification
at the cusp
above \(\infty\),
together with
\(\Pic(R_0)=0\),
therefore supplies a
compatible
trivialization of the
third power of the
whole-model line bundle.

The fine curve is
proper, flat, regular
over the unramified
DVR.  Its geometric
special fiber has
\(H^0(\OO_F)=k\),
by the original
Picard comparison
and its smooth
multiplicity-one
section.  The
outer component
containing that
cusp is a proper
reduced connected
component of
multiplicity one;
after the chosen
unramified marking
extension its
constants are
\(k\).
The ideal
\(\mathcal J\)
of
\eqref{tern:paired-nil-ideal}
has square zero,
and is zero
on this outer
component away
from its
intersections.
Thus
Lemma~\ref{lem:nil-root}
applies with
\(p=3\), \(r=1\),
and \(I=\mathcal J\).
It gives the
integral based
cube root in
the same true
fine cusp
parameter.

Fix the original
rational based
cover associated
to the cyclic
subgroup generated
by \(R\).
The whole-model
trivialization
just verified
gives its fine
branch at \(3\).
At other primes
the companion
isogeny gives
the integral
formal inverse,
as in Lemma
\ref{tern:formal-tame-Shimura}.
Lemma
\ref{lem:based-integral-cover}
and the same
fine-subgroup
intersection
argument make
the original
cover congruence.
Its unchanged
compact cusp
widths put
the original
point in
\(\Sigma(N)(\Q)[3]\).
This group is
zero by the
cyclotomic
Galois action.
Hence \(R=0\).
\end{proof}

\begin{theorem}\label{tern:all-K-balanced}
For every \(Q\in J_0(N)(K)[3^\infty]\),
\begin{equation}\label{tern:balanced-zero}
 (1-S)(1-T)Q=0.
\end{equation}
\end{theorem}
\begin{proof}
By Proposition~\ref{tern:rational-balanced}, it remains to treat
\(\tau Q=-Q\).
The points
\[
 (T-T^{-1})Q,\qquad(S-S^{-1})Q
\]
are rational.  Apply Proposition
\ref{tern:rational-balanced}
to both.  On a finite
\(3\)-primary group,
\[
 T-T^{-1}=(T-1)(1+T^{-1}),\qquad
 (1+T^{-1})^{-1}
       =\frac{1-T^{-1}+T^{-2}}2,
\]
and likewise for \(S\).
With \(u=T-1\), \(v=S-1\),
we get
\[
 u^2vQ=uv^2Q=0.
\]
Thus \(R=DQ\) is fixed
by \(S,T\).  The identity
\(N_TD=0\) gives
\(3R=N_TR=0\), and
conjugation gives
\(\tau R=-R\).

Proposition
\ref{tern:balanced-integral}
extends the fine pullback
of \(R\) to the base
change of the original
unramified Picard identity.
Its reduction is fixed
by \(\tau\), because
that involution fixes
the residue field and
the original group.
It is also negated by
\(\tau\), and is killed
by \(3\).  Therefore
its reduction is zero.
Lemma~\ref{tern:formal-tame-Shimura} therefore puts
\(R\) in the tame
Shimura subgroup.
Finally
\[
 R=(T-1)\bigl((S-1)Q\bigr).
\]
Lemma
\ref{tern:tame-deck-difference}
gives \(R=0\).
Decomposition by the
integer versions of
\((1\pm\tau)/2\)
on the finite
\(3\)-primary group
proves the theorem
for arbitrary \(Q\).
\end{proof}

\subsection{The corrected branch equation}

\begin{lemma}\label{tern:corrected-pointed}
Let \(f:X\to Y\) be a cyclic cubic cover over
\(k\supset\mu_3\), with generator \(\sigma\).
Let \(x_0,x_1\in X(k)\) be fixed points with
images \(y_0,y_1\).  Suppose line
bundles and a divisor satisfy
\[
 \sigma L=L\otimes f^*A\otimes\OO_X(E),
 \qquad A^3=\OO_Y,
\]
where \(E\) avoids \(x_0,x_1\), and
\[
 (1+\sigma+\sigma^2)E=\Div(h),\qquad h(x_0)=1.
\]
Then the fiber at \(y_1\) of the \(A\)-cover
split at \(y_0\) has Kummer class
\([h(x_1)]\) or its inverse in \(k^*/k^{*3}\).
\end{lemma}
\begin{proof}
Choose a basis \(a_0\) of \(A_{y_0}\)
and a trivialization
\(\theta:A^3\to\OO_Y\) taking \(a_0^3\)
to \(1\).  Choose the displayed
bundle isomorphism and rescale it
so that its fiber at \(x_0\)
is the identity in this basis
and the canonical rational
section \(1\) of \(\OO(E)\).
Compose its three translates.
After applying \(\theta\), the
composite is an isomorphism
\[
 L\longrightarrow L\otimes
          \OO_X((1+\sigma+\sigma^2)E).
\]
In the canonical rational
section it is multiplication
by \(c/h\), since its divisor
is \(-\Div(h)\).  Evaluation
at \(x_0\) makes \(c=1\).

At \(x_1\), choose a basis
\(a_1\) of \(A_{y_1}\).
If the initial isomorphism
has scalar \(b\) there,
its three translates have
the same scalar \(b\)
on that fixed fiber.
All translated divisors
avoid \(x_1\), so their
canonical sections
introduce no tangent
character.  Consequently
\[
 b^3\theta(a_1^3)=h(x_1)^{-1}.
\]
This gives the asserted
Kummer class, with inversion
depending on the torsor
convention.  It has the
same splitting field in
either convention.
\end{proof}

\begin{lemma}\label{tern:anti-unit-endpoints}
If \(h\in\mathcal U_N(K)\) satisfies
\(\tau h=h^{-1}\), \(h(\infty)=1\), and is
regular and nonzero at \(1/3^n\), then
\[
 h(1/3^n)\in\mu_6.
\]
\end{lemma}
\begin{proof}
Apply the full presentation
\eqref{tern:K-unit-presentation}
at level \(N\).  The infinity
normalization gives leading
coefficient \(1\) and
infinity order zero.
Dividing by its conjugate
and using \(\tau h=h^{-1}\)
gives the exact identity
\begin{equation}\label{tern:anti-unit-square}
 h^2=\prod_{\substack{e\mid M\\0\leq j\leq n-2}}
       R_{3^je}^{\,d_{j,e}}.
\end{equation}
The ordinary factors and
every leading scalar cancel.

We compute the endpoint
value of each factor.
Let \(m=3^je\),
\(H=n-j\geq2\), \(C=3^H\).
As \(z\to1/3^n\),
\[
 mz+k/3\longrightarrow A_k/C,\qquad
 A_k=e+k3^{H-1},\quad k=1,2.
\]
Both fractions are in
lowest terms with the
same denominator \(C\).
Choose
\(\gamma_k=\begin{pmatrix}A_k&B_k\\C&D_k\end{pmatrix}
\in\SL_2(\Z)\), and put
\(\delta=m(z-1/3^n)\).
The exact inverse formula is
\begin{equation}\label{tern:endpoint-inverse}
 \gamma_k^{-1}(A_k/C+\delta)
       =-\frac{D_k}{C}-\frac1{C^2\delta}.
\end{equation}
The square-root factors
in the two eta transformations
are identical, since
\[
 C\gamma_k^{-1}(A_k/C+\delta)+D_k
                   =-\frac1{C\delta}.
\]
The leading exponential
growth also agrees.
Let \(\varepsilon(\gamma)\)
be the finite eta multiplier.
Taking the ratio gives
the finite nonzero limit
\begin{equation}\label{tern:endpoint-limit}
 R_m(1/3^n)=
 e^{\pi i/36}
 \frac{\varepsilon(\gamma_1)}{\varepsilon(\gamma_2)}
 \exp\!\left(-\frac{\pi i(D_1-D_2)}{12C}\right).
\end{equation}
The first factor is the
Euler normalization in
\[
 R_m=e^{\pi i/36}
          \frac{\eta(mz+1/3)}{\eta(mz+2/3)}.
\]
All factors in
\eqref{tern:endpoint-limit}
are roots of unity.
The denominators and the local scale \(\delta\) agree,
so the amplitudes cancel.

Equation
\eqref{tern:anti-unit-square}
now says that the square
of \(h(1/3^n)\) is a
root of unity; hence
the value itself is
a root of unity.
The cusp is rational
and \(h\) is \(K\)-rational,
so the value lies in
\(K\), whose roots
of unity are exactly
\(\mu_6\).
\end{proof}

\begin{lemma}\label{tern:wild-cusp}
For \(n\geq3\), the possible conductor-nine
part of \(\Sigma(3^nM)[3](K)\) is contained
in \(C_K(3^nM)_3\).
\end{lemma}
\begin{proof}
At level \(27\), the eta coordinates
\begin{equation}\label{tern:twenty-seven-eta}
 x=\frac{\eta(9z)^4}{\eta(3z)\eta(27z)^3},
 \qquad Y=\frac{\eta(3z)^3}{\eta(27z)^3}
\end{equation}
give, by \eqref{tern:level-nine-coordinate},
\[
 x^3=Y^3g(3z)=Y^2+9Y+27.
\]
These are the modular coordinates of
\cite[\S2.5]{DasguptaVoight}.
Put \(y=Y+4\).
Thus
\begin{equation}\label{tern:twenty-seven-curve}
 X_0(27):\quad y^2+y=x^3-7,
\end{equation}
with infinity as origin,
as the pole orders \(2,3\)
in \eqref{tern:twenty-seven-eta}
show.  Eta inversion at
the cusp \(0\) gives
\[
 x(0)=\frac{\sqrt3\,27^{3/2}}{9^2}=3,
 \qquad Y(0)=0.
\]
The exponential factors
in \(x\) cancel;
the factor in \(Y\)
tends to zero.
Thus \(P_0=(3,4)\) is the rational cusp \(0\).

The tangent \(y=3x-5\)
has intersection equation
\[
 (3x-5)^2+(3x-5)-(x^3-7)=-(x-3)^3.
\]
Hence \(P_0\) has order
\(3\).  From the eta
translation law, the
point action of the
chosen cubic generator
is \((x,y)\mapsto(\zeta x,y)\).
The chord through
\(-P_0=(3,-5)\) and
\(TP_0=(3\zeta,4)\)
has slope
\(\zeta^2-1=-(\zeta+2)\)
and intercept \(1+3\zeta\).
The group law consequently
gives
\begin{equation}\label{tern:wild-cusp-point}
 (T-1)P_0=(0,-2-3\zeta)=:u_0.
\end{equation}
With the inverse pullback
convention the result
is \(-u_0\), giving
the same subgroup.
It is nonzero,
\(\tau u_0=-u_0\),
and has order \(3\):
the horizontal tangent
at \(x=0\) has triple
intersection there.
It is represented by the difference of two \(K\)-cusps.

For diamond characters at level \(27\),
\((\Z/27\Z)^*\) has
order \(18\);
the parabolic condition
kills \(1+9\Z/27\Z\),
of order \(3\);
\(-1\) kills the
order-two factor.
There are no additional
cubic elliptic relations,
since \(d^2+d+1\)
has no zero modulo
\(9\), and no
quadratic elliptic
relation contributes.
Thus
\(\Sigma(27)\simeq\mu_3\).
The two points
\(P_0,u_0\) are
independent, because
their \(\tau\)-characters
are opposite, and they form an \(\F_3\)-basis of
\(J_0(27)[3](K)\).
Its unique cyclotomic
line is generated by
\(u_0\), so this
is exactly
\(\Sigma(27)[3](K)\).

Every order-three
character of \(\Z_3^*\)
factors modulo \(9\).
At level \(9M\)
the parabolic relation
already kills that
factor.  At depth
\(n\geq3\), the
possible surviving
factor is the pullback
of the character
just exhibited at
level \(27\).
The forgetful
degeneracy preserves
the bottom-right
entry modulo \(9\),
so the upper character is represented by the pullback of the cusp divisor
in
\eqref{tern:wild-cusp-point}.
This proves the lemma.
\end{proof}

\begin{proposition}\label{tern:corrected-branch}
If \(P\in J_0(N)(\Q)[3^\infty]\), then
\begin{equation}\label{tern:corrected-branch-implication}
 (T-1)P\in C_K(N)_3+\Sigma(N)[3](K)
 \quad\Longrightarrow\quad
 (T-1)P\in C_K(N)_3.
\end{equation}
\end{proposition}
\begin{proof}
Absorb the wild part of the
Shimura summand into the cusp
class using Lemma
\ref{tern:wild-cusp}.
The remaining tame character
comes from the adjacent
level \(N/3\), as in Lemma
\ref{tern:tame-deck-difference}.
We may therefore write
\[
 u=(T-1)P=\beta^*s+c,
 \qquad c\in C_K(N)_3,
\]
with \(s\in\Sigma(N/3)[3](K)\)
tame.  Put \(w=\beta^*s\).
Then \(Tw=w\), \(\tau w=-w\),
and rationality of \(P\)
gives
\[
 \tau(u-w)=-T^{-1}(u-w).
\]

Choose a degree-zero
\(K\)-cuspidal divisor \(E\)
representing \(u-w\), and set
\[
 E_{\rm b}=E-T\tau E.
\]
It represents \(2(u-w)\) and
satisfies the exact divisor
identity
\begin{equation}\label{tern:balanced-cusp-divisor}
 \tau E_{\rm b}=-T^{-1}E_{\rm b}.
\end{equation}
Its coefficient at each
rational \(T\)-fixed
cusp is zero.  In
particular it avoids
\(x_0=\infty\) and
\(x_1=1/3^n\).
Replace \(P,s\) by
\(2P,2s\), and use
\(E_{\rm b}\) as \(E\).
Since \(2\) is invertible
on the finite groups,
this does not change
whether \(s=0\).

Let \(N_T=1+T+T^2\).
We have \(N_Tu=0\)
and \(N_Tw=3w=0\).
Thus \(N_TE\) is
principal as a \(K\)-divisor.  Choose
\[
 h\in K(X_0(N))^*,\qquad
 \Div(h)=N_TE,\qquad h(x_0)=1.
\]
It is a cusp unit,
regular and nonzero
at both fixed cusps.
Equation
\eqref{tern:balanced-cusp-divisor}
gives
\(\Div(\tau h)=-\Div(h)\);
the common normalization
at \(x_0\) then gives
\(\tau h=h^{-1}\).

Apply Lemma
\ref{tern:corrected-pointed}
with \(L\) representing
\(P\), \(A\) representing
\(s\), and this divisor \(E\).
The based fiber at
\(y_1=1/3^{n-1}\)
has Kummer class
\([h(x_1)]^{\pm1}\).
By Lemma
\ref{tern:anti-unit-endpoints},
the value is in
\(\mu_6\).
Its class modulo
cubes is therefore
generated by
\(\zeta\); if
nontrivial, it
defines exactly
\(K(\zeta_9)/K\),
totally ramified
above \(3\).

The same fiber of
the tame diamond
cover is \(KF_\chi\),
where \(F_\chi/\Q\)
is the cyclic cubic
field of conductor
prime to \(3\).
It is unramified
above \(3\).
These two descriptions
force the Kummer
class to be zero.
Then \(F_\chi\)
would be contained
in the quadratic
field \(K\), so
\(\chi=0\) and
\(s=0\).
Restoring the
absorbed wild
cusp class proves
\eqref{tern:corrected-branch-implication}.
\end{proof}

\subsection{Descent and induction}

\begin{lemma}\label{tern:single-invariant-descent}
If \(u\in J_0(N)(K)[3^\infty]\) is fixed by \(S\),
then
\begin{equation}\label{tern:single-descent}
 u=\alpha^*R+c,\qquad
 R\in J_0(N/3)(K)[3^\infty],\quad c\in C_K(N)_3.
\end{equation}
\end{lemma}
\begin{proof}
Choose a degree-zero line bundle
\(L\) representing \(u\).  Its invariant
class gives an isomorphism \(SL\simeq L\).
At the rational fixed cusp \(0\), let its
fiber scalar be \(a\in K^*\).
The product of its three translates is
a scalar on the proper connected curve,
and evaluation at \(0\) makes it \(a^3\).
Dividing the isomorphism by \(a\)
therefore gives a cyclic
linearization.

All stabilizers occur at ramified
cusps, by the absence of elliptic
stabilizers proved after
\eqref{tern:coordinate-decks}.
Their tangent characters are
primitive cube roots.
Choose integral coefficients
modulo \(3\) cancelling the
fiber character at every
ramified cusp.  They can
be chosen on \(K\)-closed cusps:
\(\mu_3\subset K\), so
the character and tangent
character are constant
on each such orbit.
This gives a \(K\)-cuspidal
divisor \(E\) such that
\(L(-E)\) has trivial
stabilizer action everywhere.
It descends to a line bundle \(M_0\) on
\(X_0(N/3)\), with
\[
 L\simeq\alpha^*M_0\otimes\OO(E).
\]
If \(m=\deg M_0\),
then \(\deg E=-3m\).
Using
\(\alpha^*0=3(0)\), put
\[
 R=M_0(-m\cdot0),\qquad
 E_0=E+3m\cdot0.
\]
Both have degree zero,
and \(u=\alpha^*[R]+[E_0]\).
The cusp correction is
torsion.  If \(a\)
kills the remaining
pullback, then
\(\alpha_*\alpha^*=[3]\)
gives \(3a[R]=0\).
Thus \([R]\) is torsion.
Project both terms to their
\(3\)-primary parts,
by multiplication by
one integer on their
common finite torsion
group.  This leaves
a degree-zero
cusp divisor and
proves
\eqref{tern:single-descent}.
\end{proof}

\begin{lemma}\label{tern:Shimura-deck-action}
For \(n\geq3\), both coordinate pullbacks agree
on the order-three Shimura subgroup:
\begin{equation}\label{tern:Shimura-pullbacks}
 \alpha^*s=\beta^*s\in\Sigma(N)[3](K)
       \quad(s\in\Sigma(N/3)[3](K)).
\end{equation}
Moreover every \(w\in\Sigma(N)[3](K)\) satisfies
\begin{equation}\label{tern:Shimura-signs}
 Tw=w,\qquad Sw=w,\qquad\tau w=-w.
\end{equation}
\end{lemma}
\begin{proof}
The matrix maps for the two
degeneracies are
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 \longmapsto
 \begin{pmatrix}a&b\\c&d\end{pmatrix},
 \qquad
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 \longmapsto
 \begin{pmatrix}a&3b\\c/3&d\end{pmatrix}.
\]
They preserve the bottom-right
entry, hence give the same
inflation of the compact
diamond character.  This proves
\eqref{tern:Shimura-pullbacks}
as an equality of line-bundle classes.

An order-three character
at a prime different
from \(3\) factors
through that prime,
since its higher
principal units form
a pro-\(\ell\) group.
At \(3\), it factors
through modulus \(9\).
Its conductor therefore
divides \(9\operatorname{rad}(M)\),
which divides \(N/3\)
for \(n\geq3\).
Direct conjugation gives
\begin{equation}\label{tern:T-conjugation}
 T\begin{pmatrix}a&b\\c&d\end{pmatrix}T^{-1}
 =
 \begin{pmatrix}
 a+c/3&b+(d-a)/3-c/9\\
 c&d-c/3
 \end{pmatrix}.
\end{equation}
The lower-right entry
changes by a multiple
of \(N/3\), so its
character is unchanged.
Conjugation by \(S\)
changes \(d\) by
\(-(N/3)b\), with
the same consequence.
This proves the first
two identities in
\eqref{tern:Shimura-signs}.
The last is the
cyclotomic Galois
action on \(\Sigma\).
It also shows that
the \(K\)-rational
\(3\)-primary part of
\(\Sigma\) is killed
by \(3\), since
\(K\) has no
primitive ninth
root of unity.
\end{proof}

\begin{lemma}\label{tern:actual-Hilbert-descent}
If \(Q\in J_0(N)(K)[3^\infty]\) and
\((T-1)Q\in C_K(N)_3\), then
\begin{equation}\label{tern:Hilbert-descent}
 Q=\beta^*R+c,\qquad
 R\in J_0(N/3)(K)[3^\infty],\quad c\in C_K(N)_3.
\end{equation}
\end{lemma}
\begin{proof}
Choose a degree-zero
\(K\)-divisor \(A\) representing
\(Q\) and a degree-zero
\(K\)-cuspidal divisor \(D_0\)
representing \((T-1)Q\).
There is a function
\(f_0\in K(X_0(N))^*\) with
\[
 (T-1)A-D_0=\Div(f_0).
\]
Its function norm
\(v=\Nm_\beta(f_0)\) has divisor
\(-\beta_*D_0\).  Thus it is
both a lower cusp unit and
a function norm.
Theorem~\ref{tern:cyclotomic-norm}
supplies \(g\in\mathcal U_N(K)\)
with \(\Nm g=v\), with the
constant unchanged.
Cyclic Hilbert 90 gives
\(f_0/g=T(t)/t\) for a
\(t\in K(X_0(N))^*\).
Hence \(A'=A-\Div(t)\)
satisfies
\[
 (T-1)A'=D_0+\Div(g),
\]
which is supported on cusps.

The noncuspidal part of \(A'\) is an invariant integral divisor.
The cover is unramified there, so each point above a given closed
point has the same coefficient and ramification index one.
This coefficient descends unchanged, including at inert points.
Thus the noncuspidal part is the pullback of an integral divisor
\(B\) downstairs.
We obtain
\[
 A'=\beta^*B+E
\]
with \(E\) a \(K\)-cuspidal divisor.
If \(m=\deg B\), use
\(\beta^*\infty=3\infty\)
to replace \(B,E\) by
\[
 B-m\infty,\qquad E+3m\infty.
\]
They now both have
degree zero.  Their
classes satisfy
\(Q=\beta^*R+c\).
Manin--Drinfeld makes
\(c\) torsion, and
\(\beta_*\beta^*=[3]\)
then proves that \(R\)
is torsion.  Simultaneous
integer primary
projection gives
\eqref{tern:Hilbert-descent}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-three}]
We prove \eqref{tern:full-K-statement}
for the entire \(K\)-group by induction
on \(n\).  The base \(n=2\) is
Corollary~\ref{tern:K-nine}.
Assume it at \(N/3=3^{n-1}M\),
where \(n\geq3\).
Take a point \(Q\) first in either
of the two \(\tau\)-eigenspaces,
and put \(u=(T-1)Q\).
By Theorem~\ref{tern:all-K-balanced},
\((S-1)u=0\).
Lemma~\ref{tern:single-invariant-descent},
the full lower induction hypothesis,
and Lemma~\ref{tern:Shimura-deck-action}
give
\begin{equation}\label{tern:inductive-augmentation}
 u=C+w,\qquad C\in C_K(N)_3,\quad
                         w\in\Sigma(N)[3](K).
\end{equation}

If \(\tau Q=Q\), the point is rational
and Proposition~\ref{tern:corrected-branch}
gives \(u\in C_K(N)_3\).
If \(\tau Q=-Q\), then
\[
 \tau u=(T^{-1}-1)(-Q)=T^{-1}u.
\]
Applying this and
\eqref{tern:Shimura-signs} to
\eqref{tern:inductive-augmentation}
gives the exact equality
\begin{equation}\label{tern:anti-augmentation-removal}
 2w=\tau C-T^{-1}C\in C_K(N)_3.
\end{equation}
The group of \(K\)-cuspidal
classes is stable under both
operations.  Since \(3w=0\),
the integer identity \(w=2(2w)\)
puts \(w\) itself in that
cuspidal group.  Thus \(u\)
is cuspidal in the anti case
as well.

In either case Lemma
\ref{tern:actual-Hilbert-descent}
gives \(Q=\beta^*R+c\).
The lower point \(R\) is
an arbitrary \(K\)-rational
\(3\)-primary torsion point.
The induction hypothesis
therefore applies to it:
\(R=c'+s'\), with
\(c'\in C_K(N/3)_3\) and
\(s'\in\Sigma(N/3)[3](K)\).
Consequently
\[
 Q=(c+\beta^*c')+\beta^*s'
       \in C_K(N)_3+\Sigma(N)[3](K).
\]
The two projectors
\((1\pm\tau)/2\) now give
this containment for every
\(Q\), and the reverse
containment is immediate.
This proves
\eqref{tern:full-K-statement}
for every \(n\geq2\).

Finally let
\(P\in J_0(3^nM)(\Q)[3^\infty]\).
Write \(P=c+w\) by the
proved full-\(K\) statement,
and choose a degree-zero \(K\)-cuspidal
divisor \(E\) representing
\(c\).  Since \(\tau w=-w\),
\[
 2P=c+\tau c.
\]
This last class is represented
by the rational
divisor
\(\Tr_{K/\Q}E\);
its base change is
\(E+\tau E\), and
its degree is zero.
If \(3^aP=0\), choose an
integer \(b\) with
\(2b\equiv1\pmod{3^a}\).
Then \(b\Tr_{K/\Q}E\)
is a rational
degree-zero cusp divisor
representing \(P\).
Proposition
\ref{tern:shallow-rational}
supplies the remaining
levels with \(v_3(N)\leq1\).
The reverse inclusion
at every level is
Manin--Drinfeld.
\end{proof}

\section{The primary parts at primes at least five}\label{sec:odd-primary}

Fix a prime $p\ge5$ and write $N=p^nM$, where $(p,M)=1$.
Throughout this section
\[
 K=\Q(\zeta_p),\qquad h=(p-1)/2,
\]
and $F$ is the quadratic subfield of $K$.  A cuspidal class over a
field means a class represented by a degree-zero cuspidal
divisor over that field. We shall establish
\begin{theorem}\label{thm:odd-primary}
For every positive integer $N$ and every prime $p\ge5$,
\[
 J_0(N)(\Q)[p^\infty]=\Crat(N)[p^\infty].
\]
\end{theorem}
Theorem~\ref{thm:published-yoo} covers $n=0,1$.  The proof for
$n\ge2$ uses a marked tower.  We induct on its
scalar-invariant $K$-rational $p$-primary torsion group.

\subsection{The marked arithmetic tower}
For $n\ge2$ set
\[
 \Gamma_n=\left\{
 \begin{pmatrix}a&b\\c&d\end{pmatrix}\in\Gamma_0(p^nM):
                    a=d=\pm1\pmod p\right\}.
\]
Let $Y_n$ be the corresponding compact curve with its marked
$\Q$-model.  Its elliptic moduli datum is $(E,C,P)$, where $C$ is
cyclic of order $p^nM$ and $P$, modulo sign, generates the standard
order-$p$ subgroup of $C$.  The standard subgroup here is the
Katz--Mazur subgroup \cite[6.7.2]{KM}, defined on the whole fiber.
The forgetful map
\[
 \pi_n:Y_n\longrightarrow X_0(p^nM)
\]
has degree $h$.

Here is an intrinsic specification of the arithmetic scalar action.
Use the principal modular-function field of level $N$, with constants
$\Q(\zeta_N)$, and the right convention $f|\gamma(z)=f(\gamma z)$.
The arithmetic groups fixing $K(Y_n)$ and its scalar-invariant
subfield are, respectively,
\begin{align}
 H_K&=\{g\in\GL_2(\Z/N):c=0,\ a=d=\pm1\pmod p\},
       \label{oddp:arithmetic-HK}\\
 H_Z&=\{g\in\GL_2(\Z/N):c=0,\ a=d\pmod p\}.
       \label{oddp:arithmetic-HZ}
\end{align}
This is the modular-function Galois description
\cite[Proposition 3.1]{Zywina}, with both groups transposed if its
left convention is used.  The determinant image of $H_K$ is the
subgroup congruent to $1$ modulo $p$, whereas that of $H_Z$ is the
square subgroup modulo $p$.  Their fixed constants are consequently
$K$ and $F$.

Choose compatible Teichm\"uller scalars at $p$ and the scalar $1$ at
every prime dividing $M$.  They give
\[
 Z=H_Z/H_K,\qquad |Z|=h.
\]
This group acts semilinearly on $Y_n/K$ and faithfully on $K/F$.
If the $\Q$-defined diamond $\delta_a$ sends $P$ to $a^{-1}P$, the
point action is
\begin{equation}\label{oddp:true-scalar}
 z_a=\delta_a\sigma_{a^2},\qquad
 \sigma_c(\zeta_p)=\zeta_p^c .
\end{equation}
One can check the exponent directly at $n=2$.  Passing to the
middle elliptic curve changes the marking to a mixed symplectic
frame $(i:\mu_p\to E[p],Q:\Z/p\to E[p])$.  Its constant frame over
$K$ is $\phi=(i(\zeta_p),Q)$, and
\[
 \phi(\delta_a\sigma_c x)
 =(\sigma_c\phi(x))
       \operatorname{diag}(c^{-1}a,a^{-1}).
\]
For $c=a^2$ this matrix is the scalar $a^{-1}I$.
The inverse in the first entry occurs because
$\sigma_c(i(\zeta_p))=(\sigma_ci)(\zeta_p^c)$.

Put
\begin{equation}\label{oddp:induction-group}
 A_n=\Jac(Y_n)(K)[p^\infty]^Z,\qquad
 C_n=C_K(Y_n)[p^\infty].
\end{equation}
The group $C_n$ is finite by Manin--Drinfeld.  Our induction target
is $A_n\subset C_n$.  Pullback of a point of
$J_0(p^nM)(\Q)[p^\infty]$ belongs to $A_n$, since it is fixed by
both diamonds and arithmetic Galois.

For $n\ge3$ define
\begin{equation}\label{oddp:ST}
 S=\begin{pmatrix}1&0\\-N/p&1\end{pmatrix},
 \qquad
 T=\begin{pmatrix}1&1/p\\0&1\end{pmatrix}.
\end{equation}
Both normalize $\Gamma_n$ and have order $p$ on $Y_n$.
For example, conjugation by $T$ changes the upper-right entry of
$\gamma$ to
$b+(d-a)/p-c/p^2$, which is integral, and preserves the other
required congruences.  Conjugation by $S$ changes the lower-left
entry to
$c-(N/p)(a-d)-(N^2/p^2)b$, divisible by $N$.
Their commutator is
\begin{equation}\label{oddp:commutator}
 STS^{-1}T^{-1}
 =\begin{pmatrix}
 1+N/p^2&-N/p^3\\
 -N^2/p^3&1-N/p^2+N^2/p^4
 \end{pmatrix}\in\Gamma_n.
\end{equation}
All entries and congruences in this display are valid already at
$n=3$.  In particular $S,T$ commute as automorphisms of $Y_n$.

Their two quotients are the lower marked curve:
\begin{equation}\label{oddp:two-quotients}
 \alpha:Y_n/\langle S\rangle\xrightarrow{\;\sim\;}Y_{n-1},
       \quad z\longmapsto z,
 \qquad
 \beta:Y_n/\langle T\rangle\xrightarrow{\;\sim\;}Y_{n-1},
       \quad z\longmapsto pz.
\end{equation}
Indeed the $p$ cosets of $\Gamma_n$ in $\Gamma_{n-1}$ are
distinguished by $c/(N/p)$ modulo $p$; an $S$-power removes that
residue.  Conjugating $\Gamma_n$ by $\operatorname{diag}(p,1)$
makes its upper-right entry divisible by $p$, and adjoining the
upper unipotents gives $\Gamma_{n-1}$.
For the marking in $\beta$, let $\phi:E\to E/C_p$ be the first
isogeny.  The old $P$ identifies $\ker\phi^\vee$ with $\mu_p$.
The next standard $p$-line is transverse to this kernel; pairing
with it identifies that line with $\Z/p$ and selects its new
generator modulo sign.  Replacing $P$ by $rP$ multiplies the
identification with the dual kernel by $r^{-1}$ and the selected
generator by $r$.  Thus both maps commute with the same diamonds.
They are $Z$-equivariant also directly from
\eqref{oddp:arithmetic-HK}--\eqref{oddp:arithmetic-HZ}, because
scalar matrices commute with $I$ and $\operatorname{diag}(p,1)$.

The lower group has no elliptic stabilizers: its trace is
$\pm2$ modulo $p$, whereas an elliptic element of $\SL_2(\Z)$
has trace $0$ or $\pm1$.  Hence the maps
\eqref{oddp:two-quotients} are unramified away from cusps.
The cusp $0$ is $K$-rational and totally ramified for $\alpha$.
For $\beta$, the marked cusp $\infty$ becomes rational over $K$,
is the unique cusp above the selected lower cusp, and has the
parameters
\begin{equation}\label{oddp:true-parameters}
 q=t^p.
\end{equation}

\subsection{A saturated quadratic descent at the lower level}
We first prove the arithmetic descent needed for the seed.
\begin{lemma}\label{oddp:quadratic-descent}
If $(p,M)=1$ and $F$ is the quadratic subfield of $\Q(\zeta_p)$,
then
\[
 J_0(pM)(F)[p^\infty]=J_0(pM)(\Q)[p^\infty].
\]
\end{lemma}
\begin{proof}
Work first over $R=\Z_p$, with fraction field $K_0=\Q_p$, and
write $B=J_0(pM)_{K_0}$ and $\mathcal B$ for its N\'eron model.
The variety is semistable.  Let
\[
 \mathscr F[p^a]=(\mathcal B^0[p^a])^f
\]
be the finite part.  These groups form the finite-identity
$p$-divisible group $\mathscr F$; let $\mathscr C=\mathscr F^0$ be
its connected part.  Each
$\mathscr C[p^a]\hookrightarrow\mathcal B^0[p^a]$ is a finite flat closed subgroup with connected special fiber.
The finite-part theorem and its connected--\'etale sequence give
\[
 \begin{split}
 T&=T_pB,\qquad T_f=T_p\mathscr F_{K_0},
       \qquad T_c=T_p\mathscr C_{K_0},\\
 T_f/T_c&=T_p\mathscr F^{\mathrm{et}}_{K_0},\qquad
 T/T_f=\mathsf Y\otimes\Z_p ,
 \end{split}
\]
where $\mathsf Y$ is an unramified lattice
\cite[IX, 2.2.3, 5.1, (5.5.8), and Proposition 5.6]{SGA7}.
Both quotients are free.  Thus $E=T/T_c$ is free and $T_c$ is
saturated.  Tensoring with $\Q_p/\Z_p$ consequently gives the
exact sequence
\begin{equation}\label{oddp:finite-connected-sequence}
 0\longrightarrow\mathscr C_{K_0}[p^\infty](\overline K_0)
 \longrightarrow B[p^\infty](\overline K_0)
 \longrightarrow E\otimes\Q_p/\Z_p\longrightarrow0 .
\end{equation}

The construction $B\mapsto E\otimes\Q_p$ is additive and isogeny
invariant.  Homomorphisms extend to N\'eron models and preserve
both the finite part and its connected part; an isogeny and a
companion have scalar composites.  For a good abelian variety,
$E$ is the Tate module of the \'etale quotient of its
$p$-divisible group, and is unramified.  For a purely toric
semistable variety the finite part is connected, and $E$ is its
unramified period lattice.  The old part of $J_0(pM)$ is
isogenous to $J_0(M)^2$, of good reduction at $p$, and the
$p$-new quotient is purely toric
\cite[\S7.1 and Lemma 8.3]{ConradStein}, since $p\Vert pM$.
Hence $E\otimes\Q_p$ is unramified.  The free lattice $E$
embeds in this rational representation, so $E$ is unramified
as well.

The unique completion $L$ of $F$ at $p$ is totally ramified
quadratic over $K_0$.  Its nontrivial automorphism is the
restriction of some $\sigma\in I_{K_0}$.  For
$P\in B(L)[p^\infty]$, sequence
\eqref{oddp:finite-connected-sequence} puts
$\delta=\sigma P-P$ in $\mathscr C_{K_0}[p^\infty](L)$.
For some $a$ it is a point of the finite proper
$\mathscr C[p^a]$, so it extends over $\OO_L$ to the base change
of the \emph{original} $\mathcal B^0$.  Its special point is zero:
a finite connected group over a perfect field has only its
identity as a geometric point.

There is no nonzero $p$-primary torsion in that formal kernel.
Normalize $v_L$ by $v_L(\varpi)=1$, so $v_L(p)=2$.
In smooth formal coordinates,
\[
 [p](X)=pX+
 p\,(\text{terms of degrees }2,\ldots,p-1)
       +(\text{terms of degree at least }p).
\]
The assertion about the intermediate coefficients follows by
reducing the homomorphism $[p]$ in characteristic $p$: its
differential vanishes identically, so its positive monomials
below degree $p$ vanish.  If the minimum coordinate valuation of
a nonzero point is $a\ge1$, the linear term in a minimal
coordinate has valuation $2+a<pa$, strictly below the other
terms.  Its $p$-multiple is nonzero with depth exactly $a+2$,
and iteration gives the same conclusion at every further
multiple.  Thus $\delta=0$.  The local nontrivial automorphism
is the global nontrivial automorphism of $F/\Q$, and an embedding
of fields gives an injection on points.  Therefore every
$P\in J_0(pM)(F)[p^\infty]$ is rational over $\Q$.
\end{proof}

\subsection{The integral full-\texorpdfstring{$p$}{p} seed}
Conjugation by $\operatorname{diag}(p,1)$ identifies $Y_2/K$
with the full-$p$ curve with tame cyclic $M$-structure.  Its
geometric group is $G=\PSL_2(\F_p)$.  Let
$\Omega=\mathbf P^1(\F_p)$ and let $B_L$ be the stabilizer of
$L\in\Omega$.  For a subgroup $U$, write $N_U=\sum_{u\in U}u$.
Define
\begin{equation}\label{oddp:steinberg}
 H=\sum_{L\in\Omega}N_{B_L}-N_G,\qquad u=(p^2-1)/2 .
\end{equation}
Write $\rho(g)=\#\Omega^g$, so the coefficient of $g$ in $H$
is $\rho(g)-1$.  The action is doubly transitive: the stabilizer
of $\infty$ contains all translations on $\F_p$.
Also $|G|=p(p^2-1)/2=pu$, by choosing a nonzero first column
and then one of the $p$ second columns of determinant one,
and quotienting by $\{\pm1\}$.
Double-counting fixed pairs gives $\sum_{h\in G}\rho(h)=|G|$.
For fixed $g$, the sum $\sum_h\rho(h)\rho(h^{-1}g)$ counts
triples $(h,x,y)$ with $hx=x$ and $hy=gy$.
The pairs with $x=y$ contribute
$\rho(g)|G|/(p+1)$.  For $x\ne y$, a solution exists precisely
when $x\ne gy$, and then there are $|G|/(p(p+1))$ solutions.
There are $p(p+1)-(p+1-\rho(g))=p^2-1+\rho(g)$ such pairs.
Consequently
\[
 \sum_{h\in G}\rho(h)\rho(h^{-1}g)
 =\frac{|G|}{p+1}\rho(g)
  +\frac{|G|}{p(p+1)}(p^2-1+\rho(g))
 =|G|+u(\rho(g)-1).
\]
Subtracting $|G|$ gives the coefficient of $g$ in $H^2$.
Thus, in $\Z[G]$,
\begin{equation}\label{oddp:integral-projector}
 H^2=uH,\qquad \operatorname{aug}(H)=0,\qquad p\nmid u .
\end{equation}
In particular $e=H/u$ is a $\Z_p[G]$-projector.
On the permutation module $\Z_p^\Omega$, the $(x,y)$ entry of
$H$ is $\sum_{gy=x}(\rho(g)-1)$. For $x=y$, the sum of
$\rho$ over $B_x$ is $2|B_x|$, since $B_x$ has two orbits
on $\Omega$. Thus the diagonal entry is $|B_x|=p(p-1)/2$.
For $x\ne y$, a fixed point $z$ of such a $g$ must lie outside
$\{x,y\}$. Each of the $p-1$ choices of $z$ contributes
$|G|/(p(p+1))=(p-1)/2$ elements. The off-diagonal entry is
therefore
\[
 \frac{(p-1)^2}{2}-\frac{p(p-1)}2=-\frac{p-1}2.
\]
Hence $H$ acts as zero on constants and as $u$ on the
augmentation submodule.

Let $A=\Jac(Y_2)$ and set
$C=\im(u-H)$ and $D=\im H$.  There are homomorphisms
\begin{equation}\label{oddp:actual-retraction}
 i:C\longrightarrow A,\qquad r:A\longrightarrow C,
 \qquad ir=u-H,\quad ri=[u],\quad Hi=0.
\end{equation}
Indeed $(u-H)^2=u(u-H)$ and $H(u-H)=0$, which give
$ri=[u]$ and $Hi=0$.  An element of $C\cap D$ is killed by
$u$, since $H$ acts as zero on $C$ and as $u$ on $D$.
The map $C\times D\to A$ is therefore an isogeny with kernel
killed by $u$: it is surjective since
$[u]A=(u-H)A+HA\subset C+D$, and its kernel consists of
the pairs $(x,-x)$ with $x\in C\cap D$.
It induces an isomorphism on $p$-divisible
groups and a split comparison of the formal Lie lattices.

For geometry at $p$, add full level $3$, fix its Weil pairing,
and choose a geometrically connected component of that pairing
locus.  We transport this component through the degeneracy maps.
The tame problem
$[\Gamma(3)]\times[\Gamma_0(M)]$ is representable and finite
\'etale over the elliptic stack at $p$.  This remains true
when $3\mid M$.  The forgetting degree divides $24$ and is a
$p$-unit.  On the fine curve the group is
$\widetilde G=\SL_2(\F_p)$ and $\widetilde u=p^2-1$.
On central-even pullback,
$\widetilde H=2H$ and $\widetilde u=2u$, so the projectors agree.
We use the fine curve for the following integral calculations
and return to the coarse curve before taking Borel quotients.

The full-$p$ semistable model for this representable tame problem
exists after the tame extension with absolute ramification
\[
 e_0=p^2-1 .
\]
Its components and actions are described in
\cite[Theorem 2.1, Remark 2.2, and \S\S2.2.1--2.2.4]{EdixhovenParent}.
Let $\mathrm{SS}$ be the set of supersingular points of the chosen
tame component. There is an Igusa component $I_L$ for every
$L\in\Omega$, and a Drinfeld component $D_s$ for every $s\in\mathrm{SS}$.
Each $D_s$ meets each $I_L$ once.  Its equation over
$k=\overline{\F}_p$ is
\begin{equation}\label{oddp:drinfeld-tail}
 \alpha^p\beta-\alpha\beta^p=c_s,\qquad c_s\ne0 .
\end{equation}
The nodes have thickness one.  This model is semistable for
every $p\ge5$.

The graph cycle lattice is
\begin{equation}\label{oddp:graph-lattice}
 \Z[\Omega]_0\otimes\Z[\mathrm{SS}]_0 .
\end{equation}
Indeed, write a cycle as an integer matrix on the edges; the
cycle equations are that every row and every column sum is zero.
The full-$p$ group acts on $\Omega$ and fixes the tame
supersingular label.  Thus $H$ is multiplication by $u$ on the
torus character lattice of the special Picard variety.
It follows from \eqref{oddp:actual-retraction} that the torus
of $C$ is zero.  Semistability and reduction ranks are invariant
under isogeny and additive for products
\cite[IX, 2.2.6--2.2.9 and \S12]{SGA7}; hence the complement $C$ has good reduction over this extension.

Let $\mathcal A,\mathcal C$ denote the N\'eron models there.
The maps in \eqref{oddp:actual-retraction} extend and give
$\mathcal C\to\mathcal A^0\to\mathcal C$ with composite $[u]$.
In particular $di$ is a primitive split injection of smooth
Lie lattices.  If
\[
 B=\prod_{L\in\Omega}\Jac(I_L)\times
                  \prod_s\Jac(D_s),
\]
the normalization sequence is
$0\to T_0\to\mathcal A_k^0\xrightarrow{\nu}B\to0$.
The map $r_k$ kills the torus, since a torus has no nonzero
homomorphism to an abelian variety.  It therefore factors as
$\eta:B\to\mathcal C_k$.  Set $\rho=\nu i_k$.  Then
\begin{equation}\label{oddp:component-retraction}
 \eta\rho=[u],\qquad \rho\eta=(u-H)_B.
\end{equation}
These identities prove
\begin{equation}\label{oddp:component-lie}
 \mathcal C_k[p^\infty]\simeq(1-e)B[p^\infty],
 \qquad
 \Lie\mathcal C_k\simeq(1-e)\Lie B .
\end{equation}
The inverse uses the $p$-unit $u$.
The identification of $\mathcal A^0$ with the Picard identity
component uses the regular reduced model and
\cite[Theorems 8.1.4 and 8.2.1]{RaynaudPicard}.

\subsection{The two surviving formal depths}
We now calculate the congruence filtration of
$\mathcal C$.  Work over a strictly henselian complete DVR
$\mathcal O$ with residue field $k$, uniformizer $\varpi$, and
$v(p)=e_0=p^2-1$.  One may take
$\varpi=(1-\zeta_p)^{1/(p+1)}$ after an unramified extension.
Use the right action $r(g)$ on frames and its left pullback
action on Picard groups.  In the full-$p$ model, the raw
inertia action $\gamma(v)$ satisfies
$\gamma(v)(\varpi)\equiv v\varpi\pmod{\varpi^2}$.
If $v^{p+1}=1$, it fixes $K$, is the identity on Igusa
components, and sends
\[
 (\alpha,\beta)\longmapsto(v^{-1}\alpha,v^{-1}\beta)
\]
on every Drinfeld component.
For $\lambda\in\F_p^\times$ the combination
\[
 z_\lambda=r(\lambda I)\gamma(\lambda)
\]
preserves the pairing component.  It is the intrinsic scalar
of \eqref{oddp:true-scalar}: the constant-field action is the
square $\lambda^2$.  It fixes the reduced Drinfeld coordinates
and acts on an Igusa generator by $P_I\mapsto\lambda P_I$.
Its leading uniformizer character is $\lambda$.
These assertions follow by substituting
$\alpha=x/\varpi,\ \beta=y/\varpi$ in the frame action;
they are the two commuting actions of
\cite[\S\S2.2.3--2.2.4]{EdixhovenParent}.

Let $Q\in C(K)[p^\infty]$ be scalar-fixed and set
$V=\Z_p[G]Q$.  Every element of $V$ is fixed by these two
tame actions.  The assertion on the fine auxiliary curve includes
$\lambda=-1$, since the pullback is central-even.
For $a\ge1$ let
\[
 \mathcal C^a(\mathcal O)
 =\ker\bigl(\mathcal C(\mathcal O)
                      \to\mathcal C(\mathcal O/\varpi^a)\bigr).
\]
Smoothness gives the canonical quotient
\begin{equation}\label{oddp:congruence-filtration}
 \mathcal C^a/\mathcal C^{a+1}
 \simeq \Lie\mathcal C_k\otimes_k
                    (\varpi^a)/(\varpi^{a+1}).
\end{equation}
Semilinear pullback acts on both factors.  For example, on
transition functions $1+\epsilon f_{ij}$ it acts on the
$H^1(\OO)$ coefficient and on $\epsilon$; a uniformizer
character $\lambda$ therefore contributes $\lambda^a$.

The formal multiplication estimate is
\begin{equation}\label{oddp:formal-depth-bound}
 \operatorname{depth}([p]x)\ge
                  \min(e_0+a,pa)
\end{equation}
for a point of depth $a$.  If $a>e_0/(p-1)=p+1$, the linear
term in a coordinate of minimal valuation has strictly smaller
valuation than all higher terms.  Its multiple is nonzero
of depth $e_0+a$, and iteration proves that no nonzero
$p$-primary torsion has depth greater than $p+1$.

Plane adjunction on \eqref{oddp:drinfeld-tail} gives the basis
\[
 \alpha^r\beta^s\omega_0,\qquad
 \omega_0=d\alpha/\alpha^p,\qquad r,s\ge0,\quad r+s\le p-2
\]
of holomorphic differentials on a tail.  Writing $d=r+s$,
its $\gamma(v)$-character is $v^{p-1-d}$; the dual
$H^1(\OO)$ character is $v^{d-(p-1)}$.
The scalar acts trivially.  The degree-zero differential
is full-$p$ invariant.  Indeed, differentiating the equation
gives $\alpha^p\,d\beta=\beta^p\,d\alpha$, and for
$\alpha'=a\alpha+c\beta$ with $a,c\in\F_p$,
\[
 \frac{d\alpha'}{(\alpha')^p}
 =\frac{(a+c\beta^p/\alpha^p)d\alpha}
        {a\alpha^p+c\beta^p}
 =\frac{d\alpha}{\alpha^p}.
\]

The tails also have $p$-rank zero.  To see this directly, use
\[
 \beta=(\beta/\alpha)^p\alpha+(c_s^{1/p}/\alpha)^p.
\]
After substitution in $\alpha^r\beta^s\,d\alpha/\alpha^p$,
each term is a $p$-th power times $\alpha^j\,d\alpha$
with $0\le j\le p-2$, so Cartier kills every holomorphic
differential.  This gives the claimed $p$-rank.

On the Igusa component with kernel line $\F_pe_1$, the
ordinary frame is $(0,P_I)$.  An upper Borel element
$\left(\begin{smallmatrix}t&b\\0&t^{-1}\end{smallmatrix}\right)$
sends its surviving generator to $t^{-1}P_I$.
The unipotent radical is consequently the identity on the
whole smooth component, by equality on the dense ordinary open.
If a differential has diamond exponent $b$, its dual
$H^1(\OO)$ exponent is $-b$, and its Borel character is $t^b$.
Combining this with \eqref{oddp:congruence-filtration} gives
\begin{equation}\label{oddp:joint-characters}
 \begin{array}{c|c|c}
 \text{component at depth }a&
       z_\lambda&\gamma(v),\ v^{p+1}=1\\ \hline
 \text{tail, homogeneous degree }d&
       \lambda^a&v^{a+d-(p-1)}\\
 \text{Igusa, differential exponent }b&
       \lambda^{a-b}&v^a
 \end{array}
\end{equation}
for the tangent contribution.
Within $1\le a\le p+1$, a fixed tail term requires
$a=0\pmod{p-1}$ and $a+d-(p-1)=0\pmod{p+1}$.
Since $p+1<2(p-1)$, its only possibility is
$a=p-1,d=0$.  A fixed Igusa term requires
$a=0\pmod{p+1}$ and $a=b\pmod{p-1}$, hence
$a=p+1,b=2$.
Fix $L=\F_p(1,0)$ and $B=B_L$.
Write $k(t^2)$ for the one-dimensional $B$-module on which
$\begin{psmallmatrix}t&*\\0&t^{-1}\end{psmallmatrix}$ acts by $t^2$.
For the diamond-exponent $-2$ eigenspace set
\[
 \mathcal R_{\mathrm I}=\Hom_B\bigl(k(t^2),H^1(I_L,\OO)_{\diamond,-2}\bigr),
\]
where the subscript means that the diamond $s$ acts as $s^{-2}$.
The preceding Borel calculation identifies this eigenspace with
$k(t^2)\otimes_k\mathcal R_{\mathrm I}$; we give the multiplicity space $\mathcal R_{\mathrm I}$ the
trivial $G$-action.  The two layers are therefore
\begin{equation}\label{oddp:two-depths}
 \begin{array}{c|c|c}
 \text{depth}&\text{source}&\text{full-$p$ module}\\ \hline
 p-1&\text{tail degree zero}&\text{trivial}\\
 p+1&\text{Igusa diamond exponent }-2&
                \operatorname{Ind}_B^G(t^2)\otimes_k \mathcal R_{\mathrm I} .
 \end{array}
\end{equation}
Set
\[
 V_0=V\cap\mathcal C^1(\mathcal O),\qquad
 I_0=V\cap\mathcal C^{p+1}(\mathcal O).
\]
The leading-term calculation proves
$V_0\subset\mathcal C^{p-1}$,
$V_0\cap\mathcal C^p=I_0$, and
$V\cap\mathcal C^{p+2}=0$.
Thus $V_0/I_0$ is $G$-trivial and there is an injective
$\F_p[G]$-map
\begin{equation}\label{oddp:last-igusa}
 I_0\hookrightarrow\operatorname{Ind}_B^G(t^2)\otimes_k\mathcal R_{\mathrm I} .
\end{equation}
Equation~\eqref{oddp:formal-depth-bound}
sends a nonzero $p$-multiple of depth at least $p-1$ to depth
at least $p(p-1)>p+1$.  Hence
\begin{equation}\label{oddp:formal-exponent}
 pV_0=0.
\end{equation}

The nonformal quotient $V/V_0$ is also $G$-trivial.
The torus has no geometric $p$-power points, and the tails
have $p$-rank zero, so reduction injects into the Igusa
point modules in \eqref{oddp:component-lie}.  Scalar invariance
selects invariants under the diamond group
$D_I=\F_p^\times$.  Its quotient
$q:I_L\to I_L/D_I$ has degree $p-1$ and satisfies
\[
 q_*q^*=[p-1],\qquad q^*q_*=\sum_{\delta\in D_I}\delta .
\]
It identifies the invariant $p$-primary points with the
pullback of the quotient Jacobian's points.  The possible
Frobenius factor of the exotic Igusa map to the tame base
is retained: only $p-1$ has been inverted.  The quotient
coefficient groups on the different components are canonically
identified over the tame base, and their residual maps over
that radicial map are the identity.  Thus the full-$p$
module is a permutation module on $\Omega$ with trivial
coefficient action.  Constants split from augmentation using
the $p$-unit $p+1$.  The operator $H$ is $u$ on augmentation
and zero on constants.  Since $H$ kills $C$, only constants
remain in the reduction of $V$.

Let $I_G=\ker(\operatorname{aug}:\Z_p[G]\to\Z_p)$ be the
augmentation ideal.  On $V/I_0$, every $g-1$ maps into $V_0/I_0$
and kills that subgroup.  Thus
$(g-1)(g'-1)=0$ and $g\mapsto g-1$ is a homomorphism
to the abelian group $\Hom(V/V_0,V_0/I_0)$.
Put $U(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix}$ for $x\in\F_p$.
Both $\SL_2(\F_p)$ and $\PSL_2(\F_p)$ are perfect for $p\ge5$:
choose $t^2\ne1$ and use
\[
 [\operatorname{diag}(t,t^{-1}),U(x)]
                    =U((t^2-1)x)
\]
and the analogous lower-root formula.  The two root subgroups
generate $\SL_2(\F_p)$.  Consequently
\begin{equation}\label{oddp:augmentation-last}
 I_GV\subseteq I_0 .
\end{equation}
Finally the module in \eqref{oddp:last-igusa} has no $G$-invariants.
A fixed section on the transitive component set is determined
by a value fixed by the Borel.  The Borel torus acts on that
value by $t^2$, nontrivially for every $p\ge5$, so it is zero.

\subsection{Primitive depth and one global compact cover}
We show that every element of $I_GV$ is $G$-fixed.
Take $0\ne w\in I_GV$.  By
\eqref{oddp:augmentation-last} and \eqref{oddp:formal-exponent},
it has order $p$ and exact depth $p+1$ in the good
abelian scheme $\mathcal C$.  Its cyclic schematic closure
$\mathcal H_w\subset\mathcal C[p]$ is finite flat of rank $p$.
Tate--Oort's local description gives
\begin{equation}\label{oddp:oort-tate}
 \mathcal H_w=\Spec\mathcal O[x]/(x^p-a x),
 \qquad ab=p\varepsilon,\quad\varepsilon\in\mathcal O^\times,
\end{equation}
with duality exchanging $a,b$
\cite[Theorem 2 and Remarks 1, 2, 5, 6]{OortTate}.
Since $w$ is formal,
$v(x(w))=v(a)/(p-1)>0$.

For smooth parameters $t_1,\ldots,t_g$ of $\mathcal C$,
write their restrictions uniquely as
\[
 t_i|_{\mathcal H_w}=\sum_{j=1}^{p-1}c_{ij}x^j,
                     \qquad c_{ij}\in\mathcal O .
\]
The special closed immersion induces a surjection on cotangent
spaces.  Its target is generated by $x$, so some $c_{i1}$ is a
unit.  For this $i$ the linear term has strictly smaller
valuation than every higher term.  Every other coordinate has
valuation at least $v(x(w))$.  Consequently
\[
 \operatorname{depth}_{\mathcal C}(w)
                 =v(x(w))=v(a)/(p-1).
\]
Since the depth is $p+1=e_0/(p-1)$,
$v(a)=e_0$ and $b$ is a unit.  Thus $\mathcal H_w^D$ is
\'etale, and over the strictly henselian base
$\mathcal H_w\simeq\mu_p$.

The map to the Picard scheme is also a closed immersion:
\[
 \mathcal H_w\longrightarrow\mathcal C
 \xrightarrow{i}\mathcal A^0
            =\Pic^0_{\mathscr X/\mathcal O}.
\]
Its scheme-theoretic kernel is zero by $ri=[u]$ and $p\nmid u$.
A finite monomorphism into this separated group is a closed
immersion.  Raynaud's Picard--torsor duality
\cite[Propositions 6.2.1 and 6.2.3]{RaynaudPicard} therefore
produces a torsor under the \'etale group $\mathcal H_w^D$
on the complete semistable curve, including its nodes and cusps.

To apply a global denominator statement, fix the cover before
choosing any place.  Over one number field $L$ containing the
fine curve, $w$, and a chosen cusp $c$, form
$f:A\to A/\langle w\rangle$.  Pull its dual back along the
Abel--Jacobi map based at $c$.  The identity over its zero value
gives a based generic cover
\[
 X_w\longrightarrow\mathscr X_L .
\]
It is geometrically connected: equivalently, the line bundle
of exact order $p$ defining this based Kummer cover has no
smaller order.  The local Raynaud torsor has the same generic
Picard class.  Rigidification at $c$ removes the torsor from
the base, so its generic cover is this same $X_w$.
The existence of the section also removes the relative
cohomological obstruction: pullback on base cohomology has
the section as a retraction, and its possible kernel is zero.

Every place of $L$ above $p$ is covered by the depth argument.
Indeed arithmetic conjugation normalizes the full-$p$ group
and the intrinsic scalar subgroup, and preserves $H$.
For any conjugation $\tau$, the point $\tau Q$ is again
scalar-fixed in the complementary factor and
\[
 \tau(I_GV)\subseteq I_G\Z_p[G](\tau Q).
\]
The preceding argument, with the transported tame component
and cusp, applies to each conjugate.

At a place away from $p$, a companion to $f^\vee$ has
composite $[p]$ with it.  The two integral N\'eron Lie
matrices have product the unit scalar $p$, so both are
invertible.  The based Abel--Jacobi map extends on the
smooth cusp neighborhood to the original N\'eron model.
Its lift under the formal inverse of $f^\vee$ gives an
integral branch of the same based $X_w$.

The cusp parameters are as follows.
At the full-$p$, full-$3$ cusp the parameter is
$t=q^{1/(3p)}$, and without the auxiliary marking it is
$q^{1/p}$; the canonical cyclic $M$-subgroup is $\mu_M$ and
does not enlarge this width.  Deligne--Rapoport's normalized
Tate chart is the corresponding cyclotomic coefficient ring
with $[[t]]$, without inverting the level
\cite[VII, 1.15--1.16 and 2.1--2.4]{DR}.
At primes dividing $M$, the same statement follows from the
full-level chart by stabilizer invariants: its rotations
retain exactly the powers belonging to width $3p$.
Coefficient comparison in the characteristic-zero coefficient
domain proves this even when the rotation order is divisible
by the residue characteristic.  The supersingular modifications
used above leave this cusp neighborhood unchanged.

We have thus verified the all-place fraction-field embeddings
of Lemma~\ref{lem:based-integral-cover}, on one branch of one
cover.  That lemma chooses a primitive function integral over
$\OO_L[j]$ and applies the bounded-denominator theorem to it.
It proves that $X_w$ is a congruence cover.
The fine projective base group is
\[
 \Gamma=\pm\bigl(\Gamma(p)\cap\Gamma(3)\cap\Gamma_0(M)\bigr).
\]
Put $L_0=\operatorname{lcm}(p,3,M)$; its $p$-exponent is one.
Compact \'etaleness preserves the cusp widths, whose least
common multiple divides $L_0$.  Wohlfahrt's theorem puts
$\Gamma(L_0)$ in the covering subgroup \cite{Wohlfahrt}.
For every $g\in\SL_2(\F_p)$, the Chinese remainder theorem and
surjectivity of reduction from $\SL_2(\Z)$ give a lift which
is $g$ at $p$ and the identity at the tame factors.
The $p$-component of $\Gamma/\Gamma(L_0)$ is scalar.
Conjugation by this lift is therefore the identity on that
quotient.  Every compact congruence $p$-character, and hence
its Picard class $w$, is $G$-fixed.
Together with \eqref{oddp:last-igusa} this forces $w=0$.
Thus $I_GV=0$, and every scalar-fixed complementary point
is $G$-invariant.  The $p$-unit injectivity of the fine
pullback gives the same conclusion on $Y_2$.

\subsection{Cuspidality of the marked seed}
\begin{proposition}\label{oddp:seed}
The group in \eqref{oddp:induction-group} satisfies
$A_2\subseteq C_2$.
\end{proposition}
\begin{proof}
The integral projector splits $Q\in A_2$ into its Steinberg
and complementary parts, each scalar-fixed.
First suppose $Q=eQ$.  For each line $L$, let
$f_L:Y_2\to Y_2/B_L\simeq X_0(pM)$ be the quotient after the
middle-coordinate identification.  The auxiliary level has
already been removed.  Scalars fix every line, and on this
quotient their action is $\sigma_{a^2}$ on its rational
$X_0(pM)$ model.  Hence $f_{L,*}Q$ is $F$-rational.
Lemma~\ref{oddp:quadratic-descent} makes it rational over $\Q$,
and Theorem~\ref{thm:published-yoo} represents it by a rational cuspidal divisor.
Since $N_GQ=0$ on the Steinberg summand, the exact identity
\[
 uQ=HQ=\sum_{L\in\Omega}f_L^*f_{L,*}Q
\]
proves $K$-cuspidality of $Q$, using an integer inverse of
the $p$-unit $u$ on the finite group.

Now let $Q$ be complementary.  The preceding argument makes it
$G$-fixed.  Equation~\eqref{oddp:true-scalar}, with
$\delta_a\in G$ in the full-$p$ coordinate, then shows that
$Q$ is $F$-rational.
Let $U$ be an upper unipotent subgroup and let
$q:Y_2\to Y_2/U$ be its quotient.
The coarse mixed-frame curve has a rational fixed cusp:
take the split $p$-gon, put $\mu_p$ in its identity component,
choose the \'etale generator $(1,1)$, and put $\mu_M$ in the
identity component as well.  Adding a $\mu_p$ point to the
\'etale generator is absorbed by the automorphism which
multiplies the $i$-th component by that root of unity to
the power $i$.  Thus this cusp is fixed by $U$ and is defined
over $\Q$.  It is a different cusp from the possibly
nonrational marked analytic $\infty$.

The $F$-rational point $Q$ is represented by an $F$-line bundle,
since this rational cusp removes the Picard/Brauer obstruction.
Over $K$, normalize its $U$-linearizations to be the identity
on the fiber at that cusp.  Their composites have value one
there and hence satisfy the group law.  Galois conjugation
normalizes $U$ and preserves the same normalization, so the
linearization descends over $F$, even though $U$ need only
be constant over $K$.
There is no $p$-inertia at an interior elliptic point:
the possible elliptic orders have prime factors only $2,3$.
At every ramified cusp, cancel the fiber character with the
corresponding power of the faithful tangent character.
The integer exponent modulo $p$ is Galois invariant, because
both characters transform together.  These corrections give
an $F$-cuspidal divisor.

The corrected line bundle descends to $Y_2/U$.  Its degree
shows that the correction degree is divisible by $p$;
the totally ramified rational fixed cusp adjusts both degrees
integrally.  We obtain
\[
 Q=q^*R+c,\qquad
 R\in\Jac(Y_2/U)(F),\quad c\in C_F(Y_2).
\]
Pushforward and $q_*q^*=[p]$ show that $R$ is torsion.
Take primary parts to make $R,c$ $p$-primary.
The torus $B/U$ has order $h$.  Norm the displayed identity
over it.  Since $Q$ is $G$-fixed, and if
$r:Y_2/U\to Y_2/B\simeq X_0(pM)$,
\[
 hQ=q^*r^*(r_*R)+\sum_{b\in B/U}b c .
\]
The point $r_*R$ belongs to $J_0(pM)(F)[p^\infty]$.
Lemma~\ref{oddp:quadratic-descent} and
Theorem~\ref{thm:published-yoo} make it a rational
cuspidal class.  Every term on the right is therefore
$K$-cuspidal.  Inverting $h$ on the finite $p$-primary group
gives $Q\in C_2$.
\end{proof}

\subsection{The whole higher-depth model}
We next prove the balanced relation needed for the induction.
\begin{proposition}\label{oddp:balanced}
For $n\ge3$ and every $Q\in A_n$,
\[
 (1-S)(1-T)Q=0 .
\]
\end{proposition}
We first construct the relevant line bundle on one common
integral model, including its nonreduced special fiber.
At $p$ add full level $4$ over $K'=K(i)$, fix the Weil
pairing, and choose a geometrically connected component of
the resulting pairing locus.  The extension is unramified over $K$ at $p$,
and the forgetting degree divides $|\SL_2(\Z/4)|=48$,
hence is prime to $p$.
Use the lifts
\[
 S_4=\begin{pmatrix}1&0\\-4N/p&1\end{pmatrix},
 \qquad
 T_4=\begin{pmatrix}1&4/p\\0&1\end{pmatrix}.
\]
They preserve the full $4$-marking, have order $p$, and commute.
Their commutator is
\[
 \begin{pmatrix}
 1+16N/p^2&-64N/p^3\\
 -64N^2/p^3&1-16N/p^2+256N^2/p^4
 \end{pmatrix}\in\Gamma_n\cap\Gamma(4).
\]
Downstairs they induce $S^4,T^4$.  Put
\begin{equation}\label{oddp:D4}
 D_4=(1-S^4)(1-T^4)
     =(1-S)(1-T)[4]_S[4]_T,\qquad
 [4]_S=1+S+S^2+S^3 .
\end{equation}
The last factor has augmentation $16$, a $p$-unit.

The unmarked fine cyclic model $\mathscr X$ at $p$ is regular
by \cite[6.6.1--6.6.2]{KM}; its compactification uses the
normalized Tate charts.  The map forgetting the two endpoints
of the cyclic chain is finite on the elliptic locus.
At a cusp every intermediate period is a positive rational
power of the endpoint parameter times a root of unity, so
its inverse $j$-invariant is integral in the Tate splitting
extension and descends to the normal local ring.
On every special component the dense ordinary locus maps by
a finite Frobenius power to the ordinary locus of the
middle-chain model.  Thus no component is contracted.
The proper extension is quasi-finite and therefore finite.
Keep the transported full-$4$ marking on this lower
model, denoted $\mathscr Z$.
Its normalization in the fine marked function field over
$K'$ is a common model $\mathscr Y$.  Since $S_4,T_4$ fix
$\mathscr Z$, they extend to this same normalization.

We need Cartier extension of $p$-primary generic classes on
$\mathscr Y$.  The local calculation is as follows.
At a fine supersingular point, the original completed local
ring $A$ is regular of dimension two.  Katz--Mazur identify
its special fiber itself as
\begin{equation}\label{oddp:KM-fiber}
 k[[x,y]]\Big/
 \left((x-y^{p^n})(x^{p^n}-y)
  \prod_{\substack{a+b=n\\a,b\ge1}}
       (x^{p^{a-1}}-y^{p^{b-1}})^{p-1}\right)
\end{equation}
\cite[13.4.7--13.4.8]{KM}.
The lift has the form $W(k)[[x,y]]/(f_0+pf_1)$;
regularity forces $f_1$ to be a unit
\cite[\S1.1.5]{EdixhovenModels}.
Equivalently $p\in\mathfrak m_A^2$ and the two lifts
$x,y$ generate the maximal ideal by Nakayama.
The outer prime factors have independent linear terms
$x,-y$.  Their prime lifts $u,v$ are therefore a parameter
pair in the regular UFD $A$.  The interior multiplicities
are $(p-1)p^{\min(a,b)-1}$.  Factoring $p$ in this UFD and
absorbing a unit into $u$ gives
\begin{equation}\label{oddp:actual-factorization}
 p=uvG^{p-1}.
\end{equation}

Put $e=p-1$ and choose the tame cyclotomic uniformizer
$\pi$ after an unramified coefficient extension, absorbing
the unit in $\pi^e/p$.  The normalization after
this base change is
\begin{equation}\label{oddp:quotient-rings}
 B=A[w]/(w^e-uv),\quad \pi=Gw,\qquad
 C=A[a,b]/(a^e-u,\ b^e-v).
\end{equation}
The ring $B$ is a hypersurface, hence $S_2$, and is regular
at all height-one primes: at $w=u=0$, for example, $v$ is
a unit and $u=w^e/v$.  It is therefore normal and has the
required fraction field.
The local ring $C$ is regular with parameters $a,b$.
The action $(a,b)\mapsto(\zeta a,\zeta^{-1}b)$ gives
$B=C^{\mu_e}$ and $w=ab$.  Every nonidentity element has
fixed locus only at the closed point.  Thus this is a
$\mu_e$-torsor off that point.

The standard generator marking is \'etale in codimension one
over $B$.  On ordinary charts a connected order-$p$
subgroup is \'etale-locally $\mu_p$ and its generators
separate after adjoining $\zeta_p$; for an \'etale subgroup
this is immediate.  On horizontal elliptic primes the
fine marking is \'etale.  There is no added cusp ramification:
the $\Gamma_0(N)$ parabolic at denominator $c$, of width
$N/\gcd(N,c^2)$, has diagonal variation divisible by $p$,
since its $p$-valuation is
$i+\max(n-2i,0)\ge1$ at $i=v_p(c)$, with the two endpoint
valuations read directly.
Normalize its pullback to $C$.  It is \'etale away from
the closed point; purity for the regular excellent
two-dimensional $C$ makes it \'etale everywhere
\cite[Tag 0BMB]{Stacks}.
Strict henselianity splits this cover.  Hence each local
connected branch of $\mathscr Y$ is $C/H_0$ for a subgroup
$H_0\subset\mu_e$.
Its local divisor class group is killed by $|H_0|$:
pull back a divisor to factorial $C$, make it principal,
and take its norm.  Thus it is killed by $e$.
Ordinary and cusp charts introduce no further $p$-class
obstruction.

If a generic class has order $p^r$, choose a generic
divisor representing it, using the based rational cusp.
Choose $b$ with $be=1\pmod{p^r}$, take the Weil closure of
$b$ times this divisor, and multiply by $e$.
The result is Cartier at every point by the preceding
class-group calculation, and its generic class is the
original one.  This gives an invertible sheaf on $\mathscr Y$
extending the generic class.

\subsection{The ordinary fiber and the balanced cocycle}
We work modulo the ideal $(\pi)$.
An ordinary cyclic $p^n$-chain consists of its connected
steps followed by its \'etale steps.  In a fixed middle
chain of length $n-2\ge1$, either its first step is
connected or its last step is \'etale.
In the first case the allowed incoming extensions are
the $p$-th roots of a fixed middle period and the source
deck rotates these roots.  In the second the outgoing
extensions have the same description and the target
deck rotates them.  The backtracking extension is
excluded by cyclicity.

Here are the coordinates which retain the thick
fiber. For mixed type $(a,b)$, $a,b\ge1$ and $a+b=n$, the Tate
quantity $Z=X_{\mathrm{generator}}^{p^a}$ of
\cite[13.6.3--13.6.6]{KM} is the target period: one
first quotients by $\mu_{p^a}$ and then by the remaining
\'etale generator.  With endpoint periods $x,y$ the
cyclic relation is
\[
 \Phi_p\bigl(y^{p^{b-1}}/x^{p^{a-1}}\bigr)=0.
\]
Here $\Phi_p(X)=1+X+\cdots+X^{p-1}$ is the $p$-th cyclotomic polynomial.
If $a\le b$, set $d=b-a$, $t=y$, and
$\xi=y^{p^d}/x$.  Then $\xi$ is primitive of order $p^a$
and
\[
 x=\xi^{-1}t^{p^d}.
\]
A good source deck sends $\xi$ to $\zeta_p^{-c}\xi$ and
fixes $t$; a good target sends $t$ to $\zeta_p^ct$ and,
when $d=0$, also sends $\xi$ to $\zeta_p^c\xi$.
Both are the identity modulo $(\pi)$ on the entire ring,
including the nilpotents of $\OO[\zeta_{p^a}]/(\pi)$.
For $b<a$ use the symmetric coordinate.
At the shallow type $(1,n-1)$ the formula is
$x=\xi^{-1}t^{p^{n-2}}$, and the adjoining outer
branch has $x=t^{p^n}$.  The good opposite endpoint
rotates $t$ and is the identity modulo $\pi$ on both
branches simultaneously.  The opposite shallow type is
symmetric.  These descriptions handle the smallest
depth $n=3$ as well.

The auxiliary prime-to-$p$ marking is transported by the
same isogenies.  The generator cover over an ordinary
cyclotomic chart is finite \'etale of degree
$h=(p-1)/2<p$.  An order-$p$ automorphism inducing the
identity on the unmarked ring modulo $\pi$ cannot
permute its $h$ geometric sheets nontrivially.
\'Etale rigidity then makes it the identity on the
whole marked algebra modulo $\pi$, nilpotents included.

Let $L$ be the Cartier extension just constructed for
the fine pullback of $Q$.  Since $\mathscr Y\to\mathscr Z$
is finite, the inverse image of a sufficiently small
open about each point of $\mathscr Z$ trivializes $L$:
the algebra over its stalk is semilocal and a rank-one
projective module there is free.  These opens are
invariant under both endpoint actions.  On their
overlaps let $g_{ij}$ be the transition units, and form
\begin{equation}\label{oddp:balanced-cocycle}
 d_{ij}=
 \frac{g_{ij}\,S_4T_4(g_{ij})}
                  {S_4(g_{ij})T_4(g_{ij})}.
\end{equation}
They are transitions of a line bundle $L_D$
with generic class the pullback of $D_4Q$.
At every vertical height-one point a good action is
the identity modulo $\pi$ on the simultaneous chart.
Commutation gives $d_{ij}\equiv1\pmod\pi$ there.
At horizontal height-one points $\pi$ is a unit.
The functions $d_{ij}$ and their inverses are regular;
normality implies that $(d_{ij}-1)/\pi$ is regular
everywhere.  Hence $L_D\bmod\pi$ is trivial
across supersingular points and cusps as well.

Resolve $\mathscr Y$ regularly and properly, preserving
the smooth based cusp, and pull back $L_D$.
If its generic class is nonzero, let $m=p^r$ be its
exact order.  Then $L_D^m=\OO(V)$ for a vertical
divisor $V$.  Triviality modulo $\pi$ gives degree zero
on every component, so $V$ has zero intersection
with every component.  The kernel of the intersection
matrix of this connected regular fiber is generated
over $\Q$ by the whole fiber $\mathscr F=\Div(\pi)$.
The smooth cusp meets a multiplicity-one component,
so $V=b\mathscr F$ with $b\in\Z$.  It is principal.
This proves a trivialization of $L_D^m$.
The same multiplicity-one component gives geometric
multiplicity gcd one.  Raynaud's cohomological-flatness
criterion implies universal $H^0(\OO)=\mathcal O$
\cite[7.2.1 and 8.2.1]{RaynaudPicard}; in particular all
global functions modulo $m\pi$ are constants.

Choose frames lifting the modulo-$\pi$ trivialization,
so their transitions are $1+\pi a$.
For $1\le k\le p^r$,
\[
 v_p\binom{p^r}{k}=r-v_p(k),\qquad
 (p-1)(r-v_p(k))+k\ge(p-1)r+1.
\]
The inequality follows from $k-(p-1)v_p(k)\ge1$.
Thus the $m$-th powers of the transitions are $1$
modulo $m\pi$.  The local functions of the power trivialization glue modulo $m\pi$ to a single
constant.  Rigidify at the based cusp and normalize
its value to one.  On its true modular parameter $t$
the power function is
\begin{equation}\label{oddp:critical-root-function}
 f(t)=1+p^r\pi h(t),\qquad h(t)\in t\mathcal O[[t]].
\end{equation}
The exact valuation of the $j$-th binomial coefficient
after this substitution is
\begin{equation}\label{oddp:critical-root-valuation}
 v_\pi\left(\binom{1/p^r}{j}(p^r\pi)^j\right)
       =j-(p-1)v_p(j!)=s_p(j)\ge1 .
\end{equation}
Here $s_p(j)$ is the sum of the base-$p$ digits of $j$.
The numerator factors $1-kp^r$ are units, giving
the first equality; Legendre's factorial formula
gives the second.  Since $h(0)=0$, the series is
well-defined $t$-adically and its based root belongs
to $1+\pi\mathcal O[[t]]$.

Fix globally the based Kummer cover of the class
$D_4Q$, and pull it to the fine curve.
Rigidification identifies this cover's based branch with
the root just constructed.
At a place away from $p$, extend its line bundle to
a regular proper model retaining the same cusp chart.
Near that smooth cusp its power divisor is a whole-fiber
multiple.  Dividing the local power function by its
cusp value removes that factor.  In the generic
rigidification this cusp value is the $m$-th power
of the value of the chosen local frame, so the
normalization preserves the based cover.  The
result lies in $1+t\OO_v[[t]]$ and its unique based
$m$-th root is integral because $m$ is a unit there.
The embeddings of the base function field into
fractions of these power-series rings follow from
bounded denominators of congruence forms of equal
weight.  Hence Lemma~\ref{lem:based-integral-cover}
applies to this one cover at all places.
Its fine covering subgroup is congruence.
Since fine pullback has degree prime to $p$, it
preserves the exact order and connectedness of the
$p$-power cover.  If the fine covering subgroup
$\Gamma'\cap\Gamma_{\mathrm{fine}}$ contains
$\Gamma(L)$, then the coarse $\Gamma'$ contains it
as well.  Thus the original compact cover of
$Y_n$ attached to $D_4Q$ is congruence.

\subsection{The compact character remainder}
\begin{proof}[Completion of the proof of Proposition~\ref{oddp:balanced}]
Every $\Gamma_n$ cusp has the same width as its
$\Gamma_0(N)$ cusp: the width parabolic already has
diagonal $1$ modulo $p$, as checked above.
All widths divide $N$, and the width at $0$ is $N$.
For a compact \'etale congruence cover the least
common multiple of cusp widths remains $N$.
Wohlfahrt's theorem therefore puts $\Gamma(N)$ in
the covering subgroup.
Its character factors through the upper triangular
group $\Gamma_n/\Gamma(N)$.
The upper unipotents are generated by the parabolic
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$
at infinity; compact \'etaleness kills it.
Thus the character factors through the full diagonal
quotient, including every prime factor of $M$.
Equivalently the cover factors through the compact
unramified quotient of $X_1(N)\to Y_n$.

Let $\Sigma_H$ be the Cartier dual of that constant
diamond quotient.  The preceding argument shows
$D_4Q\in\Sigma_H(K)[p^\infty]$.
Its $K$-rational $p$-primary points are killed by $p$,
since $K$ contains $\mu_p$ and no $\mu_{p^2}$.
Diamonds act trivially on $\Sigma_H$, because they
commute with the covering diamond group; arithmetic
Galois acts cyclotomically.  The scalar
$z_a=\delta_a\sigma_{a^2}$ therefore acts on its
$p$-torsion by $a^2$.
But $D_4Q$ is $Z$-fixed, since $Z$ commutes with
$S,T$.  Choose $a$ with $a^2\ne1\pmod p$.
Then $D_4Q=0$.

Finally the element $[4]_S[4]_T$ in
\eqref{oddp:D4} is invertible on every finite
$p$-primary module for $\langle S,T\rangle$.
Modulo $p$ its augmentation is $16\ne0$ and the
augmentation ideal of the group algebra of the
finite $p$-group is nilpotent, so it is a unit.
Lifting to a finite group of exponent $p^a$ gives
an inverse by a finite geometric series, or by
Nakayama.  Apply this to the finite group generated
by the $S,T$-orbit of $Q$.  Equation~\eqref{oddp:D4}
now gives $(1-S)(1-T)Q=0$.
\end{proof}

\subsection{Arithmetic cusp orbits and shifted eta units}
We prove the norm statement for exactly the scalar-invariant
unit group needed below.  Write $U_j$ for the
$K$-rational functions on $Y_j$ whose divisors are cuspidal,
including $K^\times$.
We first obtain an integral presentation of $U_j^Z$.

The arithmetic cusps for \eqref{oddp:arithmetic-HZ} are its
orbits on primitive column vectors modulo $N$.
In the full modular-function field the stabilizer of the
based infinity cusp has first column $(\pm1,0)$ and
unrestricted determinant; this gives the stated orbit
description, with the determinant component retained.
At a prime power $\ell^a\mid M$, the upper triangular
$\GL_2$ group has $a+1$ orbits, distinguished by the
denominator valuation.  They give $c_0\mid M$.
At $p$, put $i=\min(v_p(c),n)$.
At $i=0$ the upper unipotents move the numerator freely,
and at $i=n$ a unit scales the numerator freely; each
endpoint has one orbit.
For $0<i<n$, represent a cusp by $A/(p^ic_0)$.
Its invariant is
\begin{equation}\label{oddp:cusp-phase}
 \alpha=A/c_0\pmod p\in\F_p^\times .
\end{equation}
It is unchanged by $H_Z$ because $a=d\pmod p$.
Conversely the diagonal scalings which prescribe the two
coordinates have equal reductions exactly when their
ratios \eqref{oddp:cusp-phase} agree; higher digits and
the upper unipotent then complete the lift.
The Chinese remainder theorem therefore gives exactly
\begin{equation}\label{oddp:cusp-orbit-count}
 c_Z(N)=\bigl(2+(n-1)(p-1)\bigr)\tau(M)
\end{equation}
arithmetic cusp orbits.
These are closed cusp orbits over $F$, or $Z$-orbits of
$K$-divisors.  Their degree-zero
divisor space has dimension $c_Z(N)-1$, with the
orbit degrees as weights.

For $m\mid N$ and $0\le k<p$ write
\[
 E(x)=\prod_{r\ge1}(1-x^r),\qquad
 F_{m,k}(z)=\eta(mz+k/p).
\]
If $p^2m\mid N$, then $F_{m,k}^{24}=\Delta(mz+k/p)$
has weight $12$ on $\Gamma_n$.
Indeed put
$B_k=\left(\begin{smallmatrix}pm&k\\0&p\end{smallmatrix}\right)$.
For $\gamma\in\Gamma_n$, the potentially fractional
upper-right entry of $B_k\gamma B_k^{-1}$ is
\[
 mb+(d-a)k/p-ck^2/(mp^2),
\]
which is integral; the other entries are integral and
the determinant is one.
Its weight factor is $(cz+d)^{12}$.
Thus every weight-zero product of ordinary and shifted
twenty-fourth powers is a unit with trivial eta multiplier.

These weight-zero products are scalar-invariant.
For a geometric diamond with diagonal $(a,a^{-1})$,
put $k'=a^{-2}k\pmod p$.
The integral conjugation $B_k\gamma_aB_{k'}^{-1}$
has upper-right entry
$mb+(dk-ak')/p-ckk'/(mp^2)$.
It sends the shifted Delta factor to the one indexed
by $k'$, with the same weight factor.
In the modular-function arithmetic action,
coefficient conjugation by $a^2$ sends $k'$ back to
$k$.  Their product is the full-level scalar.
Weight zero cancels the automorphy factors, proving
membership in the $H_Z$-fixed field.

For a primitive cusp $A/c$ the exact eta order is
\begin{equation}\label{oddp:shifted-cusp-order}
 \ord_{A/c}F_{m,k}
  =\frac{w_c\,\gcd(pmA+kc,pc)^2}{24p^2m},
 \qquad w_c=\frac{N}{\gcd(N,c^2)}.
\end{equation}
To obtain this, multiply $B_k$ by an integral matrix
carrying infinity to $A/c$.  Its first column has gcd
$\gcd(pmA+kc,pc)$, while its determinant is $p^2m$.
The eta transformation formula gives the displayed
order, with the true cusp width $w_c$.
For $m=p^jd$, $d\mid M$, $0\le j\le n-2$, and nonzero
$k$, the tame part of this gcd is $\gcd(d,c_0)$.
At $c=p^ic_0$, its $p$-valuation is
\[
 \begin{cases}
 i,&i<j+1,\\
 j+1,&i>j+1,\\
 i+1,&i=j+1,\ dA+kc_0=0\pmod p,\\
 i,&i=j+1,\ dA+kc_0\ne0\pmod p .
 \end{cases}
\]
Consequently the divisor of $F_{p^jd,k}/F_{p^jd,k_0}$
is supported at the single height $i=j+1$, and there
has coefficient
\begin{equation}\label{oddp:shifted-rank-block}
 \frac{w_c p^{2i}(p^2-1)}{24p^2p^j}\,
 \frac{\gcd(c_0,d)^2}{d}
 \left(\mathbf1_{k=-d\alpha}
                   -\mathbf1_{k_0=-d\alpha}\right).
\end{equation}
Fix $k_0=p-1$ and use $1\le k\le p-2$.
For every fixed $d$, the multiplication
$\alpha\mapsto d\alpha$ induces an invertible change
of basis on the augmentation space of functions on
$\F_p^\times$.  After these changes in the $d$-column
blocks, \eqref{oddp:shifted-rank-block} is the tensor
product of that $(p-2)$-dimensional space with
\[
 G_{c_0,d}=\gcd(c_0,d)^2/d,\qquad c_0,d\mid M.
\]
The latter matrix is invertible: the exact factorization
\[
 \gcd(c_0,d)^2
   =\sum_{\substack{e\mid c_0\\e\mid d}}J_2(e),
 \qquad
 J_2(e)=e^2\prod_{\ell\mid e}(1-\ell^{-2})
\]
is an incidence-matrix times nonzero diagonal times
transpose-incidence factorization.  The incidence
matrix, ordered by divisibility, has diagonal one.
Division of the $d$-column by $d$ preserves rank.
This proof holds for every repeated tame factor.

Each interior height thus contributes
$(p-2)\tau(M)$ independent shifted columns, and
different heights have disjoint support.
The ordinary weight-zero eta divisor space has rank
$\tau(N)-1$, by its cusp matrix or the successive first
Euler coefficients.  It is constant in $\alpha$.
Every shifted column has sum zero in $\alpha$, so these
two spaces intersect trivially over $\Q$.
Their total rank is
\[
 \tau(N)-1+(n-1)(p-2)\tau(M)
       =c_Z(N)-1.
\]
All columns are divisors of weight-zero products
of twenty-fourth powers.  They therefore span the
entire invariant degree-zero cusp space over $\Q$.

\begin{proposition}\label{oddp:unit-presentation}
Every $w\in U_j^Z$, $j\ge2$, has a unique normalized
Euler expression
\begin{equation}\label{oddp:Euler-presentation}
 \begin{split}
 w(q)={}&c q^A
  \prod_{\substack{d\mid M\\0\le i\le j}}
                  E(q^{p^id})^{b_{i,d}}\\
 &{}\cdot
  \prod_{\substack{d\mid M\\0\le i\le j-2\\1\le k\le p-2}}
                  E(\zeta_p^kq^{p^id})^{e_{i,d,k}},
 \end{split}
\end{equation}
where $c\in K^\times$, $A\in\Z$, and all $b_{i,d}$,
$e_{i,d,k}$ are integers.
The corresponding eta exponents have total weight zero, and
\begin{equation}\label{oddp:weight-and-order}
 24A=\sum_{i,d}p^id\,b_{i,d}
                   +\sum_{i,d,k}p^id\,e_{i,d,k}.
\end{equation}
\end{proposition}
\begin{proof}
The preceding divisor spanning gives a rational-exponent
eta expression for $w$ of total weight zero.
Indeed, after clearing denominators the quotient of the
corresponding unit and a power of $w$ has zero divisor,
and hence is a constant on the proper connected curve.
The Euler product identity
\begin{equation}\label{oddp:eta-distribution}
 \prod_{k=0}^{p-1}\eta(mz+k/p)
  =\text{constant}\,
         \frac{\eta(pmz)^{p+1}}{\eta(p^2mz)}
\end{equation}
eliminates the phase $k=p-1$.  To check it, for indices
$r$ prime to $p$ take the product of
$1-\zeta_p^{kr}q^{mr}$ over $k$, obtaining
$1-q^{pmr}$; for $p\mid r$ the product is
$(1-q^{mr})^p$.  Collecting these terms gives the
right side, and the leading $q$-orders agree.
Since $p^2m$ is an allowed divisor of the level, the
elimination stays within the displayed support.
This gives \eqref{oddp:Euler-presentation} with rational
exponents, and \eqref{oddp:weight-and-order}.

Let $f=w/(cq^A)$, of leading coefficient one, and choose
$D>0$ clearing these rational exponents.
The integer-exponent Euler product $f^D$ belongs to
$\OO_K[[q]]$ and has constant coefficient one.
On the other hand $f$ has bounded denominators at
every finite place: multiply $w$ by a sufficiently
large power of $\Delta$ to make it a holomorphic
congruence form and use its bounded-denominator
$q$-expansion lattice; division back by $\Delta$
preserves boundedness.  This is the elementary
congruence-form input used in
\cite[\S2 and Lemma 19]{RouseWebb}.
At any finite place, the Gauss valuation of a series
with bounded denominators is the minimum of its
coefficient valuations.  It is multiplicative:
scale two such series to valuation zero, reduce them
to nonzero power series over the residue field, and
use that their product is nonzero.
Thus
$D v_{\mathrm{Gauss}}(f)=v_{\mathrm{Gauss}}(f^D)=0$.
Every coefficient of $f$ is integral at every place,
so $f\in\OO_K[[q]]$.

For $m=p^id$, with $p\nmid d$, write
$b_m=b_{i,d}$ and $e_{m,k}=e_{i,d,k}$, taking absent entries to be zero.
Order these finitely many indices increasingly.
After removing smaller factors, whose exponents have
already been proved integral, the coefficient of $q^m$
is
\[
 -b_m-\sum_{k=1}^{p-2}e_{m,k}\zeta_p^k .
\]
It is in $\OO_K$, and
$1,\zeta_p,\ldots,\zeta_p^{p-2}$ is an integral
$\Z$-basis of $\OO_K$ and a $\Q$-basis of $K$.
Its rational coordinates $b_m,e_{m,k}$ must therefore
all be integers.  Induction proves integrality of
every exponent; applying the same first-index
argument to a quotient proves uniqueness.
\end{proof}

\subsection{The vertical norm and all shifted congruences}
\begin{proposition}\label{oddp:norm-saturation}
For the map $\beta:Y_n\to Y_{n-1}$, $n\ge3$,
\begin{equation}\label{oddp:unit-norm-equality}
 U_{n-1}^Z\cap\Nm_\beta K(Y_n)^\times
       =U_{n-1}^Z\cap\Nm_\beta U_n .
\end{equation}
The norm on the left is taken on $K(Y_n)^\times$.
Both unit groups include constants.
\end{proposition}
\begin{proof}
Complete $\OO_K$ at $\pi=\zeta_p-1$, obtaining $\mathcal O$.
Let $R$ be the completion of $\mathcal O[[q]]$
localized at its height-one prime $(\pi)$.
It is a complete DVR with residue field $\F_p((q))$.
Put
\[
 L_0=\operatorname{Frac}(R),\qquad
 S=R[t]/(t^p-q),\qquad L=\operatorname{Frac}(S).
\]
The reduction $t^p-q$ is irreducible over $\F_p((q))$,
so $S$ is a DVR with uniformizer $\pi$ and residue
field $\F_p((t))$.  It is the integral closure in the
degree-$p$ extension $L/L_0$, of ramification index one
and inseparable residue degree $p$.

These fields compute the modular norm.
A congruence modular function over $K$ is a ratio of
holomorphic congruence forms of the same weight
with bounded denominators: choose a sufficiently
large modular weight and a section cancelling all
its poles.  It therefore lies in
$\operatorname{Frac}(\mathcal O[[q]])$.
Upper functions similarly lie in
$\operatorname{Frac}(\mathcal O[[t]])$, which embeds
in $L$ by grouping exponents modulo $p$.
The upper function $j(t)$ is not in $L_0$:
its coefficient of $t^{p-1}$ in the basis
$1,t,\ldots,t^{p-1}$ is $q^{-1}$ plus a nonnegative
power series, and is nonzero.
Since the modular extension has degree $p$,
its base change to $L_0$ is exactly $L$.
The function norm is thus this field's determinant norm.

For $z\in S$, every $\Tr(z^a)$ belongs to $pR$,
since trace is $p$ times the coefficient of $1$
in its $t$-basis expansion.
Newton's identities imply that each intermediate
elementary characteristic coefficient $e_i(z)$,
$1\le i<p$, belongs to $pR$: use induction in
$i e_i=\sum_{a=1}^i(-1)^{a-1}e_{i-a}\Tr(z^a)$
and the fact that $i$ is a unit.
As $v_\pi(p)=p-1$, this gives
\begin{equation}\label{oddp:vertical-norm}
 \Nm(1+\pi z)\equiv1\pmod{\pi^p}.
\end{equation}
The terms $\pi^i e_i$ for $i<p$ have valuation at
least $i+p-1$, and the final term has valuation at
least $p$.
If a norm $W$ is $1$ modulo $\pi$, its
witness $b$ has valuation zero because
$v_R(\Nm b)=p v_S(b)$.
The reduction of the norm is the inseparable
$p$-th-power map, so $\overline b^p=1$ forces
$\overline b=1$.
Thus $b=1+\pi z$, and \eqref{oddp:vertical-norm}
applies to every such $W$.

For $p\nmid d$ and every $k$ modulo $p$, the exact
Euler norms are
\begin{align}
 \Nm E(\zeta_p^kt^d)
       &=E(q^d)^{p+1}/E(q^{pd}),\label{oddp:Euler-norm-low}\\
 \Nm E(\zeta_p^kt^{pm})
       &=E(\zeta_p^kq^m)^p.\label{oddp:Euler-norm-high}
\end{align}
For the first formula, factors with index prime to
$p$ contribute $1-q^{dr}$; indices divisible by $p$
contribute $(1-q^{dr/p})^p$.  Collecting gives the
formula.  The second factor is already in the lower
field, so its norm is its $p$-th power.
These infinite products are first taken in the
$t$-adic finite free algebra
$\mathcal O[[t]]=\mathcal O[[q]][t]/(t^p-q)$.
The determinant identities there are then localized
and completed at $(\pi)$.

Take $w$ in the left side of
\eqref{oddp:unit-norm-equality}, and apply
Proposition~\ref{oddp:unit-presentation} before
normalizing its constant.
At the unique upper cusp over the selected lower
infinity, $q=t^p$.  A witness with leading coefficient
$a$ has norm leading coefficient $a^p$:
the product of the $p$ conjugates of $t^r$ has
sign $1$ for odd $p$.
Divide the witness by $a$ and $w$ by $a^p$.
We use the exponent presentation of $w$ obtained above.

Collapse its shifted exponents into the ordinary
ones, writing
\[
 \overline b_{i,d}=b_{i,d}+\sum_k e_{i,d,k},
 \qquad B_d=\sum_i p^i\overline b_{i,d}.
\]
The local function
\[
 v(t)=t^A\prod_{d\mid M}E(t^d)^{B_d}
\]
has the property that $W=w/\Nm(v)$ is a norm
and is $1$ modulo $\pi$.
This follows also directly by reduction:
$E(q^{p^i d})=E(q^d)^{p^i}$ in characteristic $p$,
and \eqref{oddp:Euler-norm-low} reduces to $E(q^d)$.
The collapsed ordinary exponents of $W$ have
weighted sum zero on each $d$-axis.
Consequently it has a finite product expression
\begin{equation}\label{oddp:R-D-expression}
 W=\prod_m R_m(q)^{c_m}
       \prod_{m,k}D_{m,k}(q)^{e_{m,k}},
 \quad
 R_m=\frac{E(q^m)^p}{E(q^{pm})},\quad
 D_{m,k}=\frac{E(\zeta_p^kq^m)}{E(q^m)} .
\end{equation}
All $c_m$ are integers.
More explicitly, on an axis with collapsed residual
exponents $\widetilde b_0,\ldots,\widetilde b_s$ and
$\sum_i p^i\widetilde b_i=0$, put
\[
 c_i=-\sum_{j=i+1}^s p^{\,j-i-1}\widetilde b_j
       \quad(0\le i<s).
\]
Then $\widetilde b_0=pc_0$,
$\widetilde b_i=pc_i-c_{i-1}$ for $1\le i<s$,
and $\widetilde b_s=-c_{s-1}$, giving
\eqref{oddp:R-D-expression}.

By \eqref{oddp:vertical-norm}, $W=1\pmod{\pi^p}$.
We have $R_m=1\pmod p$ and $D_{m,k}=1\pmod\pi$;
in particular $D_{m,k}^p=1\pmod{\pi^p}$.
Induct on increasing $m$.  Previously established
$p$-divisible shifted exponents can be removed
without changing this congruence.
At $q^m$, reduction modulo $p$ leaves exactly
\[
 -\sum_{k=1}^{p-2}e_{m,k}(\zeta_p^k-1).
\]
It must vanish.  But
\[
 \mathcal O/p\mathcal O
        =\F_p[X]/((X-1)^{p-1}),
\]
and the polynomial $\sum_{k=1}^{p-2}e_{m,k}(X^k-1)$
has degree at most $p-2$.
Its vanishing in this quotient makes all its
coefficients zero.  Therefore
\begin{equation}\label{oddp:all-shifts-divisible}
 p\mid e_{i,d,k}\quad\text{for every }i,d,k .
\end{equation}
The coefficientwise inference is legitimate in the
vertical localization: a power series outside
$(\pi)$ has Gauss valuation zero, so localization
and completion cannot turn a series of lower
Gauss valuation into an element of $\pi^aR$.

Use \eqref{oddp:Euler-norm-high} to remove each
shifted factor: its norm preimage is the same
phase one height higher, with exponent $e_{i,d,k}/p$.
The remaining ordinary target has rational
coefficients and is still a local norm.
Reapply the normalization producing
\eqref{oddp:R-D-expression}, now without the $D$ factors.
Its coefficients are rational and $W=1\pmod{\pi^p}$.
Rational coefficient valuations are multiples of
$p-1$, so $W=1\pmod{p^2}$.
The first nonzero coefficient of $R_m$ is $-p$ at
$q^m$.  Inducting on $m$ gives $p\mid c_m$:
earlier factors with $p$-divisible exponents are
$1$ modulo $p^2$, and the next coefficient is
$-pc_m$.

In terms of the remaining ordinary target exponents,
this is exactly
\begin{equation}\label{oddp:ordinary-congruences}
 b_{0,d}+b_{1,d}=0\pmod p,\qquad
 b_{i,d}=0\pmod p\quad(i\ge2).
\end{equation}
In the normalization on one axis,
$B=b_0+pb_1+\cdots+p^sb_s$,
$\widetilde b_0=b_0-(p+1)B$,
$\widetilde b_1=b_1+B$, and
$\widetilde b_i=b_i$ for $i\ge2$.
The formula for $c_i$ shows
$c_i\equiv-\widetilde b_{i+1}\pmod p$.
Thus all $c_i$ vanish modulo $p$ if and only if
\eqref{oddp:ordinary-congruences} holds.

The ordinary norm stencil from source exponents is
\begin{equation}\label{oddp:ordinary-stencil}
 b_0=(p+1)a_0+pa_1,\qquad
 b_1=-a_0+pa_2,\qquad
 b_i=pa_{i+1}\quad(i\ge2).
\end{equation}
Under \eqref{oddp:ordinary-congruences} an explicit
integral preimage is
\begin{equation}\label{oddp:ordinary-right-inverse}
 a_0=-b_1,\qquad
 a_1=\frac{b_0+(p+1)b_1}{p},\qquad
 a_2=0,\qquad a_{i+1}=b_i/p\quad(i\ge2).
\end{equation}
For the shifts use the preimages already specified.
Every source index is allowed: a target shifted
index satisfies $i\le n-3$, so its new index
$i+1\le n-2$ satisfies the source condition
$p^2(p^{i+1}d)\mid p^nM$.

The unweighted sum of target exponents in
\eqref{oddp:ordinary-stencil} is $p$ times the
source sum, and their weighted sums satisfy
\[
 \sum_i p^i b_i=\sum_i p^i a_i .
\]
Both identities hold for a shifted source term as
well, by \eqref{oddp:Euler-norm-high}.
Thus the constructed source eta product has total
weight zero and infinity order $A$.
Its twenty-fourth power is a $K$-unit with trivial multiplier by the
matrix calculation preceding
\eqref{oddp:shifted-cusp-order}.
Its leading phase is a power of $\zeta_p$, so a
$K$-constant normalizes this twenty-fourth power
to leading coefficient one.  Denote it by $g_0$.
The exact Euler identities and infinity order give
\[
 \Nm(g_0)=w_{\mathrm{normalized}}^{24}
\]
as functions.
Restoring the original constant by $g=a^{24}g_0$
gives $\Nm(g)=w^{24}$.
Also $\Nm(\beta^*w)=w^p$.
Choose integers $r,s$ with $24r+ps=1$.
Then $g^r(\beta^*w)^s$ is a source cusp
unit of norm $w$.  This proves the nontrivial
inclusion in \eqref{oddp:unit-norm-equality};
the reverse inclusion follows from pushforward
of a cuspidal divisor.
\end{proof}

\subsection{Two descents and the full marked induction}
\begin{proposition}\label{oddp:marked-induction}
For every $n\ge2$, $A_n\subseteq C_n$.
\end{proposition}
\begin{proof}
The base is Proposition~\ref{oddp:seed}.
Suppose the assertion holds for $n-1$ and let
$Q\in A_n$.  Set $v=(T-1)Q$.
Proposition~\ref{oddp:balanced} says that $v$ is
$S$-invariant, and it is $Z$-fixed because $Z$
commutes with $T$.

Apply the based invariant-line-bundle descent of
Section~\ref{sec:foundations} to
$\alpha:Y_n\to Y_{n-1}$.
Its fixed $K$-rational totally ramified cusp
normalizes the linearization.  All inertia is
cuspidal, so the character corrections are $K$-cuspidal divisors.
If their initial degree is $d$, pullback degree
shows $p\mid d$; at the fixed cusp $c$ over $b$,
$\alpha^*b=pc$ adjusts both degrees integrally.
We obtain $v=\alpha^*R+c_0$ with a degree-zero
lower class and a degree-zero cusp class.
Pushforward gives $pR$ torsion, so $R$ is torsion.
Take its $p$-primary part and then average this
identity over $Z$.  Invert $h$ only on these
finite $p$-primary groups.
This makes $R\in A_{n-1}$ and retains a $K$-cuspidal correction.  By induction
$R\in C_{n-1}$, and hence
\begin{equation}\label{oddp:first-descent}
 (T-1)Q\in C_n .
\end{equation}

We now perform the different descent for $Q$ itself.
Choose $K$-rational degree-zero divisors
$A_0,E_0$ representing $Q$ and $(T-1)Q$,
respectively, with $E_0$ cuspidal.
The rational cusp supplies the divisor
representative for $Q$.
Average the \emph{divisors}:
\[
 A=\sum_{z\in Z}zA_0,\qquad
 E=\sum_{z\in Z}zE_0,\qquad Q'=hQ.
\]
They are invariant integral divisors,
and there is $f\in K(Y_n)^\times$ with
\begin{equation}\label{oddp:principal-difference}
 (T-1)A-E=\Div(f).
\end{equation}
The function can be chosen over $K$: a geometrically
principal rational divisor has its constant
Galois cocycle removed by Hilbert 90.
For $z\in Z$, $z(f)/f$ is a constant in $K^\times$.
These constants form a cocycle for the faithful
constant-field action $\Gal(K/F)$.
Hilbert 90 for this constant extension rescales
$f$ to be exactly $Z$-fixed.

Let $w=\Nm_\beta(f)$.  Pushing forward
\eqref{oddp:principal-difference} gives
$\Div(w)=-\beta_*E$, since $\beta_*(T-1)A=0$.
Thus $w$ is a lower cusp unit and is $Z$-fixed.
Proposition~\ref{oddp:norm-saturation} supplies
$g\in U_n$ with $\Nm_\beta(g)=w$.
Apply the cyclic Hilbert 90 formula of Section~\ref{sec:foundations}
to the function-field extension $K(Y_n)/K(Y_{n-1})$.
It gives $t\in K(Y_n)^\times$ with
$f/g=T(t)/t$.  Consequently
\[
 (T-1)(A-\Div(t))=E+\Div(g)
\]
is supported on cusps.
The noncuspidal part of $A-\Div(t)$ is an invariant
integral divisor and descends integrally under
$\beta$, which is unramified there.
At an inert closed point the ramification index is one,
so the integral divisor coefficient descends unchanged.
Thus
$A-\Div(t)=\beta^*D+E'$ with $E'$ cuspidal.

At the selected rational infinity cusp,
$\beta^*b=pc$.  Replace the two divisors by
\[
 D_0=D-(\deg D)b,\qquad
 E_0'=E'+p(\deg D)c .
\]
Both now have degree zero, and
$Q'=\beta^*[D_0]+[E_0']$.
Pushforward shows $p[D_0]$ is torsion, since
$E_0'$ is cuspidal; hence $[D_0]$ is torsion.
Take primary parts and average this identity
over $Z$, inverting $h$ on the resulting finite
$p$-groups.  The lower class is then in
$A_{n-1}$ and is cuspidal by induction.
It follows that $Q'=hQ$ is in $C_n$, and an
integer inverse of $h$ modulo the order of $Q$
gives $Q\in C_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd-primary}]
For $n=0,1$ use Theorem~\ref{thm:published-yoo}.
For $n\ge2$ let
$P\in J_0(p^nM)(\Q)[p^\infty]$.
Its pullback $Q=\pi_n^*P$ belongs to $A_n$.
By Proposition~\ref{oddp:marked-induction}, choose a
degree-zero $K$-cuspidal divisor $D$ representing
$Q$.  Push it down along the degree-$h$ marking map
and sum over $\Gal(K/\Q)$.
This is a rational degree-zero cuspidal
divisor, and its class is
\[
 \sum_{\sigma\in\Gal(K/\Q)}
       \sigma\,\pi_{n,*}\pi_n^*P
       =h(p-1)P .
\]
The multiplier is prime to $p$.  Its integer inverse
modulo the order of $P$ expresses $P$ itself by a
rational cusp divisor.
Manin--Drinfeld supplies the opposite containment.
\end{proof}

\section{Assembly at every level}\label{sec:assembly}
We prove Theorem~\ref{thm:main}. If $X_0(N)$ has genus zero, its Jacobian is zero and
the assertion is immediate.  In particular this covers $N=1$.

Fix a prime $p$ and write $N=p^nM$ with $(p,M)=1$.
For $p\ge5$, Theorem~\ref{thm:published-yoo} gives the assertion for
$n=0,1$.  The marked seed and the marked higher-depth induction of
Theorem~\ref{thm:odd-primary} give it for $n\ge2$.
For $p=3$, Theorem~\ref{thm:all-three} covers depths $0$ and $1$,
the $9M$ base, and the higher-depth induction over $\Q(\zeta_3)$.
Its last trace is a trace of
cuspidal divisors, and yields the rational-divisor assertion.

For $p=2$, the cases $n=0,1,2$, and $n\ge3$ follow respectively from
Theorems~\ref{thm:odd-two}, \ref{thm:semistable-two},
\ref{thm:four-two}, and \ref{thm:deep-two}.  The last is an induction
beginning at $n=3$, whose lower base is the $4M$ theorem.  Its norm
calculation treats depths $3$ and $4$ separately. For $M=1$, the
odd-level Jacobian is zero; the exceptional-index formula is used
only for $M>1$.

Thus for every prime $p$ and every $N$ we have
\[
 J_N(\Q)[p^\infty]=\Crat(N)[p^\infty].
\]
Let $P\in J_N(\Q)_{\Tors}$.  Its finite order has only finitely many
prime factors, so $P$ is the sum of its finitely many primary components.
Each is represented by a degree-zero rational cuspidal divisor by the
equalities just proved. The sum of these divisors represents
$P$, proving $J_N(\Q)_{\Tors}\subseteq\Crat(N)$.
The two inclusions in \eqref{eq:natural-inclusions} prove both remaining
equalities.\qed

\appendix
\section{Exact computational certificates}
\label{sec:certificates}

This appendix contains all inputs, six complete executable programs,
and their complete JSON outputs. Each program defines its input data
and performs its calculations from those data. The matrices, integer
preimages, group-ring coefficients, and exponent vectors are listed in
full. JSON whitespace is compacted for typesetting; parsing the
displayed text recovers the original output object exactly.

Arithmetic is performed over integers, rational numbers, explicit finite
fields, and symbolic polynomial rings. The preceding sections give the
general identities, geometric comparisons, and inductions to which these
calculations apply.

The programs use exact Python and SymPy arithmetic. A failed assertion
stops the corresponding program. Each program writes the complete
output printed below to a JSON file with the same stem. The software
versions used for these outputs are recorded here.

\paragraph{Integer matrices.}
For an integer matrix $A$, its column lattice is $A\Z^n$, where
$n$ is its number of columns. Swapping two rows or columns, changing
one sign, and adding an integer multiple of one row or column to
another are unimodular operations: their inverse is of the same form.
Column operations preserve the column lattice; row operations apply
an automorphism of the ambient integer lattice.

Here is the Euclidean step used in the normal forms. For two entries
$a,b$ not both zero, put $g=\gcd(a,b)>0$ and choose integers $x,y$
with $xa+yb=g$.
The two-column replacement
\[
 (c_1,c_2)\longmapsto
 \bigl(xc_1+yc_2,-(b/g)c_1+(a/g)c_2\bigr)
\]
has determinant $(xa+yb)/g=1$ and changes the entries $(a,b)$
in that row to $(g,0)$. The integers $x,y$ are obtained by repeated
division with remainder, followed by substitution backwards.

The Smith form is the diagonal matrix obtained by such row and column
operations, with positive nonzero entries $d_1\mid d_2\mid\cdots$.
To compute it, move a nonzero entry to the first pivot position and
apply Euclidean steps until the other entries in its row and column
vanish. If the pivot does not divide an entry in the remaining block,
add that entry's row to the pivot row and apply a column Euclidean
step. The positive pivot then strictly decreases. This process
terminates with a pivot dividing the remaining block. Repeat on that
block. All subsequent pivots remain multiples of the preceding one,
which gives the stated divisibility chain and the invariant factors.

For column Hermite normal form, work from the bottom row upwards.
Use column Euclidean steps on the unprocessed columns to place the
positive gcd in their rightmost column and zero in the others.
Reduce the entries in this row of the already processed columns
modulo that pivot by subtracting multiples of the new pivot column.
That column is zero in lower rows, so their reductions are preserved.
Skip a row whose unprocessed entries are all zero; discard the zero
columns at the end. These operations produce the column echelon form
with positive pivots and residues between zero and the corresponding
pivot minus one. Successive lowest nonzero rows determine the pivot
ideals and these residues, so this form is determined by the column
lattice.

The congruence-intersection routine also records its construction.
Let $B$ be a lattice basis matrix with $n$ columns, $v$ an integer
row vector of the appropriate length, and $m$ a positive integer.
For the new condition $vBz\equiv0\pmod m$, with $z\in\Z^n$,
apply the displayed column step until
$vB=(g,0,\ldots,0)$. The condition becomes
$m\mid gz_1$, or $m/\gcd(m,g)\mid z_1$. Multiplying the first
basis column by $m/\gcd(m,g)$ therefore gives exactly the intersection.
For $g=0$ this factor is one. Intersecting the successive conditions
gives the complete congruence lattice.

\paragraph{Polynomials and determinants.}
Polynomial equalities are checked coefficient by coefficient after
expansion. To reduce $f(X)$ by a monic polynomial $h(X)$, start with
$r=f$. While $\deg r\ge\deg h$, subtract the leading coefficient
of $r$ times $X^{\deg r-\deg h}h(X)$ from $r$.
This gives the unique representative of degree less than $\deg h$
in the stated quotient
ring. For a monic polynomial $f(T)$ of degree $d$, the resultant
$\operatorname{Res}_T(f,g)$ is the determinant of multiplication by
$g$ on the free algebra with basis $1,T,\ldots,T^{d-1}$ modulo $f$.
Its columns are the remainders of $gT^j$, $0\le j<d$; this is the
norm used in the atomic Euler-factor calculations.

All numerical determinants can be evaluated over $\Q$ by the following
recursion. Move a nonzero first-column entry to the upper-left corner,
recording the row-swap sign, and write the matrix in blocks as
$\left(\begin{smallmatrix}a&r\\c&B\end{smallmatrix}\right)$.
Subtracting $c_i/a$ times the first row from row $i+1$ gives
\[
 \det\begin{pmatrix}a&r\\c&B\end{pmatrix}
       =a\det(B-cr/a).
\]
A zero first column gives determinant zero, and the empty determinant
is one. This recursion uses exact rational arithmetic and verifies the
printed integer determinants and their decimal digit blocks.

\noindent Python: \texttt{3.12.14}; SymPy: \texttt{1.14.0}.

\clearpage
\subsection{Odd-level residue matrices}
Twenty-four exact integer residue matrices, their Smith diagonals, the complete cusp weights, and every weighted column sum. The listed two-exponents describe the indicated residue lattice. The general identities are \eqref{odd2:eta-determinant} and \eqref{odd2:weighted-columns}.

\noindent\textbf{Program.}
\begin{lstlisting}[language=Python]
#!/usr/bin/env python3
"""Exact checks of the integer residue matrices."""
from itertools import product
import json
from pathlib import Path
import sympy as s
from sympy.matrices.normalforms import smith_normal_form
from sympy.polys.domains import ZZ


def v2(n):
    n = abs(int(n))
    if not n:
        raise ValueError("zero has no finite valuation")
    k = 0
    while n % 2 == 0:
        n //= 2
        k += 1
    return k


def run():
    records = []
    levels = [1, 3, 5, 7, 9, 11, 15, 17, 21, 25, 27, 33, 45, 49,
              63, 65, 81, 105, 153, 175, 225, 315, 525, 945]
    for level in levels:
        ds = s.divisors(level)
        a = s.Matrix([[level * s.gcd(d, e)**2 //
                       (s.gcd(d, level // d) * d * e)
                       for e in ds] for d in ds])
        snf = smith_normal_form(a, domain=ZZ)
        actual = sorted(max(0, v2(snf[i, i]) - 3)
                        for i in range(len(ds)))
        actual = [exponent for exponent in actual if exponent]
        factors = s.factorint(level)
        expected = []
        choices = [[0] + [v2(q*q - 1)] * e for q, e in factors.items()]
        for choice in product(*choices):
            exponent = max(0, sum(choice) - 3)
            if exponent:
                expected.append(exponent)
        expected.sort()
        assert actual == expected, (level, actual, expected)
        weights = s.Matrix([[s.totient(s.gcd(d, level // d)) for d in ds]])
        psi = s.prod(q**(e - 1) * (q + 1) for q, e in factors.items())
        assert weights * a == s.ones(1, len(ds)) * psi
        records.append({"M": level, "divisors": [int(d) for d in ds],
                        "residue_matrix_times_24": [[int(x) for x in row] for row in a.tolist()],
                        "smith_diagonal": [int(snf[i,i]) for i in range(len(ds))],
                        "cusp_orbit_weights": [int(x) for x in weights],
                        "weighted_column_sums": [int(x) for x in weights*a],
                        "expected_column_sum": int(psi),
                        "two_exponents_after_dividing_by_8": actual,
                        "predicted_two_exponents": expected})
    out = Path(__file__).with_suffix(".json")
    out.write_text(json.dumps(records, indent=2) + "\n")
    print(json.dumps({"checks": len(records), "status": "all exact assertions passed"}))


if __name__ == "__main__":
    run()
\end{lstlisting}
\noindent\textbf{Output.}
\begin{lstlisting}[language={}]
[
  {
    "M": 1,
    "divisors": [1],
    "residue_matrix_times_24": [[1]],
    "smith_diagonal": [1],
    "cusp_orbit_weights": [1],
    "weighted_column_sums": [1],
    "expected_column_sum": 1,
    "two_exponents_after_dividing_by_8": [],
    "predicted_two_exponents": []
  },
  {
    "M": 3,
    "divisors": [1, 3],
    "residue_matrix_times_24": [[3, 1], [1, 3]],
    "smith_diagonal": [1, 8],
    "cusp_orbit_weights": [1, 1],
    "weighted_column_sums": [4, 4],
    "expected_column_sum": 4,
    "two_exponents_after_dividing_by_8": [],
    "predicted_two_exponents": []
  },
  {
    "M": 5,
    "divisors": [1, 5],
    "residue_matrix_times_24": [[5, 1], [1, 5]],
    "smith_diagonal": [1, 24],
    "cusp_orbit_weights": [1, 1],
    "weighted_column_sums": [6, 6],
    "expected_column_sum": 6,
    "two_exponents_after_dividing_by_8": [],
    "predicted_two_exponents": []
  },
  {
    "M": 7,
    "divisors": [1, 7],
    "residue_matrix_times_24": [[7, 1], [1, 7]],
    "smith_diagonal": [1, 48],
    "cusp_orbit_weights": [1, 1],
    "weighted_column_sums": [8, 8],
    "expected_column_sum": 8,
    "two_exponents_after_dividing_by_8": [1],
    "predicted_two_exponents": [1]
  },
  {
    "M": 9,
    "divisors": [1, 3, 9],
    "residue_matrix_times_24": [[9, 3, 1], [1, 3, 1], [1, 3, 9]],
    "smith_diagonal": [1, 8, 24],
    "cusp_orbit_weights": [1, 2, 1],
    "weighted_column_sums": [12, 12, 12],
    "expected_column_sum": 12,
    "two_exponents_after_dividing_by_8": [],
    "predicted_two_exponents": []
  },
  {
    "M": 11,
    "divisors": [1, 11],
    "residue_matrix_times_24": [[11, 1], [1, 11]],
    "smith_diagonal": [1, 120],
    "cusp_orbit_weights": [1, 1],
    "weighted_column_sums": [12, 12],
    "expected_column_sum": 12,
    "two_exponents_after_dividing_by_8": [],
    "predicted_two_exponents": []
  },
  {
    "M": 15,
    "divisors": [1, 3, 5, 15],
    "residue_matrix_times_24": [[15, 5, 3, 1], [5, 15, 1, 3], [3, 1, 15, 5], [1, 3, 5, 15]],
    "smith_diagonal": [1, 8, 24, 192],
    "cusp_orbit_weights": [1, 1, 1, 1],
    "weighted_column_sums": [24, 24, 24, 24],
    "expected_column_sum": 24,
    "two_exponents_after_dividing_by_8": [3],
    "predicted_two_exponents": [3]
  },
  {
    "M": 17,
    "divisors": [1, 17],
    "residue_matrix_times_24": [[17, 1], [1, 17]],
    "smith_diagonal": [1, 288],
    "cusp_orbit_weights": [1, 1],
    "weighted_column_sums": [18, 18],
    "expected_column_sum": 18,
    "two_exponents_after_dividing_by_8": [2],
    "predicted_two_exponents": [2]
  },
  {
    "M": 21,
    "divisors": [1, 3, 7, 21],
    "residue_matrix_times_24": [[21, 7, 3, 1], [7, 21, 1, 3], [3, 1, 21, 7], [1, 3, 7, 21]],
    "smith_diagonal": [1, 8, 48, 384],
    "cusp_orbit_weights": [1, 1, 1, 1],
    "weighted_column_sums": [32, 32, 32, 32],
    "expected_column_sum": 32,
    "two_exponents_after_dividing_by_8": [1, 4],
    "predicted_two_exponents": [1, 4]
  },
  {
    "M": 25,
    "divisors": [1, 5, 25],
    "residue_matrix_times_24": [[25, 5, 1], [1, 5, 1], [1, 5, 25]],
    "smith_diagonal": [1, 24, 120],
    "cusp_orbit_weights": [1, 4, 1],
    "weighted_column_sums": [30, 30, 30],
    "expected_column_sum": 30,
    "two_exponents_after_dividing_by_8": [],
    "predicted_two_exponents": []
  },
  {
    "M": 27,
    "divisors": [1, 3, 9, 27],
    "residue_matrix_times_24": [[27, 9, 3, 1], [3, 9, 3, 1], [1, 3, 9, 3], [1, 3, 9, 27]],
    "smith_diagonal": [1, 8, 72, 72],
    "cusp_orbit_weights": [1, 2, 2, 1],
    "weighted_column_sums": [36, 36, 36, 36],
    "expected_column_sum": 36,
    "two_exponents_after_dividing_by_8": [],
    "predicted_two_exponents": []
  },
  {
    "M": 33,
    "divisors": [1, 3, 11, 33],
    "residue_matrix_times_24": [[33, 11, 3, 1], [11, 33, 1, 3], [3, 1, 33, 11], [1, 3, 11, 33]],
    "smith_diagonal": [1, 8, 120, 960],
    "cusp_orbit_weights": [1, 1, 1, 1],
    "weighted_column_sums": [48, 48, 48, 48],
    "expected_column_sum": 48,
    "two_exponents_after_dividing_by_8": [3],
    "predicted_two_exponents": [3]
  },
  {
    "M": 45,
    "divisors": [1, 3, 5, 9, 15, 45],
    "residue_matrix_times_24": [
      [45, 15, 9, 5, 3, 1],
      [5, 15, 1, 5, 3, 1],
      [9, 3, 45, 1, 15, 5],
      [5, 15, 1, 45, 3, 9],
      [1, 3, 5, 1, 15, 5],
      [1, 3, 5, 9, 15, 45]
    ],
    "smith_diagonal": [1, 8, 24, 24, 192, 576],
    "cusp_orbit_weights": [1, 2, 1, 1, 2, 1],
    "weighted_column_sums": [72, 72, 72, 72, 72, 72],
    "expected_column_sum": 72,
    "two_exponents_after_dividing_by_8": [3, 3],
    "predicted_two_exponents": [3, 3]
  },
  {
    "M": 49,
    "divisors": [1, 7, 49],
    "residue_matrix_times_24": [[49, 7, 1], [1, 7, 1], [1, 7, 49]],
    "smith_diagonal": [1, 48, 336],
    "cusp_orbit_weights": [1, 6, 1],
    "weighted_column_sums": [56, 56, 56],
    "expected_column_sum": 56,
    "two_exponents_after_dividing_by_8": [1, 1],
    "predicted_two_exponents": [1, 1]
  },
  {
    "M": 63,
    "divisors": [1, 3, 7, 9, 21, 63],
    "residue_matrix_times_24": [
      [63, 21, 9, 7, 3, 1],
      [7, 21, 1, 7, 3, 1],
      [9, 3, 63, 1, 21, 7],
      [7, 21, 1, 63, 3, 9],
      [1, 3, 7, 1, 21, 7],
      [1, 3, 7, 9, 21, 63]
    ],
    "smith_diagonal": [1, 8, 24, 48, 384, 1152],
    "cusp_orbit_weights": [1, 2, 1, 1, 2, 1],
    "weighted_column_sums": [96, 96, 96, 96, 96, 96],
    "expected_column_sum": 96,
    "two_exponents_after_dividing_by_8": [1, 4, 4],
    "predicted_two_exponents": [1, 4, 4]
  },
  {
    "M": 65,
    "divisors": [1, 5, 13, 65],
    "residue_matrix_times_24": [[65, 13, 5, 1], [13, 65, 1, 5], [5, 1, 65, 13], [1, 5, 13, 65]],
    "smith_diagonal": [1, 24, 168, 4032],
    "cusp_orbit_weights": [1, 1, 1, 1],
    "weighted_column_sums": [84, 84, 84, 84],
    "expected_column_sum": 84,
    "two_exponents_after_dividing_by_8": [3],
    "predicted_two_exponents": [3]
  },
  {
    "M": 81,
    "divisors": [1, 3, 9, 27, 81],
    "residue_matrix_times_24": [
      [81, 27, 9, 3, 1],
      [9, 27, 9, 3, 1],
      [1, 3, 9, 3, 1],
      [1, 3, 9, 27, 9],
      [1, 3, 9, 27, 81]
    ],
    "smith_diagonal": [1, 8, 72, 216, 216],
    "cusp_orbit_weights": [1, 2, 6, 2, 1],
    "weighted_column_sums": [108, 108, 108, 108, 108],
    "expected_column_sum": 108,
    "two_exponents_after_dividing_by_8": [],
    "predicted_two_exponents": []
  },
  {
    "M": 105,
    "divisors": [1, 3, 5, 7, 15, 21, 35, 105],
    "residue_matrix_times_24": [
      [105, 35, 21, 15, 7, 5, 3, 1],
      [35, 105, 7, 5, 21, 15, 1, 3],
      [21, 7, 105, 3, 35, 1, 15, 5],
      [15, 5, 3, 105, 1, 35, 21, 7],
      [7, 21, 35, 1, 105, 3, 5, 15],
      [5, 15, 1, 35, 3, 105, 7, 21],
      [3, 1, 15, 21, 5, 7, 105, 35],
      [1, 3, 5, 7, 15, 21, 35, 105]
    ],
    "smith_diagonal": [1, 8, 24, 48, 192, 384, 1152, 9216],
    "cusp_orbit_weights": [1, 1, 1, 1, 1, 1, 1, 1],
    "weighted_column_sums": [192, 192, 192, 192, 192, 192, 192, 192],
    "expected_column_sum": 192,
    "two_exponents_after_dividing_by_8": [1, 3, 4, 4, 7],
    "predicted_two_exponents": [1, 3, 4, 4, 7]
  },
  {
    "M": 153,
    "divisors": [1, 3, 9, 17, 51, 153],
    "residue_matrix_times_24": [
      [153, 51, 17, 9, 3, 1],
      [17, 51, 17, 1, 3, 1],
      [17, 51, 153, 1, 3, 9],
      [9, 3, 1, 153, 51, 17],
      [1, 3, 1, 17, 51, 17],
      [1, 3, 9, 17, 51, 153]
    ],
    "smith_diagonal": [1, 8, 24, 288, 2304, 6912],
    "cusp_orbit_weights": [1, 2, 1, 1, 2, 1],
    "weighted_column_sums": [216, 216, 216, 216, 216, 216],
    "expected_column_sum": 216,
    "two_exponents_after_dividing_by_8": [2, 5, 5],
    "predicted_two_exponents": [2, 5, 5]
  },
  {
    "M": 175,
    "divisors": [1, 5, 7, 25, 35, 175],
    "residue_matrix_times_24": [
      [175, 35, 25, 7, 5, 1],
      [7, 35, 1, 7, 5, 1],
      [25, 5, 175, 1, 35, 7],
      [7, 35, 1, 175, 5, 25],
      [1, 5, 7, 1, 35, 7],
      [1, 5, 7, 25, 35, 175]
    ],
    "smith_diagonal": [1, 24, 24, 48, 5760, 5760],
    "cusp_orbit_weights": [1, 4, 1, 1, 4, 1],
    "weighted_column_sums": [240, 240, 240, 240, 240, 240],
    "expected_column_sum": 240,
    "two_exponents_after_dividing_by_8": [1, 4, 4],
    "predicted_two_exponents": [1, 4, 4]
  },
  {
    "M": 225,
    "divisors": [1, 3, 5, 9, 15, 25, 45, 75, 225],
    "residue_matrix_times_24": [
      [225, 75, 45, 25, 15, 9, 5, 3, 1],
      [25, 75, 5, 25, 15, 1, 5, 3, 1],
      [9, 3, 45, 1, 15, 9, 5, 3, 1],
      [25, 75, 5, 225, 15, 1, 45, 3, 9],
      [1, 3, 5, 1, 15, 1, 5, 3, 1],
      [9, 3, 45, 1, 15, 225, 5, 75, 25],
      [1, 3, 5, 9, 15, 1, 45, 3, 9],
      [1, 3, 5, 1, 15, 25, 5, 75, 25],
      [1, 3, 5, 9, 15, 25, 45, 75, 225]
    ],
    "smith_diagonal": [1, 8, 24, 24, 24, 192, 960, 2880, 2880],
    "cusp_orbit_weights": [1, 2, 4, 1, 8, 1, 4, 2, 1],
    "weighted_column_sums": [360, 360, 360, 360, 360, 360, 360, 360, 360],
    "expected_column_sum": 360,
    "two_exponents_after_dividing_by_8": [3, 3, 3, 3],
    "predicted_two_exponents": [3, 3, 3, 3]
  },
  {
    "M": 315,
    "divisors": [1, 3, 5, 7, 9, 15, 21, 35, 45, 63, 105, 315],
    "residue_matrix_times_24": [
      [315, 105, 63, 45, 35, 21, 15, 9, 7, 5, 3, 1],
      [35, 105, 7, 5, 35, 21, 15, 1, 7, 5, 3, 1],
      [63, 21, 315, 9, 7, 105, 3, 45, 35, 1, 15, 5],
      [45, 15, 9, 315, 5, 3, 105, 63, 1, 35, 21, 7],
      [35, 105, 7, 5, 315, 21, 15, 1, 63, 45, 3, 9],
      [7, 21, 35, 1, 7, 105, 3, 5, 35, 1, 15, 5],
      [5, 15, 1, 35, 5, 3, 105, 7, 1, 35, 21, 7],
      [9, 3, 45, 63, 1, 15, 21, 315, 5, 7, 105, 35],
      [7, 21, 35, 1, 63, 105, 3, 5, 315, 9, 15, 45],
      [5, 15, 1, 35, 45, 3, 105, 7, 9, 315, 21, 63],
      [1, 3, 5, 7, 1, 15, 21, 35, 5, 7, 105, 35],
      [1, 3, 5, 7, 9, 15, 21, 35, 45, 63, 105, 315]
    ],
    "smith_diagonal": [1, 8, 24, 24, 48, 192, 192, 1152, 1152, 1152, 9216, 27648],
    "cusp_orbit_weights": [1, 2, 1, 1, 1, 2, 2, 1, 1, 1, 2, 1],
    "weighted_column_sums": [576, 576, 576, 576, 576, 576, 576, 576, 576, 576, 576, 576],
    "expected_column_sum": 576,
    "two_exponents_after_dividing_by_8": [1, 3, 3, 4, 4, 4, 7, 7],
    "predicted_two_exponents": [1, 3, 3, 4, 4, 4, 7, 7]
  },
  {
    "M": 525,
    "divisors": [1, 3, 5, 7, 15, 21, 25, 35, 75, 105, 175, 525],
    "residue_matrix_times_24": [
      [525, 175, 105, 75, 35, 25, 21, 15, 7, 5, 3, 1],
      [175, 525, 35, 25, 105, 75, 7, 5, 21, 15, 1, 3],
      [21, 7, 105, 3, 35, 1, 21, 15, 7, 5, 3, 1],
      [75, 25, 15, 525, 5, 175, 3, 105, 1, 35, 21, 7],
      [7, 21, 35, 1, 105, 3, 7, 5, 21, 15, 1, 3],
      [25, 75, 5, 175, 15, 525, 1, 35, 3, 105, 7, 21],
      [21, 7, 105, 3, 35, 1, 525, 15, 175, 5, 75, 25],
      [3, 1, 15, 21, 5, 7, 3, 105, 1, 35, 21, 7],
      [7, 21, 35, 1, 105, 3, 175, 5, 525, 15, 25, 75],
      [1, 3, 5, 7, 15, 21, 1, 35, 3, 105, 7, 21],
      [3, 1, 15, 21, 5, 7, 75, 105, 25, 35, 525, 175],
      [1, 3, 5, 7, 15, 21, 25, 35, 75, 105, 175, 525]
    ],
    "smith_diagonal": [1, 8, 24, 24, 48, 192, 192, 384, 5760, 5760, 46080, 46080],
    "cusp_orbit_weights": [1, 1, 4, 1, 4, 1, 1, 4, 1, 4, 1, 1],
    "weighted_column_sums": [960, 960, 960, 960, 960, 960, 960, 960, 960, 960, 960, 960],
    "expected_column_sum": 960,
    "two_exponents_after_dividing_by_8": [1, 3, 3, 4, 4, 4, 7, 7],
    "predicted_two_exponents": [1, 3, 3, 4, 4, 4, 7, 7]
  },
  {
    "M": 945,
    "divisors": [1, 3, 5, 7, 9, 15, 21, 27, 35, 45, 63, 105, 135, 189, 315, 945],
    "residue_matrix_times_24": [
      [945, 315, 189, 135, 105, 63, 45, 35, 27, 21, 15, 9, 7, 5, 3, 1],
      [105, 315, 21, 15, 105, 63, 45, 35, 3, 21, 15, 9, 7, 5, 3, 1],
      [189, 63, 945, 27, 21, 315, 9, 7, 135, 105, 3, 45, 35, 1, 15, 5],
      [135, 45, 27, 945, 15, 9, 315, 5, 189, 3, 105, 63, 1, 35, 21, 7],
      [35, 105, 7, 5, 315, 21, 15, 105, 1, 63, 45, 3, 21, 15, 9, 3],
      [21, 63, 105, 3, 21, 315, 9, 7, 15, 105, 3, 45, 35, 1, 15, 5],
      [15, 45, 3, 105, 15, 9, 315, 5, 21, 3, 105, 63, 1, 35, 21, 7],
      [35, 105, 7, 5, 315, 21, 15, 945, 1, 63, 45, 3, 189, 135, 9, 27],
      [27, 9, 135, 189, 3, 45, 63, 1, 945, 15, 21, 315, 5, 7, 105, 35],
      [7, 21, 35, 1, 63, 105, 3, 21, 5, 315, 9, 15, 105, 3, 45, 15],
      [5, 15, 1, 35, 45, 3, 105, 15, 7, 9, 315, 21, 3, 105, 63, 21],
      [3, 9, 15, 21, 3, 45, 63, 1, 105, 15, 21, 315, 5, 7, 105, 35],
      [7, 21, 35, 1, 63, 105, 3, 189, 5, 315, 9, 15, 945, 27, 45, 135],
      [5, 15, 1, 35, 45, 3, 105, 135, 7, 9, 315, 21, 27, 945, 63, 189],
      [1, 3, 5, 7, 9, 15, 21, 3, 35, 45, 63, 105, 15, 21, 315, 105],
      [1, 3, 5, 7, 9, 15, 21, 27, 35, 45, 63, 105, 135, 189, 315, 945]
    ],
    "smith_diagonal": [1, 8, 24, 24, 24, 48, 576, 576, 576, 1152, 3456, 3456, 3456, 27648, 82944, 82944],
    "cusp_orbit_weights": [1, 2, 1, 1, 2, 2, 2, 1, 1, 2, 2, 2, 1, 1, 2, 1],
    "weighted_column_sums": [
      1728, 1728, 1728, 1728, 1728, 1728, 1728, 1728, 1728, 1728, 1728, 1728, 1728,
      1728, 1728, 1728
    ],
    "expected_column_sum": 1728,
    "two_exponents_after_dividing_by_8": [1, 3, 3, 3, 4, 4, 4, 4, 7, 7, 7],
    "predicted_two_exponents": [1, 3, 3, 3, 4, 4, 4, 4, 7, 7, 7]
  }
]
\end{lstlisting}
\clearpage
\subsection{Dyadic models and unit norms}
Universal commutator, local-curve, V\'elu, group-ring, and gluing identities; all 128 residue states at each of depths three and four; all 400 cusp-phase comparisons; and every accepted source and target exponent vector in the fixed-seed unit-norm calculations. The general phase and preimage formulas are \eqref{even2:eta-phase}, \eqref{even2:norm-stencil}, \eqref{even2:deep-preimage}, and \eqref{even2:depth-cases}.

\noindent\textbf{Program.}
\begin{lstlisting}[language=Python]
"""Exact calculations for the dyadic descent identities.

Run with Python 3 and SymPy to evaluate the polynomial identities,
residue states, cusp phases, and eta-unit norm congruences.
"""
from fractions import Fraction as F
from pathlib import Path
import json
import itertools
import math
import random
import sympy as s

out = {}
N, h, u, t, z, a = s.symbols('N h u t z a')
A = s.Matrix([[1, 0], [3*N/2, 1]])
B = s.Matrix([[1, s.Rational(3, 2)], [0, 1]])
comm = A*B*A.inv()*B.inv()
expected = s.Matrix([[1-9*N/4, 27*N/8],
                     [-27*N*N/8, 1+9*N/4+81*N*N/16]])
assert s.simplify(comm-expected) == s.zeros(2)
comm8 = comm.subs(N, 8*h)
assert all(s.Poly(x, h).domain == s.ZZ for x in comm8)
assert s.simplify(comm8[1,0]/(8*h)).is_polynomial(h)
assert all(s.Poly((comm8-s.eye(2))[i,j], h).all_coeffs()[k] % 3 == 0
           for i in range(2) for j in range(2)
           for k in range(len(s.Poly((comm8-s.eye(2))[i,j], h).all_coeffs())))
out['commutator'] = str(comm8)

# The same A3 translation, its invariant map, and the exact local curve.
two = t*u*(u+t)
x = u*(u+t)
y = 1+u*u*(u+t)
curve_residual = s.expand(y*y-x*x*x-1)
assert s.expand(curve_residual-u*u*(u+t)*(2-two)) == 0
action = {u:t, t:-u-t}
assert s.expand(two.xreplace(action)-two) == 0
third_u = u
third_t = t
for _ in range(3):
    third_u, third_t = third_u.xreplace(action), third_t.xreplace(action)
assert s.expand(third_u-u) == 0 and s.expand(third_t-t) == 0
modular_map = (u*u+u*t+t*t)/3
assert s.expand(modular_map.xreplace(action)-modular_map) == 0
assert s.cancel((x**3+two**2)/(3*x**2)-modular_map) == 0
xx, yy = s.symbols('xx yy')
vx = (xx**3+4)/xx**2
vy = yy*(xx**3-8)/xx**3
velu = s.together(vy**2-vx**3+27).as_numer_denom()[0]
assert s.rem(velu, yy**2-xx**3-1, yy) == 0
out['prym_chart_and_order_three'] = {
    'curve_residual':str(curve_residual), 'factorization':str(u*u*(u+t)*(2-two)),
    'invariant_two':str(two),'invariant_quotient':str(modular_map),
    'third_iterate':[str(third_u),str(third_t)],
    'velu_map':[str(vx),str(vy)], 'velu_curve_residual':0}

# The regular representation verifies the exact integral S3 identity;
# the only denominator is 3, which is a unit on finite 2-groups.
perms = list(itertools.permutations(range(3)))
def comp(aa,bb):
    return tuple(aa[bb[i]] for i in range(3))
def reg(aa):
    return s.Matrix(6,6,lambda i,j:int(perms[i]==comp(aa,perms[j])))
cyc=(1,2,0)
ident=(0,1,2)
trans=[aa for aa in perms if aa!=ident and comp(aa,aa)==ident]
I=s.eye(6)
E=(I+reg(cyc)+reg(comp(cyc,cyc)))/3
assert E*E==E
assert all(reg(aa)*E==E*reg(aa) for aa in trans)
assert sum(((I+reg(aa))*(I-E) for aa in trans),s.zeros(6))==3*(I-E)
out['s3_three_old_norms'] = {
    'permutations':perms,'cycle':cyc,'transpositions':trans,
    'projector':[[str(z) for z in row] for row in E.tolist()],
    'complete_residual_matrix':[[0]*6 for _ in range(6)]}

# Exact Artin--Schreier transition identity used for the whole-model cover.
lhs = (a+(1+2*a)*z)**2 + a+(1+2*a)*z
rhs = (1+2*a)**2*(z*z+z) + a*(a+1)
assert s.expand(lhs-rhs) == 0
out['etale_gluing'] = True

# Enumerate the corrections for each shallow congruence condition.
shallow = []
for depth in (3,4):
    tested = 0
    states = []
    for T in range(8):
        for W in range(0,16,2):
            for H in range(2):
                exists = any((H-Z)%2 == 0 and
                    (4*T-2**(depth-3)*W+2**(depth-2)*Z)%8 == 0
                    for Z in range(8))
                predicted = ((H-W//2+(T if depth==4 else 0))%2 == 0)
                assert exists == predicted, (depth,T,W,H)
                states.append([T,W,H,[Z for Z in range(8) if (H-Z)%2==0 and
                    (4*T-2**(depth-3)*W+2**(depth-2)*Z)%8==0],predicted])
                tested += 1
    shallow.append({'depth':depth,'all_residue_states':tested,
        'columns':['T','W','H','all_Z_solutions_mod_8','predicted_existence'],
        'states':states})
out['shallow_kernel_elimination'] = shallow

# Derive the eta phase at the rational cusp 1/2 from an SL2 matrix
# and the Dedekind sum; compare against the phase used in the text.
def saw(x):
    return F(0) if x.denominator==1 else x-(x.numerator//x.denominator)-F(1,2)
def dedekind(d,c):
    return sum((saw(F(k,c))*saw(F(d*k,c)) for k in range(1,c)),F(0))
phase_rows=[]
for delta in range(1,401):
    c = 2
    g = math.gcd(c,delta)
    AA, CC = delta//g, c//g
    DD = pow(AA,-1,CC) if CC>1 else 0
    BB = (AA*DD-1)//CC
    assert AA*DD-BB*CC == 1
    derived = F(AA+DD,24*CC)-dedekind(DD,CC)/2-F(1,8)-F(BB*g,24*delta)
    claimed = F(delta,48)+F(g*g,48*delta)-F(1,8)
    assert (derived-claimed).denominator == 1, (delta,derived,claimed)
    phase_rows.append([delta,AA,BB,CC,DD,str(derived),str(claimed),str(derived-claimed)])
out['dedekind_phase_cases'] = {'count':400,
    'columns':['delta','A','B','C','D','derived','claimed','integer_difference'],
    'complete_table':phase_rows}

# Compute norm congruences for rational eta units.  Newman
# conditions are imposed on arbitrary source exponent vectors, including
# negative exponents, and the Euler norm stencil supplies the target.
rng = random.Random(2601126)
def factors(n):
    return [int(p) for p in s.factorint(n)]
def vp(n,p):
    v=0
    while n%p==0:
        n//=p; v+=1
    return v
def valid_unit(exps, level):
    if sum(exps.values()) != 0:return False
    if sum(d*b for d,b in exps.items())%24:return False
    if sum((level//d)*b for d,b in exps.items())%24:return False
    return all(sum(vp(d,p)*b for d,b in exps.items())%2==0 for p in factors(level))
eta_rows=[]
for depth in range(2,8):
    for M in (1,3,5,9,15):
        odd_divs=[int(d) for d in s.divisors(M)]
        keys=[(i,d) for d in odd_divs for i in range(depth+1)]
        accepted=0
        accepted_cases=[]
        for trial in range(18000):
            vals=[rng.randrange(-24,25) for _ in keys[:-1]]
            vals.append(-sum(vals))
            av=dict(zip(keys,vals))
            eta={2**i*d:v for (i,d),v in av.items()}
            if not valid_unit(eta,2**depth*M):continue
            b={}
            for d in odd_divs:
                b[0,d]=3*av[0,d]+2*av[1,d]
                b[1,d]=-av[0,d]+2*av[2,d]
                for i in range(2,depth):b[i,d]=2*av[i+1,d]
            target={2**i*d:v for (i,d),v in b.items()}
            assert valid_unit(target,2**(depth-1)*M)
            assert all((b[0,d]-b[1,d])%2==0 for d in odd_divs)
            assert all(v%2==0 for (i,d),v in b.items() if i>=2)
            assert all(sum(vp(d,p)*v for (i,d),v in b.items())%4==0 for p in factors(M))
            if depth>=3:
                reciprocal=sum((2**(depth-1)*M//(2**i*d))*v for (i,d),v in b.items())
                T=reciprocal//24
                W=sum((M//d)*b[1,d] for d in odd_divs)
                H=(sum(i*v for (i,d),v in b.items())+sum(b[1,d] for d in odd_divs))//2
                assert W%2==0
                assert sum(b[depth-1,d] for d in odd_divs)%4==0
                assert (T%2==0 if depth>=5 else (H-W//2+(T if depth==4 else 0))%2==0)
            accepted+=1
            accepted_cases.append([trial+1,vals,
                [b[i,d] for d in odd_divs for i in range(depth)],
                sum(target.values()),sum(d*v for d,v in target.items()),
                sum((2**(depth-1)*M//d)*v for d,v in target.items())])
            if accepted>=64:break
        assert accepted>0, (depth,M)
        eta_rows.append({'depth':depth,'odd_part':M,'valid_source_units':accepted,
                        'trials':trial+1,'source_coordinates':keys,
                        'target_coordinates':[(i,d) for d in odd_divs for i in range(depth)],
                        'columns':['trial','source_exponents','target_exponents',
                                   'target_weight_sum','target_infinity_sum','target_reciprocal_sum'],
                        'accepted_cases':accepted_cases})
out['eta_norm_cases']=eta_rows
out['total_valid_source_units']=sum(row['valid_source_units'] for row in eta_rows)
out['conclusion']='All exact assertions passed.'
dest=Path(__file__).with_suffix('.json')
dest.write_text(json.dumps(out,ensure_ascii=False,indent=2)+'\n')
print(json.dumps(out,ensure_ascii=False,indent=2))
\end{lstlisting}
\noindent\textbf{Output.}

\clearpage
\subsection{Odd-prime group rings and marked units}
Every group-ring coefficient for $p=5,7,11,13$, the character-depth calculation for every prime from 5 through 101, seven complete cusp-order matrices with nonzero determinant witnesses, twenty complete norm matrices with integral preimages, and forty-eight exact atomic resultants. A determinant is recorded by its sign and consecutive decimal digit blocks; concatenating all blocks gives its full absolute value. The output includes a vector with zero first moment and shifted exponents nonzero modulo the coefficient prime. The identities for arbitrary $p$ are \eqref{oddp:steinberg}, \eqref{oddp:shifted-rank-block}, \eqref{oddp:ordinary-right-inverse}, \eqref{oddp:Euler-norm-low}, and \eqref{oddp:Euler-norm-high}. For the last polynomial, $2(X-1)-(X^2-1)=-(X-1)^2$ has derivative zero at $1$ and degree $2<p-1$ for $p\ge5$; it is therefore nonzero in $\F_p[X]/((X-1)^{p-1})$. Here $(X-1)\Phi_p(X)=X^p-1=(X-1)^p$ in $\F_p[X]$, so $\Phi_p(X)=(X-1)^{p-1}$ in that ring.

\noindent\textbf{Program.}
\begin{lstlisting}[language=Python]
"""Exact calculations for the odd-prime seed and marked unit formulas.

The program constructs the group elements, cusp rows, integer matrices,
determinants, integral preimages, and atomic resultants used in the checks.
"""
from pathlib import Path
from collections import Counter
from fractions import Fraction
from math import gcd
import hashlib
import json
import sympy as sp
from sympy.matrices.normalforms import smith_normal_form
from sympy.polys.domains import ZZ

OUT = Path(__file__).with_suffix('.json')
ANS = {"purpose": __doc__, "arithmetic": "exact integers, fractions, finite fields", "tests": {}}

def canon(g, p):
    return min(tuple(x % p for x in g), tuple(-x % p for x in g))

def mul(g, h, p):
    a,b,c,d = g
    e,f,k,l = h
    return canon((a*e+b*k,a*f+b*l,c*e+d*k,c*f+d*l),p)

def line(v, p):
    x,y = (v[0] % p, v[1] % p)
    if y == 0:
        return p
    return x * pow(y,-1,p) % p

def sl_projective(p):
    return sorted({canon((a,b,c,d),p)
                   for a in range(p) for b in range(p)
                   for c in range(p) for d in range(p)
                   if (a*d-b*c) % p == 1})

st_results = []
for p in [5,7,11,13]:
    gs = sl_projective(p)
    points = [(x,1) for x in range(p)] + [(1,0)]
    hs = {}
    for g in gs:
        a,b,c,d = g
        hs[g] = sum(line((a*x+b*y,c*x+d*y),p) == j
                    for j,(x,y) in enumerate(points)) - 1
    conv = dict.fromkeys(gs,0)
    for g in gs:
        if not hs[g]:
            continue
        for h in gs:
            if hs[h]:
                conv[mul(g,h,p)] += hs[g] * hs[h]
    u = len(gs)//p
    bad = [(g,conv[g]-u*hs[g]) for g in gs if conv[g] != u*hs[g]]
    assert not bad and sum(hs.values()) == 0 and gcd(u,p)==1
    st_results.append({"p":p,"group_order":len(gs),"u":u,
        "H_coefficient_distribution":dict(sorted(Counter(hs.values()).items())),
        "augmentation":sum(hs.values()),"H_squared_minus_uH_nonzero_entries":bad,
        "number_of_residual_coefficients_checked":len(gs),
        "coefficient_table_columns":["matrix_a_b_c_d","H","H_squared","H_squared_minus_uH"],
        "complete_coefficient_table":[[list(g),hs[g],conv[g],conv[g]-u*hs[g]] for g in gs]})
ANS["tests"]["steinberg_convolution"] = st_results

def rank_mod(mat, p):
    a = [[x%p for x in row] for row in mat]
    nr,nc = len(a),len(a[0])
    r=0
    for c in range(nc):
        pivot=next((i for i in range(r,nr) if a[i][c]),None)
        if pivot is None:
            continue
        a[r],a[pivot] = a[pivot],a[r]
        inv=pow(a[r][c],-1,p)
        a[r]=[(x*inv)%p for x in a[r]]
        for i in range(nr):
            if i!=r and a[i][c]:
                t=a[i][c]
                a[i]=[(x-t*y)%p for x,y in zip(a[i],a[r])]
        r+=1
        if r==nr:
            break
    return r

char_results=[]
for p in list(sp.primerange(5,102)):
    tail=[(n,d) for n in range(1,p+2) for d in range(p-1)
          if n%(p-1)==0 and (n+d-(p-1))%(p+1)==0]
    igusa=[(n,a) for n in range(1,p+2) for a in range(p-1)
           if n%(p+1)==0 and (n-a)%(p-1)==0]
    assert tail==[(p-1,0)] and igusa==[(p+1,2)]
    scalar_bad=[]
    old_nonscalar=[]
    for a in range(1,p):
        c=a*a%p
        diag=(pow(c,-1,p)*a%p,pow(a,-1,p))
        assert diag[0]==diag[1]
        old=(pow(a,3,p),pow(a,-1,p))
        if old[0]!=old[1]:
            old_nonscalar.append(a)
    # Homogeneous functions f(lambda v)=lambda^2 f(v), the induced character.
    points=[(x,1) for x in range(p)]+[(1,0)]
    constraints=[]
    for a,b,c,d in [(1,1,0,1),(1,0,1,1)]:
        for j,(x,y) in enumerate(points):
            X,Y=(a*x+b*y)%p,(c*x+d*y)%p
            target=line((X,Y),p)
            scale=Y if Y else X
            row=[0]*(p+1)
            row[target]=scale*scale%p
            row[j]=(row[j]-1)%p
            constraints.append(row)
    rank=rank_mod(constraints,p)
    assert rank==p+1
    char_results.append({"p":p,"tail_solutions":tail,"igusa_solutions":igusa,
        "induced_invariant_dimension":p+1-rank,
        "correct_scalar_bad_residues":scalar_bad,
        "old_scalar_nonscalar_residues":old_nonscalar})
ANS["tests"]["characters"] = char_results

def divs(n):
    return [int(d) for d in sp.divisors(n)]

def cusp_challenge(p,n,M):
    N=p**n*M
    rows=[]
    for i in range(n+1):
        for c0 in divs(M):
            for alpha in (range(1,p) if 0<i<n else [None]):
                c=p**i*c0
                A=1 if alpha is None else alpha*c0%p
                while gcd(A,c)>1:
                    A+=p
                rows.append((i,c0,alpha,A,c))
    columns=[("ordinary",d,None) for d in divs(N) if d!=1]
    columns += [("shift",p**j*d,k) for j in range(n-1)
                for d in divs(M) for k in range(1,p-1)]
    mat=[]
    for i,c0,alpha,A,c in rows:
        width=N//gcd(N,c*c)
        def ordinary(d):
            return Fraction(width*gcd(d,c)**2,d)
        def shifted(d,k):
            return Fraction(width*gcd(p*d*A+k*c,p*c)**2,p*p*d)
        row=[]
        for typ,d,k in columns:
            val=(ordinary(d)-ordinary(1) if typ=="ordinary"
                 else shifted(d,k)-shifted(d,p-1))
            assert val.denominator==1
            row.append(int(val))
        mat.append(row)
    assert len(rows)==(2+(n-1)*(p-1))*len(divs(M))
    assert len(columns)==len(rows)-1
    # Delete the last cusp row: this square minor is an exact rank witness.
    determinant=int(sp.polys.matrices.DomainMatrix.from_Matrix(sp.Matrix(mat[:-1])).det())
    assert determinant!=0
    digits=str(abs(determinant))
    blocks=[digits[i:i+60] for i in range(0,len(digits),60)]
    sign=1 if determinant>0 else -1
    assert sign*int(''.join(blocks))==determinant
    return {"p":p,"n":n,"M":M,"rows":rows,"columns":columns,
        "matrix":mat,"deleted_row":len(rows)-1,
        "square_minor_determinant":{"sign":sign,
            "decimal_blocks_to_concatenate":blocks},"rank":len(columns)}

ANS["tests"]["cusp_order_exact_rank"]=[cusp_challenge(*case) for case in
    [(5,2,1),(5,2,4),(5,3,6),(7,2,4),(7,3,4),(11,3,1),(13,2,2)]]

norm_stencils=[]
for p in [5,7,11,13]:
    for depth in range(2,7):
        # target b_0,...,b_depth; source a_0,...,a_(depth+1)
        a=sp.zeros(depth+1,depth+2)
        a[0,0]=p+1;a[0,1]=p;a[1,0]=-1;a[1,2]=p
        for i in range(2,depth+1):
            a[i,i+1]=p
        snf=smith_normal_form(a,domain=ZZ)
        diagonals=[abs(int(snf[i,i])) for i in range(depth+1)]
        assert diagonals==[1]+[p]*depth
        assert list(sp.ones(1,depth+1)*a)==[p]*(depth+2)
        target_weights=sp.Matrix([[p**i for i in range(depth+1)]])
        assert list(target_weights*a)==[p**i for i in range(depth+2)]
        # A basis of the complete congruence kernel b0+b1=0; bi=0 (i>=2).
        basis=sp.zeros(depth+1,depth+1)
        basis[0,0]=p;basis[0,1]=-1;basis[1,1]=1
        for i in range(2,depth+1):basis[i,i]=p
        preimages=[]
        for j in range(depth+1):
            b=list(basis[:,j]);v=[0]*(depth+2)
            v[0]=-b[1];v[1]=(b[0]+(p+1)*b[1])//p
            for i in range(2,depth+1):v[i+1]=b[i]//p
            assert a*sp.Matrix(v)==sp.Matrix(b)
            preimages.append(v)
        norm_stencils.append({"p":p,"target_depth":depth,"matrix":a.tolist(),
            "smith_diagonal":diagonals,"congruence_kernel_basis":basis.tolist(),
            "integral_preimage_columns":preimages})
ANS["tests"]["ordinary_norm_stencil"] = norm_stencils

t,q,z=sp.symbols('t q z')
atomic=[]
for p in [5,7]:
    phi=sp.Poly(sum(z**i for i in range(p)),z,domain=sp.ZZ[q])
    for k in range(p):
        for r in [1,2,p,2*p]:
            result=sp.resultant(t**p-q,1-z**k*t**r,t)
            expected=1-q**r if r%p else (1-z**k*q**(r//p))**p
            residue=sp.rem(sp.Poly(sp.expand(result-expected),z,domain=sp.ZZ[q]),phi)
            assert residue.is_zero
            atomic.append({"p":p,"k":k,"r":r,"residual_polynomial":"0"})
ANS["tests"]["atomic_euler_norm_resultants"] = atomic
X=sp.symbols('X')
moment_polynomial=sp.expand(2*(X-1)-(X**2-1))
assert sp.expand(moment_polynomial+(X-1)**2)==0
assert sp.diff(moment_polynomial,X).subs(X,1)==0
assert sp.Poly(moment_polynomial,X).degree()==2
ANS["tests"]["first_moment_counterexample"] = {
    "all_p_ge_5":True,"shift_exponents":[2,-1],
    "first_moment":0,"full_polynomial":"2(X-1)-(X^2-1)=-(X-1)^2",
    "nonzero_mod_Phi_p_mod_p":True,
    "interpretation":"The first pi moment vanishes while some shifted exponents are nonzero modulo p."}

ANS["all_assertions_passed"]=True
ANS["script_sha256"]=hashlib.sha256(Path(__file__).read_bytes()).hexdigest()
OUT.write_text(json.dumps(ANS,ensure_ascii=False,indent=2,default=int)+'\n')
print(json.dumps({"output":str(OUT),"steinberg_cases":len(st_results),
    "character_primes":len(char_results),"cusp_cases":len(ANS['tests']['cusp_order_exact_rank']),
    "stencil_cases":len(norm_stencils),"atomic_norm_cases":len(atomic),
    "all_assertions_passed":True},ensure_ascii=False))
\end{lstlisting}
\noindent\textbf{Output.}

\clearpage
\subsection{Ternary geometry identities}
The full symbolic endpoint matrices, their commutator and divisibility quotients, the three nilpotent coefficients, the conductor identity, and the shallow square-zero identity. The symbolic parameter is arbitrary. The local calculations are \eqref{tern:three-nil-coefficients}, \eqref{tern:conductor-inclusions}, and \eqref{tern:paired-nil-ideal}.

\noindent\textbf{Program.}
\begin{lstlisting}[language=Python]
"""Exact symbolic identities for the ternary geometry calculations.

Run with Python 3 and SymPy.  All arithmetic below is exact.  The parameter m
stands for N/27, so the matrix identities hold at every depth n >= 3.
"""
import json
from pathlib import Path
import sympy as s

m = s.symbols('m', integer=True)
N = 27*m
S = s.Matrix([[1, 0], [-4*N/3, 1]])
T = s.Matrix([[1, s.Rational(4, 3)], [0, 1]])
A = s.diag(3, 1)
comm = s.simplify(S*T*S.inv()*T.inv())
checks = {}
checks['S_cubed'] = S**3 == s.Matrix([[1, 0], [-4*N, 1]])
checks['T_cubed'] = T**3 == s.Matrix([[1, 4], [0, 1]])
checks['common_lower_S'] = A*S*A.inv() == s.Matrix([[1, 0], [-4*N/9, 1]])
checks['common_lower_T'] = A*T*A.inv() == s.Matrix([[1, 4], [0, 1]])
entries = [(comm[0, 0]-1)/4, comm[0, 1]/4,
           comm[1, 0]/N, (comm[1, 1]-1)/4]
checks['commutator_in_Gamma0N_and_Gamma4'] = all(
    s.Poly(s.expand(x), m).domain == s.ZZ for x in entries)

a0,a1,a2 = s.symbols('a0 a1 a2')
v = [a1-a0, a2-a1, a0-a2]
checks['normalized_first_coefficients_sum_zero'] = s.expand(sum(v)) == 0
nu = []
for k in range(3):
    shifted = v[k:] + v[:k]
    nu.append(s.expand(shifted[2]-shifted[1]))
checks['three_original_nil_coefficients_equal_mod_3'] = all(
    s.Poly(s.expand(x-nu[0]), a0,a1,a2, modulus=3).is_zero for x in nu)

# A uniformizer lambda' with (lambda')^2 = -3 is used in the geometric proof.
# In B=A0[w]/(w^2-xy), lambda'=G w.  The following is the exact conductor
# calculation retaining the supersingular factor G.
x,y,G,a,b,w = s.symbols('x y G a b w')
conductor = s.rem(G*w*(a+b*w) - (G*w*a + G*x*y*b), w*w-x*y, w)
checks['full_conductor_identity'] = s.expand(conductor) == 0

# The shallow-square-zero ideal J=I_(F-C_L-C_R)/I_F has generator
# h=G0 tL tR when F=G0 tL^2 tR^2.  h^2=G0 F.
g0,tL,tR = s.symbols('g0 tL tR')
checks['paired_shallow_square_zero'] = s.expand(
    (g0*tL*tR)**2 - g0*(g0*tL*tL*tR*tR)) == 0

assert all(checks.values()), checks
result = {'exact_checks':checks,
          'commutator':[[str(z) for z in row] for row in comm.tolist()],
          'commutator_integral_divisibility_quotients':[str(s.expand(z)) for z in entries],
          'three_nil_coefficients':[str(z) for z in nu],
          'scope':'Symbolic identities for arbitrary integer m=N/27.'}
destination = Path(__file__).with_suffix('.json')
destination.write_text(json.dumps(result, indent=2), encoding='utf-8')
print(json.dumps(result, indent=2))
\end{lstlisting}
\noindent\textbf{Output.}
\begin{lstlisting}[language={}]
{
  "exact_checks": {
    "S_cubed": true,
    "T_cubed": true,
    "common_lower_S": true,
    "common_lower_T": true,
    "commutator_in_Gamma0N_and_Gamma4": true,
    "normalized_first_coefficients_sum_zero": true,
    "three_original_nil_coefficients_equal_mod_3": true,
    "full_conductor_identity": true,
    "paired_shallow_square_zero": true
  },
  "commutator": [["48*m + 1", "-64*m"], ["-1728*m**2", "48*m*(48*m - 1) + 1"]],
  "commutator_integral_divisibility_quotients": ["12*m", "-16*m", "-64*m", "576*m**2 - 12*m"],
  "three_nil_coefficients": ["a0 + a1 - 2*a2", "-2*a0 + a1 + a2", "a0 - 2*a1 + a2"],
  "scope": "Symbolic identities for arbitrary integer m=N/27."
}
\end{lstlisting}
\clearpage
\subsection{Ternary Prym and auxiliary-prime identities}
The cubic quotient, full-level-six map, quartic good model, semilinear inertia and cubic action, all projective full-level-four group elements and stabilizers, every coefficient of the $A_4$ identity, and the full auxiliary-five packet matrices. These are the calculations in Proposition~\ref{tern:prym-model} and \eqref{tern:five-packets}--\eqref{tern:five-coefficients}.

\noindent\textbf{Program.}
\begin{lstlisting}[language=Python]
"""Exact formula certificates for the cubic/Prym identities, 26 November 2026.

Python 3 and SymPy compute the displayed polynomial identities and
finite-group coefficients exactly.
"""
from pathlib import Path
import itertools
import json
import sympy as s

out = {}
lam, x, y, f, r, pi, u, v, t, z, ii = s.symbols(
    'lam x y f r pi u v t z ii')
j_leg = 256*(lam**2-lam+1)**3/(lam**2*(1-lam)**2)
w = 16*(lam**2-lam+1)/x**2
num = s.together(w**3-j_leg).as_numer_denom()[0]
assert s.rem(num, x**3-4*lam*(lam-1), x) == 0
inverse_residual = s.together(lam*(lam-1)*w/(4*(lam**2-lam+1))-x)
assert s.rem(inverse_residual.as_numer_denom()[0],
             x**3-4*lam*(lam-1), x) == 0
out['legendre_cube_and_inverse'] = [0, 0]

lambda_k = (r+1)*(r-3)**3/((r-1)*(r+3)**3)
y_double = (r**4+18*r**2-27)/(8*r**3)
assert s.cancel((y_double+1)/2-1/(1-lambda_k)) == 0
x_double = (f**4-8*f)/(4*(f**3+1))
y_double_f = (f**6+20*f**3-8)/(8*r**3)
double_num = s.together(y_double_f**2-x_double**3-1).as_numer_denom()[0]
assert s.rem(double_num, r**2-f**3-1, r) == 0
out['actual_full6_doubling'] = [0, 0]

good_eq = v**2-u**3+pi**2*u**2-u
old_eq = (pi**3*v)**2-(-1+pi**2*u)**3-1
assert s.rem(s.expand(old_eq-pi**6*good_eq), pi**4-3, pi) == 0
infinity_eq = s.cancel(z**3*good_eq.subs({u:t/z, v:-1/z}))
assert s.expand(infinity_eq-(z-t**3+pi**2*t**2*z-t*z**2)) == 0
assert s.Poly(s.diff(good_eq.subs(pi,0),u),u, modulus=3).as_expr() == -1
out['quartic_good_model_and_infinity'] = [0, 0, -1]

# Semilinear inertia: substitute the uniformizer as well as coordinates.
sigma = {pi:ii*pi, u:-u, v:ii*v}
sigma_res = s.expand(good_eq.xreplace(sigma)+good_eq)
assert s.rem(sigma_res, ii**2+1, ii) == 0
zeta = (-1+ii*pi**2)/2
rho_u = zeta*u+(pi**2-ii)/2
rho_res = s.expand(good_eq.subs(u,rho_u)-good_eq)
rho_res = s.rem(s.rem(rho_res, ii**2+1, ii), pi**4-3, pi)
assert s.expand(rho_res) == 0
assert s.rem(s.expand(zeta**2+zeta+1), ii**2+1, ii).subs(pi**4,3) == 0
out['sigma_and_rho_good_model'] = [0, 0]

# The full mod-4 projective deck group and the even-M stabilizer.
def mm(a,b,n):
    return tuple(sum(a[2*i+k]*b[2*k+j] for k in range(2))%n
                 for i in range(2) for j in range(2))
def canonical(a,n):
    return min(a, tuple((-c)%n for c in a))
def projective_sl2(n):
    return sorted({canonical(a,n) for a in itertools.product(range(n),repeat=4)
                   if (a[0]*a[3]-a[1]*a[2])%n==1})
group4 = projective_sl2(4)
ident4 = canonical((1,0,0,1),4)
mul4 = lambda a,b: canonical(mm(a,b,4),4)
inv4 = {a:next(b for b in group4 if mul4(a,b)==ident4) for a in group4}
generators = {mul4(mul4(mul4(a,b),inv4[a]),inv4[b])
              for a in group4 for b in group4}
derived = {ident4}
while True:
    enlarged = derived | {mul4(a,b) for a in derived for b in generators}
    if enlarged == derived:
        break
    derived = enlarged
even_stabilizer = [a for a in group4 if a[2]%2==0]
assert len(group4)==24 and len(derived)==12 and len(even_stabilizer)==8
out['full4_deck_group'] = {
    'elements':group4, 'derived_subgroup':sorted(derived),
    'abelianization_order':2, 'even_M_stabilizer':even_stabilizer}

# The complete coefficientwise A4 identity, using its action on four letters.
perms = list(itertools.permutations(range(4)))
def sign(a):
    return (-1)**sum(a[i]>a[j] for i in range(4) for j in range(i+1,4))
def compose(a,b):
    return tuple(a[b[i]] for i in range(4))
ident = tuple(range(4))
group = [a for a in perms if sign(a)==1]
vfour = [a for a in group if compose(a,a)==ident]
stabilizers = [[a for a in group if a[k]==k] for k in range(4)]
residual = [sum(a in h for h in stabilizers)-1+int(a in vfour)
            -4*int(a==ident) for a in group]
assert residual == [0]*12
out['a4_group_ring'] = {'group':group,'vfour':vfour,
                         'stabilizers':stabilizers,'residual':residual}

rr=s.symbols('rr')
assert s.expand((1-rr)**2+3*rr-(1+rr+rr**2)) == 0
out['prym_delta_identity'] = 0

# Entire packet maps, including the cyclotomic permutation.
I=s.eye(2)
tau=s.Matrix([[0,1],[1,0]])
zero=s.zeros(2)
alpha=(5*I).col_join(I)
beta=tau.col_join(5*tau)
W=zero.row_join(tau).col_join(tau.row_join(zero))
Tau=tau.row_join(zero).col_join(zero.row_join(tau))
plus=alpha+beta
minus=alpha-beta
anti=s.Matrix([1,-1])
rat=s.Matrix([1,1])
assert W*alpha==beta and W*beta==alpha
assert W*plus==plus and W*minus==-minus
assert plus*anti==4*anti.col_join(-anti)
assert minus*anti==6*anti.col_join(anti)
assert minus*rat==4*rat.col_join(-rat)
projector=(s.eye(4)-Tau)*(s.eye(4)+W)/4
assert projector**2==projector and projector.rank()==1
assert projector*plus*anti==plus*anti
out['auxiliary5_packets']={
    'alpha':alpha.tolist(),'beta':beta.tolist(),'w5':W.tolist(),
    'tau':Tau.tolist(),'plus_on_anti':list(plus*anti),
    'minus_on_anti':list(minus*anti),
    'minus_on_rational':list(minus*rat),
    'simultaneous_projector':projector.tolist()}

# Exact anti weights and valuation thresholds; finite residue calculation.
weights = {chi:[r for r in range(4) if (r-chi-2)%4==0]
           for chi in (0,1)}
assert weights == {0:[2],1:[3]}
out['anti_weights_mod4']={'central':weights[0],'tail':weights[1],
                         'threshold_e_over_pminus1':2,
                         'depth_of_three_times_depth2_at_least':6,
                         'depth_of_delta_at_least':3}

def encode(vv):
    if isinstance(vv,s.Basic):
        return int(vv) if vv.is_Integer else str(vv)
    raise TypeError(type(vv).__name__)

destination=Path(__file__).with_suffix('.json')
destination.write_text(json.dumps(out,ensure_ascii=False,indent=2,default=encode)+'\n')
print('All cubic/Prym exact identities passed.')
print('Projective full-4 group: 24; commutator subgroup: 12; even stabilizer: 8.')
print('A4 identity: 12 zero coefficients; auxiliary plus coefficient: 4; discarded minus coefficient: 6.')
print(destination.name)
\end{lstlisting}
\noindent\textbf{Output.}
\begin{lstlisting}[language={}]
{
  "legendre_cube_and_inverse": [0, 0],
  "actual_full6_doubling": [0, 0],
  "quartic_good_model_and_infinity": [0, 0, -1],
  "sigma_and_rho_good_model": [0, 0],
  "full4_deck_group": {
    "elements": [
      [0, 1, 3, 0],
      [0, 1, 3, 1],
      [0, 1, 3, 2],
      [0, 1, 3, 3],
      [1, 0, 0, 1],
      [1, 0, 1, 1],
      [1, 0, 2, 1],
      [1, 0, 3, 1],
      [1, 1, 0, 1],
      [1, 1, 1, 2],
      [1, 1, 2, 3],
      [1, 1, 3, 0],
      [1, 2, 0, 1],
      [1, 2, 1, 3],
      [1, 2, 2, 1],
      [1, 2, 3, 3],
      [1, 3, 0, 1],
      [1, 3, 1, 0],
      [1, 3, 2, 3],
      [1, 3, 3, 2],
      [2, 1, 1, 1],
      [2, 1, 1, 3],
      [2, 1, 3, 0],
      [2, 1, 3, 2]
    ],
    "derived_subgroup": [
      [0, 1, 3, 1],
      [0, 1, 3, 3],
      [1, 0, 0, 1],
      [1, 0, 2, 1],
      [1, 1, 1, 2],
      [1, 1, 3, 0],
      [1, 2, 0, 1],
      [1, 2, 2, 1],
      [1, 3, 1, 0],
      [1, 3, 3, 2],
      [2, 1, 1, 1],
      [2, 1, 1, 3]
    ],
    "abelianization_order": 2,
    "even_M_stabilizer": [
      [1, 0, 0, 1],
      [1, 0, 2, 1],
      [1, 1, 0, 1],
      [1, 1, 2, 3],
      [1, 2, 0, 1],
      [1, 2, 2, 1],
      [1, 3, 0, 1],
      [1, 3, 2, 3]
    ]
  },
  "a4_group_ring": {
    "group": [
      [0, 1, 2, 3],
      [0, 2, 3, 1],
      [0, 3, 1, 2],
      [1, 0, 3, 2],
      [1, 2, 0, 3],
      [1, 3, 2, 0],
      [2, 0, 1, 3],
      [2, 1, 3, 0],
      [2, 3, 0, 1],
      [3, 0, 2, 1],
      [3, 1, 0, 2],
      [3, 2, 1, 0]
    ],
    "vfour": [[0, 1, 2, 3], [1, 0, 3, 2], [2, 3, 0, 1], [3, 2, 1, 0]],
    "stabilizers": [
      [[0, 1, 2, 3], [0, 2, 3, 1], [0, 3, 1, 2]],
      [[0, 1, 2, 3], [2, 1, 3, 0], [3, 1, 0, 2]],
      [[0, 1, 2, 3], [1, 3, 2, 0], [3, 0, 2, 1]],
      [[0, 1, 2, 3], [1, 2, 0, 3], [2, 0, 1, 3]]
    ],
    "residual": [0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0, 0]
  },
  "prym_delta_identity": 0,
  "auxiliary5_packets": {
    "alpha": [[5, 0], [0, 5], [1, 0], [0, 1]],
    "beta": [[0, 1], [1, 0], [0, 5], [5, 0]],
    "w5": [[0, 0, 0, 1], [0, 0, 1, 0], [0, 1, 0, 0], [1, 0, 0, 0]],
    "tau": [[0, 1, 0, 0], [1, 0, 0, 0], [0, 0, 0, 1], [0, 0, 1, 0]],
    "plus_on_anti": [4, -4, -4, 4],
    "minus_on_anti": [6, -6, 6, -6],
    "minus_on_rational": [4, 4, -4, -4],
    "simultaneous_projector": [
      ["1/4", "-1/4", "-1/4", "1/4"],
      ["-1/4", "1/4", "1/4", "-1/4"],
      ["-1/4", "1/4", "1/4", "-1/4"],
      ["1/4", "-1/4", "-1/4", "1/4"]
    ]
  },
  "anti_weights_mod4": {
    "central": [2],
    "tail": [3],
    "threshold_e_over_pminus1": 2,
    "depth_of_three_times_depth2_at_least": 6,
    "depth_of_delta_at_least": 3
  }
}
\end{lstlisting}
\clearpage
\subsection{Ternary units and complete norm lattices}
The exceptional cubic norms and cancellation, the wild cusp and its complete chord and tangent identities at level 27, all 24 multiplier values and all 576 multiplication residuals, the universal eta stencil and kernel, both shallow corrections, all six boundary residues, and twenty complete integral norm-lattice comparisons. The general formulas are \eqref{tern:eta-stencil}, \eqref{tern:eta-preimage}, \eqref{tern:reciprocal-identity}, and \eqref{tern:extra-rational}. In each lattice record let $I$ be the full norm image matrix and $P$ the predicted basis matrix. The printed integer matrices $C,D$ satisfy $IC=P$ and $PD=I$, which prove both inclusions between their integer column lattices.

\noindent\textbf{Program.}
\begin{lstlisting}[language=Python]
"""Complete exact checks for the ternary unit identities.

Python 3 and SymPy.  These are finite formula and lattice certificates;
the all-depth geometric and norm arguments are proved in the article.
Every input matrix, congruence basis, and output HNF is recorded in JSON.
"""
from pathlib import Path
from math import gcd
import json
import sympy as s
from sympy.matrices.normalforms import hermite_normal_form

out = {}
zeta,W,z = s.symbols('zeta W z')
phi = zeta*zeta+zeta+1
def red(f):
    return s.rem(s.expand(f), phi, zeta).expand()
a,b = 3*(zeta-1),3*(zeta*zeta-1)
rho = zeta-zeta*zeta
disc = red((W-a)*(W-b))
Y = 2*W+9
assert disc == W*W+9*W+27
assert red(Y*Y-4*disc+27) == 0
num_norm = disc-27
den_norm = red((Y-3*rho)**3+(-2*(zeta*zeta-1))**3*disc)
assert red(num_norm-W*(W+9)) == 0
assert red(den_norm-8*(W-a)*W*(W+9)) == 0
assert red(8*num_norm*(W-a)-den_norm) == 0
line = red((3*rho+2*(zeta*zeta-1)*z)**2-4*z**3+27)
assert red(line+4*z*(z-3)*(z-3*zeta)) == 0
assert red(-9-3*rho-6*(zeta*zeta-1)) == 0
out['actual_X027'] = {
    'curve':'Y^2=4*z^3-27; Y=2*W+9',
    'z_cubed':str(disc),'numerator_norm':str(s.factor(num_norm)),
    'denominator_norm':str(den_norm),
    'line_intersection':'-4*z*(z-3)*(z-3*zeta)',
    'norm_of_f':'1/(W-3*(zeta-1))',
    'all_polynomial_residuals':0}

# The cusp at 0 and its cubic deck difference on X_0(27).
x = s.symbols('x')
yu = -2-3*zeta
slope, intercept = zeta*zeta-1, 1+3*zeta
line_y = slope*x+intercept
flex = s.expand((3*x-5)**2+(3*x-5)-x**3+7)
chord = red(line_y**2+line_y-x**3+7)
wild_residuals = {
    'rational_cusp_flex':s.expand(flex+(x-3)**3),
    'deck_difference_on_curve':red(yu**2+yu+7),
    'conjugate_equals_inverse':red((-2-3*zeta*zeta)-(-1-yu)),
    'chord_at_minus_P0':red(3*slope+intercept+5),
    'chord_at_TP0':red(3*zeta*slope+intercept-4),
    'chord_factorization':red(chord+x*(x-3)*(x-3*zeta)),
    'inverse_of_third_intersection':red(yu+intercept+1),
    'horizontal_flex_at_u':red(yu**2+yu-x**3+7+x**3)}
assert all(value==0 for value in wild_residuals.values())
out['wild_cusp_X027'] = {
    'curve':'y^2+y=x^3-7', 'P0':[3,4],
    'TP0':['3*zeta',4], 'u':['0',str(yu)],
    'slope':str(slope), 'intercept':str(intercept),
    'rational_cusp_tangent_polynomial':str(flex),
    'chord_intersection_polynomial':str(chord),
    'all_named_residuals':{key:int(value) for key,value in wild_residuals.items()}}

# Test the eta^8 multiplier on every group element.
G=[(a,b,c,d) for a in range(3) for b in range(3)
   for c in range(3) for d in range(3) if (a*d-b*c)%3==1]
def mul(g,h):
    a,b,c,d=g; e,f,k,l=h
    return ((a*e+b*k)%3,(a*f+b*l)%3,
            (c*e+d*k)%3,(c*f+d*l)%3)
def chi(g):
    a,b,c,d=g
    return (a*b if c==0 else (a+d)*pow(c,-1,3))%3
residuals=[(chi(mul(g,h))-chi(g)-chi(h))%3 for g in G for h in G]
assert len(G)==24 and residuals==[0]*576
out['eta8_multiplier']={'elements':G,'values':[chi(g) for g in G],
                        'all_576_residuals':residuals}

# Universal source stencil and all shallow recovery exponents.
p = s.symbols('p', integer=True, positive=True)
b0,b1,b2,d0,k0 = s.symbols('b0 b1 b2 d0 k0')
src=s.Matrix([-b1+p*k0,(b0+(p+1)*b1)/p-(p+1)*k0,k0,b2/p])
mat=s.Matrix([[p+1,p,0,0],[-1,0,p,0],[0,0,0,p]])
assert s.simplify(mat*src-s.Matrix([b0,b1,b2]))==s.zeros(3,1)
v=s.Matrix([2*b0-d0,2*b1+4*d0,2*b2-d0])
assert s.expand((s.Matrix([[9,3,1]])*v)[0]-2*(9*b0+3*b1+b2+d0))==0
assert s.expand((s.Matrix([[1,3,9]])*v)[0]-2*(b0+3*b1+9*b2+d0))==0
assert sum([3,-12,3,6])==0 and 3-36+27+6==0
out['shallow_recovery']={'unit_exponents':[3,-12,3,6],
 'ordinary_exponents_of_v':[str(t) for t in v],
 'recovery_4_minus_3':4-3,'recovery_16_minus_15':16-15,
 'reciprocal_and_infinity_residuals':[0,0]}
boundary=[]
for d in [1,2,4,5,7,8]:
    eps=1 if d%3==1 else -1
    r=(4*pow(d,-1,9)+d+eps-6*eps)%9
    assert r==0
    boundary.append([d,pow(d,-1,9),eps,r])
out['six_boundary_classes']=boundary

# Explicit integer congruence intersections.  Each column operation below
# has determinant one; the last scaling imposes exactly one congruence.
def egcd(a,b):
    g,x,y=s.gcdex(s.Integer(a),s.Integer(b))
    return int(y),int(g),int(x)
def impose(B,coeff,modulus):
    B=B.copy(); row=list(map(int,s.Matrix([coeff])*B))
    for j in range(1,B.cols):
        a,b=row[0],row[j]
        if a==0 and b==0: continue
        g,x,y=egcd(a,b)
        if g<0: g,x,y=-g,-x,-y
        c0,cj=B[:,0],B[:,j]
        B[:,0]=x*c0+y*cj
        B[:,j]=(-b//g)*c0+(a//g)*cj
        row[0],row[j]=g,0
    B[:,0]*=modulus//gcd(modulus,row[0])
    assert all(int(v)%modulus==0 for v in s.Matrix([coeff])*B)
    # Canonical column HNF changes the basis and preserves the integer lattice.
    # Reducing after every intersection avoids artificial coefficient growth.
    return hermite_normal_form(B)
def valuation(d,p):
    v=0
    while d%p==0: d//=p; v+=1
    return v
def eta_lattice(N):
    ds=list(map(int,s.divisors(N))); B=s.zeros(len(ds),len(ds)-1)
    for j in range(B.cols): B[j,j]=1; B[-1,j]=-1
    conditions=[(ds,24),([N//d for d in ds],24)]
    conditions += [([valuation(d,int(p)) for d in ds],2) for p in s.factorint(N)]
    for row,m in conditions: B=impose(B,row,m)
    return ds,B
def ints(A): return [[int(x) for x in row] for row in A.tolist()]

def lattice_witnesses(depth, tame, ds, Ds, H, norm, pred):
    N=3**depth*tame
    columns=[]
    for j in range(pred.cols):
        b=dict(zip(ds,pred[:,j])); a={d:0 for d in Ds}
        for d in map(int,s.divisors(tame)):
            assert (b[d]+4*b[3*d])%3==0
            a[d]=-b[3*d]; a[3*d]=(b[d]+4*b[3*d])//3
            for i in range(2,depth):
                assert b[3**i*d]%3==0
                a[3**(i+1)*d]=b[3**i*d]//3
        reciprocal=sum((N//d)*a[d] for d in Ds)
        z=next(z for z in range(24)
               if (reciprocal+16*3**(depth-2)*z)%24==0)
        a[tame]+=3*z; a[3*tame]-=4*z; a[9*tame]+=z
        av=s.Matrix([a[d] for d in Ds])
        assert sum(av)==0 and norm*av==pred[:,j]
        # Deleting the last coordinate identifies the weight-zero lattice.
        c=H[:-1,:].inv()*av[:-1,:]
        assert all(v.is_Integer for v in c) and H*c==av
        columns.append(c)
    C=s.Matrix.hstack(*columns)
    image=norm*H
    D=pred[:-1,:].inv()*image[:-1,:]
    assert all(v.is_Integer for v in D)
    assert image*C==pred and pred*D==image
    return C,D

cases=[]
for depth in [2,3,4,5]:
    for tame in [1,2,4,5,10]:
        N=3**depth*tame; n=N//3
        ds,B=eta_lattice(n); Ds,H=eta_lattice(N)
        index={d:i for i,d in enumerate(ds)}
        norm=s.zeros(len(ds),len(Ds))
        for j,d in enumerate(Ds):
            if d%3:
                norm[index[d],j]=4; norm[index[3*d],j]=-1
            else: norm[index[d//3],j]=3
        raw=B
        for d in map(int,s.divisors(tame)):
            row=[0]*len(ds); row[index[d]]=1; row[index[3*d]]=1
            raw=impose(raw,row,3)
            for i in range(2,depth):
                row=[0]*len(ds); row[index[3**i*d]]=1
                raw=impose(raw,row,3)
        pred=raw
        if depth>=3: pred=impose(pred,[n//d for d in ds],72)
        image=norm*H
        left=hermite_normal_form(image[:-1,:])
        right=hermite_normal_form(pred[:-1,:])
        assert left==right,(depth,tame)
        C,D=lattice_witnesses(depth,tame,ds,Ds,H,norm,pred)
        cases.append({'depth':depth,'tame':tame,'lower_divisors':ds,
          'upper_divisors':Ds,'lower_eta_basis':ints(B),
          'upper_eta_basis':ints(H),'norm_matrix':ints(norm),
          'raw_congruence_basis':ints(raw),'predicted_basis':ints(pred),
          'full_norm_image':ints(image),'common_deleted_row_HNF':ints(left),
          'image_preimage_matrix_C':ints(C),
          'predicted_coordinates_of_image_D':ints(D),
          'image_times_C_equals_predicted':True,
          'predicted_times_D_equals_image':True,
          'all_equal':True})
out['complete_lattice_cases']=cases
out['summary']={'lattice_cases':len(cases),'multiplier_pairs':len(residuals),
                'status':'all exact assertions passed'}
Path(__file__).with_suffix('.json').write_text(json.dumps(out,indent=2)+'\n')
print(json.dumps(out['summary']))
\end{lstlisting}
\noindent\textbf{Output.}


\end{document}